\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=6.75in,paperheight=9.5in,inner=.82in,outer=.78in,top=.83in,bottom=.87in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\Zp}{\ZZ_p}
\newcommand{\Qp}{\QQ_p}
\newcommand{\Cp}{\CC_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}

\newcommand{\HT}{\mathrm{H10}}
\newcommand{\IF}{\mathrm{IF}}
\newcommand{\Succ}{\mathrm{Succ}}
\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\gh}{\mathrm{gh}}
\newcommand{\Wbig}{W}
\newcommand{\Wp}{W_{p^\infty}}
\newcommand{\Sig}[2]{\Sigma^{#1}_{#2}}
\newcommand{\Pii}[2]{\Pi^{#1}_{#2}}
\newcommand{\Del}[2]{\Delta^{#1}_{#2}}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\res}{\!\restriction\!}

\newcommand{\id}{\operatorname{id}}

\providecommand{\cR}{\mathcal R}
\providecommand{\Tot}{\mathrm{Tot}}
\providecommand{\Imm}{\mathrm{Imm}}
\providecommand{\Int}{\operatorname{Int}}
\providecommand{\Path}{\operatorname{Path}}
\hypersetup{pdftitle={Polynomial equations at the top of the analytical hierarchy: entire functions, Witt vectors and sequence rings},pdfauthor={David Ganz}}
\title{Polynomial equations at the top of the analytical hierarchy: entire functions, Witt vectors and sequence rings}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Solvability of polynomial equations in a ring whose elements are infinite objects is a priori a $\Sigma^1_1$ question. We show that this bound is attained by purely existential problems over natural rings. Hilbert's tenth problem for entire functions of two complex variables, with the coordinates and the exponentials $e^{2\pi iz_1}$, $e^{2\pi iz_2}$ named, is $\Sigma^1_1$-complete, and so is its $p$-adic analogue. The ring of big Witt vectors of the integers has the same Diophantine problem as the integers, but with a single Frobenius or Verschiebung operator added the problem becomes $\Sigma^1_1$-complete. Polynomial difference equations in sequences are $\Sigma^1_1$-complete over the integers, the rationals and the reals.

We also determine what keeps neighbouring problems below this level. Over compact rings the sequence problem is $\Pi^0_1$; it is $\Pi^0_1$-complete over the $p$-adic integers and for Witt vectors of the $p$-adic integers with Verschiebung, and decidable over finite rings and, by a theorem of Ovchinnikov, Pogudin and Scanlon, over algebraically closed fields. For rings of entire functions defined by a growth bound the problem is $\Sigma^0_2$-complete. Restricting the solutions of one fixed family of systems to computable, arithmetical or hyperarithmetical entire functions gives $\Sigma^0_3$-complete, arithmetical-jump-complete and $\Pi^1_1$-complete problems. The $\Sigma^1_1$ lower bounds share one mechanism: an integer attached to each factor of a product, a Diophantine shift between factors, and Kleene's theorem on ill-founded recursive trees.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{s:intro}
Hilbert's tenth problem for a ring $R$ asks for an algorithm deciding whether a finite system of polynomial equations has a solution in $R$. Over $\ZZ$ there is none: by the theorem of Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Mat70}, solvability over $\ZZ$ is complete for the computably enumerable sets, that is, $\Sig01$-complete. The same level has since been established for many rings and fields; see the surveys \cite{PheidasZahidi,Poonen}. In all these cases the hard direction is a reduction from the halting problem, and the easy direction is the observation that solutions, being finite objects, can be enumerated.

When the elements of $R$ are infinite objects, such as entire functions, infinite sequences or Witt vectors, the easy direction disappears. A solution is then a real number's worth of data, and the statement ``there is a solution'' is a priori only $\Sig11$: an existential quantifier over Baire space followed by an arithmetical condition. Between $\Sig01$ and $\Sig11$ lies the whole arithmetical and hyperarithmetical hierarchy. The undecidability proofs known for rings of analytic functions \cite{LipshitzPheidas,GFP,PheidasVidaux,CGPPV,PastenOrder} reduce from Hilbert's tenth problem over $\ZZ$ and therefore give $\Sig01$-hardness, with no information on where in this range the problem lies.

This paper shows that the a priori bound is attained, by purely existential problems over rings that occur in nature, and it determines what prevents it from being attained in neighbouring rings. Throughout, $\HT(R;L)$ denotes the set of finite systems of equations between terms built from $+$, $\cdot$, the integers and a set $L$ of named constants and unary operations, that have a solution in $R$ (Definition~\ref{d:h10}). No quantifier alternation and no extra predicates are involved.

\subsection{Entire functions}
Let $\OO(\CC^2)$ be the ring of entire functions of two complex variables, and let $\OO(\Cp^2)$ be the ring of power series in two variables over $\Cp$ that converge everywhere. Put $s(z)=\prod_{n\ge0}(1-p^nz)$, an entire function on $\Cp$ with simple zeros at the points $p^{-n}$.

\begin{theorem}\label{t:mainA}
\begin{enumerate}
\item $\HT(\OO(\CC^2);z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2})$ is $\Sig11$-complete.
\item For every prime $p$, $\HT(\OO(\Cp^2);z_1,z_2,s(z_1),s(z_2))$ is $\Sig11$-complete.
\end{enumerate}
In particular neither problem is arithmetical or hyperarithmetical, and in each case the set of unsolvable systems is $\Pii11$-complete.
\end{theorem}

Part (1) is Theorem~\ref{t:entire} and part (2) is Theorem~\ref{t:padic}. The mechanism is the following. Modulo $e^{2\pi iz_2}-1$, an entire function of two variables is the same thing as an arbitrary sequence of entire functions of one variable, one on each line $z_2=n$ (Lemma~\ref{l:lines}). On a single line the integers are a Diophantine set of constants, by a one-variable argument (Lemma~\ref{l:intconst}; in the $p$-adic case by the rigidity of a Pell equation, Lemma~\ref{l:pell}). A single unknown function therefore carries an arbitrary sequence of integers, one per line. Lines in the other direction meet the horizontal lines at the points $(n,n)$ and $(n+1,n)$, and a function that is constant along them transports the integer of line $n+1$ to line $n$. This is a successor relation between consecutive lines, and with it one can say that the sequence is an infinite path through a computable tree. The existence of such a path is the standard $\Sig11$-complete problem.

The exponentials can be replaced. Section~\ref{s:tilt} shows that $e^{2\pi iz_2}$ may be replaced by $e^{2\pi i(z_2-\omega z_1)}$ for any $\omega\in\CC$ with the same reduction (Theorem~\ref{t:tilt}); arithmetic properties of the slope play no role, because the slope is itself Diophantine. It also gives a criterion in terms of the zero set of a one-variable function $s$ (Theorem~\ref{t:zeroset}), which applies to $\sin\pi z$, to $1/\Gamma$ and to several canonical products (Corollary~\ref{c:B-examples}). In the plain language $\{z_1,z_2\}$ the same conclusion holds under a hypothesis on one-variable entire functions which we state precisely and do not prove (Theorem~\ref{t:plain}). Hilbert's tenth problem for entire functions of one complex variable, in the language $\{z\}$, remains open; nothing in this paper decides it.

\subsection{Witt vectors}
The ring $\Wbig(\ZZ)$ of big Witt vectors of the integers embeds, through its ghost components, into $\ZZ^{\NN_{\ge1}}$ as the subring cut out by Dwork's congruences (Lemma~\ref{l:dwork}). It carries the Frobenius operators $F_m$ and the Verschiebung operators $V_m$; the $F_m$ are the Adams operations of its $\lambda$-ring structure. As a ring, $\Wbig(\ZZ)$ has the same Diophantine problem as $\ZZ$. One operator changes this completely.

\begin{theorem}\label{t:mainB}
Let $\Phi$ be a finite or computable set of operators among the $F_m$ and $V_m$, $m\ge1$.
\begin{enumerate}
\item If $\Phi$ contains $F_m$ or $V_m$ for some $m\ge2$, then $\HT(\Wbig(\ZZ);\Phi)$ is $\Sig11$-complete. Otherwise it equals $\HT(\ZZ)$ and is $\Sig01$-complete.
\item For every prime $p$ and every nonempty $\Phi\subseteq\{F,V\}$, the $p$-typical problem $\HT(\Wp(\ZZ);\Phi)$ is $\Sig11$-complete.
\item Over $\Zp$ the problems $\HT(\Wbig(\Zp);\Phi)$ and $\HT(\Wp(\Zp);\Phi)$ are $\Pii01$. They are $\Pii01$-complete when $\Phi$ contains $V_p$, respectively $V$.
\end{enumerate}
\end{theorem}

This combines Proposition~\ref{p:wittring}, Theorems~\ref{t:wittV}, \ref{t:wittF} and~\ref{t:wittZp}, and Corollary~\ref{c:E-all}. The case of a single Frobenius is the delicate one, since $F_m$ is a ring endomorphism and positive existential formulas cannot separate an element from its images (Proposition~\ref{p:wittobs}). It is handled by passing to ratios, which turns the problem into one about rational sequences with a shift, and then by an Archimedean device of Pogudin, Scanlon and Wibmer \cite{PSW} that forces integrality.

\subsection{Sequence rings}
The simplest rings in which the phenomenon can be studied are the rings $A^\NN$ of sequences in a ring $A$, with coordinatewise operations and the shift $\sigma$. A system of equations over $(A^\NN,\sigma)$ is a system of polynomial difference equations to be solved in sequences.

\begin{theorem}\label{t:mainC}
\begin{enumerate}
\item If $A$ is a finite ring, $\HT(A^\NN,\sigma)$ is decidable.
\item If $A$ is an algebraically closed field, $\HT(A^\NN,\sigma)$ is decidable \textup{(Ovchinnikov, Pogudin and Scanlon \cite{OPS})}.
\item $\HT(\Zp^\NN,\sigma)$ is $\Pii01$-complete.
\item For every subring $A$ of $\RR$, $\HT(A^\NN,\sigma)$ is $\Sig11$-hard. It is $\Sig11$-complete for $A=\ZZ$, $\QQ$, the real algebraic numbers, and $\RR$.
\end{enumerate}
\end{theorem}

Parts (1)--(4) are Proposition~\ref{p:finite} and Theorems~\ref{t:seqC}, \ref{t:seqZp} and~\ref{t:seqR}; Table~\ref{tab:D-summary} collects further cases. Undecidability over real sequences is due to Pogudin, Scanlon and Wibmer \cite{PSW}; the exact level is new. In (3) the lower bound encodes a Turing machine tape in the digits of two $p$-adic integers, one for each half of the tape, and uses the undecidability of the immortality problem \cite{Hooper,KariOllinger}.

\subsection{One principle and its limits}
The $\Sig11$ lower bounds above have a common shape: an integer attached to each factor of a product, a Diophantine shift between factors, and Kleene's tree problem. For entire functions, integer sequences and Witt vectors with Verschiebung they are instances of one statement; for real and rational sequences and for Witt vectors with Frobenius the integers are not directly available and integrality is forced by a countdown argument (Lemma~\ref{l:countdown}). A \emph{sequence coding} in a structure $M$ (Definition~\ref{d:coding}) is a Diophantine way of attaching an integer sequence to each element of a Diophantine set, such that every sequence occurs and polynomial relations between consecutive terms are Diophantine.

\begin{theorem}\label{t:mainD}
\begin{enumerate}
\item If $M$ has a sequence coding, then $\HT(M)$ is $\Sig11$-hard; if moreover $M$ has a $\Sig11$ presentation, it is $\Sig11$-complete \textup{(Theorem~\ref{t:principle})}. A sufficient condition is a family of ring homomorphisms $\rho_k$ on $M$ with Diophantine common kernel, a Diophantine set of elements with integer images realising every integer sequence, and a Diophantine relation shifting the index \textup{(Theorem~\ref{t:product})}.
\item If $A$ is a compact Hausdorff topological ring with continuous operations, or is positively $\aleph_0$-saturated, and $\HT(A)$ is decidable or merely $\Pii01$, then $\HT(A^\NN,\sigma)$ is $\Pii01$ \textup{(Theorem~\ref{t:cap})}.
\item Let $G\subseteq\OO(\CC^2)$ be a ring of entire functions defined by a growth bound of exponential type or of finite order. Then $\HT(G;z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2})$ is $\Sig02$-complete \textup{(Theorem~\ref{t:growth})}.
\end{enumerate}
\end{theorem}

Thus the level is governed by two features of the factors over which the product is formed. A discrete unbounded Diophantine set, the integers, lifts the problem to $\Sig11$. Compactness brings it down to $\Pii01$, and within the compact range the level can be $\Pii01$-complete ($\Zp$) or decidable ($\CC$, finite rings). A growth condition on the witnesses, which makes the space of candidate solutions $\sigma$-compact, brings the two-variable problem down to $\Sig02$. Restricting instead the effectivity of the witnesses produces every intermediate level: for one and the same computable family of systems over $\OO(\CC^2)$, solvability by computable functions is $\Sig03$-complete, by arithmetical functions it is computably enumerable in $\emptyset^{(\omega)}$ and complete for that class, by hyperarithmetical functions it is $\Pii11$-complete, and by arbitrary entire functions it is $\Sig11$-complete (Theorem~\ref{t:ladder}). Finally, no invariant of the shape of a system bounds the ordinal rank of its unsolvability: for every $\Pii11$-norm on the unsolvable systems, a family differing in one integer coefficient is cofinal (Proposition~\ref{p:ranks}).

\subsection{Relation to earlier work}
Robinson \cite{Robinson51} proved that the first-order theory of the ring of entire functions is undecidable, and Becker, Henson and Rubel \cite{BHR} studied the expressive power of the full first-order language of such rings. These results concern formulas with arbitrary quantifier alternations. For existential sentences, Lipshitz and Pheidas \cite{LipshitzPheidas} and Garcia-Fritz and Pasten \cite{GFP} proved undecidability for non-Archimedean entire functions in one variable, Pheidas and Vidaux \cite{PheidasVidaux} for complex meromorphic functions in several variables, Chompitaki, Garcia-Fritz, Pasten, Pheidas and Vidaux \cite{CGPPV} for exponential polynomials, and Pasten \cite{PastenOrder} for holomorphic functions of bounded order. We use the Pell rigidity underlying \cite{LipshitzPheidas,GFP} in Section~\ref{s:padic}. The combinatorial ancestor of the coupling between lines is Harel's theorem that the recurring domino problem is $\Sig11$-complete \cite{Harel}; the comparison is made in Remark~\ref{r:A-harel}.

The paper continues three earlier ones. In \cite{Ganz1} it is shown that for a bilinear map over a commutative ring of finite type the associated Diophantine problem is decidable when the image generates a finite group and is otherwise $\Sig01$-complete. Rings of finite type have finitely presented elements, so $\Sig01$ is the ceiling there. The present paper treats the first rings beyond finite type and finds that the dichotomy is replaced by the range from decidable through $\Pii01$ and $\Sig02$ to $\Sig11$, with compactness playing the part that finiteness of the image plays in \cite{Ganz1}. In \cite{Ganz2}, $\Sig11$-completeness was obtained for sentences with two quantifier blocks over the real field expanded by a predicate, for an extension problem on an infinite cyclic cover, and for an observation problem on integer strips with a shift \cite[\S\S4.3, 15, 18]{Ganz2}; all three were derived from one tree problem \cite[Theorem~D]{Ganz2}. Here the same tree problem is reached by a single block of existential quantifiers over rings given in advance, and the strips of \cite{Ganz2} reappear as the model case $\ZZ^\NN$ of Section~\ref{s:seq} (Remark~\ref{r:D-ganz2}). Rational points and Hilbert's tenth problem over $\QQ$, the subject of \cite{Ganz3}, are not used.

\subsection{Organisation}
Section~\ref{s:prelim} fixes conventions, proves the form of Kleene's theorem that is used, and gives the $\Sig11$ upper bound. Section~\ref{s:principle} contains the principle, the compactness cap and the statement on ranks. Sections~\ref{s:entire} and~\ref{s:tilt} treat complex entire functions, Section~\ref{s:padic} the $p$-adic case and Section~\ref{s:growth} growth bounds and effective witnesses. Section~\ref{s:seq} treats sequence rings and Section~\ref{s:witt} Witt vectors. Section~\ref{s:synthesis} collects the results in one table and lists open problems. Sections~\ref{s:entire}--\ref{s:witt} depend on Sections~\ref{s:prelim} and~\ref{s:principle} and, except for the use of Section~\ref{s:seq} in Section~\ref{s:witt} and of Section~\ref{s:entire} in Sections~\ref{s:tilt}--\ref{s:growth}, can be read independently.

\section{Preliminaries}\label{s:prelim}

This section fixes the objects of the paper and the recursion-theoretic facts we use. In \S\ref{ss:A-structures} we define structures, their Hilbert tenth problems and Diophantine sets, and record exactly which Boolean operations Diophantine sets are closed under. In \S\ref{ss:A-hier} we recall the arithmetical and analytical hierarchies. In \S\ref{ss:A-trees} we introduce a uniformly computable family of trees $T_e$, prove that the set $\IF$ of indices of trees with an infinite path is $\Sig11$-complete, and construct one integer polynomial $U$ that describes the successor relation of all the trees $T_e$ at once; this polynomial is the only input from the DPRM theorem needed in the paper. In \S\ref{ss:A-pres} we prove the upper bound: if the elements of a structure can be coded by points of Baire space so that equality and the operations are $\Sig11$, then its Hilbert tenth problem is $\Sig11$.

\subsection{Structures and Diophantine sets}\label{ss:A-structures}

All rings are commutative with identity.

\begin{definition}\label{d:h10}
A \emph{structure} $(M,L)$ consists of a commutative ring $M$ and a set $L$ of symbols, each of which is either a constant symbol $c$, interpreted as an element $c^M\in M$, or a unary operation symbol $f$, interpreted as a map $f^M\colon M\to M$. The set $L$ is finite, or $L=\{\ell_0,\ell_1,\dots\}$ is \emph{computable}, meaning that the kind of $\ell_i$ (constant or operation) is a computable function of $i$. We write $M$ for $(M,L)$ when $L$ is clear from the context. \emph{$L$-terms} are built from variables and integers by $+$, $-$, $\cdot$, the constants of $L$ and the unary operations of $L$; the integer $n$ denotes $n\cdot1_M$. An \emph{equation} is an expression $t=s$ between $L$-terms, and a \emph{system} is a finite set of equations. A system $\Phi(x_1,\dots,x_v)$ is \emph{solvable in $M$} if some $\bar a\in M^v$ satisfies all its equations. Terms and systems are finite strings over a computable alphabet; we fix a G\"odel numbering and regard sets of systems as subsets of $\NN$. The \emph{Hilbert tenth problem} of $M$ is
\[\HT(M)=\HT(M,L)=\{\Phi:\ \Phi\text{ is a system solvable in }M\}.\]
A set $X\subseteq M^j$ is \emph{Diophantine} if there is a system $\Phi(x_1,\dots,x_j,y_1,\dots,y_r)$ with
\[X=\{\bar a\in M^j:\ \exists\bar b\in M^r\ \ M\models\Phi(\bar a,\bar b)\}.\]
The formula $\exists\bar y\bigwedge_{(t=s)\in\Phi}t=s$ is then a \emph{Diophantine definition} of $X$. Diophantine formulas are positive-existential and contain conjunctions only; no parameters other than the named constants occur. Disjunctions are not part of the definition. They are available when $M$ is a domain (Lemma~\ref{l:A-closure}(iii)), and every use of them below is flagged as such.
\end{definition}

\begin{lemma}\label{l:A-closure}
Let $(M,L)$ be a structure.
\begin{enumerate}
\item[(i)] Every system is equivalent to a system of the form $\{t_1=0,\dots,t_n=0\}$.
\item[(ii)] Diophantine relations are closed under finite intersection, existential projection, substitution of $L$-terms for variables, and the addition of dummy variables. From Diophantine definitions of the inputs one computes a Diophantine definition of the output.
\item[(iii)] If $M$ is a domain, the union of two Diophantine subsets of $M^j$ is Diophantine, uniformly: if $X$ is defined by $\exists\bar y\bigwedge_{i\le p}t_i(\bar x,\bar y)=0$ and $Y$ by $\exists\bar z\bigwedge_{j\le q}s_j(\bar x,\bar z)=0$, with $\bar y$ and $\bar z$ disjoint, then $X\cup Y$ is defined by $\exists\bar y\bar z\bigwedge_{i,j}t_i(\bar x,\bar y)s_j(\bar x,\bar z)=0$.
\item[(iv)] $\HT(M)$ is closed under conjunction: there is a computable map $(\Phi,\Psi)\mapsto\Phi\wedge\Psi$ with $\Phi\wedge\Psi\in\HT(M)$ if and only if $\Phi,\Psi\in\HT(M)$. If $M$ is a domain there is also a computable $(\Phi,\Psi)\mapsto\Phi\vee\Psi$ with $\Phi\vee\Psi\in\HT(M)$ if and only if $\Phi\in\HT(M)$ or $\Psi\in\HT(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Replace $t=s$ by $t-s=0$.
(ii) Let $X$ be defined by $\exists\bar y\,\Phi(\bar x,\bar y)$ and $Y$ by $\exists\bar z\,\Psi(\bar x,\bar z)$, with the bound variables renamed apart. Then $X\cap Y$ is defined by $\exists\bar y\bar z\,(\Phi\cup\Psi)$. The projection $\{\bar a:\exists b\ (\bar a,b)\in X\}$ of $X\subseteq M^{j+1}$ is defined by $\exists x_{j+1}\bar y\,\Phi$. Substituting terms for the free variables of $\Phi$, or adding variables that occur in no equation, gives definitions of the substituted and the enlarged relation. All of these are syntactic operations and computable.
(iii) If $\bar a\in X$ with witness $\bar b$, then $(\bar b,\bar 0)$ makes all products vanish, and symmetrically for $Y$. Conversely, let $\bar b,\bar c$ make all products $t_i(\bar a,\bar b)s_j(\bar a,\bar c)$ vanish. If $t_i(\bar a,\bar b)=0$ for all $i$ then $\bar a\in X$. Otherwise $t_{i_0}(\bar a,\bar b)\ne0$ for some $i_0$, and since $M$ is a domain, $s_j(\bar a,\bar c)=0$ for every $j$, so $\bar a\in Y$.
(iv) Take $\Phi\wedge\Psi=\Phi\cup\Psi'$, where $\Psi'$ is $\Psi$ with its variables renamed apart from those of $\Phi$. For a domain, write both systems as in (i) and apply (iii) with $j=0$.
\end{proof}

\begin{remark}[Systems versus single equations]\label{r:A-single}
Over $\ZZ$ a system $t_1=\dots=t_n=0$ is equivalent to the single equation $\sum t_i^2=0$. In general a system can be replaced by one equation when there is an \emph{anisotropic} term $F(u,v)$, that is, an $L$-term with $F(u,v)=0\iff u=v=0$ in $M$. Then $t_1=\dots=t_n=0$ is equivalent to $F(t_1,F(t_2,\dots F(t_{n-1},t_n)\dots))=0$. The term $u^2+v^2$ is anisotropic in every subring of a product of formally real fields, for example $\ZZ$, $\ZZ^\NN$, $\RR^\NN$. No anisotropic term exists in $\CC$ or in $\CC^\NN$ (ring language). Indeed, a nonconstant $F\in\CC[u,v]$ with $F(0,0)=0$ has infinitely many zeros in $\CC^2$: if $\deg_uF=d\ge1$, then $F(\cdot,v)$ has a root for each of the infinitely many $v$ at which the leading coefficient does not vanish, and if $d=0$ then $F=F(v)$ vanishes on a whole line. Constant sequences then give nontrivial zeros in $\CC^\NN$. So being a domain is neither necessary nor sufficient for the reduction. We never reduce systems to single equations: all results of this paper concern finite systems, as in Definition~\ref{d:h10}.
\end{remark}

\subsection{The arithmetical and analytical hierarchies}\label{ss:A-hier}

We use the standard notions of computability \cite{Rogers} and the effective descriptive set theory of \cite[Ch.~3--4]{Moschovakis}, and we recall only what is needed. Let $\NN^\NN$ be Baire space and $\NN^{<\NN}$ the set of finite sequences of natural numbers. For $\alpha\in\NN^\NN$ and $t\in\NN$ we write $\alpha\res t=(\alpha(0),\dots,\alpha(t-1))$. A \emph{relation} is a subset $P$ of a product space $X=\NN^k\times(\NN^\NN)^l$. It is \emph{computable} if some oracle Turing machine decides $P(\bar n,\bar\alpha)$ with oracles $\bar\alpha$. The classes are defined as follows:
\begin{itemize}
\item $P$ is $\Sig01$ if $P(x)\iff\exists t\,R(x,t)$ with $R$ computable; $\Sig0{n+1}$ relations are the projections $\exists t\,Q(x,t)$ of $\Pii0n$ relations $Q$; $\Pii0n$ is the class of complements of $\Sig0n$ relations, and $\Del0n=\Sig0n\cap\Pii0n$. A relation is \emph{arithmetical} if it lies in $\bigcup_n\Sig0n$. On $\NN^k$ these are the classical classes of Kleene and Mostowski, and the arithmetical relations are those definable in $(\NN,+,\cdot)$. With function arguments they are the relations definable by first-order formulas of arithmetic in which the $\alpha_i$ appear as unary function symbols.
\item $P$ is $\Sig11$ if $P(x)\iff\exists\beta\in\NN^\NN\,Q(x,\beta)$ with $Q$ in $\Pii01$; $\Sig1{n+1}$ is the class of projections along $\NN^\NN$ of $\Pii1n$ relations; $\Pii1n$ is the class of complements of $\Sig1n$ relations, and $\Del1n=\Sig1n\cap\Pii1n$.
\end{itemize}
We use these facts.

\smallskip
\noindent(F1) \emph{Closure.} For $n\ge1$ the class $\Sig1n$ contains all arithmetical relations and is closed under computable substitution, $\wedge$, $\vee$, bounded number quantifiers, $\exists^\NN$, $\forall^\NN$ and $\exists^{\NN^\NN}$ \cite[3E.2, 3E.3]{Moschovakis}. In particular $\exists\beta\,B(x,\beta)$ is $\Sig11$ whenever $B$ is arithmetical, and every arithmetical relation is $\Del11$.

\noindent(F2) \emph{Kleene normal form.} $P\subseteq\NN^k$ is $\Sig11$ if and only if there is a computable $R\subseteq\NN^k\times\NN$ with $P(\bar n)\iff\exists\alpha\,\forall t\,R(\bar n,\seq{\alpha\res t})$, where $\seq{\cdot}$ is the coding of finite sequences of \eqref{eq:A-code} below \cite[4A.1(ii)]{Moschovakis}, \cite{Kleene55}.

\noindent(F3) \emph{Reductions.} For $A,B\subseteq\NN$, $A\le_mB$ if there is a total computable $f$ with $n\in A\iff f(n)\in B$. A set $B$ is \emph{$\Gamma$-hard} if $A\le_mB$ for every $A\in\Gamma$, and \emph{$\Gamma$-complete} if moreover $B\in\Gamma$. Each class above is closed downward under $\le_m$, by closure under computable substitution.

\noindent(F4) \emph{Suslin--Kleene.} A set $A\subseteq\NN$ is $\Del11$ if and only if it is hyperarithmetical, that is, computable in one of Kleene's sets $H_a$, $a\in\mathcal O$ \cite{Kleene55}; see \cite[7B.4, 7B.6]{Moschovakis} for the theorem in the form used in effective descriptive set theory.
\smallskip

\subsection{Trees, the set $\IF$, and one polynomial for all successor relations}\label{ss:A-trees}

\paragraph{Coding of finite sequences.} Let $\pi(x,y)=\tfrac12(x+y)(x+y+1)+y$ be Cantor's pairing function, a bijection $\NN^2\to\NN$ with $\pi(x,y)\ge x$. Define $\seq\sigma\in\NN$ for $\sigma\in\NN^{<\NN}$ by recursion on the length:
\begin{equation}\label{eq:A-code}
\seq{()}=0,\qquad \seq{\sigma^\frown j}=\pi(\seq\sigma,j)+1 .
\end{equation}
This is a bijection $\NN^{<\NN}\to\NN$. Indeed, by strong induction on $c\in\NN$, $c$ has exactly one preimage. For $c=0$ it is $()$, since codes of nonempty sequences are positive. For $c>0$, write $c-1=\pi(x,j)$ uniquely. Then $x\le c-1<c$, so $x=\seq\sigma$ for exactly one $\sigma$, and $\sigma^\frown j$ is the only preimage of $c$. Decoding is computable, and so are the length and the entries of the sequence coded by $c$. We identify a set of finite sequences with its set of codes. In particular, if $\tau\sqsubseteq\sigma$ ($\tau$ an initial segment of $\sigma$) then $\seq\tau\le\seq\sigma$.

\paragraph{Trees.} A \emph{tree} is a set $T\subseteq\NN^{<\NN}$ closed under initial segments. An \emph{infinite path} of $T$ is an $\alpha\in\NN^\NN$ with $\alpha\res t\in T$ for all $t$. For a tree $T$ and integers $a,b\in\ZZ$ we write
\[\Succ_T(a,b)\iff \exists\sigma\in\NN^{<\NN}\ \exists j\in\NN\ \bigl(a=\seq\sigma\ \wedge\ b=\seq{\sigma^\frown j}\ \wedge\ \sigma^\frown j\in T\bigr).\]
By \eqref{eq:A-code}, $\Succ_T(a,b)$ holds if and only if $a,b\in\NN$, $b\ge1$, the first component of $\pi^{-1}(b-1)$ is $a$, and $b\in T$. In particular $\Succ_T$ is false whenever $a<0$ or $b<0$.

Let $\varphi_e$ be the $e$-th partial computable function of one variable, and write $\varphi_{e,s}(x)=y$ if the $e$-th machine on input $x$ halts within $s$ steps with output $y$. This relation is computable in $(e,s,x,y)$, it is monotone in $s$, and it is false for $s=0$. Put
\begin{equation}\label{eq:A-Te}
T_e=\{\sigma\in\NN^{<\NN}:\ \text{there is no }\tau\sqsubseteq\sigma\text{ with }\varphi_{e,|\sigma|}(\seq\tau)=0\}.
\end{equation}

\begin{lemma}\label{l:trees}
\begin{enumerate}
\item[(a)] Each $T_e$ is a tree, and $\{(e,\sigma):\sigma\in T_e\}$ is computable.
\item[(b)] $\IF=\{e:T_e\text{ has an infinite path}\}$ is $\Sig11$-complete, and $\mathrm{WF}=\NN\setminus\IF$ is $\Pii11$-complete.
\item[(c)] There are $m\in\NN$ and a polynomial $U(e,a,b,c_1,\dots,c_m)\in\ZZ[e,a,b,c_1,\dots,c_m]$ such that for all $e\in\NN$ and all $a,b\in\ZZ$
\begin{equation}\label{eq:A-U}
\begin{aligned}
\Succ_{T_e}(a,b)&\iff\exists\bar c\in\ZZ^m\ \ U(e,a,b,\bar c)=0\\
&\iff\exists\bar c\in\NN^m\ \ U(e,a,b,\bar c)=0.
\end{aligned}
\end{equation}
\end{enumerate}
We put $P_e(a,b,\bar c)=U(e,a,b,\bar c)\in\ZZ[a,b,\bar c]$, which is computable from $e$.
\end{lemma}

\begin{proof}
(a) To decide whether $\sigma\in T_e$, list the $|\sigma|+1$ initial segments $\tau$ of $\sigma$ and run the $e$-th machine on each $\seq\tau$ for $|\sigma|$ steps. If $\sigma'\sqsubseteq\sigma$ and $\sigma'\notin T_e$, there is $\tau\sqsubseteq\sigma'$ with $\varphi_{e,|\sigma'|}(\seq\tau)=0$. Then $\tau\sqsubseteq\sigma$ and, by monotonicity, $\varphi_{e,|\sigma|}(\seq\tau)=0$, so $\sigma\notin T_e$. Hence $T_e$ is closed under initial segments.

(b) $e\in\IF\iff\exists\alpha\,\forall t\ \alpha\res t\in T_e$. The matrix is $\Pii01$ by (a), so $\IF\in\Sig11$. Now let $P\subseteq\NN$ be $\Sig11$. By (F2), $P(n)\iff\exists\alpha\forall t\,R(n,\seq{\alpha\res t})$ with $R$ computable. Let $g(n,x)=1$ if $R(n,x)$ and $g(n,x)=0$ otherwise. By the $s$-$m$-$n$ theorem there is a total computable $h$ with $\varphi_{h(n)}(x)=g(n,x)$ for all $n,x$. We claim that $\alpha$ is an infinite path of $T_{h(n)}$ if and only if $R(n,\seq{\alpha\res t})$ for all $t$. Suppose that $R(n,\seq{\alpha\res t_0})$ fails. Then $\varphi_{h(n)}(\seq{\alpha\res t_0})=0$ with some halting time $s$, and for $t\ge\max(t_0,s)$ the segment $\tau=\alpha\res t_0$ witnesses $\alpha\res t\notin T_{h(n)}$. Conversely, if $R(n,\seq{\alpha\res t})$ holds for all $t$, then $\varphi_{h(n)}(\seq\tau)=1\ne0$ for every initial segment $\tau$ of $\alpha$, so every $\alpha\res t$ lies in $T_{h(n)}$. Hence $P\le_m\IF$ via $h$. If $P$ is $\Pii11$, then $\NN\setminus P\le_m\IF$ via some $h$, and the same $h$ reduces $P$ to $\mathrm{WF}$.

(c) The relation $S(e,a,b)\iff\Succ_{T_e}(a,b)$ on $\NN^3$ is computable by (a) and the description of $\Succ$ after \eqref{eq:A-code}. By the theorem of Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Mat70} (see \cite{MatBook}), every computably enumerable relation on $\NN^k$ is Diophantine over $\NN$. So there are $n$ and $Q\in\ZZ[e,a,b,y_1,\dots,y_n]$ with $S(e,a,b)\iff\exists\bar y\in\NN^n\ Q(e,a,b,\bar y)=0$ for all $(e,a,b)\in\NN^3$. Write $q(w_1,\dots,w_4)=w_1^2+w_2^2+w_3^2+w_4^2$, and let $\bar w_1,\dots,\bar w_n,\bar u,\bar v$ be disjoint quadruples of variables. Put $m=4n+8$ and
\[U(e,a,b,\bar w,\bar u,\bar v)=Q\bigl(e,a,b,q(\bar w_1),\dots,q(\bar w_n)\bigr)^2+\bigl(a-q(\bar u)\bigr)^2+\bigl(b-q(\bar v)\bigr)^2.\]
Let $e\in\NN$ and $a,b\in\ZZ$. A sum of three squares of integers vanishes only if each term does. So $U=0$ at an integer point means $a=q(\bar u)\ge0$, $b=q(\bar v)\ge0$ and $Q(e,a,b,y_1,\dots,y_n)=0$ with $y_i=q(\bar w_i)\in\NN$, whence $S(e,a,b)$. Conversely, if $\Succ_{T_e}(a,b)$ then $a,b\in\NN$ and some $\bar y\in\NN^n$ has $Q(e,a,b,\bar y)=0$. By Lagrange's four-squares theorem we can write $a$, $b$ and each $y_i$ as values of $q$, and this gives an integer zero of $U$. Since $U$ depends on the variables $\bar w,\bar u,\bar v$ only through their squares, replacing an integer zero by its absolute values gives a zero in $\NN^m$. This proves \eqref{eq:A-U}.
\end{proof}

\begin{lemma}\label{l:path}
Let $T$ be a tree and $k_0\in\NN$. If integers $d_{k_0},d_{k_0+1},\dots$ satisfy $\Succ_T(d_k,d_{k+1})$ for all $k\ge k_0$, then $T$ has an infinite path. No condition is imposed on $d_{k_0}$ (it need not code the root). Conversely, if $\alpha$ is an infinite path of $T$, then $d_k=\seq{\alpha\res k}$ satisfies $\Succ_T(d_k,d_{k+1})$ for all $k\ge0$. If $T=T_e$, there are then $\bar c(k)\in\NN^m\subseteq\ZZ^m$ with $P_e(d_k,d_{k+1},\bar c(k))=0$ for all $k$.
\end{lemma}

\begin{proof}
By the definition of $\Succ_T$ and the injectivity of \eqref{eq:A-code}, each $d_k$ ($k\ge k_0$) is the code of a unique $\sigma_k$, and $\sigma_{k+1}=\sigma_k^\frown j_k\in T$ for some $j_k$. Thus $\sigma_{k_0}\sqsubseteq\sigma_{k_0+1}\sqsubseteq\cdots$ and $|\sigma_k|=|\sigma_{k_0}|+k-k_0$. Let $\alpha(i)=\sigma_k(i)$ for any $k$ with $|\sigma_k|>i$; this does not depend on $k$. For every $t$, $\alpha\res t$ is an initial segment of $\sigma_k$ for all large $k>k_0$. Since $\sigma_k\in T$ and $T$ is closed under initial segments, $\alpha\res t\in T$. The converse holds because $\alpha\res(k+1)=(\alpha\res k)^\frown\alpha(k)\in T$, and the witnesses come from \eqref{eq:A-U}.
\end{proof}

\begin{corollary}\label{c:nothyp}
Let $A\subseteq\NN$ be $\Sig11$-complete, for example $A=\IF$. Then $A$ is not $\Pii11$. In particular $A$ is neither hyperarithmetical nor arithmetical, and $\NN\setminus A$ is $\Pii11$-complete.
\end{corollary}

\begin{proof}
By the $s$-$m$-$n$ theorem let $s$ be total computable with $\varphi_{s(e,n)}(x)\simeq\varphi_e(\pi(n,x))$, and put $V(e,n)\iff s(e,n)\in\IF$. Then $V$ is $\Sig11$. Every $\Sig11$ set $P$ has the form $\{n:V(e,n)\}$: with $R$ and $g$ as in the proof of Lemma~\ref{l:trees}(b), choose $e$ with $\varphi_e(\pi(n,x))=g(n,x)$. Then $\varphi_{s(e,n)}=g(n,\cdot)$ is total with values in $\{0,1\}$, and the argument of Lemma~\ref{l:trees}(b), which used only this property of $\varphi_{h(n)}$, shows that $T_{s(e,n)}$ has an infinite path if and only if $P(n)$. So $P(n)\iff V(e,n)$. Suppose $\IF\in\Pii11$. Then $V\in\Pii11$ by (F3), so $D=\{n:\neg V(n,n)\}$ is $\Sig11$ and $D=\{n:V(e_0,n)\}$ for some $e_0$. This gives $V(e_0,e_0)\iff e_0\in D\iff\neg V(e_0,e_0)$, a contradiction. For a general $\Sig11$-complete $A$ we have $\IF\le_mA$, so $A\in\Pii11$ would give $\IF\in\Pii11$. Hence $A\notin\Del11$, so $A$ is not hyperarithmetical by (F4), and not arithmetical by (F1). Finally, if $B\in\Pii11$ then $\NN\setminus B\le_mA$ via some $f$, and $f$ also reduces $B$ to $\NN\setminus A$, which is $\Pii11$. (Compare the hierarchy theorem \cite[3F.7]{Moschovakis}.)
\end{proof}

\subsection{Presentations and the upper bound}\label{ss:A-pres}

\begin{definition}\label{d:presentation}
Let $\Gamma$ be one of the classes $\Sig1n$ ($n\ge1$), or the class of arithmetical relations. A \emph{$\Gamma$ presentation} of a structure $(M,L)$, with $0,1$ counted among the constants of $L$, is a set $D\subseteq\NN^\NN$ together with a surjection $\nu\colon D\to M$ such that the following relations are in $\Gamma$:
$D$;
$E=\{(\alpha,\beta)\in D^2:\nu\alpha=\nu\beta\}$;
$\mathrm{Add}=\{(\alpha,\beta,\gamma)\in D^3:\nu\alpha+\nu\beta=\nu\gamma\}$;
$\mathrm{Mul}=\{(\alpha,\beta,\gamma)\in D^3:\nu\alpha\cdot\nu\beta=\nu\gamma\}$;
$\mathrm{Con}=\{(i,\alpha):\ell_i\text{ is a constant},\ \alpha\in D,\ \nu\alpha=\ell_i^M\}$; and
$\mathrm{Op}=\{(i,\alpha,\beta):\ell_i\text{ is an operation},\ \alpha,\beta\in D,\ \nu\beta=\ell_i^M(\nu\alpha)\}$.
An arithmetical presentation is in particular a $\Sig11$ presentation, by (F1). For the results of this paper the relevant case is $\Gamma=\Sig11$.
\end{definition}

\begin{lemma}\label{l:upper}
If $(M,L)$ has a $\Sig1n$ presentation ($n\ge1$), then $\HT(M)\in\Sig1n$. In particular, a structure with an arithmetical or $\Sig11$ presentation has $\HT(M)\in\Sig11$.
\end{lemma}

\begin{proof}
\emph{Flattening.} Given a system $\Phi$ in variables $x_1,\dots,x_v$, list the distinct subterms $\tau_1,\dots,\tau_N$ of its terms, with the variables first, after first rewriting every integer $n\ge2$ as $1+\dots+1$ and every integer $-n<0$ as $0-(1+\dots+1)$; the constants $0$ and $1$ of $L$ are among the subterms. Introduce a variable $z_i$ for $\tau_i$, and let $\Phi^\flat$ be the system containing, for each $\tau_i$ that is not a variable, one equation according to its outermost symbol: $z_i=z_j+z_k$ if $\tau_i=\tau_j+\tau_k$; $z_j=z_i+z_k$ if $\tau_i=\tau_j-\tau_k$; $z_i=z_jz_k$ if $\tau_i=\tau_j\tau_k$; $z_i=c$ if $\tau_i$ is a constant $c$; $z_i=f(z_j)$ if $\tau_i=f(\tau_j)$. Add $z_i=z_j$ for each equation $\tau_i=\tau_j$ of $\Phi$. The map $\Phi\mapsto\Phi^\flat$ is computable. Moreover, $\Phi$ is solvable if and only if $\Phi^\flat$ is: a solution $\bar a$ of $\Phi$ gives the solution $z_i=\tau_i(\bar a)$ of $\Phi^\flat$, and if $\bar z$ solves $\Phi^\flat$, then by induction on subterms $z_i=\tau_i(z_1,\dots,z_v)$, so $(z_1,\dots,z_v)$ solves $\Phi$.

\emph{Coding.} For $\alpha\in\NN^\NN$ let $(\alpha)_i(t)=\alpha(\pi(i,t))$; the map $(\alpha,i)\mapsto(\alpha)_i$ is computable. Let $R(\Phi,\alpha)$ be the relation stating that $\Phi$ is (the number of) a system, $(\alpha)_i\in D$ for all $i<N(\Phi)$, and for each $j$ less than the number of equations of $\Phi^\flat$, if the $j$-th equation is $z_i=z_{i'}+z_{i''}$ then $\mathrm{Add}((\alpha)_{i'},(\alpha)_{i''},(\alpha)_i)$, if it is $z_i=z_{i'}z_{i''}$ then $\mathrm{Mul}(\dots)$, if it is $z_i=\ell_r$ then $\mathrm{Con}(r,(\alpha)_i)$, if it is $z_i=\ell_r(z_{i'})$ then $\mathrm{Op}(r,(\alpha)_{i'},(\alpha)_i)$, and if it is $z_i=z_{i'}$ then $E((\alpha)_i,(\alpha)_{i'})$. Each clause has the form (computable condition on $\Phi,j$) $\Rightarrow$ ($\Sig1n$ relation of computably substituted arguments), that is, a disjunction of a computable relation and a $\Sig1n$ relation. The clauses are combined by $\wedge$ and bounded number quantifiers, so $R\in\Sig1n$ by (F1). We claim
\[\Phi\in\HT(M)\iff\exists\alpha\ R(\Phi,\alpha),\]
and then $\HT(M)\in\Sig1n$ by (F1). If $\bar z$ solves $\Phi^\flat$, choose codes $\alpha_i\in D$ with $\nu\alpha_i=z_i$ (since $\nu$ is surjective) and splice them into one $\alpha$ with $(\alpha)_i=\alpha_i$. Then $R(\Phi,\alpha)$ holds, because the relations $\mathrm{Add},\dots,E$ express the operations on the values $\nu\alpha_i$. Conversely, if $R(\Phi,\alpha)$, then $z_i=\nu((\alpha)_i)$ solves $\Phi^\flat$, by the definitions of these relations, and so $\Phi$ is solvable.
\end{proof}

Only $D$, $E$, the graphs and the codes of constants occur in this proof, and all of them occur positively under an existential quantifier over $\NN^\NN$; neither $\ne$ nor the complement of $E$ is used. This is why quotients by complicated congruences cost nothing, provided the congruence itself is $\Sig11$.

\begin{example}\label{e:A-ZN}
$(\ZZ^\NN,+,\cdot,\sigma)$, with $\sigma$ the left shift $(\sigma x)_k=x_{k+1}$, has an arithmetical presentation. Let $\zeta\colon\NN\to\ZZ$ be the bijection $\zeta(2n)=n$, $\zeta(2n+1)=-n-1$, let $D=\NN^\NN$ and $\nu(\alpha)=(\zeta(\alpha(k)))_k$. Then $E(\alpha,\beta)\iff\forall k\,\alpha(k)=\beta(k)$, $\mathrm{Add}(\alpha,\beta,\gamma)\iff\forall k\,\zeta(\alpha(k))+\zeta(\beta(k))=\zeta(\gamma(k))$, and similarly for $\mathrm{Mul}$, for the graph $\forall k\,\beta(k)=\alpha(k+1)$ of $\sigma$, and for the constants $0,1$. All of these are $\Pii01$.
\end{example}

\begin{remark}[Absoluteness]\label{r:A-abs}
Suppose the relations of a presentation are given by $\Sig12$ formulas with a real parameter $p$, for instance by arithmetical or $\Sig11$ formulas. For each system $\Phi$ the statement $\Phi\in\HT(M)$ is then the $\Sig12(p)$ statement $\exists\alpha\,R(\Phi,\alpha)$ of the proof above. By Shoenfield's absoluteness theorem \cite[8F.10]{Moschovakis}, it has the same truth value in $V$ and in every transitive model of $\mathrm{ZF}$ that contains $\omega_1$ and $p$, for example $L[p]$. Here the structure is interpreted in that model by the same formulas. So the Hilbert tenth problems of all structures studied in this paper, and the completeness statements about them, are absolute, and in particular cannot be changed by forcing.
\end{remark}

\begin{remark}[Some hypothesis on $M$ is needed]\label{r:A-ultra}
Let $\mathcal F$ be a nonprincipal ultrafilter on $\NN$, $R_{\mathcal F}=\ZZ^\NN/\mathcal F$, and let $\omega\in R_{\mathcal F}$ be the class of $(n)_n$, named as a constant. For a system $\Phi(\omega,\bar y)$, choosing witnesses coordinatewise shows that $\Phi$ is solvable in $R_{\mathcal F}$ if and only if $\{n:\Phi(n,\bar y)\text{ is solvable in }\ZZ\}\in\mathcal F$. By the DPRM theorem, every computable set $X\subseteq\NN$ has the form $\{n:\Phi_X(n,\bar y)\text{ solvable in }\ZZ\}$ for a system $\Phi_X$ computable from an index of $X$. Hence $\HT(R_{\mathcal F},\omega)$ determines which computable sets lie in $\mathcal F$. The Boolean algebra of computable sets modulo finite sets is countable and atomless, so its Stone space is homeomorphic to the Cantor set and it has $2^{\aleph_0}$ ultrafilters. Each of them, together with the cofinite sets, extends to a nonprincipal ultrafilter on $\NN$. So $\HT(R_{\mathcal F},\omega)$ takes $2^{\aleph_0}$ values as $\mathcal F$ varies. Since there are only countably many $\Sig11$ sets, all but countably many of these values are not $\Sig11$. By Lemma~\ref{l:upper}, for the corresponding $\mathcal F$ the ring $R_{\mathcal F}$ with $\omega$ has no $\Sig11$ presentation.
\end{remark}

\section{The coupled-product principle and its caps}\label{s:principle}

This section contains the abstract mechanism behind the $\Sig11$ lower bounds of the paper and the matching obstructions. (For real and rational sequences, where the integers are not Diophantine, Section~\ref{s:seq} runs the same reduction through a countdown gadget instead of a Diophantine set of integer sequences.) A structure has a \emph{sequence coding} if it can existentially describe integer sequences and impose one polynomial relation between consecutive terms. Theorem~\ref{t:principle} shows that this makes the Hilbert tenth problem $\Sig11$-hard, because it can express that a tree has an infinite path. Theorem~\ref{t:product} gives the form in which sequence codings arise in Sections~\ref{s:entire}--\ref{s:seq}: a family of ring homomorphisms $\rho_k$, a Diophantine set on which the $\rho_k$ take every integer sequence as values, a Diophantine common kernel, and a Diophantine shift. On the other side, Theorem~\ref{t:cap} shows that products $A^\NN$ coupled by the shift stay in $\Pii01$ when the factor $A$ is compact or saturated and has a decidable Hilbert tenth problem. Propositions~\ref{p:finite} and~\ref{p:realgap} mark the two edges of this cap. Proposition~\ref{p:ranks} shows that in a $\Sig11$-complete Hilbert tenth problem one family of systems of fixed shape is cofinal in every $\Pii11$-norm on the unsolvable systems.

\subsection{Sequence codings}\label{ss:A-coding}

\begin{definition}\label{d:coding}
A \emph{sequence coding} in a structure $(M,L)$ consists of a Diophantine set $S\subseteq M$, a map $\delta\colon S\to\ZZ^\NN$ and a computable map assigning to each $m\in\NN$ and each polynomial $P\in\ZZ[a,b,c_1,\dots,c_m]$ a Diophantine formula $\Theta_P(y,x_1,\dots,x_m)$, such that:
\begin{enumerate}
\item[(S)] (soundness) if $y,x_1,\dots,x_m\in S$ and $M\models\Theta_P(y,\bar x)$, then
$P\bigl(\delta(y)_k,\delta(y)_{k+1},\delta(x_1)_k,\dots,\delta(x_m)_k\bigr)=0$ for all $k\in\NN$;
\item[(C)] (completeness) if sequences $d,c_1,\dots,c_m\in\ZZ^\NN$ satisfy
\[P\bigl(d_k,d_{k+1},c_1(k),\dots,c_m(k)\bigr)=0\quad\text{for all }k\in\NN,\]
then there are $y,x_1,\dots,x_m\in S$ with $\delta(y)=d$, $\delta(x_i)=c_i$ and $M\models\Theta_P(y,\bar x)$.
\end{enumerate}
No computability or definability is required of $\delta$.
\end{definition}

Fix a Diophantine definition $\exists\bar w\,\Lambda(y,\bar w)$ of $S$ and, for each $P$, write $\Theta_P(y,\bar x)=\exists\bar v\,\theta_P(y,\bar x,\bar v)$ with a system $\theta_P$ computable from $P$. With $U$, $m$ and $P_e$ as in Lemma~\ref{l:trees}(c), let $\Psi_e$ be the system
\begin{equation}\label{eq:A-Psi}
\Psi_e:\qquad \Lambda(y,\bar w_0)\ \cup\ \bigcup_{i=1}^m\Lambda(x_i,\bar w_i)\ \cup\ \theta_{P_e}(y,x_1,\dots,x_m,\bar v),
\end{equation}
in the unknowns $y,\bar x,\bar w_0,\dots,\bar w_m,\bar v$, where the tuples $\bar w_i$ and $\bar v$ are pairwise disjoint.

\begin{theorem}\label{t:principle}
Let $(M,L)$ have a sequence coding. Then $e\mapsto\Psi_e$ is computable and, for all $e\in\NN$,
\[e\in\IF\iff\Psi_e\in\HT(M).\]
Hence $\HT(M)$ is $\Sig11$-hard. It is not hyperarithmetical, and its complement in the set of systems is $\Pii11$-hard. If moreover $(M,L)$ has a $\Sig11$ presentation (Definition~\ref{d:presentation}), then $\HT(M)$ is $\Sig11$-complete and the set of unsolvable systems is $\Pii11$-complete.
\end{theorem}

\begin{proof}
Computability: $P_e$ is computable from $e$, $\theta_P$ from $P$, and \eqref{eq:A-Psi} is a syntactic combination.

Suppose that $\Psi_e$ has a solution in $M$. Then $y,x_1,\dots,x_m\in S$ (witnessed by $\bar w_0,\dots,\bar w_m$) and $M\models\Theta_{P_e}(y,\bar x)$ (witnessed by $\bar v$). Let $d_k=\delta(y)_k$ and $c_i(k)=\delta(x_i)_k$. By soundness, $U(e,d_k,d_{k+1},\bar c(k))=P_e(d_k,d_{k+1},\bar c(k))=0$ for every $k$, so $\Succ_{T_e}(d_k,d_{k+1})$ for every $k$ by \eqref{eq:A-U}. By Lemma~\ref{l:path}, $T_e$ has an infinite path.

Conversely, let $\alpha$ be an infinite path of $T_e$. By Lemma~\ref{l:path}, $d_k=\seq{\alpha\res k}$ and suitable $\bar c(k)\in\ZZ^m$ satisfy $P_e(d_k,d_{k+1},\bar c(k))=0$ for all $k$. Completeness, applied to $d$ and $c_i=(c_i(k))_k$, gives $y,\bar x\in S$ with $M\models\Theta_{P_e}(y,\bar x)$. Choosing witnesses $\bar w_i$ for membership in $S$ and $\bar v$ for $\Theta_{P_e}$ gives a solution of $\Psi_e$.

So $\IF\le_m\HT(M)$. Since $\IF$ is $\Sig11$-complete (Lemma~\ref{l:trees}(b)), $\HT(M)$ is $\Sig11$-hard. If $\HT(M)$ were $\Pii11$, then so would be $\IF$, contradicting Corollary~\ref{c:nothyp}; so $\HT(M)$ is not $\Pii11$, and in particular not hyperarithmetical by (F4). The same reduction gives $e\in\mathrm{WF}\iff\Psi_e$ is unsolvable, so the set of unsolvable systems is $\Pii11$-hard. With a $\Sig11$ presentation, $\HT(M)\in\Sig11$ by Lemma~\ref{l:upper}, and the set of systems is computable.
\end{proof}

\begin{theorem}\label{t:product}
Let $(M,L)$ be a structure, and let $\rho_k\colon M\to A_k$ ($k\in\NN$) be ring homomorphisms into rings of characteristic $0$; we regard $\ZZ$ as a subring of each $A_k$. Assume:
\begin{enumerate}
\item[(1)] (vanishing) $J=\bigcap_k\ker\rho_k$ is Diophantine in $M$;
\item[(2)] (integrality) there is a Diophantine set $Z\subseteq M$ with $\rho_k(x)\in\ZZ$ for all $x\in Z$ and all $k$, such that every $d\in\ZZ^\NN$ equals $(\rho_k(x))_k$ for some $x\in Z$;
\item[(3)] (shift) there is a Diophantine relation $\Sh(x,y)$ on $M$ such that for $x,y\in Z$, $\Sh(x,y)$ implies $\rho_k(y)=\rho_{k+1}(x)$ for all $k$, and for every $x\in Z$ there is $y\in Z$ with $\Sh(x,y)$.
\end{enumerate}
Then $S=Z$, $\delta(x)=(\rho_k(x))_k$ and
\begin{equation}\label{eq:A-ThetaP}
\Theta_P(y,\bar x)\ =\ \exists y'\,\bigl[\,y'\in Z\ \wedge\ \Sh(y,y')\ \wedge\ P(y,y',\bar x)\in J\,\bigr]
\end{equation}
form a sequence coding. Hence $\HT(M)$ is $\Sig11$-hard, and $\Sig11$-complete if $(M,L)$ has a $\Sig11$ presentation.
\end{theorem}

\begin{proof}
$\Theta_P$ is Diophantine and computable from $P$. Indeed, $y'\in Z$ and $\Sh(y,y')$ are Diophantine. The condition $P(y,y',\bar x)\in J$ is obtained from a Diophantine definition $\exists\bar u\,\Lambda_J(x,\bar u)$ of $J$ by substituting the term $P(y,y',\bar x)$ for $x$. The conjunction and the outer $\exists y'$ are handled by Lemma~\ref{l:A-closure}(ii).

Soundness. Let $y,\bar x\in Z$ and let $y'$ witness $\Theta_P(y,\bar x)$. Then $y'\in Z$ and $\rho_k(y')=\rho_{k+1}(y)$ for all $k$, by (3). Since $\rho_k$ is a unital ring homomorphism and $P$ has integer coefficients,
\[\begin{aligned}0=\rho_k\bigl(P(y,y',\bar x)\bigr)&=P\bigl(\rho_k(y),\rho_k(y'),\rho_k(x_1),\dots,\rho_k(x_m)\bigr)\\&=P\bigl(\delta(y)_k,\delta(y)_{k+1},\delta(x_1)_k,\dots,\delta(x_m)_k\bigr),\end{aligned}\]
where the left equality holds because $P(y,y',\bar x)\in J\subseteq\ker\rho_k$. The right-hand side is evaluated in $\ZZ\subseteq A_k$. Since $A_k$ has characteristic $0$, the map $\ZZ\to A_k$ is injective, so the integer $P(\delta(y)_k,\dots)$ is $0$.

Completeness. Given $d,c_1,\dots,c_m$ as in (C), use (2) to choose $y,x_i\in Z$ with $\delta(y)=d$ and $\delta(x_i)=c_i$, and use (3) to choose $y'\in Z$ with $\Sh(y,y')$. Then $\rho_k(y')=d_{k+1}$, and $\rho_k(P(y,y',\bar x))=P(d_k,d_{k+1},\bar c(k))=0$ for every $k$. So $P(y,y',\bar x)\in J$, and $y'$ witnesses $\Theta_P(y,\bar x)$. The last sentence follows from Theorem~\ref{t:principle}.
\end{proof}

\begin{remark}[Fixed shape]\label{r:A-shape}
In the situation of Theorem~\ref{t:product}, let $u$ be a new unknown and let $\Psi$ be the system \eqref{eq:A-Psi} built from $U(u,a,b,\bar c)$ in place of $P_e$, where $u$ enters $\theta$ through the substituted term $U(u,y,y',\bar x)$. Then $\Psi_e$ may be replaced by $\Psi\cup\{u=e\}$. This is equivalent, because $u=e$ forces $u=e\cdot1_M$ and $\rho_k(e\cdot1_M)=e$. So all the systems of the reduction consist of one fixed system together with the equation $u=e$. They have the same unknowns, the same monomials and the same degrees, and differ in one integer constant.
\end{remark}

\begin{example}[The model case]\label{e:A-model}
Let $M=(\ZZ^\NN,+,\cdot,\sigma)$ with $(\sigma x)_k=x_{k+1}$, and let $\rho_k$ be the $k$-th projection. Then $J=\{0\}$ is defined by $x=0$, $Z=\ZZ^\NN$ by the empty system, and $\Sh(x,y)$ by $y=\sigma x$. Substituting, $\Theta_P(y,\bar x)$ is equivalent to the single equation $P(y,\sigma y,\bar x)=0$. So the reduction of Theorem~\ref{t:principle} becomes
\begin{equation}\label{eq:A-modelPsi}
e\in\IF\iff \exists Y,X_1,\dots,X_m\in\ZZ^\NN\ \ U(e,Y,\sigma Y,X_1,\dots,X_m)=0.
\end{equation}
This can also be checked directly. Coordinatewise the equation says that $U(e,Y_k,Y_{k+1},X_1(k),\dots,X_m(k))=0$ for all $k$, that is, $\Succ_{T_e}(Y_k,Y_{k+1})$ for all $k$, and Lemma~\ref{l:path} applies. With the arithmetical presentation of Example~\ref{e:A-ZN}, $\HT(\ZZ^\NN,+,\cdot,\sigma)$ is $\Sig11$-complete. Without the shift nothing of this survives: $\HT(\ZZ^\NN,+,\cdot)=\HT(\ZZ)$, because the diagonal $\ZZ\to\ZZ^\NN$ and the projection $\ZZ^\NN\to\ZZ$ are ring homomorphisms and transport solutions in both directions. Theorem~\ref{t:seqZ} contains the full statement, and Section~\ref{s:seq} treats real and rational sequences. In Sections~\ref{s:entire}--\ref{s:padic} the projections become restrictions of entire functions to lines and the shift is produced by an analytic coupling, and in Section~\ref{s:witt} the role of $\delta$ is played by a non-multiplicative combination of ghost components of Witt vectors (there only Theorem~\ref{t:principle} is used, because the relevant $\delta$ is not given by ring homomorphisms).
\end{example}

\subsection{The cap: compact and saturated factors}\label{ss:A-cap}

Throughout this subsection $A$ is a commutative ring with a finite set $L_A$ of named constants and unary operations. The product $A^\NN$ carries the coordinatewise ring operations, the diagonal constants $c\mapsto(c,c,\dots)$, the coordinatewise unary operations, and the left shift $\sigma$. We write $\HT(A^\NN,\sigma)$ for its Hilbert tenth problem. For a tuple of sequences $X=(X^{(1)},\dots,X^{(m)})\in(A^\NN)^m$ let $X_k=(X^{(1)}(k),\dots,X^{(m)}(k))\in A^m$.

\begin{lemma}[Window form]\label{l:A-window}
From a system $\Phi$ over $(A^\NN,\sigma)$ in unknowns $X^{(1)},\dots,X^{(m)}$ one can compute $r\in\NN$ and a system $\varphi(\bar x_0,\dots,\bar x_r)$ of $L_A$-equations in variables $\bar x_j=(x_j^{(1)},\dots,x_j^{(m)})$ such that for all $X\in(A^\NN)^m$
\[A^\NN\models\Phi(X)\iff A\models\varphi(X_k,X_{k+1},\dots,X_{k+r})\ \text{ for every }k\in\NN.\]
\end{lemma}

\begin{proof}
By induction on terms, every term $t$ of the language of $(A^\NN,\sigma)$ has a computable $r_t$ and an $L_A$-term $t^\natural(\bar x_0,\dots,\bar x_{r_t})$ with $t(X)(k)=t^\natural(X_k,\dots,X_{k+r_t})$ for all $X$ and $k$. For the unknown $X^{(i)}$ take $r=0$ and $x_0^{(i)}$. Integers and named constants are diagonal, so they are their own $\natural$-terms. For $t\pm s$, $ts$ and $f(t)$ the operations are coordinatewise: take $r=\max(r_t,r_s)$ and $t^\natural\pm s^\natural$, $t^\natural s^\natural$, $f(t^\natural)$. For the shift, $(\sigma t)(X)(k)=t(X)(k+1)$, so $(\sigma t)^\natural(\bar x_0,\dots,\bar x_{r_t+1})=t^\natural(\bar x_1,\dots,\bar x_{r_t+1})$. An equation $t=s$ holds in $A^\NN$ if and only if it holds at every coordinate. Let $r$ be the maximum of the $r_t$ over the terms of $\Phi$, and let $\varphi=\{t^\natural=s^\natural:(t=s)\in\Phi\}$.
\end{proof}

For $K\in\NN$ let $\chi_{\Phi,K}$ be the $L_A$-system in the variables $\bar x_0,\dots,\bar x_{K+r}$
\begin{equation}\label{eq:A-chi}
\chi_{\Phi,K}:\qquad \bigcup_{k=0}^{K}\varphi(\bar x_k,\bar x_{k+1},\dots,\bar x_{k+r}),
\end{equation}
which is computable from $(\Phi,K)$. Call $A$ \emph{positively $\aleph_0$-saturated} if the following holds for every finite tuple $\bar b$ in $A$ and every countable set $p(\bar x)$ of Diophantine formulas in finitely many free variables $\bar x$ with parameters $\bar b$: if every finite subset of $p$ has a common solution in $A$, then $p$ has a common solution in $A$. Every $\aleph_0$-saturated structure, in particular every $\aleph_1$-saturated one, has this property. Indeed, for a type in finitely many variables over a finite parameter set this is $\aleph_0$-saturation, which may be applied one variable at a time.

\begin{theorem}\label{t:cap}
Assume that $\HT(A)=\HT(A,L_A)$ is decidable, or more generally $\Pii01$. Assume also one of:
\begin{enumerate}
\item[(a)] $A$ carries a compact Hausdorff topology in which the ring operations and the named unary operations are continuous;
\item[(b)] $A$ is positively $\aleph_0$-saturated, for instance $\aleph_1$-saturated;
\item[(c)] for some nonprincipal ultrafilter $\mathcal F$ on $\NN$ there is an isomorphism of $L_A$-structures $A^\NN/\mathcal F\to A$, where $L_A$ acts coordinatewise on the ultrapower.
\end{enumerate}
Then for every system $\Phi$ over $(A^\NN,\sigma)$
\begin{equation}\label{eq:A-capeq}
\Phi\in\HT(A^\NN,\sigma)\iff\forall K\in\NN\ \ \chi_{\Phi,K}\in\HT(A),
\end{equation}
and therefore $\HT(A^\NN,\sigma)\in\Pii01$.
\end{theorem}

The hypothesis on $\HT(A)$ is a single uniform one: one algorithm decides membership of all finite $L_A$-systems in $\HT(A)$ (or one computable $R$ satisfies $\Psi\in\HT(A)\iff\forall n\,R(\Psi,n)$). Decidability of each individual system would not suffice. The theorem concerns the index set $\NN$ with one shift; the same argument for the index sets $\NN^d$ and $\ZZ^d$ with $d$ commuting shifts is given in Proposition~\ref{p:D-grid}.

\begin{proof}
If $X$ solves $\Phi$, then by Lemma~\ref{l:A-window} $(X_0,\dots,X_{K+r})$ solves $\chi_{\Phi,K}$ for every $K$. This proves $\Rightarrow$ in \eqref{eq:A-capeq}. Granting $\Leftarrow$, if $\HT(A)=\{\Psi:\forall n\,R(\Psi,n)\}$ with $R$ computable, then $\Phi\in\HT(A^\NN,\sigma)\iff\forall K\forall n\,R(\chi_{\Phi,K},n)$, which is $\Pii01$ because $(\Phi,K)\mapsto\chi_{\Phi,K}$ is computable. It remains to prove $\Leftarrow$ under each hypothesis. So assume that every $\chi_{\Phi,K}$ is solvable in $A$.

(a) Give $\mathcal X=(A^m)^\NN$ the product topology; it is compact by Tychonoff's theorem, and Hausdorff. Let $C_K$ be the set of $\xi\in\mathcal X$ with $A\models\varphi(\xi_k,\dots,\xi_{k+r})$ for all $k\le K$. For each equation $t^\natural=s^\natural$ of $\varphi$ and each $k$, the map $\xi\mapsto(t^\natural(\xi_k,\dots,\xi_{k+r}),s^\natural(\xi_k,\dots,\xi_{k+r}))\in A^2$ is continuous, as a composite of projections, constants and continuous operations. The diagonal of $A^2$ is closed because $A$ is Hausdorff, so the preimage of the diagonal is closed. Hence $C_K$, a finite intersection of such preimages, is closed. It is nonempty: a solution of $\chi_{\Phi,K}$, extended by $0$ beyond the index $K+r$, lies in $C_K$. Since $C_0\supseteq C_1\supseteq\cdots$, the family $(C_K)$ has the finite intersection property, so by compactness some $\xi$ lies in every $C_K$. Then $X^{(i)}(k)=\xi_k^{(i)}$ solves $\Phi$ by Lemma~\ref{l:A-window}.

(b) For $n\ge-1$ and $N\ge n$ let $\gamma_{n,N}(\bar x_0,\dots,\bar x_n)$ be the Diophantine formula
\[\exists\bar x_{n+1}\dots\bar x_{N+r}\ \bigwedge_{k=0}^{N}\varphi(\bar x_k,\dots,\bar x_{k+r})\]
(for $n=-1$ it is the sentence $\exists\bar x_0\dots\bar x_{N+r}\,\chi_{\Phi,N}$). Note that $\gamma_{n,N'}$ implies $\gamma_{n,N}$ for $N\le N'$: keep the witnesses and drop the extra conjuncts and variables. We construct $\bar a_0,\bar a_1,\dots\in A^m$ such that for every $n\ge-1$
\[(\ast)_n\qquad A\models\gamma_{n,N}(\bar a_0,\dots,\bar a_n)\quad\text{for all }N\ge n.\]
$(\ast)_{-1}$ is the hypothesis. Assume $(\ast)_n$, and consider the countable set $p_{n+1}(\bar x_{n+1})=\{\gamma_{n+1,N}(\bar a_0,\dots,\bar a_n,\bar x_{n+1}):N\ge n+1\}$ of Diophantine formulas with the finitely many parameters $\bar a_0,\dots,\bar a_n$. A finite subset of $p_{n+1}$ is implied by the single formula with the largest $N$, say $N_0$. By $(\ast)_n$ the formula $\gamma_{n,N_0}(\bar a_0,\dots,\bar a_n)$ holds, and a witness for its first block of variables $\bar x_{n+1}$ satisfies $\gamma_{n+1,N_0}(\bar a_0,\dots,\bar a_n,\cdot)$. So $p_{n+1}$ is finitely satisfiable. By positive $\aleph_0$-saturation some $\bar a_{n+1}$ realizes it, which is $(\ast)_{n+1}$. Finally, for each $k$, $(\ast)_{k+r}$ with $N=k+r$ contains the conjunct $\varphi(\bar a_k,\dots,\bar a_{k+r})$, whose variables are all instantiated. Hence $A\models\varphi(\bar a_k,\dots,\bar a_{k+r})$ for all $k$, and $X^{(i)}(k)=a_k^{(i)}$ solves $\Phi$.

(c) For each $K$ choose $\xi^{(K)}\in(A^m)^\NN$ whose first $K+r+1$ entries solve $\chi_{\Phi,K}$ (and arbitrary afterwards). In $B=A^\NN/\mathcal F$ let $\Xi_k\in B^m$ be the class of $(\xi^{(K)}_k)_{K\in\NN}$. The $L_A$-operations of $B$ are coordinatewise and well defined on classes. So for an equation $t^\natural=s^\natural$ of $\varphi$, the element $t^\natural(\Xi_k,\dots,\Xi_{k+r})-s^\natural(\Xi_k,\dots,\Xi_{k+r})$ is the class of a sequence whose $K$-th entry vanishes whenever $K\ge k$. Cofinite sets belong to the nonprincipal $\mathcal F$, so $B\models\varphi(\Xi_k,\dots,\Xi_{k+r})$ for all $k$. An isomorphism $\theta\colon B\to A$ of $L_A$-structures preserves the truth of equations between $L_A$-terms, so $(\theta(\Xi_k))_k$ satisfies $\varphi$ at every $k$, and it solves $\Phi$ by Lemma~\ref{l:A-window}.
\end{proof}

\begin{corollary}\label{c:A-capinst}
\begin{enumerate}
\item[(i)] $\HT(\CC^\NN,+,\cdot,\sigma)\in\Pii01$.
\item[(ii)] For every prime $p$, $\HT(\Zp^\NN,+,\cdot,\sigma)\in\Pii01$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) We verify (c) of Theorem~\ref{t:cap} for $A=\CC$ in the ring language, for any nonprincipal ultrafilter $\mathcal F$ on $\NN$. $B=\CC^\NN/\mathcal F$ is a field: if the class of $x$ is nonzero then $G=\{K:x_K\ne0\}\in\mathcal F$, and the class of $y$ with $y_K=x_K^{-1}$ on $G$ and $0$ elsewhere is its inverse. It is algebraically closed: for a monic polynomial over $B$ of positive degree, with coefficient classes of $(a_{i,K})_K$, choose for each $K$ a root $z_K\in\CC$ of the $K$-th coordinate polynomial; the class of $(z_K)$ is a root. It has characteristic $0$, since $n\cdot1$ is nonzero in every coordinate. Its cardinality is $2^{\aleph_0}$: it is at most $|\CC^\NN|=2^{\aleph_0}$, and at least $|\CC|$ because the diagonal embedding is injective. Two algebraically closed fields of the same characteristic and the same uncountable cardinality have the same transcendence degree over the prime field, and are therefore isomorphic \cite{Steinitz}; see \cite[Ch.~V, \S2 and Ch.~VIII, \S1]{Lang}. So $B\cong\CC$.

It remains to show that $\HT(\CC)$ is decidable. A system is a finite set of polynomials $f_1,\dots,f_s\in\ZZ[\bar x]$. By the weak Nullstellensatz \cite[Ch.~IX, \S1]{Lang} it has a zero in $\CC$ if and only if $1\notin(f_1,\dots,f_s)\CC[\bar x]$. This is equivalent to $1\notin(f_1,\dots,f_s)\QQ[\bar x]$. Indeed, if $1=\sum g_if_i$ with $g_i\in\CC[\bar x]$, apply to every coefficient a $\QQ$-linear map $\lambda\colon\CC\to\QQ$ with $\lambda|_\QQ=\id$. Since the $f_i$ have rational coefficients, this gives $1=\sum\lambda(g_i)f_i$ in $\QQ[\bar x]$. Membership of $1$ in an ideal of $\QQ[\bar x]$ given by generators is decidable \cite{Hermann}.

(ii) $\Zp$ is a compact Hausdorff topological ring, being the inverse limit of the finite rings $\ZZ/p^n$, so (a) holds. The set $\HT(\Zp)$ is $\Pii01$ by the same compactness. A system $f_1=\dots=f_s=0$ with $f_i\in\ZZ[x_1,\dots,x_v]$ is solvable in $\Zp$ if and only if it is solvable in $\ZZ/p^n$ for every $n$. Indeed, the sets $\{\bar x\in\Zp^v:f_i(\bar x)\in p^n\Zp\ \forall i\}$ are closed, nonempty (lift a solution modulo $p^n$ to $\ZZ^v$) and decreasing, and a point of their intersection is a solution. Solvability modulo $p^n$ is decidable by finite search. In fact $\HT(\Zp)$ is decidable: the elementary theory of $\Qp$ is decidable by the work of Ax--Kochen and Ershov \cite{AxKochen,Ershov}, and $\Zp$ is existentially definable in $\Qp$, by $x\in\Zp\iff\exists y\ y^2=1+px^2$ for $p$ odd and $x\in\ZZ_2\iff\exists y\ y^2=1+8x^2$. (If $x\in\Zp$ the right-hand side is a square by Hensel's lemma. If $v(x)<0$ then $1+px^2$, respectively $1+8x^2$, has odd valuation, or for $p=2$ and $v(x)=-1$ is a unit $\equiv3\bmod4$, and is not a square.) The theorem only needs $\Pii01$.
\end{proof}

For $\CC$ the bound of Corollary~\ref{c:A-capinst}(i) is not sharp: $\HT(\CC^\NN,\sigma)$ is decidable (Theorem~\ref{t:seqC}). For $\Zp$ it is sharp: $\HT(\Zp^\NN,\sigma)$ is $\Pii01$-complete (Theorem~\ref{t:seqZp}), and the same holds for $\Wp(\Zp)$ with Frobenius and Verschiebung (Theorem~\ref{t:wittZp}). For finite factors the bound improves to decidability.

\begin{proposition}\label{p:finite}
Let $A$ be a finite ring with finitely many named constants and unary operations, given by its finite tables; for instance $A=\FF_q$. Then $\HT(A^\NN,\sigma)$ is decidable, and every solvable system has a periodic solution.
\end{proposition}

\begin{proof}
Compute $r$ and $\varphi$ by Lemma~\ref{l:A-window}, and let $\Sigma=A^m$, a finite alphabet. By Lemma~\ref{l:A-window}, the solutions of $\Phi$ are the sequences $\xi\in\Sigma^\NN$ all of whose windows $(\xi_k,\dots,\xi_{k+r})$ lie in the finite, computable set $W=\{w\in\Sigma^{r+1}:A\models\varphi(w)\}$; they form a one-sided shift of finite type \cite{LindMarcus}. If $r=0$, a solution exists if and only if $W\ne\emptyset$, and then a constant solution exists. If $r\ge1$, let $G$ be the finite directed graph with vertex set $\Sigma^r$ and an edge $u\to u'$ whenever some $w\in W$ has $u=(w_0,\dots,w_{r-1})$ and $u'=(w_1,\dots,w_r)$. A solution $\xi$ gives the infinite walk $(\xi_k,\dots,\xi_{k+r-1})_k$. Conversely, along an infinite walk $(u_k)_k$ put $\xi_k=(u_k)_0$; by induction $u_k=(\xi_k,\dots,\xi_{k+r-1})$, and the edge $u_k\to u_{k+1}$ shows that $(\xi_k,\dots,\xi_{k+r})\in W$. An infinite walk in a finite graph repeats a vertex, so $G$ has a directed cycle; conversely a cycle, traversed forever from one of its vertices, is a periodic infinite walk. So $\Phi$ is solvable if and only if $G$ has a directed cycle, which is decidable, and then it has a periodic solution.
\end{proof}

At the other edge, local compactness is not enough, and the step from ``every finite stage is solvable'' to ``solvable'' genuinely fails.

\begin{proposition}\label{p:realgap}
Over $(\RR^\NN,+,\cdot,\sigma)$ the system
\begin{equation}\label{eq:A-realgap}
\sigma z=z+1,\qquad \sigma x=x,\qquad x-z=y^2
\end{equation}
in unknown sequences $x,y,z$ has no solution, while every finite stage $\chi_K$ of it is solvable in $\RR$. Hence \eqref{eq:A-capeq} fails for $A=\RR$, and $\RR$ satisfies none of (a)--(c) of Theorem~\ref{t:cap}, although $\HT(\RR)$ is decidable \cite{Tarski51}.
\end{proposition}

\begin{proof}
Here $r=1$, and $\varphi$ consists of $z_1=z_0+1$, $x_1=x_0$, $x_0-z_0=y_0^2$. A solution would satisfy $z_k=z_0+k$, $x_k=x_0$ and $x_0-z_0-k=y_k^2\ge0$ for every $k$, which is impossible for $k>x_0-z_0$. For the stage $K$ take $z_k=k$, $x_k=K$ for $k\le K+1$, $y_k=\sqrt{K-k}$ for $k\le K$, and $y_{K+1}=0$; the constraints for $k\le K$ hold. If (a), (b) or (c) held, \eqref{eq:A-capeq} would hold by the proof of Theorem~\ref{t:cap}. (Directly: the countable set of Diophantine formulas $\{\exists y\ x-n=y^2:n\in\NN\}$ is finitely satisfiable in $\RR$ but not realized.)
\end{proof}

The system \eqref{eq:A-realgap} isolates the mechanism by which the real field escapes the cap. Positivity, expressed by squares, together with the shift creates the unbounded discrete progression $z_0+k$. In fact $\HT(\RR^\NN,\sigma)$ is $\Sig11$-complete (Theorem~\ref{t:seqR}).

\begin{remark}[Comparison with recurring dominoes]\label{r:A-harel}
The gap between Theorems~\ref{t:principle} and~\ref{t:cap} has a classical analogue for tilings. Whether a finite set of Wang tiles tiles the plane is a $\Pii01$ question, because the tilings form a closed subset of a compact space and a tiling exists as soon as all finite squares can be tiled (K\"onig's lemma). By Berger's theorem \cite{Berger} it is $\Pii01$-complete. Harel showed that asking in addition for a tiling in which a distinguished tile occurs infinitely often makes the problem $\Sig11$-complete \cite[Thm.~6.3]{Harel}. In both settings compactness of the space of configurations is what holds the complexity at $\Pii01$, but the exits differ. Harel keeps a finite alphabet and adds a non-closed, $\Pii02$ recurrence condition. We keep only closed, local conditions, namely equations at each coordinate coupled by the shift, and leave compactness through the alphabet: a factor ring in which the discrete unbounded set $\ZZ$ is available. Indeed $\IF$ is exactly a one-dimensional tiling problem with alphabet $\NN$ and local rule $\Succ_{T_e}$, and Lemma~\ref{l:path} identifies its tilings with the paths of $T_e$. Theorem~\ref{t:cap} shows that a compact or saturated alphabet brings this one-dimensional problem back to $\Pii01$. Proposition~\ref{p:finite} shows that a finite alphabet makes it decidable, in contrast with Berger's two-dimensional theorem. Harel's proof also passes through transformations of infinitely branching trees, as does ours via $\IF$.
\end{remark}

\subsection{Ranks of unsolvable systems}\label{ss:A-ranks}

Let $(M,L)$ be a structure and let $\mathcal U$ be the set of (numbers of) systems not solvable in $M$. Following \cite[4B]{Moschovakis}, a \emph{norm} on a set $P\subseteq\NN$ is a map $\phi\colon P\to\mathrm{Ord}$. Its associated relations are
\[\begin{aligned}x\le^*_\phi y&\iff x\in P\wedge\bigl(y\notin P\vee\phi(x)\le\phi(y)\bigr),\\ x<^*_\phi y&\iff x\in P\wedge\bigl(y\notin P\vee\phi(x)<\phi(y)\bigr).\end{aligned}\]
The norm $\phi$ is a \emph{$\Pii11$-norm} if both relations are $\Pii11$. (This is equivalent to the definition in \cite[4B]{Moschovakis}, by \cite[4B.1]{Moschovakis}.) Then $P=\{x:x\le^*_\phi x\}$ is $\Pii11$. Conversely, every $\Pii11$ set admits a $\Pii11$-norm \cite[4B.2]{Moschovakis}, for instance the rank of a well-founded tree pulled back along a reduction to $\mathrm{WF}$. So if $\HT(M)\in\Sig11$, for instance if $M$ has a $\Sig11$ presentation, then $\mathcal U$ carries $\Pii11$-norms. They are ordinal measures of ``how unsolvable'' a system is.

\begin{proposition}\label{p:ranks}
Let $(M,L)$ have a sequence coding, let $\Psi_e$ be the systems \eqref{eq:A-Psi}, and let $\phi$ be a $\Pii11$-norm on $\mathcal U$. Then for every $\Psi^0\in\mathcal U$ there is $e$ with $\Psi_e\in\mathcal U$ and $\phi(\Psi_e)>\phi(\Psi^0)$. Thus $\{\phi(\Psi_e):\Psi_e\in\mathcal U\}$ is cofinal in $\phi[\mathcal U]$. If the coding comes from Theorem~\ref{t:product}, all $\Psi_e$ consist of one fixed system and the equation $u=e$ (Remark~\ref{r:A-shape}). So no invariant of shape (number of unknowns or equations, degrees, monomials) bounds the norm of unsolvable systems.
\end{proposition}

\begin{proof}
Suppose, for a contradiction, that $\phi(\Psi_e)\le\phi(\Psi^0)$ for every $e$ with $\Psi_e\in\mathcal U$. We claim
\begin{equation}\label{eq:A-ranks}
\{e:\Psi_e\in\mathcal U\}=\{e:\neg(\Psi^0<^*_\phi\Psi_e)\}.
\end{equation}
If $\Psi_e\in\mathcal U$, then $\phi(\Psi^0)<\phi(\Psi_e)$ fails by assumption and $\Psi_e\notin\mathcal U$ fails, so $\Psi^0<^*_\phi\Psi_e$ fails. If $\Psi_e\notin\mathcal U$, then $\Psi^0<^*_\phi\Psi_e$ holds, because $\Psi^0\in\mathcal U$. This proves \eqref{eq:A-ranks}. Its right-hand side is the preimage of the complement of the $\Pii11$ relation $<^*_\phi$ under the computable map $e\mapsto(\Psi^0,\Psi_e)$, hence $\Sig11$. Its left-hand side is $\mathrm{WF}$, by Theorem~\ref{t:principle}, and $\mathrm{WF}$ is $\Pii11$. So $\mathrm{WF}$ would be $\Del11$, which contradicts Corollary~\ref{c:nothyp} applied to $\IF$.
\end{proof}

The argument is the boundedness principle for $\Pii11$-norms \cite[4A.4]{Moschovakis} in the form needed here: a $\Pii11$-complete part of $\mathcal U$ cannot sit below a single value of a $\Pii11$-norm. The norm of a particular $\Psi_e$ depends on the reduction and not only on the tree. For example, replacing $T_e$ by $\{()\}\cup\{(0)^\frown\tau:\tau\in T_e\}$ preserves the existence of paths and raises the rank of well-founded trees. An intrinsic, coding-free rank on unsolvable systems that is attached to a geometric invariant is not known to us.

\subsection{The trichotomy}\label{ss:A-trichotomy}

The results of this section organize the rest of the paper. For rings built from infinitely many factors coupled by a shift or by an analytic coupling, Hilbert's tenth problem falls into one of three regimes. If the factors are finite, it is decidable (Proposition~\ref{p:finite}). If the factors are compact or saturated with a decidable (or $\Pii01$) Hilbert tenth problem, it is $\Pii01$ (Theorem~\ref{t:cap}). This bound is attained for $\Zp^\NN$ (Theorem~\ref{t:seqZp}) and for Witt vectors over $\Zp$ (Theorem~\ref{t:wittZp}). For algebraically closed factors it collapses to decidability (Theorem~\ref{t:seqC}). Growth bounds on the elements produce an intermediate ceiling $\Sig02$ (Theorem~\ref{t:growth}). Finally, if every integer sequence is realized on a Diophantine set and a shift is Diophantine, it is $\Sig11$-complete (Theorems~\ref{t:principle} and~\ref{t:product}), the maximum allowed by Lemma~\ref{l:upper}. This happens for entire functions of two variables with exponentials (Theorems~\ref{t:entire} and~\ref{t:tilt}), for their $p$-adic analogues (Theorem~\ref{t:padic}) and for integer sequences with the shift (Theorem~\ref{t:seqZ}). For rational and real sequences with the shift (Theorem~\ref{t:seqR}) and for Witt vectors of $\ZZ$ with Frobenius alone (Theorem~\ref{t:wittF}) the integers are not available as a Diophantine set, and the same conclusion is reached by a countdown that forces integrality at infinitely many coordinates (Lemma~\ref{l:countdown}). The structure of the lower-bound proofs is the same in every case: realize a sequence of integers, shift it Diophantinely, and impose $U(e,\cdot)$ on consecutive terms.

\providecommand{\cR}{\mathcal R}
\providecommand{\Tot}{\mathrm{Tot}}

\section{Entire functions of two complex variables}\label{s:entire}

In this section we prove that Hilbert's tenth problem for the ring $\OO(\CC^2)$ of entire
functions of two complex variables, with the constants $z_1,z_2,e^{2\pi i z_1},e^{2\pi i z_2}$,
is $\Sig11$-complete (Theorem~\ref{t:entire}). The lower bound is an application of the
product form of the coupled-product principle, Theorem~\ref{t:product}. Restriction to the
horizontal lines $z_2=k$ gives ring homomorphisms onto the ring $\OO(\CC)$ of entire functions
of one variable; modulo $e^{2\pi i z_2}-1$ the ring $\OO(\CC^2)$ is the full product of copies of
$\OO(\CC)$ indexed by these lines (Lemma~\ref{l:lines}), so that positive-existential conditions
can be imposed line by line; the integers are Diophantine as constants on a line
(Lemma~\ref{l:intconst}); and the vertical lines $z_1=m$, which meet the horizontal line $z_2=k$
at the points $(k,k)$ and $(k+1,k)$, couple the value carried by line $k$ to the value carried by
line $k+1$. The upper bound comes from a $\Sig11$ presentation by Taylor coefficients
(Lemma~\ref{l:B-pres}). In \S\ref{ss:B-plain} we treat the languages without exponentials,
conditionally on named definability hypotheses, and we show that in one variable a natural class
of problems in which values at different points are not coupled is only $\Pii02$-complete
(Proposition~\ref{p:pointwise}).

\paragraph{Earlier work.} R.~M.~Robinson proved that the full first-order theory of the ring of
entire functions of one variable, in the language of rings, is undecidable
\cite{Robinson51}; Becker, Henson and Rubel studied the much greater expressive power of the
full first-order theory of rings of holomorphic functions \cite{BHR}. For positive-existential
sentences, that is for analogues of Hilbert's tenth problem, the known results interpret the
integers and therefore give $\Sig01$-hardness: Lipshitz and Pheidas for entire functions on
$\Cp$ in the language with the variable $z$ \cite{LipshitzPheidas}; Garcia-Fritz and Pasten for
non-archimedean entire functions in every characteristic \cite{GFP}; Pheidas and Vidaux for
holomorphic and meromorphic functions in at least two complex variables, in the language with
$z_1,z_2$ and an additional evaluation predicate \cite{PheidasVidaux}; Chompitaki,
Garcia-Fritz, Pasten, Pheidas and Vidaux for rings of exponential polynomials \cite{CGPPV}; and
Pasten for entire functions of bounded order \cite{PastenOrder}. Whether Hilbert's tenth problem
for $\OO(\CC)$ with the constant $z$ is decidable is a well-known open problem (see
\cite{PastenOrder,PheidasVidaux}). We do not address it, and nothing in this section is a
claim about it; Theorem~\ref{t:plain}(c) below is conditional on two hypotheses that are not
known to hold.

\subsection{Conventions and analytic lemmas}\label{ss:B-analytic}

We write $\cA=\OO(\CC)$, with variable $z$, and $\cR=\OO(\CC^2)$, with variables $z_1,z_2$. We
use the following standard facts about holomorphic functions of several variables
\cite[Ch.~II]{Hormander}. Every $F\in\OO(\CC^N)$ is the sum of its Taylor series
$\sum_\alpha a_\alpha z^\alpha$ at the origin, which converges absolutely and uniformly on compact
subsets of $\CC^N$, and the Cauchy estimates
$|a_\alpha|\le R^{-|\alpha|}\max\{|F(z)|:|z_1|=\dots=|z_N|=R\}$ hold for every $R>0$.
Conversely, a power series with $\sum_\alpha|a_\alpha|\rho^{|\alpha|}<\infty$ for every $\rho>0$
defines an entire function. Locally uniform limits of holomorphic functions are holomorphic, a
function that is holomorphic near every point of $\CC^N$ is entire, compositions of holomorphic
maps are holomorphic, and $\OO(\CC^N)$ is an integral domain (identity theorem). In particular
two power series that agree as functions have the same coefficients.

Throughout this subsection $s\in\cA$ is a nonzero entire function all of whose zeros are
simple, and $D=s^{-1}(0)$; $D$ is closed, discrete and countable. We put $s_1=s(z_1)$ and
$s_2=s(z_2)$ in $\cR$. The main case is $s=e^{2\pi iz}-1$, $D=\ZZ$; the general case is used in
\S\ref{ss:B-zeroset}. For $F\in\cR$ and $d\in\CC$ we write $F(\cdot,d)\in\cA$ for the restriction
$z\mapsto F(z,d)$ to the \emph{horizontal line} $z_2=d$, and $F(d,\cdot)$ for the restriction to
the \emph{vertical line} $z_1=d$. Restriction to a line is a ring homomorphism $\cR\to\cA$.

\begin{lemma}[Hadamard division]\label{l:B-had}
Let $N\ge1$, let $\ell$ be a nonconstant affine function on $\CC^N$, and let $Q\in\OO(\CC^N)$
vanish on the hyperplane $\{\ell=0\}$. Then $Q=\ell\,Q_1$ for some $Q_1\in\OO(\CC^N)$.
Consequently, for every $Q\in\cR$ there is $\Delta Q\in\OO(\CC^3)$ with
\begin{equation}\label{eq:B-dq}
Q(x,w)-Q(y,w)=(x-y)\,\Delta Q(x,y,w)\qquad(x,y,w\in\CC).
\end{equation}
\end{lemma}

\begin{proof}
Choose an invertible complex affine map $A$ of $\CC^N$ with $\ell(A(u))=u_1$. The function
$Q\circ A$ is entire and vanishes on $\{u_1=0\}$. Write $Q\circ A=\sum_\alpha b_\alpha u^\alpha$
(everywhere convergent). Setting $u_1=0$ gives the identically vanishing everywhere convergent
series $\sum_{\alpha_1=0}b_\alpha u^\alpha$ in $u_2,\dots,u_N$, so $b_\alpha=0$ whenever
$\alpha_1=0$. Put $H=\sum_{\alpha_1\ge1}b_\alpha u^{\alpha-e_1}$. For every $\rho>0$,
$\sum_{\alpha_1\ge1}|b_\alpha|\rho^{|\alpha|-1}\le\rho^{-1}\sum_\alpha|b_\alpha|\rho^{|\alpha|}<\infty$,
so $H$ is entire, and $Q\circ A=u_1H$. Then $Q_1=H\circ A^{-1}$ is entire and $Q=\ell Q_1$. For
\eqref{eq:B-dq} apply this on $\CC^3$ to $(x,y,w)\mapsto Q(x,w)-Q(y,w)$ and $\ell=x-y$.
\end{proof}

\begin{lemma}[division by $s_2$]\label{l:B-div}
If $G\in\cR$ vanishes on every horizontal line $z_2=d$, $d\in D$, then $G\in s_2\cR$. In one
variable: if $g\in\cA$ vanishes on $D$, then $g\in s\cA$.
\end{lemma}

\begin{proof}
On the open set $\CC\times(\CC\setminus D)$ the function $H=G/s_2$ is holomorphic. Let $d\in D$.
Since the zero of $s$ at $d$ is simple and $D$ is discrete, there are $r>0$ and a holomorphic
$u$ without zeros on the disc $B=\{|w-d|<r\}$ with $s(w)=(w-d)u(w)$ there. By
Lemma~\ref{l:B-had}, applied to the affine function $z_2-d$, $G=(z_2-d)G_1$ with $G_1\in\cR$.
On $\CC\times B$ the function $G_1/u(z_2)$ is holomorphic and coincides with $H$ off the line
$z_2=d$. Hence $H$ extends holomorphically across every line $z_2=d$, $d\in D$; the extension is
entire, and $s_2H=G$ holds off the lines, hence everywhere by continuity. For the one-variable
statement apply this to $G(z_1,z_2)=g(z_2)$ and restrict the quotient to $z_1=0$.
\end{proof}

\begin{lemma}[extension]\label{l:B-ext}
For every family $(f_d)_{d\in D}$ of elements of $\cA$ there is $F\in\cR$ with $F(\cdot,d)=f_d$
for every $d\in D$. Symmetrically, there is $F\in\cR$ with $F(d,\cdot)=f_d$ for every $d\in D$.
\end{lemma}

\begin{proof}
Enumerate $D=\{d_0,d_1,\dots\}$ without repetition (the enumeration is finite if $D$ is). For
each $j$ the function $(w-d_j)^{-1}s(w)$ is entire (Lemma~\ref{l:B-had}) and $s'(d_j)\ne0$, so
\[
L_j(w)=\frac{s(w)}{(w-d_j)\,s'(d_j)}
\]
is entire, with $L_j(d_j)=1$ and $L_j(d_i)=0$ for $i\ne j$ (because $s(d_i)=0$ and $d_i\ne d_j$).
Let $J_0=\{j:|d_j|<2\}$, a finite set. For $j\notin J_0$ put $\rho_j=|d_j|/2\ge1$,
\[
M_j=\max_{|z|\le\rho_j}|f_{d_j}(z)|\cdot\max_{|w|\le\rho_j}|L_j(w)|,
\]
and choose an integer $k_j\ge0$ with $M_j2^{-k_j}\le2^{-j}$. Define
\begin{equation}\label{eq:B-extsum}
F(z_1,z_2)=\sum_{j\in J_0}f_{d_j}(z_1)L_j(z_2)+\sum_{j\notin J_0}f_{d_j}(z_1)L_j(z_2)
\Big(\frac{z_2}{d_j}\Big)^{k_j}.
\end{equation}
Let $\rho\ge1$. Only finitely many $j$ satisfy $|d_j|<2\rho$, because $D$ is closed and
discrete. If $j\notin J_0$ and $|d_j|\ge2\rho$, then $\rho\le\rho_j$, and on the closed bidisc
$\{|z_1|\le\rho,\ |z_2|\le\rho\}$ the $j$-th term of \eqref{eq:B-extsum} is bounded by
$M_j(\rho/|d_j|)^{k_j}\le M_j2^{-k_j}\le2^{-j}$. Hence the series converges uniformly on every
bidisc and $F$ is entire. At $z_2=d_i$ every term with $j\ne i$ vanishes, since $L_j(d_i)=0$,
and the $i$-th term equals $f_{d_i}(z_1)$, since $L_i(d_i)=1$ and $(d_i/d_i)^{k_i}=1$. So
$F(\cdot,d_i)=f_{d_i}$. The vertical statement follows by exchanging the variables.
\end{proof}

\begin{lemma}[the quotient by $s_2$ is a product over lines]\label{l:lines}
The map $\cR\to\prod_{d\in D}\cA$, $F\mapsto(F(\cdot,d))_{d\in D}$, is a surjective ring
homomorphism with kernel $s_2\cR$; hence $\cR/s_2\cR\cong\prod_{d\in D}\cA$. The $d$-th
component sends $z_1\mapsto z$, $z_2\mapsto d$, $f(z_1)\mapsto f$ and $f(z_2)\mapsto f(d)$ for
$f\in\cA$; in particular $s_1\mapsto s$ and $s_2\mapsto0$. The same holds for the vertical lines
and $s_1\cR$.
\end{lemma}

\begin{proof}
Each component is a restriction, hence a ring homomorphism. The kernel contains $s_2\cR$
because $s(d)=0$, and is contained in it by Lemma~\ref{l:B-div}. Surjectivity is
Lemma~\ref{l:B-ext}.
\end{proof}

\begin{lemma}[points with a variable abscissa]\label{l:B-point}
\begin{enumerate}
\item Let $\Lambda\in\cR$ be constant on each line $z_2=d$, $d\in D$, with value $\lambda_d$.
For $Q\in\cR$,
\[
Q\in s_2\cR+(z_1-\Lambda)\cR\iff Q(\lambda_d,d)=0\ \text{ for every }d\in D .
\]
In particular, for $c\in\CC$, $Q\in(s_2,\,z_1-z_2-c)$ if and only if $Q(d+c,d)=0$ for all
$d\in D$.
\item For $(b_1,b_2)\in\CC^2$, $Q\in(z_1-b_1,\,z_2-b_2)$ if and only if $Q(b_1,b_2)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $Q=s_2A+(z_1-\Lambda)B$, evaluate at $(\lambda_d,d)$: $s(d)=0$ and
$\Lambda(\lambda_d,d)=\lambda_d$. Conversely, by \eqref{eq:B-dq},
$Q(z_1,z_2)-Q(\Lambda(z_1,z_2),z_2)=(z_1-\Lambda)\,\Delta Q(z_1,\Lambda,z_2)$, and
$\Delta Q(z_1,\Lambda,z_2)\in\cR$. The function $R_0(z_1,z_2)=Q(\Lambda(z_1,z_2),z_2)$ is
entire, and on the line $z_2=d$ it is the constant $Q(\lambda_d,d)=0$. By
Lemma~\ref{l:B-div}, $R_0\in s_2\cR$. The special case is $\Lambda=z_2+c$.
(b) One direction is evaluation. Conversely, $Q-Q(b_1,z_2)=(z_1-b_1)\Delta Q(z_1,b_1,z_2)$,
and $Q(b_1,z_2)$ vanishes on the line $z_2=b_2$, so it lies in $(z_2-b_2)\cR$ by
Lemma~\ref{l:B-had}.
\end{proof}

All ideal memberships in this paper are existential conditions: $Q\in(g_1,\dots,g_k)$ means
$\exists A_1,\dots,A_k\ Q=\sum_iA_ig_i$, and the generators may themselves be terms in unknowns.

\paragraph{Linewise lifting of formulas.} Let $E\subseteq\cA$ be a finite set of named
one-variable functions (for instance $E=\{e^{2\pi iz}\}$ or $E=\{s\}$), and for $e\in E$ write
$e^{(1)}=e(z_1)$ and $e^{(2)}=e(z_2)$. Let
\[
\varphi(\bar x)\ :\ \exists\bar y\ \textstyle\bigwedge_{j=1}^kP_j(z,\bar e,\bar x,\bar y)=0,
\]
with polynomials $P_j$ with integer coefficients, be a system over $(\cA;z,E)$. For $S\in\cR$ (a constant of the language or an unknown) we
define the \emph{horizontal lift modulo $S$}, the \emph{vertical lift modulo $S$} and the
\emph{copy in the variable $z_2$}:
\begin{align*}
\varphi^h_S(\bar X)&:\ \exists\bar Y\,\exists\bar C\ \textstyle\bigwedge_jP_j(z_1,\bar e^{(1)},\bar X,\bar Y)=S\,C_j,\\
\varphi^v_S(\bar X)&:\ \exists\bar Y\,\exists\bar C\ \textstyle\bigwedge_jP_j(z_2,\bar e^{(2)},\bar X,\bar Y)=S\,C_j,\\
\varphi^{(2)}(\bar X)&:\ \exists\bar Y\ \textstyle\bigwedge_jP_j(z_2,\bar e^{(2)},\bar X,\bar Y)=0,
\end{align*}
and $\varphi^{(1)}$ likewise with $z_1$. We abbreviate $\varphi^h=\varphi^h_{s_2}$ and
$\varphi^v=\varphi^v_{s_1}$. These are systems over $\ZZ[z_1,z_2,\bar e^{(1)},\bar e^{(2)},S]$.

\begin{lemma}[linewise transfer]\label{l:B-transfer}
Let $\bar X$ be a tuple in $\cR$.
\begin{enumerate}
\item If $\cR\models\varphi^h_S(\bar X)$ and $S$ vanishes on the line $z_2=d$, then
$\cA\models\varphi(\bar X(\cdot,d))$. Likewise for $\varphi^v_S$ and a vertical line $z_1=d$ on
which $S$ vanishes.
\item $\cR\models\varphi^h(\bar X)$ if and only if $\cA\models\varphi(\bar X(\cdot,d))$ for every
$d\in D$; and $\cR\models\varphi^v(\bar X)$ if and only if $\cA\models\varphi(\bar X(d,\cdot))$
for every $d\in D$.
\item If $\cR\models\varphi^{(2)}(\bar X)$ then $\cA\models\varphi(\bar X(a,\cdot))$ for every
$a\in\CC$. If $\cA\models\varphi(\bar x)$ then $\cR\models\varphi^{(2)}(\bar x(z_2))$. The same
holds for $\varphi^{(1)}$ with horizontal restrictions.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply the restriction homomorphism to $z_2=d$; it sends $z_1\mapsto z$,
$e^{(1)}\mapsto e$ and $S\mapsto0$, so the restricted witnesses $\bar Y(\cdot,d)$ witness
$\varphi(\bar X(\cdot,d))$. (b) The direction ``$\Rightarrow$'' is (a), since $s_2$ vanishes on
the lines $z_2=d$, $d\in D$. Conversely, choose for each $d\in D$ witnesses $\bar y_d$ in $\cA$
and use Lemma~\ref{l:B-ext} to obtain $\bar Y$ in $\cR$ with $\bar Y(\cdot,d)=\bar y_d$. Then
$P_j(z_1,\bar e^{(1)},\bar X,\bar Y)$ vanishes on every line $z_2=d$, $d\in D$, so it equals
$s_2C_j$ for some $C_j\in\cR$ by Lemma~\ref{l:B-div}. The vertical case is symmetric.
(c) Restriction to $z_1=a$ is a homomorphism $\cR\to\cA$ with $z_2\mapsto z$ and
$e^{(2)}\mapsto e$, and $f\mapsto f(z_2)$ is a homomorphism $\cA\to\cR$ with $z\mapsto z_2$ and
$e\mapsto e^{(2)}$.
\end{proof}

\subsection{Constants and integers on a line}\label{ss:B-const}

\begin{lemma}[constants]\label{l:B-const}
Let $\kappa(c)$ be the system
\begin{equation}\label{eq:B-kappa}
\exists u\,\exists v\ \big[\,c(c-1)(cu-1)=0\ \wedge\ c(c-1)((c-1)v-1)=0\,\big].
\end{equation}
In $\cA$, $\kappa(c)$ holds if and only if $c$ is a constant function; in $\cR$ as well.
\end{lemma}

\begin{proof}
We use that $\cA$ and $\cR$ are domains (this is the one place where a disjunction is
converted into a system). If $c(c-1)\ne0$, the equations say $cu=1$ and $(c-1)v=1$, i.e.\ $c$
and $c-1$ are units. If $c(c-1)=0$, then $c=0$ or $c=1$. So $\kappa(c)$ holds iff $c\in\{0,1\}$
or $c$ and $c-1$ are both units. In $\cA$ a unit is an entire function without zeros, so in the
second case $c$ omits the values $0$ and $1$ and is constant by the little Picard theorem
\cite[Ch.~16]{Rudin}. Conversely, a constant $c\notin\{0,1\}$ satisfies the equations with the
constants $u=1/c$, $v=1/(c-1)$, and $c\in\{0,1\}$ satisfies them with $u=v=0$. In $\cR$ the
same argument applies once we know that an entire $c$ on $\CC^2$ omitting $0$ and $1$ is
constant: for every $p\in\CC^2$, $t\mapsto c(tp)$ is an entire function of one variable omitting
$0$ and $1$, hence constant, so $c(p)=c(0)$.
\end{proof}

\begin{lemma}[integer constants on a line]\label{l:intconst}
In $\cA$ with the constants $z$ and $q=e^{2\pi iz}$, the system
\begin{equation}\label{eq:B-zeta}
\zeta(c)\ :\ \kappa(c)\ \wedge\ \exists Q\ \ q-1=(z-c)\,Q
\end{equation}
holds exactly for the constant functions with value in $\ZZ$. Consequently, in $\cR$ with the
constants $z_1,z_2,q_1=e^{2\pi iz_1},q_2=e^{2\pi iz_2}$ and with $s_j=q_j-1$, the set
\[
\ZZ^h=\{X\in\cR:\ X(\cdot,n)\text{ is a constant integer for every }n\in\ZZ\}
\]
is Diophantine, defined by $\zeta^h=\zeta^h_{s_2}$, and the set $\ZZ^v$ of functions that are
integer constants on every vertical line $z_1=n$, $n\in\ZZ$, is Diophantine, defined by
$\zeta^v=\zeta^v_{s_1}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{l:B-const}, $c$ is a constant. For a constant $c$, if $q-1=(z-c)Q$ then
$e^{2\pi ic}=1$ by evaluation at $z=c$; conversely if $e^{2\pi ic}=1$ then $q-1$ vanishes at
$c$ and $Q=(q-1)/(z-c)$ is entire by Lemma~\ref{l:B-had}. And $e^{2\pi ic}=1$ iff $c\in\ZZ$
(negative integers included). The second statement follows from
Lemma~\ref{l:B-transfer}(b) with $s=e^{2\pi iz}-1$, $D=\ZZ$, $E=\{q\}$; note that
$s_2=q_2-1$ is a term of the language, $q^{(1)}=q_1$ and $q^{(2)}=q_2$.
\end{proof}

\subsection{The upper bound: a \texorpdfstring{$\Sig11$}{Sigma11} presentation}\label{ss:B-upper}

\begin{lemma}\label{l:B-pres}
Let $N\ge1$, let $x\in\NN^\NN$, and let $f_1,\dots,f_r\in\OO(\CC^N)$ be functions whose Taylor
coefficients at $0$ are computable from $x$, uniformly in the coefficient index. Then the
structure $(\OO(\CC^N);f_1,\dots,f_r)$ has a presentation in the sense of
Definition~\ref{d:presentation} in which the set of codes, equality, the graphs of $+$ and
$\cdot$ and the sets of codes of $0,1,f_1,\dots,f_r$ are arithmetical in $x$. Consequently
$\HT(\OO(\CC^N);f_1,\dots,f_r)\in\Sig11(x)$; if $x$ is computable it is in $\Sig11$. This
applies to $(\cR;z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2})$ with $x$ computable.
\end{lemma}

\begin{proof}
Fix a computable enumeration of the Gaussian rationals $\QQ(i)$. A \emph{name} of $a\in\CC$ is a
sequence $(a_n)_{n\in\NN}$ in $\QQ(i)$ with $|a_n-a|\le2^{-n}$ for all $n$. A sequence
$(a_n)$ is a name of some complex number iff $|a_n-a_m|\le2^{-n}+2^{-m}$ for all $n,m$ (then it
is Cauchy, and its limit $a$ satisfies $|a_n-a|\le2^{-n}$); this is a $\Pii01$ condition. For
names $(a_n),(b_n)$ of $a,b$ we have $a=b$ iff $\forall n\ |a_n-b_n|\le2^{1-n}$, a $\Pii01$
condition. More generally, let $p$ be a polynomial in $k$ variables whose coefficients are given
by names; then for names $(c_n)$ and $(a_{1,n}),\dots,(a_{k,n})$,
\begin{equation}\label{eq:B-polyeq}
c=p(a_1,\dots,a_k)\iff\forall j\ \exists n\ge j\ \ \big|c_n-p_n(a_{1,n},\dots,a_{k,n})\big|<2^{-j},
\end{equation}
where $p_n$ has the $n$-th approximations as coefficients. Indeed, the quantity inside the
absolute value converges to $c-p(\bar a)$ as $n\to\infty$. If $c=p(\bar a)$ the right side holds.
If $c\ne p(\bar a)$, put $\eta=|c-p(\bar a)|/2$ and choose $n_0$ such that the quantity exceeds
$\eta$ in absolute value for all $n\ge n_0$; then for every $j\ge n_0$ with $2^{-j}<\eta$ no
$n\ge j$ satisfies the inequality. The right side of \eqref{eq:B-polyeq} is $\Pii02$, uniformly
in a code of $p$.

A \emph{code} of $F\in\OO(\CC^N)$ is a family $(a_{\alpha,n})_{\alpha\in\NN^N,n\in\NN}$ of
Gaussian rationals (coded as a point of $\NN^\NN$) such that (i) for each $\alpha$,
$(a_{\alpha,n})_n$ is a name of a complex number $a_\alpha$, and (ii)
\[
\forall R\in\NN\ \exists M\in\NN\ \forall\alpha\ \forall n\ \ |a_{\alpha,n}|\le MR^{-|\alpha|}+2^{-n},
\]
which says that $|a_\alpha|\le MR^{-|\alpha|}$ for all $\alpha$. The code denotes
$F=\sum_\alpha a_\alpha z^\alpha$. Condition (ii) implies $\sum_\alpha|a_\alpha|\rho^{|\alpha|}<\infty$
for every $\rho$ (take $R>\rho$), so $F$ is entire; conversely every entire $F$ has a code, by
the Cauchy estimates. The set of codes is arithmetical ($\Pii03$). Two codes denote the same
function iff all their coefficients agree, a $\Pii01$ condition. Since absolutely convergent
power series may be added and multiplied termwise, a code $\gamma$ denotes $F_\alpha+F_\beta$
(resp.\ $F_\alpha F_\beta$) iff for every multi-index $\nu$ the $\nu$-th coefficient of $\gamma$
equals $a_\nu+b_\nu$ (resp.\ the finite sum $\sum_{\mu\le\nu}a_\mu b_{\nu-\mu}$), which by
\eqref{eq:B-polyeq} is $\Pii02$. Finally, a code denotes $f_i$ iff each of its coefficients
equals the corresponding coefficient of $f_i$, which has a name computable from $x$; by
\eqref{eq:B-polyeq} this is $\Pii02$ in $x$. Lemma~\ref{l:upper} (whose proof relativises to
$x$ verbatim) gives $\HT\in\Sig11(x)$. The coefficients of $e^{2\pi iz_j}$ are $(2\pi i)^k/k!$
at $z_j^k$ and $0$ elsewhere, computable since $\pi$ is.
\end{proof}

\subsection{The theorem}\label{ss:B-main}

For the rest of this section, except where stated otherwise, $s=e^{2\pi iz}-1$, $D=\ZZ$,
$q_j=e^{2\pi iz_j}$ and $s_j=q_j-1$, and the language of $\cR$ is $L_0=\{z_1,z_2,q_1,q_2\}$.
Let $(T_e)_e$, $U(e,a,b,c_1,\dots,c_m)$ and $P_e=U(e,\cdot)$ be as in Lemma~\ref{l:trees}, so
that $\Succ_{T_e}(a,b)\iff\exists\bar c\in\ZZ^m\ P_e(a,b,\bar c)=0$ for integers $a,b$.

\begin{theorem}\label{t:entire}
$\HT(\OO(\CC^2);z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2})$ is $\Sig11$-complete. More precisely,
the map $e\mapsto\Phi_e$ defined by \eqref{eq:B-system} below is computable, and $\Phi_e$ is
solvable in $\OO(\CC^2)$ if and only if $T_e$ has an infinite path.
\end{theorem}

We first verify the hypotheses of the product form, Theorem~\ref{t:product}. For $k\in\NN$ let
$\rho_k:\cR\to\cA$ be the restriction $F\mapsto F(\cdot,k)$; $\cA$ has characteristic $0$. Let
$\ZZ^h$ and $\ZZ^v$ be the Diophantine sets of Lemma~\ref{l:intconst}, and for $X\in\ZZ^h$ write
$x_n\in\ZZ$ for the constant value of $X$ on the line $z_2=n$ ($n\in\ZZ$).

\begin{proposition}\label{p:B-hyp}
The structure $(\cR;L_0)$ with the homomorphisms $\rho_k$ ($k\in\NN$) satisfies the hypotheses
of Theorem~\ref{t:product}:
\begin{enumerate}
\item \emph{(vanishing)} $J=\bigcap_{k\in\NN}\ker\rho_k=\{X:X(\cdot,k)=0\text{ for all }k\in\NN\}$
is Diophantine: for $X\in\cR$,
\begin{equation}\label{eq:B-J}
\begin{aligned}
X\in J\iff{}&\exists T_1,\dots,T_4\ \exists C\\
&\Big[\textstyle\bigwedge_i\zeta^h(T_i)\ \wedge\
\big(z_2+1+\sum_{i=1}^4T_i^2\big)X=s_2C\Big].
\end{aligned}
\end{equation}
\item \emph{(integrality)} $\ZZ^h$ is Diophantine, $\rho_k(X)\in\ZZ$ for all $X\in\ZZ^h$ and
$k\in\NN$, and every $d\in\ZZ^\NN$ equals $(\rho_k(X))_{k\in\NN}$ for some $X\in\ZZ^h$.
\item \emph{(shift)} The Diophantine relation
\begin{equation}\label{eq:B-Sh}
\begin{aligned}
\Sh(X,Y)\ :\ \exists G\ \big[&\zeta^v(G)\ \wedge\ X-G\in(s_2,\,z_1-z_2)\\
&\wedge\ Y-G\in(s_2,\,z_1-z_2-1)\big]
\end{aligned}
\end{equation}
satisfies: for $X,Y\in\ZZ^h$, $\Sh(X,Y)$ implies $\rho_k(Y)=\rho_{k+1}(X)$ for all
$k\in\NN$; and for every $X\in\ZZ^h$ there is $Y\in\ZZ^h$ with $\Sh(X,Y)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Soundness.} Suppose the right side of \eqref{eq:B-J} holds, and let $k\in\NN$. On the
line $z_2=k$ each $T_i$ is an integer constant $t_i$ (Lemma~\ref{l:intconst}), and $s_2$
vanishes, so restriction gives $(k+1+\sum_it_i^2)X(\cdot,k)=0$ in $\cA$. The first factor is an
integer $\ge1$, so $X(\cdot,k)=0$. \emph{Completeness.} Let $X\in J$. For $n\ge0$ put
$t_{i,n}=0$; for $n<0$ choose $t_{1,n},\dots,t_{4,n}\in\ZZ$ with $\sum_it_{i,n}^2=-n-1\ge0$
(Lagrange's four-square theorem). By Lemma~\ref{l:B-ext} there are $T_i\in\cR$ with
$T_i(\cdot,n)=t_{i,n}$ for all $n\in\ZZ$; then $T_i\in\ZZ^h$. The function
$(z_2+1+\sum_iT_i^2)X$ restricts on the line $z_2=n$ to $(n+1+\sum_it_{i,n}^2)X(\cdot,n)$, which
is $0$ for $n\ge0$ because $X\in J$, and for $n<0$ because the first factor is $0$. By
Lemma~\ref{l:B-div} it lies in $s_2\cR$.

(b) $\ZZ^h$ is Diophantine by Lemma~\ref{l:intconst}, and its elements restrict to integer
constants on all lines $z_2=k$. Given $d\in\ZZ^\NN$, Lemma~\ref{l:B-ext} gives $X\in\cR$ with
$X(\cdot,k)=d_k$ for $k\ge0$ and $X(\cdot,n)=0$ for $n<0$; then $X\in\ZZ^h$ and
$\rho_k(X)=d_k$.

(c) \emph{Soundness.} Let $X,Y\in\ZZ^h$ and let $G$ witness \eqref{eq:B-Sh}. By
Lemma~\ref{l:intconst}, $G$ is an integer constant $g_m$ on each vertical line $z_1=m$,
$m\in\ZZ$. Lemma~\ref{l:B-point}(a) with $\Lambda=z_2$ gives $X(n,n)=G(n,n)$, that is
$x_n=g_n$, for every $n\in\ZZ$; the point $(n,n)$ lies on the horizontal line $n$ and on the
vertical line $n$. With $\Lambda=z_2+1$ it gives $Y(n+1,n)=G(n+1,n)$; the point $(n+1,n)$ lies
on the horizontal line $n$ and on the vertical line $n+1$, so $y_n=g_{n+1}=x_{n+1}$. Hence
$\rho_k(Y)=\rho_{k+1}(X)$ for every $k$ (indeed for every $k\in\ZZ$). \emph{Completeness.} Let
$X\in\ZZ^h$. By Lemma~\ref{l:B-ext} choose $G\in\cR$ with $G(m,\cdot)=x_m$ for all $m\in\ZZ$
and $Y\in\cR$ with $Y(\cdot,n)=x_{n+1}$ for all $n\in\ZZ$. Then $G\in\ZZ^v$, so $\zeta^v(G)$
holds, and $Y\in\ZZ^h$. The function $X-G$ vanishes at every $(n,n)$, and $Y-G$ at every
$(n+1,n)$, $n\in\ZZ$; Lemma~\ref{l:B-point}(a) gives the two memberships.
\end{proof}

For a concrete reduction we unwind Theorem~\ref{t:product} for these data. Let $\Phi_e$ be the
system, in the unknowns $F,G,W_1,\dots,W_m,T_1,\dots,T_4$ and the witnesses of the displayed
formulas,
\begin{equation}\label{eq:B-system}
\Phi_e:\quad
\begin{cases}
\zeta^h(F),\ \ \zeta^h(W_j)\ (j\le m),\ \ \zeta^h(T_i)\ (i\le4),\ \ \zeta^v(G),\\[2pt]
F-G\in(s_2,\ z_1-z_2),\\[2pt]
\big(z_2+1+\sum_{i=1}^4T_i^2\big)\, P_e(F,G,\bar W)\in(s_2,\ z_1-z_2-1).
\end{cases}
\end{equation}
It is a finite system of polynomial equations with coefficients in $\ZZ[L_0]$; all its
ingredients are fixed except the polynomial $P_e=U(e,\cdot)$, whose coefficients are polynomials
in $e$. Hence $e\mapsto\Phi_e$ is computable.

\begin{proof}[Proof of Theorem~\ref{t:entire}]
By Proposition~\ref{p:B-hyp} and Theorem~\ref{t:product}, $\HT(\cR;L_0)$ is $\Sig11$-hard, and
by Lemma~\ref{l:B-pres} it is in $\Sig11$. We also verify directly that $\Phi_e$ is a reduction.

\emph{Soundness.} Let $\Phi_e$ be solvable. By Lemma~\ref{l:intconst}, on the horizontal line
$z_2=n$ ($n\in\ZZ$) the functions $F,W_j,T_i$ are integer constants $c_n,w_{j,n},t_{i,n}$, and on
the vertical line $z_1=m$ the function $G$ is an integer constant $g_m$. By
Lemma~\ref{l:B-point}(a), the second line of \eqref{eq:B-system} gives $c_n=g_n$ for all
$n\in\ZZ$, evaluating at $(n,n)$. The third line, evaluated at $(n+1,n)$, gives
\[
\big(n+1+\textstyle\sum_it_{i,n}^2\big)\,P_e(c_n,\,g_{n+1},\,w_{1,n},\dots,w_{m,n})=0 .
\]
For $n\ge0$ the first factor is a positive integer, so $P_e(c_n,c_{n+1},\bar w_n)=0$ with
$\bar w_n\in\ZZ^m$, i.e.\ $\Succ_{T_e}(c_n,c_{n+1})$. By Lemma~\ref{l:path}, $T_e$ has an
infinite path.

\emph{Completeness.} Let $\alpha$ be an infinite path of $T_e$. For $n\ge0$ put
$c_n=\langle\alpha\res n\rangle$, let $\bar w_n\in\ZZ^m$ witness $\Succ_{T_e}(c_n,c_{n+1})$, and
put $t_{i,n}=0$. For $n<0$ put $c_n=0$, $\bar w_n=0$, and choose $t_{i,n}\in\ZZ$ with
$\sum_it_{i,n}^2=-n-1$. By Lemma~\ref{l:B-ext} choose $F,W_j,T_i$ with these constant values on
the horizontal lines, and $G$ with $G(m,\cdot)=c_m$ on the vertical lines. The conditions
$\zeta^h,\zeta^v$ hold by Lemma~\ref{l:intconst}. The function $F-G$ vanishes at every $(n,n)$.
At $(n+1,n)$ the product in the third line equals $(n+1+\sum_it_{i,n}^2)P_e(c_n,c_{n+1},\bar w_n)$,
which vanishes for $n\ge0$ by the choice of $\bar w_n$ and for $n<0$ because the first factor is
$0$. Lemma~\ref{l:B-point}(a) gives both memberships.
\end{proof}

By Corollary~\ref{c:nothyp}, $\HT(\cR;L_0)$ is neither arithmetical nor hyperarithmetical, and
its complement is $\Pii11$-complete.

\begin{remark}\label{r:B-paths}
A solution of $\Phi_e$ yields a path of $T_e$ arithmetically in its Taylor coefficients:
$c_n=F(0,n)=\sum_ka_{0k}n^k$ is an integer, determined by any approximation to within $1/3$ (which
the Turing jump of the coefficient array provides), and $c_0,c_1,\dots$ code the initial segments
of one path. Applied to a computable tree that
has infinite paths but no hyperarithmetical path (Kleene; see \cite{Sacks}), this gives a system
over $\ZZ[L_0]$ that is solvable in $\OO(\CC^2)$ but has no solution whose Taylor coefficients
form a hyperarithmetical array. The mechanism, rows of a two-dimensional object coding the nodes of
a path, is the analytic counterpart of Harel's proof that the recurring domino problem is
$\Sig11$-complete \cite{Harel}.
\end{remark}

\subsection{Languages without exponentials}\label{ss:B-plain}

Without the exponentials the method needs two ingredients that we cannot supply unconditionally:
a positive-existential definition of the integers among the constants of $\OO(\CC)$, and a
positive-existential way to force a function to vanish on infinitely many lines. We state
precisely what follows from them. All formulas below are systems over $\ZZ[z]$ in $\cA$ (a domain,
so positive-existential formulas and systems define the same sets).

\begin{itemize}
\item[\textup{(H$_\ZZ$)}] There is a system $\zeta_0(c)$ over $\ZZ[z]$ such that
$\cA\models\zeta_0(f)$ iff $f$ is a constant function with value in $\ZZ$.
\item[\textup{(H$_S$)}] There is a system $\sigma(S)$ over $\ZZ[z]$ such that every $S\in\cA$
with $\cA\models\sigma(S)$ vanishes at every $n\in\NN$, and $\cA\models\sigma(e^{2\pi iz}-1)$.
\item[\textup{(E)}] There is a system $\varepsilon(c,u)$ over $\ZZ[z]$ such that
$\cA\models\varepsilon(c,u)$ iff $c$ is a constant function and $u=e^{cz}$.
\item[\textup{(H$_I$)}] There is a system $\iota(f)$ over $\ZZ[z]$ defining
$I_\NN=\{f\in\cA:f(n)\in\ZZ\text{ for all }n\in\NN\}$.
\item[\textup{(H$_{\rm sh}$)}] There is a system $\chi(f,g)$ over $\ZZ[z]$ such that
$\cA\models\chi(f,g)$ implies $g(n)=f(n+1)$ for all $n\in\NN$, and for every $f\in I_\NN$ there is
$g$ with $\cA\models\chi(f,g)$.
\end{itemize}

\begin{theorem}\label{t:plain}
\begin{enumerate}
\item Assume \textup{(H$_\ZZ$)} and \textup{(H$_S$)}. Then $\HT(\OO(\CC^2);z_1,z_2)$ is
$\Sig11$-complete.
\item \textup{(E)} implies \textup{(H$_\ZZ$)} and \textup{(H$_S$)}. Hence under \textup{(E)}
the conclusion of \textup{(a)} holds.
\item Assume \textup{(H$_I$)} and \textup{(H$_{\rm sh}$)}. Then $\HT(\OO(\CC);z)$ is
$\Sig11$-complete.
\end{enumerate}
\end{theorem}

\begin{proof}
The upper bounds in (a) and (c) are Lemma~\ref{l:B-pres}.

(a) Here the one-variable formulas use no named functions ($E=\emptyset$). Let $\Phi^0_e$ be
the system in the unknowns $S_1,S_2,F,G,\bar W,\bar T$ (and witnesses)
\begin{equation}\label{eq:B-plain}
\begin{cases}
\sigma^{(2)}(S_2),\ \ \sigma^{(1)}(S_1),\\[2pt]
(\zeta_0)^h_{S_2}(F),\ \ (\zeta_0)^h_{S_2}(W_j),\ \ (\zeta_0)^h_{S_2}(T_i),\\[2pt]
(\zeta_0)^v_{S_1}(G),\qquad F-G\in(S_2,\ z_1-z_2),\\[2pt]
\big(z_2+1+\sum_iT_i^2\big)P_e(F,G,\bar W)\in(S_2,\ z_1-z_2-1),
\end{cases}
\end{equation}
a system over $\ZZ[z_1,z_2]$, computable from $e$. \emph{Soundness.} By
Lemma~\ref{l:B-transfer}(c), every vertical restriction $S_2(a,\cdot)$ satisfies $\sigma$, so
$S_2(a,n)=0$ for all $a\in\CC$ and $n\in\NN$: $S_2$ vanishes on the horizontal lines $z_2=n$,
$n\in\NN$. Likewise $S_1$ vanishes on the vertical lines $z_1=m$, $m\in\NN$. By
Lemma~\ref{l:B-transfer}(a), $F,W_j,T_i$ are integer constants $c_n,w_{j,n},t_{i,n}$ on the lines
$z_2=n$, $n\in\NN$, and $G$ is an integer constant $g_m$ on the lines $z_1=m$, $m\in\NN$.
Evaluating the memberships at $(n,n)$ and $(n+1,n)$ for $n\in\NN$, where $S_2$ vanishes, gives
$c_n=g_n$ and $(n+1+\sum_it_{i,n}^2)P_e(c_n,g_{n+1},\bar w_n)=0$, as in the proof of
Theorem~\ref{t:entire}; so $\Succ_{T_e}(c_n,c_{n+1})$ for all $n\in\NN$ and $T_e$ has a path by
Lemma~\ref{l:path}. Only lines and points with indices in $\NN$ were used.
\emph{Completeness.} Put $S_j=e^{2\pi iz_j}-1=s_j$; it satisfies $\sigma^{(j)}$ by
Lemma~\ref{l:B-transfer}(c) and \textup{(H$_S$)}. With this choice the lifts modulo $S_j$ are the
lifts $\varphi^h,\varphi^v$ of Lemma~\ref{l:B-transfer}(b), and the completeness part of the
proof of Theorem~\ref{t:entire} applies verbatim with $\zeta_0$ in place of $\zeta$, since
integer constants satisfy $\zeta_0$.

(b) Let $\varepsilon$ be as in \textup{(E)}, and $\kappa$ as in \eqref{eq:B-kappa}. Put
\[
\zeta_0(c):\ \kappa(c)\wedge\exists u\,\exists u_1\,\exists Q\ \big[\varepsilon(1,u_1)\wedge
\varepsilon(c,u)\wedge u-1=(u_1-1)Q\big].
\]
Then $u_1=e^z$ and $u=e^{cz}$ for the constant $c$. The zeros of $e^z-1$ are the points
$2\pi ik$, $k\in\ZZ$, all simple. By Lemma~\ref{l:B-div} (one-variable form) and evaluation,
$e^z-1$ divides $e^{cz}-1$ in $\cA$ iff $e^{2\pi ikc}=1$ for all $k\in\ZZ$, iff $c\in\ZZ$. So
$\zeta_0$ witnesses \textup{(H$_\ZZ$)}. Next put
\[
\sigma(S):\ \exists\tau\,\exists v\,\exists U\,\exists Q\ \big[\tau v=1\wedge\varepsilon(\tau,U)\wedge
S=U-1\wedge S=(z-1)Q\big].
\]
If $\sigma(S)$ holds, $\tau$ is a nonzero constant, $S=e^{\tau z}-1$, and $S(1)=0$ gives
$e^\tau=1$, so $\tau=2\pi ik$ with $k\in\ZZ\setminus\{0\}$; then $S(n)=e^{2\pi ikn}-1=0$ for all
$n\in\ZZ$. Conversely $\tau=2\pi i$, $v=1/(2\pi i)$, $U=e^{2\pi iz}$ and
$Q=(e^{2\pi iz}-1)/(z-1)$ (entire by Lemma~\ref{l:B-had}) witness $\sigma(e^{2\pi iz}-1)$.

(c) Let $\iota,\chi$ be as in \textup{(H$_I$)}, \textup{(H$_{\rm sh}$)}. First, for $Q\in\cA$,
\begin{equation}\label{eq:B-vanN}
Q(n)=0\text{ for all }n\in\NN\iff\iota(Q)\wedge\exists r\,\big[r^2=2\wedge\iota(rQ)\big].
\end{equation}
Indeed an entire $r$ with $r^2=2$ is continuous with values in $\{\pm\sqrt2\}$, hence a constant
$\pm\sqrt2$, and $Q(n)\in\ZZ$, $\pm\sqrt2\,Q(n)\in\ZZ$ force $Q(n)=0$ because $\sqrt2$ is
irrational; the converse is clear. Consider the system, computable from $e$,
\[
\iota(F),\ \ \iota(W_j)\ (j\le m),\ \ \chi(F,F'),\ \ \text{``}P_e(F,F',\bar W)\text{ vanishes on }\NN\text{''}
\]
(the last condition written with \eqref{eq:B-vanN}). \emph{Soundness.} Put $c_n=F(n)\in\ZZ$
and $\bar w_n=\bar W(n)\in\ZZ^m$. By \textup{(H$_{\rm sh}$)}, $F'(n)=c_{n+1}$, so
$P_e(c_n,c_{n+1},\bar w_n)=0$ and $\Succ_{T_e}(c_n,c_{n+1})$ for all $n\in\NN$; Lemma~\ref{l:path}
gives a path. \emph{Completeness.} Given a path $\alpha$ and witnesses $\bar w_n$ as before, choose
entire $F,W_j$ with $F(n)=\langle\alpha\res n\rangle$ and $W_j(n)=w_{j,n}$ for $n\in\NN$ (apply
Lemma~\ref{l:B-ext} to constant data and restrict to $z_1=0$), and choose $F'$ with $\chi(F,F')$
by \textup{(H$_{\rm sh}$)}. Then $F'(n)=F(n+1)$, $P_e(F,F',\bar W)$ vanishes on $\NN$, and all
conditions hold.
\end{proof}

We do not know whether any of \textup{(H$_\ZZ$)}, \textup{(H$_S$)}, \textup{(E)},
\textup{(H$_I$)}, \textup{(H$_{\rm sh}$)} holds. The next proposition explains the role of the
coupling hypothesis \textup{(H$_{\rm sh}$)}: integrality conditions at the points of $\NN$ alone,
with nothing that relates the value at $n$ to the value at $n+1$, give only $\Pii02$.

\begin{proposition}\label{p:pointwise}
Let PW be the class of systems of the form
``there is $W\in\cA^k$ with $Q_1(z,W),\dots,Q_r(z,W)\in I_\NN$'', where
$Q_i\in\ZZ[\sqrt2][z,w_1,\dots,w_k]$. The set of solvable PW-systems is $\Pii02$-complete.
\end{proposition}

\begin{proof}
\emph{Reduction to points.} A PW-system is solvable iff for every $n\in\NN$ there is
$w\in\CC^k$ with $Q_i(n,w)\in\ZZ$ for all $i$. One direction is evaluation at $n$. Conversely,
given such $w^{(n)}$ for each $n$, choose $W\in\cA^k$ with $W(n)=w^{(n)}$ (interpolation, as in
the proof of Theorem~\ref{t:plain}(c)); then $Q_i(n,W(n))\in\ZZ$ for all $n$ and $i$.

\emph{Upper bound.} For fixed $n$ the condition reads
$\exists\bar m\in\ZZ^r\ \exists w\in\CC^k\ \bigwedge_iQ_i(n,w)=m_i$. The inner condition is the
solvability in $\CC$ of a finite system of polynomial equations with coefficients in
$\QQ(\sqrt2)$; by Hilbert's Nullstellensatz it holds iff $1$ is not in the ideal the system
generates in $\QQ(\sqrt2)[w]$, which is decidable (equivalently, the theory of algebraically
closed fields of characteristic $0$ is decidable \cite{ChangKeisler}), uniformly in
$(Q_1,\dots,Q_r,n,\bar m)$. So solvability is $\forall n\,\exists\bar m\,[\text{decidable}]$, a
$\Pii02$ condition.

\emph{Hardness.} The set $\Tot=\{e:\varphi_e\text{ is total}\}$ is $\Pii02$-complete
\cite{Rogers}. By the uniform DPRM theorem \cite{Mat70,MatBook} there is
$P\in\ZZ[e,n,x_1,\dots,x_k]$ with $\varphi_e(n)\!\downarrow\iff\exists\bar x\in\ZZ^k\
P(e,n,\bar x)=0$ for $e,n\in\NN$. Map $e$ to the PW-system with $Q_j=w_j$ ($j\le k$),
$Q_{k+1}=P(e,z,w)$ and $Q_{k+2}=\sqrt2\,P(e,z,w)$. By the reduction to points it is solvable iff
for every $n$ there is $w\in\ZZ^k$ with $P(e,n,w)\in\ZZ$ and $\sqrt2\,P(e,n,w)\in\ZZ$, i.e.\
$P(e,n,w)=0$; that is, iff $e\in\Tot$.
\end{proof}

\begin{remark}\label{r:B-pw}
Under \textup{(H$_I$)} every PW-system is an instance of $\HT(\OO(\CC);z)$: replace $\sqrt2$ by
an unknown $\varrho$ with $\varrho^2=2$ and impose $\iota(Q_i^\varrho(z,W))$, where $Q_i^\varrho$
has $\varrho$ in place of $\sqrt2$. If $\varrho=-\sqrt2$ is chosen, apply a field automorphism
$\theta$ of $\CC$ with $\theta(\sqrt2)=-\sqrt2$ to the pointwise values $w^{(n)}$: the conditions
$Q_i^{-\sqrt2}(n,w^{(n)})\in\ZZ$ become $Q_i(n,\theta(w^{(n)}))\in\ZZ$, so by the reduction to
points both choices give the same answer. Without coupling, interpolation decouples the points:
$\cA/(\sin\pi z)\cong\prod_{n\in\ZZ}\CC$ is a product of fields, whereas
$\cR/(\sin\pi z_2)\cong\prod_{n\in\ZZ}\cA$ (Lemma~\ref{l:lines}) is a product of rings in which
the integers are Diophantine, and the transverse lines provide the coupling.
\end{remark}

\section{Tilted exponentials and the zero-set criterion}\label{s:tilt}

This section determines how much of the exponential data of Theorem~\ref{t:entire} the
mechanism needs. First, the two exponentials may be taken along any two linearly independent
linear forms, provided each form is normalised by a rational point: the forms are then
positive-existentially definable, and a linear change of coordinates reduces to
Theorem~\ref{t:entire} (Theorems~\ref{t:tilt} and~\ref{t:B-forms}). In particular
$e^{2\pi i(z_2-\omega z_1)}$ gives $\Sig11$-hardness for every slope $\omega\in\CC$, whatever its
Diophantine approximation properties. With a single exponential we prove $\Sig01$-hardness
unconditionally and $\Sig11$-hardness under \textup{(H$_S$)} (Proposition~\ref{p:B-oneexp}), and
we explain why unnormalised forms only give the rational numbers (Remark~\ref{r:B-unnorm}).
Second, the exponential may be replaced by any entire function $s$ with simple zeros whose zero
set $D$ defines $\ZZ$ existentially over $\CC$ (Theorem~\ref{t:zeroset}); the shift
$n\mapsto n+1$ is not needed, because a solution can choose its own successor map on $D$.
Examples include $\sin\pi z$, $1/\Gamma$, canonical products over $k$-th powers and the
Weierstrass $\sigma$-function of $\ZZ[i]$ (Corollary~\ref{c:B-examples}).

Notation is as in Section~\ref{s:entire}: $\cA=\OO(\CC)$, $\cR=\OO(\CC^2)$, $\kappa$ is the
system \eqref{eq:B-kappa}, which defines the constants in $\cR$ (Lemma~\ref{l:B-const}), and
$x\mid y$ abbreviates $\exists Q\ xQ=y$.

\subsection{Tilted exponentials}\label{ss:B-tilt}

\begin{lemma}[pinning a linear form]\label{l:B-pin}
Let $\ell=az_1+bz_2$ be a nonzero linear form and $e=e^{2\pi i\ell}\in\cR$. For constants
$(x,y)\in\CC^2\setminus\{0\}$,
\[
(xz_1+yz_2)\mid e-1\ \text{ in }\cR\iff(x,y)=\mu(a,b)\text{ for some }\mu\in\CC^\times .
\]
\end{lemma}

\begin{proof}
Put $m=xz_1+yz_2$. If $(x,y)=\mu(a,b)$, then $\{m=0\}=\{\ell=0\}$, on which $e-1$ vanishes, so
$m\mid e-1$ by Lemma~\ref{l:B-had}. Conversely, if $mQ=e-1$, then $e-1$ vanishes on the line
$\{m=0\}=\CC v$, $v=(-y,x)\ne0$, that is $e^{2\pi it\ell(v)}=1$ for all $t\in\CC$. A function
$t\mapsto e^{2\pi i\lambda t}$ is constant only if $\lambda=0$, so $\ell(v)=0$. Hence the kernels
of the nonzero linear forms $m$ and $\ell$ on $\CC^2$, both of dimension one, coincide, and the
forms are proportional.
\end{proof}

For $\omega\in\CC$ put
\[
q=e^{2\pi iz_1},\quad r_\omega=e^{2\pi i(z_2-\omega z_1)},\quad
L_\omega=\{z_1,z_2,q,r_\omega\},\quad L^1_\omega=\{z_1,z_2,r_\omega\}.
\]
So $L_0$ is the language of Theorem~\ref{t:entire}.

\begin{corollary}[the slope is definable]\label{c:B-slope}
For every $\omega\in\CC$, the constant function $\omega$ is the unique $c\in\cR$ with
$\kappa(c)\wedge(z_2-cz_1)\mid r_\omega-1$. This is a system over $\ZZ[L^1_\omega]$.
\end{corollary}

\begin{proof}
By Lemma~\ref{l:B-const}, $c$ is a constant. Apply Lemma~\ref{l:B-pin} with $\ell=z_2-\omega z_1$
and $(x,y)=(-c,1)$: the condition holds iff $(-c,1)=\mu(-\omega,1)$, i.e.\ $\mu=1$ and $c=\omega$.
\end{proof}

For a system $\Phi$ over $\ZZ[L_0]$ and elements or terms $t_1,\dots,t_4$, write
$\Phi[t_1,t_2,t_3,t_4]$ for the system obtained by replacing the constants $z_1,z_2,q_1,q_2$ by
$t_1,\dots,t_4$. If $\theta$ is a ring automorphism of $\cR$, then $\bar X$ solves
$\Phi[\bar t]$ iff $\theta(\bar X)$ solves $\Phi[\theta(\bar t)]$; in particular
$\Phi[\bar t]$ is solvable iff $\Phi[\theta(\bar t)]$ is.

\begin{theorem}\label{t:tilt}
For every $\omega\in\CC$, $\HT(\OO(\CC^2);L_\omega)$ is $\Sig11$-hard, by a reduction that does
not depend on $\omega$, and it is $\Sig11(x)$ for every name $x$ of $\omega$. In particular it is
$\Sig11$-complete for every computable $\omega$.
\end{theorem}

\begin{proof}
Let $\Phi_e$ be the system of Theorem~\ref{t:entire}, and let
\[
\Phi^{\rm tilt}_e:\quad\exists W\ \Big[\kappa(W)\wedge(z_2-Wz_1)\mid r_\omega-1\wedge
\Phi_e[z_1,\ z_2-Wz_1,\ q,\ r_\omega]\Big],
\]
a system over $\ZZ[L_\omega]$ computed from $e$ alone (the symbol $r_\omega$ is a constant of the
language; its interpretation is the only place where $\omega$ enters). By
Corollary~\ref{c:B-slope}, every solution has $W=\omega$, so $\Phi^{\rm tilt}_e$ is solvable iff
$\Phi_e[z_1,z_2-\omega z_1,q,r_\omega]$ is solvable in $\cR$. The map
$\Psi(u,v)=(u,v+\omega u)$ is a biholomorphism of $\CC^2$, so $\theta(F)=F\circ\Psi$ is a ring
automorphism of $\cR$, with $\theta(z_1)=z_1$, $\theta(z_2-\omega z_1)=z_2$,
$\theta(q)=e^{2\pi iz_1}$ and $\theta(r_\omega)=e^{2\pi iz_2}$ (writing $z_1,z_2$ for the
coordinates $u,v$). Hence $\Phi_e[z_1,z_2-\omega z_1,q,r_\omega]$ is solvable iff $\Phi_e$ is
solvable in $(\cR;L_0)$, iff $T_e$ has an infinite path (Theorem~\ref{t:entire}). For the upper
bound, the coefficient of $z_1^jz_2^k$ in $r_\omega$ is $(2\pi i)^{j+k}(-\omega)^j/(j!\,k!)$,
computable from any name of $\omega$ uniformly in $(j,k)$; Lemma~\ref{l:B-pres} applies.
\end{proof}

The leaves $\{z_2-\omega z_1=n\}$ are disjoint closed complex lines for every $\omega$; density
phenomena occur only for their real traces, which play no role. The only property of $\omega$
used is that it is the unique slope along which $r_\omega$ is identically $1$.

\begin{theorem}\label{t:B-forms}
Let $\ell_1,\ell_2$ be linearly independent linear forms on $\CC^2$, and suppose that for
$j=1,2$ there is $p_j\in\QQ^2$ with $\ell_j(p_j)=1$. Let $L$ be a set of entire functions
containing $z_1,z_2,e^{2\pi i\ell_1},e^{2\pi i\ell_2}$. Then $\HT(\OO(\CC^2);L)$ is
$\Sig11$-hard; if $L$ is finite and the Taylor coefficients of its members are computable, it is
$\Sig11$-complete. The same holds with $p_j\in\QQ(i)^2$ if the constant function $i$ belongs to
$L$.
\end{theorem}

\begin{proof}
Write $\ell_j=a_jz_1+b_jz_2$, $e_j=e^{2\pi i\ell_j}$, and $p_j=(\alpha_j,\beta_j)$. Clearing
denominators, the condition $x\alpha_j+y\beta_j=1$ becomes an equation
$A_jx+B_jy=N_j$ with integers $A_j,B_j,N_j$, $N_j\ne0$ (with coefficients in $\ZZ[i]$ in the
last case, $i$ being a constant of $L$). We claim that $(a_j,b_j)$ is the unique pair of
constants $(x,y)$ with $(xz_1+yz_2)\mid e_j-1$ and $A_jx+B_jy=N_j$. The pair $(0,0)$ violates the
second condition. For $(x,y)\ne0$ the first condition says $(x,y)=\mu(a_j,b_j)$ with
$\mu\ne0$ (Lemma~\ref{l:B-pin}), and then the second says $\mu\,\ell_j(p_j)=\mu=1$. This proves
the claim. Let
\begin{multline*}
\Phi^{\rm lin}_e:\ \exists X_1,Y_1,X_2,Y_2\ \Big[\textstyle\bigwedge_{j=1,2}\big(\kappa(X_j)\wedge
\kappa(Y_j)\wedge(X_jz_1+Y_jz_2)\mid e_j-1\\
\wedge A_jX_j+B_jY_j=N_j\big)\wedge
\Phi_e[X_1z_1+Y_1z_2,\ X_2z_1+Y_2z_2,\ e_1,\ e_2]\Big].
\end{multline*}
By the claim it is solvable iff $\Phi_e[\ell_1,\ell_2,e_1,e_2]$ is solvable. The linear map
$\Lambda=(\ell_1,\ell_2):\CC^2\to\CC^2$ is invertible, and $\theta(F)=F\circ\Lambda^{-1}$ is a
ring automorphism of $\cR$ with $\theta(\ell_j)=z_j$ and $\theta(e_j)=e^{2\pi iz_j}$. So
$\Phi^{\rm lin}_e$ is solvable iff $\Phi_e$ is solvable in $(\cR;L_0)$, iff $T_e$ has a path.
Members of $L$ other than those named are not used. The upper bound is Lemma~\ref{l:B-pres}.
\end{proof}

Theorem~\ref{t:tilt} is the case $\ell_1=z_1$, $\ell_2=z_2-\omega z_1$, $p_1=(1,0)$,
$p_2=(0,1)$. The restriction to rational normalisation points in the absence of $i$ is needed by
this argument: with $\QQ(i)$-points one would introduce $i$ as an unknown $I$ with $I^2=-1$, and
the choice $I=-i$ pins the forms $\ell_j/\ell_j(\bar p_j)$ instead of $\ell_j$, which do not match
the exponentials.

\begin{proposition}[one exponential]\label{p:B-oneexp}
Let $\omega\in\CC$.
\begin{enumerate}
\item $\HT(\OO(\CC^2);L^1_\omega)$ is $\Sig01$-hard.
\item Assume \textup{(H$_S$)}. Then $\HT(\OO(\CC^2);L^1_\omega)$ is $\Sig11$-hard, and
$\Sig11$-complete if $\omega$ is computable.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For a constant $c$, $r_\omega-1\in(z_1,\,z_2-c)$ iff $r_\omega(0,c)=e^{2\pi ic}=1$ iff
$c\in\ZZ$, by Lemma~\ref{l:B-point}(b). So $\zeta_1(c):\ \kappa(c)\wedge r_\omega-1\in(z_1,z_2-c)$
defines the integer constants. A system $\bigwedge_iP_i(\bar x)=0$ over $\ZZ$ is mapped to
$\exists\bar X\,[\bigwedge_k\zeta_1(X_k)\wedge\bigwedge_iP_i(\bar X)=0]$; since the constants form
a copy of $\CC$ inside $\cR$, the image is solvable iff the system has an integer solution. As
$\HT(\ZZ)$ is $\Sig01$-complete \cite{Mat70}, the claim follows.

(b) We first treat $\omega=0$, i.e.\ the language $\{z_1,z_2,E\}$ with $E=e^{2\pi iz_2}$; put
$s_2=E-1$, whose zero set is the union of the horizontal lines $z_2=n$, $n\in\ZZ$. One-variable
formulas are lifted as in \S\ref{ss:B-analytic}, horizontally modulo $s_2$ and vertically modulo
an unknown $S_1$, with $E=q^{(2)}$ for $q=e^{2\pi iz}$. Consider the system in the unknowns
$S_1,F,G,\bar W,\bar W',\bar T,\bar T'$:
\begin{equation}\label{eq:B-oneexp}
\begin{cases}
\sigma^{(1)}(S_1),\\[2pt]
\kappa^h(F),\ \kappa^h(W_j),\ \kappa^h(T_i),\qquad
\zeta^v_{S_1}(G),\ \zeta^v_{S_1}(W'_j),\ \zeta^v_{S_1}(T'_i),\\[2pt]
F-G,\ \ W_j-W'_j,\ \ T_i-T'_i\in(s_2,\ z_1-z_2),\\[2pt]
\big(z_2+1+\sum_{i=1}^4T_i^2\big)P_e(F,G,\bar W)\in(s_2,\ z_1-z_2-1).
\end{cases}
\end{equation}
Here $\zeta^v_{S_1}(G)$ is the vertical lift of \eqref{eq:B-zeta}; it says that $G$ is constant
on vertical lines modulo $S_1$ and that $E-1=(z_2-G)A+S_1B$ for some $A,B$.

\emph{Soundness.} As in the proof of Theorem~\ref{t:plain}(a), $S_1$ vanishes on the vertical
lines $z_1=m$, $m\in\NN$, so by Lemma~\ref{l:B-transfer}(a) the functions $G,W'_j,T'_i$ are
integer constants on these lines (on $z_1=m$ the lifted \eqref{eq:B-zeta} reads
$(t-g_m)\mid e^{2\pi it}-1$ in $\cA$). By Lemma~\ref{l:B-transfer}(b) and
Lemma~\ref{l:B-const}, $F,W_j,T_i$ are constants $c_n,w_{j,n},t_{i,n}$ on every horizontal line
$z_2=n$. For $n\in\NN$, the third line of \eqref{eq:B-oneexp} at $(n,n)$ gives $c_n=g_n\in\ZZ$,
$w_{j,n}=w'_{j,n}\in\ZZ$ and $t_{i,n}=t'_{i,n}\in\ZZ$. The fourth line at $(n+1,n)$, where
$G=g_{n+1}=c_{n+1}$, gives $(n+1+\sum_it_{i,n}^2)P_e(c_n,c_{n+1},\bar w_n)=0$ with a positive
first factor. So $\Succ_{T_e}(c_n,c_{n+1})$ for all $n\in\NN$, and $T_e$ has a path by
Lemma~\ref{l:path}.

\emph{Completeness.} Let $\alpha$ be a path; define the integers $c_n,\bar w_n,t_{i,n}$
($n\in\ZZ$) as in the completeness part of the proof of Theorem~\ref{t:entire}. Take
$S_1=e^{2\pi iz_1}-1$, which satisfies $\sigma^{(1)}$ by \textup{(H$_S$)} and
Lemma~\ref{l:B-transfer}(c), and has simple zeros exactly on the lines $z_1=m$, $m\in\ZZ$. By
Lemma~\ref{l:B-ext} choose $F,W_j,T_i$ with the constant values $c_n,w_{j,n},t_{i,n}$ on the lines
$z_2=n$, and $G,W'_j,T'_i$ with the constant values $c_m,w_{j,m},t_{i,m}$ on the lines $z_1=m$.
All lifted conditions hold by Lemma~\ref{l:B-transfer}(b) (horizontally with $s_2$, vertically
with $S_1=s_1$) and Lemmas~\ref{l:B-const} and~\ref{l:intconst}. The differences in the third line
vanish at every $(n,n)$, and the product in the fourth line vanishes at every $(n+1,n)$, for $n\ge0$
by the choice of $\bar w_n$ and for $n<0$ by the padding. Lemma~\ref{l:B-point}(a) gives the
memberships.

For general $\omega$ apply this to the system \eqref{eq:B-oneexp} with $z_1,z_2,E$ replaced by
$z_1,\ z_2-Wz_1,\ r_\omega$, prefixed by $\exists W\,[\kappa(W)\wedge(z_2-Wz_1)\mid r_\omega-1]$;
by Corollary~\ref{c:B-slope} and the automorphism $\theta$ of the proof of Theorem~\ref{t:tilt},
it is solvable iff \eqref{eq:B-oneexp} is. The upper bound is Lemma~\ref{l:B-pres}.
\end{proof}

Compared with Theorem~\ref{t:plain}(a), one exponential removes the need for
\textup{(H$_\ZZ$)}: integrality on the vertical lines comes from $E$, and it is transported to the
horizontal lines through the points $(n,n)$.

\begin{remark}[unnormalised forms]\label{r:B-unnorm}
Let $\ell=az_1+bz_2\ne0$ be arbitrary and $e=e^{2\pi i\ell}$. In $(\cR;z_1,z_2,e)$ the set of
constants $c$ satisfying
\begin{multline*}
\exists x,y\ \big[\kappa(x)\wedge\kappa(y)\wedge(xz_1+yz_2)\mid e-1\\
\wedge(xz_1+yz_2-1)\mid e-1\wedge(xz_1+yz_2-c)\mid e-1\big]
\end{multline*}
is exactly $\QQ$. Indeed, $(x,y)=(0,0)$ is excluded because $0\mid e-1$ would mean $e=1$. Otherwise
$(x,y)=\mu^{-1}(a,b)$ with $\mu\ne0$ by Lemma~\ref{l:B-pin}, so $\ell=\mu m$ with $m=xz_1+yz_2$. On
the line $\{m=c'\}$ the function $\ell$ is the constant $\mu c'$, so by Lemma~\ref{l:B-had}
$(m-c')\mid e-1$ iff $e^{2\pi i\mu c'}=1$ iff $\mu c'\in\ZZ$. The second condition gives
$\mu\in\ZZ\setminus\{0\}$, the third gives $c\in\mu^{-1}\ZZ$, and every $\mu\in\ZZ\setminus\{0\}$
occurs (take $(x,y)=\mu^{-1}(a,b)$). The union of the sets $\mu^{-1}\ZZ$ is $\QQ$. Thus the
normalisation that pins $\ell$ exactly, and the integers with it, is replaced by an unknown
integer scale, and singling out $\mu=\pm1$ (``$1$ generates the group of periods'') is a universal
condition. The method therefore yields $\HT(\QQ)\le_m\HT(\cR;z_1,z_2,e)$ for one unnormalised
exponential, which is of no use since the decidability of $\HT(\QQ)$ is open, and we do not know
whether $\HT(\cR;z_1,z_2,e^{2\pi i\ell_1},e^{2\pi i\ell_2})$ is $\Sig01$-hard for arbitrary
unnormalised independent forms. We also do not know whether
$\HT(\cR;z_1,z_2,e^{2\pi iz_2})$ is $\Sig11$-hard without \textup{(H$_S$)}: every condition
modulo $E-1$ acts line by line, and the only transverse families we can force come from
one-variable formulas in $z_1$.
\end{remark}

\subsection{The zero-set criterion}\label{ss:B-zeroset}

For $D\subseteq\CC$, a set $X\subseteq\CC$ is \emph{Diophantine over $(\CC;D)$ with parameters
$c_1,\dots,c_r\in\CC$} if there is a finite system of polynomials $P_i\in\ZZ[x,\bar y,\bar d,\bar c]$
with
\[
x\in X\iff\exists\bar y\in\CC^a\ \exists\bar d\in D^b\ \textstyle\bigwedge_iP_i(x,\bar y,\bar d,\bar c)=0 .
\]

\begin{theorem}\label{t:zeroset}
Let $s\in\cA$ have infinitely many zeros, all simple, and let $D=s^{-1}(0)$. Let
$c_1,\dots,c_r\in\CC$ and suppose that $\ZZ$ is Diophantine over $(\CC;D)$ with parameters
$\bar c$. Then $\HT(\OO(\CC^2);z_1,z_2,s(z_1),s(z_2),c_1,\dots,c_r)$, where the $c_k$ are
constant functions, is $\Sig11$-hard. If the Taylor coefficients of $s$ and the numbers $c_k$ are
computable, it is $\Sig11$-complete.
\end{theorem}

\begin{proof}
The upper bound is Lemma~\ref{l:B-pres}. We work with the one-variable language $\{z\}\cup E$,
$E=\{s,c_1,\dots,c_r\}$, and the lifts of \S\ref{ss:B-analytic} with $s_j=s(z_j)$; constant
functions lift to themselves. Lemmas~\ref{l:B-div}--\ref{l:B-transfer} hold for this $s$. In
$\cA$ consider
\begin{align*}
\delta(c)&:\ \kappa(c)\wedge\exists Q\ s=(z-c)Q,\\
\zeta_D(x)&:\ \kappa(x)\wedge\exists\bar Y\exists\bar D\Big[\textstyle\bigwedge_k\kappa(Y_k)\wedge
\bigwedge_l\delta(D_l)\wedge\bigwedge_iP_i(x,\bar Y,\bar D,\bar c)=0\Big].
\end{align*}
For a constant $c$, $(z-c)\mid s$ iff $s(c)=0$ (evaluation and Lemma~\ref{l:B-had}), so $\delta$
defines the constants in $D$. The constants form a subfield of $\cA$ isomorphic to $\CC$, so a
polynomial identity among constants is an identity in $\CC$, and $\zeta_D$ defines the integer
constants. Let $\Psi_e$ be the system, computable from $e$, in the unknowns
$F,W_1,\dots,W_m,\Lambda,G$:
\begin{equation}\label{eq:B-zeroset}
\begin{cases}
\zeta_D^h(F),\ \ \zeta_D^h(W_j)\ (j\le m),\ \ \delta^h(\Lambda),\ \ \zeta_D^v(G),\\[2pt]
F-G\in(s_2,\ z_1-z_2),\\[2pt]
P_e(F,G,W_1,\dots,W_m)\in(s_2,\ z_1-\Lambda).
\end{cases}
\end{equation}

\emph{Soundness.} By Lemma~\ref{l:B-transfer}(b), on each horizontal line $z_2=d$, $d\in D$,
the functions $F,W_j$ are integer constants $f_d,w_{j,d}$ and $\Lambda$ is a constant
$\lambda_d\in D$; on each vertical line $z_1=d$, $G$ is an integer constant $g_d$. By
Lemma~\ref{l:B-point}(a) with $\Lambda=z_2$, $f_d=g_d$ for every $d\in D$. By
Lemma~\ref{l:B-point}(a) with the given $\Lambda$, $P_e$ vanishes at $(\lambda_d,d)$; this point
lies on the horizontal line $d$ and on the vertical line $\lambda_d\in D$, so
$P_e(f_d,g_{\lambda_d},\bar w_d)=P_e(f_d,f_{\lambda_d},\bar w_d)=0$, i.e.\
$\Succ_{T_e}(f_d,f_{\lambda_d})$, for every $d\in D$. Choose any $d^0\in D$ and put
$d^{n+1}=\lambda_{d^n}$. Then $\Succ_{T_e}(f_{d^n},f_{d^{n+1}})$ for all $n$, and $T_e$ has a
path by Lemma~\ref{l:path}.

\emph{Completeness.} Let $\alpha$ be a path. Enumerate $D=\{d^0,d^1,\dots\}$ without repetition
($D$ is countably infinite). Put $\lambda_{d^n}=d^{n+1}$, $f_{d^n}=\langle\alpha\res n\rangle$,
$g_{d^n}=f_{d^n}$, and let $\bar w_{d^n}\in\ZZ^m$ witness $\Succ_{T_e}(f_{d^n},f_{d^{n+1}})$. By
Lemma~\ref{l:B-ext} choose $F,W_j,\Lambda$ with these constant values on the horizontal lines
$z_2=d$, $d\in D$, and $G$ with $G(d,\cdot)=g_d$. Integer constants satisfy $\zeta_D$ in $\cA$
(with constant witnesses $\bar y\in\CC^a$, $\bar d\in D^b$, the $\kappa$-witnesses of
Lemma~\ref{l:B-const} and the quotients $s/(z-d_l)$), and $\lambda_d$ satisfies $\delta$; so the
lifted conditions hold by Lemma~\ref{l:B-transfer}(b). The function $F-G$ vanishes at every
$(d,d)$, and $P_e(F,G,\bar W)$ vanishes at every $(\lambda_d,d)$, where it equals
$P_e(f_d,f_{\lambda_d},\bar w_d)$. Lemma~\ref{l:B-point}(a) gives the memberships.
\end{proof}

Every line carries a constraint, and the successor map $d\mapsto\lambda_d$ is chosen by the
solution; this is why no ordering of $D$ and no padding of ``negative'' lines is needed, and why
$D$ must be infinite (a finite $D$ would force a cycle of successor steps, which is impossible since
each step lengthens the coded sequence). For $s=e^{2\pi iz}-1$ the theorem is a second proof of
Theorem~\ref{t:entire}.

To check computability in the examples we use the following lemma. For $p\in\NN$ let
$E_p(u)=(1-u)\exp(u+u^2/2+\dots+u^p/p)$ be the Weierstrass elementary factor.

\begin{lemma}\label{l:B-comp}
Let $g(z)=z^ae^{\beta z}$ with $a\in\NN$ and $\beta\in\CC$ computable, let $p\in\NN$, and let $(d_n)_{n\ge1}$ be a
computable sequence of nonzero complex numbers such that $|d_n|\ge2$ for $n>n_0$ and there is a
computable $\tau(N)\ge\sum_{n>N}|d_n|^{-p-1}$ with $\tau(N)\to0$. Then
$f(z)=g(z)\prod_{n\ge1}E_p(z/d_n)$ is entire, its zeros are those of $g$ together with the points
$d_n$, with multiplicities added, and its Taylor coefficients are computable.
\end{lemma}

\begin{proof}
For $|u|\le1/2$ we have $\log E_p(u)=-\sum_{j>p}u^j/j$ (principal branch), so
$|\log E_p(u)|\le\frac{|u|^{p+1}}{p+1}\sum_{i\ge0}|u|^i\le2|u|^{p+1}$. Given $\rho\ge1$, all but
finitely many $n$ have $|d_n|\ge2\rho$ (the series $\sum_n|d_n|^{-p-1}$ converges), and
for them $|\log E_p(z/d_n)|\le2\rho^{p+1}|d_n|^{-p-1}$ on $|z|\le\rho$; so the product converges
locally uniformly, $f$ is entire, and its zeros are as stated \cite[Ch.~15]{Rudin}. Put
$f_N=g\prod_{n\le N}E_p(z/d_n)$; its Taylor coefficients are computable uniformly in $N$, being a
finite Cauchy product of computable power series. For $N\ge n_0$ and $|z|=1$,
$f=f_N\exp(\Lambda_N)$ with $|\Lambda_N|\le2\tau(N)$, hence
$|f-f_N|\le|f_N|(e^{2\tau(N)}-1)\le4B\tau(N)$ once $2\tau(N)\le1$, where
$B=e^{|\beta|}\prod_{n\le n_0}\big((1+|d_n|^{-1})\exp(\sum_{j\le p}|d_n|^{-j})\big)\,e^{2\tau(n_0)}$
is a computable bound for $|f_N|$ on $|z|=1$ (use $|\log E_p(z/d_n)|\le2|d_n|^{-p-1}$ for $n>n_0$). By the Cauchy estimates every
Taylor coefficient of $f$ differs from that of $f_N$ by at most $4B\tau(N)$; since $\tau(N)\to0$
and $\tau$ is computable, this gives the coefficients of $f$ to any prescribed precision.
\end{proof}

\begin{corollary}\label{c:B-examples}
$\HT(\OO(\CC^2);z_1,z_2,s(z_1),s(z_2))$ is $\Sig11$-complete for each of the following $s$:
\begin{enumerate}
\item $s=\sin\pi z$, with $D=\ZZ$;
\item $s=1/\Gamma$, with $D=\{0,-1,-2,\dots\}$;
\item $s=z\prod_{n\ge1}(1-z/n^k)$ for a fixed $k\ge2$, with $D=\{n^k:n\in\NN\}$;
\item $s=\sigma_{\ZZ[i]}$, the Weierstrass $\sigma$-function of the lattice $\ZZ[i]$, with $D=\ZZ[i]$.
\end{enumerate}
It is also $\Sig11$-complete for $s=e^z-1$ with the additional constant $\pi$, i.e.\ for the
language $\{z_1,z_2,e^{z_1},e^{z_2},\pi\}$.
\end{corollary}

\begin{proof}
In each case we check that the zeros are simple, that $\ZZ$ is Diophantine over $(\CC;D)$, and
that $s$ (and $\pi$) is computable; Theorem~\ref{t:zeroset} then applies.

(a) The zeros of $\sin\pi z$ are the integers, simple since the derivative there is
$\pi\cos\pi n=\pm\pi$. Here $D=\ZZ$, so $x\in\ZZ\iff\exists d\in D\ x=d$. The Taylor coefficients
$(-1)^k\pi^{2k+1}/(2k+1)!$ are computable.

(b) We use the Weierstrass product $1/\Gamma(z)=ze^{\gamma z}\prod_{n\ge1}(1+z/n)e^{-z/n}$,
$\gamma$ Euler's constant \cite[Ch.~5, \S2.4]{Ahlfors}. This is Lemma~\ref{l:B-comp} with
$g=ze^{\gamma z}$, $p=1$, $d_n=-n$, $n_0=1$ and $\tau(N)=2/(N+1)\ge\sum_{n>N}n^{-2}$; $\gamma$ is computable
(for instance $0\le\sum_{k\le n}1/k-\log n-\gamma\le1/n$), so $g$ has computable coefficients.
The zeros are $0,-1,-2,\dots$, all simple. Every integer is a difference of two elements of
$D$: $m=0-(-m)$ for $m\ge0$ and $m=m-0$ for $m<0$. So
$x\in\ZZ\iff\exists d,d'\in D\ x=d-d'$.

(c) By Lemma~\ref{l:B-comp} with $g=z$, $p=0$, $d_n=n^k$, $n_0=1$, $\tau(N)=2/(N+1)\ge\sum_{n>N}n^{-k}$, $s$ is
entire and computable, with simple zeros at the distinct points $0$ and $n^k$, $n\ge1$. By
Hilbert's solution of Waring's problem \cite{Hilbert1909} there is $g=g(k)$ such that every
natural number is a sum of $g$ $k$-th powers of natural numbers (zeros allowed). Hence
$x\in\ZZ\iff\exists d_1,\dots,d_g,d'_1,\dots,d'_g\in D\ \ x=\sum_id_i-\sum_id'_i$.

(d) Let $\omega_1,\omega_2,\dots$ enumerate $\ZZ[i]\setminus\{0\}$ by nondecreasing modulus,
computably, and $\sigma_{\ZZ[i]}(z)=z\prod_nE_2(z/\omega_n)$. The unit squares
$\omega+[0,1)^2$ for the lattice points with $k<|\omega|\le k+1$ ($k\ge1$) are disjoint and lie in
the annulus $k-\sqrt2<|z|<k+1+\sqrt2$, whose area is less than $40(k+1)$; so there are fewer than
$40(k+1)$ such points, and $\sum_{|\omega|>R}|\omega|^{-3}\le\sum_{k\ge R}40(k+1)k^{-3}\le160/R$
for integers $R\ge1$. Since the enumeration is by modulus, the terms with index $n>N$ have
modulus at least $|\omega_{N+1}|$. If $|\omega_{N+1}|>1$, all of them lie in $|\omega|>R_N$ with
$R_N=\max(1,\lceil|\omega_{N+1}|\rceil-1)$; if $|\omega_{N+1}|=1$, the four units contribute at most
$4$ in addition. So $\tau(N)=164/R_N$ is as required in Lemma~\ref{l:B-comp} with $p=2$, $g=z$.
So $\sigma_{\ZZ[i]}$ is entire and computable, with simple
zeros exactly at $\ZZ[i]$. By Denef's theorem \cite{Denef75}, $\ZZ$ is a Diophantine subset of the
ring of integers of every imaginary quadratic field, in particular of $\ZZ[i]$: there are polynomials
$P_i$ with coefficients in $\ZZ[i]$ such that for $x\in\ZZ[i]$, $x\in\ZZ$ iff
$\exists\bar y\in\ZZ[i]^b\bigwedge_iP_i(x,\bar y)=0$. Write $P_i^I$ for $P_i$ with $i$ replaced
by a variable $I$. Then
\[
x\in\ZZ\iff\exists I\in\CC\ \exists d\in D\ \exists\bar y\in D^b\ \big[I^2=-1\wedge x=d\wedge
\textstyle\bigwedge_iP_i^I(x,\bar y)=0\big].
\]
For $I=i$ this is the definition above. For $I=-i$, complex conjugation $u\mapsto u^*$, which maps $\ZZ[i]$
onto itself, turns a solution into a solution $(x^*,\bar y^*)$ of $\bigwedge_iP_i=0$, so
$x^*\in\ZZ$ and $x\in\ZZ$; conversely for $x\in\ZZ$ the choice $I=i$ works. So $\ZZ$ is Diophantine over
$(\CC;\ZZ[i])$.

For $s=e^z-1$: the zeros are $D=2\pi i\ZZ$, all simple, the coefficients $1/k!$ are computable,
and so is $\pi$. With the parameter $\pi$,
$x\in\ZZ\iff\exists y\in\CC\ \exists d\in D\ (y^2=-1\wedge d=2\pi yx)$: here $y=\pm i$ and
$d=\pm2\pi ix\in2\pi i\ZZ$ iff $x\in\ZZ$.
\end{proof}

\begin{remark}\label{r:B-zeroset-open}
Without $\pi$, the zero set $D=2\pi i\ZZ$ of $e^z-1$ defines $\QQ$ existentially over $(\CC;D)$:
$x\in\QQ$ iff there are $d,d'\in D$ and $v\in\CC$ with $dx=d'$ and $dv=1$. We do not know
whether $\ZZ$ is Diophantine over $(\CC;2\pi i\ZZ)$, nor, for instance, over $(\CC;\{\log n:n\ge1\})$.
The method also stops on other domains: on the bidisc, on products of annuli, or for real-analytic
functions on $\RR^2$ with $\sin\pi x_j$, the constants are not known to be positive-existentially
definable on the lines, since the little Picard theorem is not available there.
\end{remark}

\section{Entire functions of two $p$-adic variables}\label{s:padic}

Fix a prime $p$. Let $\Cp$ be the completion of an algebraic closure $\overline{\QQ}_p$ of $\Qp$, with the absolute value normalised by $|p|=p^{-1}$ and the valuation $v_p=-\log_p|\cdot|$. In this section we prove the $p$-adic counterpart of Theorem~\ref{t:entire}.

\begin{theorem}\label{t:padic}
For every prime $p$ let $s(z)=\prod_{n\ge0}(1-p^nz)$. Then $\HT(\OO(\Cp^2),\{z_1,z_2,s(z_1),s(z_2)\})$ is $\Sig11$-complete.
\end{theorem}

The architecture is that of Section~\ref{s:entire}. Restriction to the lines $z_2=a_n:=p^{-n}$, $n\ge0$, identifies $\OO(\Cp^2)/s(z_2)\OO(\Cp^2)$ with $\prod_{n\ge0}\OO(\Cp)$ (Corollary~\ref{c:C-lines}, the analogue of Lemma~\ref{l:lines}); on each line the integers are positive-existentially definable as constants (Lemma~\ref{l:C-int}, the analogue of Lemma~\ref{l:intconst}); and the lines $z_1=z_2$ and $pz_1=z_2$ couple the factor of index $n$ with the factor of index $n+1$, because the multiplicative shift $w\mapsto w/p$ maps $a_n$ to $a_{n+1}$. Theorem~\ref{t:product} then gives the lower bound. What differs from the complex case is the analysis: maximum moduli are replaced by Gauss norms, Picard's theorem by the elementary fact that units of $\OO(\Cp)$ are constant, and the transcendental function $e^{2\pi iz}$, which is not available over $\Cp$, by the Pell equation $X^2-(z^2-1)Y^2=1$, whose entire solutions are rigid (Lemma~\ref{l:pell}). Everything we need from $p$-adic function theory is derived in \S\ref{ss:C-gauss}--\ref{ss:C-div} from the multiplicativity of Gauss norms, so that the section can be read independently of Section~\ref{s:entire}. The upper bound (\S\ref{ss:C-upper}) needs a coding of $\Cp$; we code it through a countable dense algebraically closed subfield, quantified existentially.

\subsection{Gauss norms}\label{ss:C-gauss}

For $m\ge1$ let $\OO(\Cp^m)$ be the set of formal power series $f=\sum_{\alpha\in\NN^m}a_\alpha z^\alpha\in\Cp[[z_1,\dots,z_m]]$ with $|a_\alpha|r^{|\alpha|}\to0$ as $|\alpha|\to\infty$ for every real $r>0$; these are exactly the power series converging on all of $\Cp^m$. Put $\OO(\Cp^0)=\Cp$. Let $\cL$ be the set of Laurent series $f=\sum_{k\in\ZZ}b_kt^k$ with $|b_k|r^k\to0$ as $|k|\to\infty$ for every $r>0$ (the functions analytic on $\Cp^\times$). For $r>0$ the \emph{Gauss norm} is $|f|_r=\max_\alpha|a_\alpha|r^{|\alpha|}$, resp.\ $\max_k|b_k|r^k$; the maximum exists and is attained at finitely many indices because the terms tend to $0$. On $\Cp=\OO(\Cp^0)$ put $|x|_r=|x|$. We use freely that in the complete non-archimedean field $\Cp$ a family $(x_i)_{i\in I}$, $I$ countable, is summable iff $x_i\to0$, that its sum does not depend on the order, that $|\sum x_i|\le\max|x_i|$, and that products of summable families may be rearranged \cite{Robert}. With these rules the Cauchy product makes $\OO(\Cp^m)$ a subring of the formal power series ring and $\cL$ a commutative ring: the coefficient $\sum_ib_ic_{k-i}$ of a product in $\cL$ is a summable family, since $|b_ic_{k-i}|r^k\le|b_i|r^i\,|c_{k-i}|r^{k-i}$, and it satisfies $|\sum_ib_ic_{k-i}|r^k\to0$ as $|k|\to\infty$ because one of $|i|,|k-i|$ is at least $|k|/2$. We regard $\OO(\Cp)$ as a subring of $\cL$ via $z\mapsto t$. Clearly $|f+g|_r\le\max(|f|_r,|g|_r)$, and on power series $|f|_r$ is nondecreasing in $r$.

\begin{lemma}\label{l:C-gauss}
Let $r>0$.
\begin{enumerate}
\item $|fg|_r=|f|_r|g|_r$ for $f,g$ in $\OO(\Cp^m)$ or in $\cL$. In particular these rings are integral domains.
\item For $0\ne f=\sum b_kt^k\in\cL$ let $\iota^-(f,r)$ and $\iota^+(f,r)$ be the least and the greatest $k$ with $|b_k|r^k=|f|_r$. Then $\iota^\pm(fg,r)=\iota^\pm(f,r)+\iota^\pm(g,r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a total order $\preceq$ on the index set ($\NN^m$ or $\ZZ$) compatible with addition: the lexicographic order. Let $f=\sum a_\alpha z^\alpha$, $g=\sum c_\beta z^\beta$ be nonzero and let $\alpha_0,\beta_0$ be the $\preceq$-least indices at which $|a_\alpha|r^{|\alpha|}$ resp.\ $|c_\beta|r^{|\beta|}$ attains its maximum (for $\cL$ read $k$ for $\alpha$ and $r^k$ for $r^{|\alpha|}$). The coefficient of $fg$ at $\gamma_0=\alpha_0+\beta_0$ is $\sum_{\alpha+\beta=\gamma_0}a_\alpha c_\beta$. The term $\alpha=\alpha_0$ has $|a_{\alpha_0}c_{\beta_0}|r^{|\gamma_0|}=|f|_r|g|_r$. For $\alpha\prec\alpha_0$ we have $|a_\alpha|r^{|\alpha|}<|f|_r$; for $\alpha\succ\alpha_0$ we have $\beta=\gamma_0-\alpha\prec\beta_0$ and $|c_\beta|r^{|\beta|}<|g|_r$. Since the terms tend to $0$, the supremum of the remaining terms is attained, hence is $<|f|_r|g|_r$, and the ultrametric inequality gives $|\text{coefficient}|\,r^{|\gamma_0|}=|f|_r|g|_r$. So $|fg|_r\ge|f|_r|g|_r$; the reverse inequality is the ultrametric inequality. For (2), take $\preceq$ the usual order of $\ZZ$: the argument shows that the coefficient at $\iota^-(f,r)+\iota^-(g,r)$ is dominant, and for $k<\iota^-(f,r)+\iota^-(g,r)$ every term $b_ic_{k-i}$ has $i<\iota^-(f,r)$ or $k-i<\iota^-(g,r)$, so the coefficient at $k$ is not dominant. This proves the claim for $\iota^-$; reversing the order gives it for $\iota^+$.
\end{proof}

\begin{lemma}\label{l:C-subst}
Let $B$ be $\OO(\Cp^m)$ for some $m\ge0$, or $\cL$.
\begin{enumerate}
\item If $(f_N)$ in $B$ is Cauchy for every $|\cdot|_r$, then it converges coefficientwise to some $f\in B$ and $|f-f_N|_r\to0$ for every $r$.
\item Let $F=\sum a_\alpha z^\alpha\in\OO(\Cp^n)$ and $G=(G_1,\dots,G_n)\in B^n$. For $r>0$ let $R\ge\max_j|G_j|_r$. Then $F(G):=\sum_\alpha a_\alpha G^\alpha$ converges in $B$ and $|F(G)|_r\le|F|_R$.
\item For fixed $G$, the map $F\mapsto F(G)$ is a ring homomorphism $\OO(\Cp^n)\to B$ sending $z_j$ to $G_j$ and fixing constants. Substitutions compose: if $H\in\OO(\Cp^k)^n$ and $G\in B^k$ then $F(H)(G)=F(H(G))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The coefficients of $f_N$ converge because $|a_\alpha|r^{|\alpha|}\le|f|_r$. Let $f$ be the coefficientwise limit, fix $r$ and $\varepsilon>0$, and choose $N_0$ with $|f_N-f_M|_r\le\varepsilon$ for $N,M\ge N_0$. Letting $M\to\infty$ coefficientwise gives $|a_\alpha(f)-a_\alpha(f_N)|r^{|\alpha|}\le\varepsilon$ for all $\alpha$ and $N\ge N_0$. Since $f_{N_0}\in B$, $|a_\alpha(f_{N_0})|r^{|\alpha|}<\varepsilon$ for all large $|\alpha|$, hence $|a_\alpha(f)|r^{|\alpha|}\le\varepsilon$ for all large $|\alpha|$; so $f\in B$ and $|f-f_N|_r\le\varepsilon$ for $N\ge N_0$.
(2) By Lemma~\ref{l:C-gauss}(1), $|a_\alpha G^\alpha|_r\le|a_\alpha|R^{|\alpha|}\to0$, so the partial sums over $|\alpha|\le N$ are Cauchy in $|\cdot|_r$ for every $r$, and (1) applies; the bound follows from the ultrametric inequality.
(3) The map is additive and is multiplicative on polynomials. Let $F,H\in\OO(\Cp^n)$ and let $F_N,H_N$ be their truncations at total degree $N$. The terms of degree $\le N$ of $F_NH_N$ and of $FH$ coincide, so $(FH)_N-F_NH_N$ is the part of $F_NH_N$ of degree $>N$, whose coefficients are sums of products $a_\beta c_\gamma$ with $|\beta|+|\gamma|>N$. Hence $|(FH)_N-F_NH_N|_R\le\max\big(\sup_{|\beta|>N/2}|a_\beta|R^{|\beta|}\,|H|_R,\ |F|_R\sup_{|\gamma|>N/2}|c_\gamma|R^{|\gamma|}\big)\to0$. By (2) the substitution is continuous: $|\Phi(G)|_r\le|\Phi|_R$ for all $\Phi$. Therefore $(FH)(G)=\lim(FH)_N(G)=\lim F_N(G)H_N(G)=F(G)H(G)$, all limits in every $|\cdot|_r$. Composition: both sides are continuous in $F$ and agree for polynomials $F$, since $F\mapsto F(H)$ and $\Phi\mapsto\Phi(G)$ are homomorphisms.
\end{proof}

Special cases used below: evaluation $F(b)$ at $b\in\Cp^n$ ($m=0$), with $|F(b)|\le|F|_r$ for $r\ge\max|b_j|$; the restrictions to horizontal and vertical lines
\[\rho_d(F)=F(z,d),\qquad \rho'_d(F)=F(d,z)\qquad(d\in\Cp),\]
which are ring homomorphisms $\OO(\Cp^2)\to\OO(\Cp)$ with $|\rho_d(F)|_r\le|F|_{\max(r,|d|)}$; the elements $s(z_1),s(z_2)\in\OO(\Cp^2)$; substitutions $Q(\lambda(z_2),z_2)$; and substitution into $\cL$. By composition, $\rho_d(F)(b)=F(b,d)$.

\begin{lemma}[Units]\label{l:C-units}
Every unit of $\cL$ has the form $at^k$ with $a\in\Cp^\times$ and $k\in\ZZ$. Every unit of $\OO(\Cp)$ is a nonzero constant.
\end{lemma}

\begin{proof}
Let $uv=1$ in $\cL$. By Lemma~\ref{l:C-gauss}(2) applied at radius $r$, $\iota^-(u,r)+\iota^-(v,r)=0=\iota^+(u,r)+\iota^+(v,r)$. Since $\iota^-\le\iota^+$ for both factors, $\iota^-(u,r)=\iota^+(u,r)=:k(r)$: at every radius exactly one term of $u=\sum b_kt^k$ is dominant. We show that $k(r)$ is constant. Let $S=\{r>0:k(r)=k(r_0)\}$ for some $r_0$ and write $k_0=k(r_0)$. On a compact interval $[r_1,r_2]\subset(0,\infty)$ we have $|b_k|r^k\le\max(|b_k|r_1^k,|b_k|r_2^k)\to0$ uniformly as $|k|\to\infty$, so near $r_0$ only finitely many indices can compete with $k_0$, and the finitely many strict inequalities $|b_k|r_0^k<|b_{k_0}|r_0^{k_0}$ persist in a neighbourhood by continuity: $S$ is open. If $r_j\to r_*>0$ with $r_j\in S$, then by continuity $|b_{k_0}|r_*^{k_0}\ge|b_k|r_*^k$ for all $k$, so $k_0$ is a dominant index at $r_*$, and by uniqueness $k(r_*)=k_0$: $S$ is closed in $(0,\infty)$. Hence $k(r)=k_0$ for all $r>0$, that is $|b_k|<|b_{k_0}|r^{k_0-k}$ for all $k\ne k_0$ and all $r>0$. Letting $r\to0$ (if $k<k_0$) or $r\to\infty$ (if $k>k_0$) gives $b_k=0$. So $u=b_{k_0}t^{k_0}$.
If $f\in\OO(\Cp)$ is a unit with inverse $g$, then $f$ is a unit of $\cL$, so $f=at^k$ with $k\ge0$ and $g=a^{-1}t^{-k}$; since $g$ has no negative powers, $k=0$.
\end{proof}

\subsection{The function $s$}\label{ss:C-s}

Put $a_n=p^{-n}$ for $n\ge0$, so $|a_n|=p^n\to\infty$, and $s_N(z)=\prod_{n<N}(1-p^nz)$. Note $|1-p^nz|_r=\max(1,p^{-n}r)$.

\begin{lemma}\label{l:C-s}
\begin{enumerate}
\item The products $s_N$ converge in $\OO(\Cp)$ to $s$, and $|s|_r=\prod_{n\ge0}\max(1,p^{-n}r)$ (a finite product). The coefficients of $s=\sum_k\beta_kz^k$ are the rational numbers $\beta_k=(-1)^kp^{k(k-1)/2}\big/\prod_{j=1}^k(1-p^j)$, with $|\beta_k|=p^{-k(k-1)/2}$.
\item The zeros of $s$ in $\Cp$ are exactly the points $a_n$, $n\ge0$.
\item For each $n$ the product $s^{(n)}=\prod_{m\ge0,m\ne n}(1-p^mz)$ converges in $\OO(\Cp)$, $s=(1-p^nz)s^{(n)}$, $|s^{(n)}|_r\le|s|_r$, and $\gamma_n:=s^{(n)}(a_n)=\prod_{m\ne n}(1-p^{m-n})$ satisfies $|\gamma_n|=p^{n(n+1)/2}\ge1$. In particular each $a_n$ is a simple zero of $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $s_{N+1}-s_N=-p^Nzs_N$, so $|s_{N+1}-s_N|_r=p^{-N}r|s_N|_r\le p^{-N}r\prod_{n\ge0}\max(1,p^{-n}r)\to0$; by Lemma~\ref{l:C-subst}(1) the limit $s$ exists, and $|s|_r=\lim|s_N|_r$. The substitution $z\mapsto pz$ is a continuous endomorphism (Lemma~\ref{l:C-subst}) mapping $s_N(z)$ to $s_{N+1}(z)/(1-z)$, i.e.\ $(1-z)s_N(pz)=s_{N+1}(z)$; in the limit $(1-z)s(pz)=s(z)$. Comparing coefficients, $\beta_kp^k-\beta_{k-1}p^{k-1}=\beta_k$, so $\beta_k=-p^{k-1}\beta_{k-1}/(1-p^k)$; with $\beta_0=1$ this gives the formula, and $|1-p^j|=1$ gives $|\beta_k|$.
(2) Let $u_N=\prod_{n\ge N}(1-p^nz)$, which converges by the same estimate, with $s=s_Nu_N$. For $r<p^N$ every finite product $P=\prod_{N\le n<M}(1-p^nz)$ has $|P|_r=1$ and $|(1-p^Mz)P-1|_r\le\max(|P-1|_r,p^{-M}r)$, so by induction $|u_N-1|_r\le p^{-N}r<1$. If $s(b)=0$, choose $N$ with $p^N>|b|$; then $|u_N(b)-1|\le|u_N-1|_{|b|}<1$, so $u_N(b)\ne0$ and $s_N(b)=0$, i.e.\ $b=a_n$ for some $n<N$. Conversely $s(a_n)=0$ by (3).
(3) Convergence and $|s^{(n)}|_r=\prod_{m\ne n}\max(1,p^{-m}r)\le|s|_r$ are as in (1); $s=(1-p^nz)s^{(n)}$ holds for the partial products and passes to the limit. By evaluation, $\gamma_n$ is the limit of the partial products. For $m<n$, $|1-p^{m-n}|=p^{n-m}$; the factors with $m>n$ form $u_{n+1}(a_n)$, of absolute value $1$ by the estimate in (2) (here $|a_n|=p^n<p^{n+1}$). Hence $|\gamma_n|=\prod_{m<n}p^{n-m}=p^{n(n+1)/2}$.
\end{proof}

\subsection{Division, interpolation and point ideals}\label{ss:C-div}

Write $\cA=\OO(\Cp)$ (variable $z$), $\mathcal R=\OO(\Cp^2)$, and $s_j=s(z_j)\in\mathcal R$. Every $F=\sum a_{ij}z_1^iz_2^j\in\mathcal R$ can be written $F=\sum_iF_i(z_2)z_1^i$ with $F_i(w)=\sum_ja_{ij}w^j\in\cA$, and $|F_i|_rr^i=\max_j|a_{ij}|r^{i+j}\to0$ as $i\to\infty$.

\begin{lemma}\label{l:C-div1}
\begin{enumerate}
\item If $f\in\cA$ and $f(b)=0$, then $f=(z-b)g$ with $g\in\cA$.
\item If $f\in\cA$ vanishes at every $a_n$, then $f=sh$ with $h\in\cA$ and $|h|_r=|f|_r/|s|_r\le|f|_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $f=\sum f_kz^k$ and $g=\sum_jg_jz^j$ with $g_j=\sum_{k>j}f_kb^{k-1-j}$. With $R=\max(r,|b|)$, $|g_j|r^j\le\sup_{k>j}|f_k|R^{k-1}\to0$, so $g\in\cA$. The coefficient of $z^j$ in $(z-b)g$ is $g_{j-1}-bg_j=f_j$ for $j\ge1$ and $-bg_0=f_0-f(b)=f_0$ for $j=0$.
(2) Define $h_0=f$ and, inductively, $h_{N+1}=h_N/(1-p^Nz)$. This is possible: $f=s_Nh_N$ and $s_N(a_N)=\prod_{n<N}(1-p^{n-N})\ne0$, so $h_N(a_N)=0$, and $1-p^Nz=-p^N(z-a_N)$ with $p^N$ a unit, so (1) applies. By Lemma~\ref{l:C-gauss}, $|h_N|_r=|f|_r/|s_N|_r\le|f|_r$. Since $h_N-h_{N+1}=-p^Nzh_{N+1}$, $|h_N-h_{N+1}|_r\le p^{-N}r|f|_r\to0$, so $h_N\to h\in\cA$, and $|h|_r=\lim|h_N|_r=|f|_r/|s|_r$. Finally $|sh_N-f|_r=|(s-s_N)h_N|_r\le|s-s_N|_r|f|_r\to0$, so $sh=f$; and $|s|_r\ge1$.
\end{proof}

\begin{lemma}\label{l:C-div2}
If $F\in\mathcal R$ and $\rho_{a_n}(F)=0$ for all $n\ge0$, then $F\in s_2\mathcal R$. Symmetrically, if $\rho'_{a_n}(F)=0$ for all $n$, then $F\in s_1\mathcal R$.
\end{lemma}

\begin{proof}
$\rho_{a_n}(F)=\sum_iF_i(a_n)z^i$, so $F_i(a_n)=0$ for all $i,n$, and Lemma~\ref{l:C-div1}(2) gives $F_i=sH_i$ with $|H_i|_r\le|F_i|_r$. Write $H_i=\sum_jh_{ij}w^j$ and $H=\sum_{i,j}h_{ij}z_1^iz_2^j$. Fix $r$ and $\varepsilon>0$. We have $|h_{ij}|r^{i+j}\le|H_i|_rr^i\le|F_i|_rr^i$, which is $<\varepsilon$ for $i\ge I$; and for each of the finitely many $i<I$, $|h_{ij}|r^{i+j}<\varepsilon$ for $j\ge J$ since $H_i\in\cA$. So $H\in\mathcal R$. The coefficient of $z_1^iz_2^j$ in $s(z_2)H$ is the coefficient of $w^j$ in $sH_i=F_i$, so $s_2H=F$. The vertical case is symmetric.
\end{proof}

\begin{lemma}[Interpolation along lines]\label{l:C-interp}
For every sequence $(f_n)_{n\ge0}$ in $\cA$ there is $F\in\mathcal R$ with $\rho_{a_n}(F)=f_n$ for all $n$; symmetrically there is $G$ with $\rho'_{a_n}(G)=f_n$ for all $n$.
\end{lemma}

\begin{proof}
Let $L_n=s^{(n)}/\gamma_n\in\cA$. By Lemma~\ref{l:C-s}(3), $L_n(a_n)=1$, $L_n(a_m)=0$ for $m\ne n$ (the factor $1-p^mz$ vanishes at $a_m$), and $|L_n|_r\le|s|_r$. For $n\ge1$ choose $k_n\in\NN$ with $|f_n|_{p^{n/2}}p^{-nk_n/2}\le p^{-n}$, and let $k_0=0$. Put
\[F=\sum_{n\ge0}f_n(z_1)\,L_n(z_2)\,(p^nz_2)^{k_n}.\]
By Lemma~\ref{l:C-gauss}(1) the $n$-th term has Gauss norm $|f_n|_r|L_n|_r(p^{-n}r)^{k_n}$. For $r\le p^{n/2}$ this is at most $|f_n|_{p^{n/2}}|s|_rp^{-nk_n/2}\le|s|_rp^{-n}$. So for each $r$ the terms tend to $0$ in $|\cdot|_r$ and $F\in\mathcal R$ by Lemma~\ref{l:C-subst}(1). Since $\rho_{a_m}$ is continuous, $\rho_{a_m}(F)=\sum_nf_n\,L_n(a_m)(p^na_m)^{k_n}=f_m$.
\end{proof}

\begin{corollary}\label{c:C-lines}
The map $F\mapsto(\rho_{a_n}(F))_{n\ge0}$ is a surjective ring homomorphism $\mathcal R\to\prod_{n\ge0}\cA$ with kernel $s_2\mathcal R$. It sends $z_1,z_2,s_1,s_2$ to $(z)_n,(a_n)_n,(s)_n,0$.
\end{corollary}

\begin{proof}
Surjectivity is Lemma~\ref{l:C-interp}; the kernel contains $s_2\mathcal R$ because $s(a_n)=0$, and is contained in it by Lemma~\ref{l:C-div2}.
\end{proof}

\begin{lemma}[Point ideals]\label{l:C-points}
Let $\lambda(w)$ be $w$ or $w/p$. For $Q\in\mathcal R$ the following are equivalent: $Q(\lambda(a_n),a_n)=0$ for every $n\ge0$; $Q\in(s_2,\,z_1-\lambda(z_2))\mathcal R$. Moreover $(s_2,z_1-z_2/p)=(s_2,pz_1-z_2)$.
\end{lemma}

\begin{proof}
If $Q=s_2A+(z_1-\lambda(z_2))B$, evaluate at $(\lambda(a_n),a_n)$. Conversely write $Q=\sum_iQ_i(z_2)z_1^i$. Note $|\lambda|_r\le pr$. Let
\[B=\sum_{i\ge1}Q_i(z_2)\sum_{j<i}z_1^j\lambda(z_2)^{i-1-j}.\]
The $i$-th term has Gauss norm at most $|Q_i|_r(pr)^{i-1}\le|Q_i|_{pr}(pr)^{i-1}$, which tends to $0$ since $Q\in\mathcal R$; so $B\in\mathcal R$. Let $Q_\lambda=Q(\lambda(z_2),z_2)\in\mathcal R$ (Lemma~\ref{l:C-subst}); it is $q(z_2)$ for $q(w)=\sum_iQ_i(w)\lambda(w)^i\in\cA$. The identity $Q-Q_\lambda=(z_1-\lambda(z_2))B$ holds for the truncations $\sum_{i\le N}$ and passes to the limit. By composition of substitutions $q(a_n)=Q(\lambda(a_n),a_n)=0$, so $q=sh$ with $h\in\cA$ by Lemma~\ref{l:C-div1}(2), and $Q=(z_1-\lambda(z_2))B+s_2h(z_2)$. The last assertion holds because $p$ is a unit of $\mathcal R$.
\end{proof}

\subsection{Pell rigidity and the integers on a line}\label{ss:C-pell}

Let $\Lambda=\ZZ[z][w]/(w^2-z^2+1)$; its elements are uniquely $a+bw$ with $a,b\in\ZZ[z]$, and the norm $N(a+bw)=(a+bw)(a-bw)=a^2-(z^2-1)b^2$ is multiplicative. Since $(z+w)(z-w)=1$, $z+w$ is a unit, and we define $x_n,y_n\in\ZZ[z]$ for $n\in\ZZ$ by
\begin{equation}\label{eq:C-xy}
(z+w)^n=x_n+y_nw\qquad\text{in }\Lambda .
\end{equation}
Then $x_n^2-(z^2-1)y_n^2=N(z+w)^n=1$; applying the automorphism $w\mapsto-w$ gives $(z-w)^n=(z+w)^{-n}=x_n-y_nw$, so $x_{-n}=x_n$ and $y_{-n}=-y_n$. Specialising $z=1$ maps $\Lambda$ onto $\ZZ[w]/(w^2)$, where $(1+w)^n=1+nw$; hence
\begin{equation}\label{eq:C-yn1}
y_n(1)=n\qquad(n\in\ZZ).
\end{equation}

\begin{lemma}[Pell rigidity]\label{l:pell}
The solutions $(X,Y)\in\OO(\Cp)^2$ of $X^2-(z^2-1)Y^2=1$ are exactly the pairs $(\varepsilon x_n,\varepsilon y_n)$ with $\varepsilon\in\{1,-1\}$ and $n\in\ZZ$. In particular every solution consists of polynomials with integer coefficients, and $\{Y(1)\}$ ranges exactly over $\ZZ$.
\end{lemma}

Rigidity statements of this kind underlie the undecidability proofs of Lipshitz and Pheidas \cite{LipshitzPheidas} and of Garcia-Fritz and Pasten \cite{GFP}; note that the set of pairs $(\pm x_n,y_n)$ coincides with the set above because $(-x_n,-y_n)=(-x_{-n},y_{-n})$. We give a short self-contained proof from Lemma~\ref{l:C-units}.

\begin{proof}
In $\cL$ put $\zeta=(t+t^{-1})/2$ and $\omega=(t-t^{-1})/2$. Then $\omega^2=\zeta^2-1$, $\zeta+\omega=t$ and $\zeta-\omega=t^{-1}$. By Lemma~\ref{l:C-subst}, $\Psi:\cA\to\cL$, $X\mapsto X(\zeta)$, is a ring homomorphism. The map $\theta:\sum b_kt^k\mapsto\sum b_{-k}t^k$ is a ring automorphism of $\cL$ with $|\theta f|_r=|f|_{1/r}$; it is continuous, fixes $\zeta$, and sends $\omega$ to $-\omega$, so $\theta\circ\Psi=\Psi$ (both are continuous homomorphisms agreeing on polynomials).

\emph{$\Psi$ is injective.} Let $0\ne X=\sum a_nz^n$, fix $r>1$, put $R=|1/2|r$, and let $N$ be the largest index with $|a_N|R^N=|X|_R=:M$. The coefficient of $t^N$ in $\zeta^n=2^{-n}(t+t^{-1})^n$ is $0$ for $n<N$, equals $2^{-N}$ for $n=N$, and has absolute value at most $|2|^{-n}$ for $n>N$. Hence in the coefficient of $t^N$ of $\Psi(X)=\sum a_n\zeta^n$ the term $n=N$ has absolute value $Mr^{-N}$, and every term $n>N$ has absolute value at most $|a_n|R^nr^{N-n}\,r^{-N}\le Mr^{-1}\,r^{-N}$. So this coefficient is nonzero.

\emph{Solutions.} The homomorphism $\Lambda\to\cL$, $z\mapsto\zeta$, $w\mapsto\omega$, is well defined and maps \eqref{eq:C-xy} to $t^n=\Psi(x_n)+\Psi(y_n)\omega$ and $t^{-n}=\Psi(x_n)-\Psi(y_n)\omega$. So each $(\varepsilon x_n,\varepsilon y_n)$ is a solution. Conversely let $X^2-(z^2-1)Y^2=1$ in $\cA$, and put $h=\Psi(X)+\Psi(Y)\omega$. Then $\theta(h)=\Psi(X)-\Psi(Y)\omega$ and $h\,\theta(h)=\Psi(X^2-(z^2-1)Y^2)=1$. By Lemma~\ref{l:C-units}, $h=at^n$ with $a\in\Cp^\times$, $n\in\ZZ$; then $\theta(h)=at^{-n}$ and $a^2=1$, so $a=\varepsilon\in\{\pm1\}$. Hence $\Psi(X)=(h+\theta h)/2=\varepsilon\Psi(x_n)$ and $\Psi(Y)\omega=\varepsilon\Psi(y_n)\omega$. As $\cL$ is a domain and $\omega\ne0$, $\Psi(Y)=\varepsilon\Psi(y_n)$, and injectivity of $\Psi$ gives $X=\varepsilon x_n$, $Y=\varepsilon y_n$. The last assertion follows from \eqref{eq:C-yn1} and $\varepsilon y_n=y_{\varepsilon n}$.
\end{proof}

\begin{lemma}[Integers as constants]\label{l:C-int}
In $\cA=\OO(\Cp)$ with the constant $z$, the formula
\begin{equation}\label{eq:C-int}
\Int_p(c):\ \exists v,X,Y,Q\ \big[c(cv-1)=0\wedge X^2-(z^2-1)Y^2=1\wedge Y-c=(z-1)Q\big]
\end{equation}
defines the set of constant functions with value in $\ZZ$.
\end{lemma}

\begin{proof}
Suppose $\Int_p(c)$. Since $\cA$ is a domain, $c=0$ or $cv=1$; in the second case $c$ is a unit, hence a nonzero constant by Lemma~\ref{l:C-units}. Evaluating $Y-c=(z-1)Q$ at $z=1$ gives $c=Y(1)\in\ZZ$ by Lemma~\ref{l:pell}. Conversely, for $c=m\in\ZZ$ take $v=1/m$ (or $v=0$ if $m=0$), $X=x_m$, $Y=y_m$ and $Q=(y_m-m)/(z-1)\in\ZZ[z]$, a polynomial by \eqref{eq:C-yn1}.
\end{proof}

\subsection{Proof of Theorem~\ref{t:padic}: the lower bound}\label{ss:C-lower}

A one-variable system over $\cA$ in the constant $z$ (and, if needed, $s(z)$) has the form $\varphi(\bar x)=\exists\bar y\bigwedge_jP_j(z,s,\bar x,\bar y)=0$ with $P_j$ integer polynomials. Its \emph{horizontal lift} and \emph{vertical lift} are the $\mathcal R$-systems
\begin{gather*}
\varphi^h(\bar X):\ \exists\bar Y\,\exists\bar C\ \bigwedge_jP_j(z_1,s_1,\bar X,\bar Y)=s_2C_j,\\
\varphi^v(\bar X):\ \exists\bar Y\,\exists\bar C\ \bigwedge_jP_j(z_2,s_2,\bar X,\bar Y)=s_1C_j .
\end{gather*}

\begin{lemma}[Linewise transfer]\label{l:C-transfer}
$\mathcal R\models\varphi^h(\bar X)$ if and only if $\cA\models\varphi(\rho_{a_n}(\bar X))$ for every $n\ge0$; and $\mathcal R\models\varphi^v(\bar X)$ if and only if $\cA\models\varphi(\rho'_{a_n}(\bar X))$ for every $n\ge0$.
\end{lemma}

\begin{proof}
($\Rightarrow$) Apply the homomorphism $\rho_{a_n}$, which maps $z_1\mapsto z$, $s_1\mapsto s$ and $s_2\mapsto s(a_n)=0$. ($\Leftarrow$) Choose witnesses $\bar y_n$ for $\varphi(\rho_{a_n}\bar X)$ and, by Lemma~\ref{l:C-interp}, $\bar Y\in\mathcal R$ with $\rho_{a_n}(\bar Y)=\bar y_n$. Then $\rho_{a_n}(P_j(z_1,s_1,\bar X,\bar Y))=0$ for all $n$, and Lemma~\ref{l:C-div2} gives $C_j$. The vertical case is symmetric.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{t:padic}]
We verify the hypotheses of Theorem~\ref{t:product} for $M=(\mathcal R;z_1,z_2,s_1,s_2)$, $A_k=\cA$ (a ring of characteristic $0$) and $\rho_k=\rho_{a_k}$, $k\ge0$. All formulas below are conjunctions of equations with coefficients in $\ZZ[z_1,z_2,s_1,s_2]$; membership $X\in(g_1,g_2)$ stands for $\exists A,B\ X=Ag_1+Bg_2$.

\emph{Vanishing.} $J=\bigcap_k\ker\rho_k=s_2\mathcal R$ by Corollary~\ref{c:C-lines}; it is defined by $\exists C\ x=s_2C$.

\emph{Integrality.} Let $Z$ be defined by $\Int_p^h(x)$. By Lemmas~\ref{l:C-transfer} and~\ref{l:C-int}, $x\in Z$ iff every $\rho_k(x)$ is an integer constant. For $d\in\ZZ^\NN$, Lemma~\ref{l:C-interp} gives $x$ with $\rho_k(x)=d_k$, and $x\in Z$.

\emph{Shift.} Let
\begin{equation}\label{eq:C-shift}
\Sh(x,y):\quad\exists G\ \big[\,\Int_p^v(G)\ \wedge\ x-G\in(s_2,\,z_1-z_2)\ \wedge\ y-G\in(s_2,\,pz_1-z_2)\,\big].
\end{equation}
Let $x,y\in Z$ with $\Sh(x,y)$, write $\rho_k(x)=x_k$, $\rho_k(y)=y_k$ (integer constants) and $\rho'_{a_m}(G)=g_m$ (integer constants, by Lemma~\ref{l:C-transfer} for vertical lifts). By composition of substitutions, $x(a_k,a_k)=\rho_k(x)(a_k)=x_k$ and $G(a_k,a_k)=\rho'_{a_k}(G)(a_k)=g_k$, and the point $(a_k,a_k)$ satisfies $s_2=0$ and $z_1=z_2$; so the second conjunct gives $x_k=g_k$. The point $(a_{k+1},a_k)$ satisfies $s_2=0$ and $pz_1=z_2$, and $y(a_{k+1},a_k)=y_k$, $G(a_{k+1},a_k)=\rho'_{a_{k+1}}(G)(a_k)=g_{k+1}$; so the third conjunct gives $y_k=g_{k+1}=x_{k+1}$. Hence $\rho_k(y)=\rho_{k+1}(x)$ for all $k$. Conversely, given $x\in Z$ with values $x_k$, choose by Lemma~\ref{l:C-interp} $G$ with $\rho'_{a_m}(G)=x_m$ and $y$ with $\rho_k(y)=x_{k+1}$. Then $G$ satisfies $\Int_p^v$ and $y\in Z$; $x-G$ vanishes at every $(a_k,a_k)$ and $y-G$ at every $(a_{k+1},a_k)$, so both memberships hold by Lemma~\ref{l:C-points} (with $\lambda(w)=w$, resp.\ $\lambda(w)=w/p$ and the generator $pz_1-z_2$).

Theorem~\ref{t:product} now shows that $\HT(\mathcal R,\{z_1,z_2,s_1,s_2\})$ is $\Sig11$-hard.
\end{proof}

\subsection{The upper bound}\label{ss:C-upper}

Elements of $\Cp$ are not finite objects, and $\Cp$ has no canonical countable dense subfield with an obviously arithmetical presentation. We avoid this by quantifying over a code of such a subfield; only the following algebraic facts are needed. Let $F_0=\{x\in\Cp: x\text{ algebraic over }\QQ\}$.

\begin{lemma}\label{l:C-F0}
\begin{enumerate}
\item $F_0$ is a countable algebraically closed subfield of $\Cp$, dense in $\Cp$, and $v_p(F_0^\times)\subseteq\QQ$.
\item Let $F$ be a field of characteristic $0$ which is algebraic over $\QQ$ and algebraically closed, and let $w:F\to\RR\cup\{\infty\}$ be a valuation with $w|_\QQ=v_p$. Then there is a field isomorphism $\tau:F\to F_0$ with $v_p(\tau(x))=w(x)$ for all $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) An element of $\Cp$ algebraic over $\QQ$ is algebraic over $\Qp$, hence lies in $\overline{\QQ}_p$, which is algebraically closed; so the roots in $\overline\QQ_p$ of a polynomial over $F_0$ are algebraic over $\QQ$, and $F_0$ is an algebraically closed field, countable as the algebraic closure of $\QQ$ in $\overline\QQ_p$. For density, since $\overline\QQ_p$ is dense in $\Cp$ it suffices to approximate $\alpha\in\overline\QQ_p$. Let $f=\sum_{i\le n}f_iX^i\in\Qp[X]$ be its monic minimal polynomial, $\varepsilon>0$, and, by density of $\QQ$ in $\Qp$, choose a monic $g=\sum g_iX^i\in\QQ[X]$ of degree $n$ with $|g_i-f_i|\max(1,|\alpha|)^n<\varepsilon$. Then $|g(\alpha)|=|g(\alpha)-f(\alpha)|<\varepsilon$. Writing $g=\prod_{i=1}^n(X-\beta_i)$ with $\beta_i\in\overline\QQ_p$, we get $\prod|\alpha-\beta_i|<\varepsilon$, so some $\beta_i\in F_0$ satisfies $|\alpha-\beta_i|<\varepsilon^{1/n}$. Values: for $x$ in a finite extension $E$ of $\Qp$ of degree $d$, $|x|=|N_{E/\Qp}(x)|^{1/d}$ \cite[Ch.~II, Thm.~(4.8)]{Neukirch}, so $v_p(x)\in\frac1d\ZZ$.
(2) Let $K=\QQ(\theta)\subseteq F$ be a finite extension of $\QQ$ and $\widehat K$ its completion for $w$. The closure of $\QQ$ in $\widehat K$ is a complete field in which $\QQ$ is dense with the $p$-adic absolute value, hence a copy of $\Qp$. The field $\Qp(\theta)\subseteq\widehat K$ is finite over $\Qp$, hence complete \cite[Ch.~II, Thm.~(4.8)]{Neukirch}; it contains the dense subset $K$, so $\widehat K=\Qp(\theta)$. Let $\theta'\in\overline\QQ_p$ be a root of the minimal polynomial of $\theta$ over $\Qp$ and $\sigma:\Qp(\theta)\to\Qp(\theta')\subseteq\Cp$ the $\Qp$-isomorphism with $\sigma(\theta)=\theta'$. Then $x\mapsto|\sigma(x)|$ is an absolute value on $\Qp(\theta)$ extending that of $\Qp$, so by uniqueness of such extensions \cite[Ch.~II, Thm.~(4.8)]{Neukirch} it equals $p^{-w}$. Thus $\sigma|_K$ is a $\QQ$-embedding $K\to F_0$ ($\theta'$ is algebraic over $\QQ$) with $v_p\circ\sigma=w$ on $K$. Now write $F=\bigcup_nK_n$ with $K_1\subseteq K_2\subseteq\dots$ finite extensions of $\QQ$ ($F$ is countable). The sets $E_n$ of $\QQ$-embeddings $\tau_n:K_n\to F_0$ with $v_p\circ\tau_n=w|_{K_n}$ are finite (at most $[K_n:\QQ]$ elements) and nonempty, and restriction maps $E_{n+1}$ into $E_n$. By K\"onig's lemma there is a compatible sequence $(\tau_n)$, whose union $\tau:F\to F_0$ is an embedding with $v_p\circ\tau=w$. Its image is algebraically closed and $F_0$ is algebraic over it, so $\tau$ is onto.
\end{proof}

\begin{proposition}\label{p:C-upper}
$\HT(\OO(\Cp^2),\{z_1,z_2,s_1,s_2\})\in\Sig11$.
\end{proposition}

\begin{proof}
A \emph{field code} is a point $c\in\NN^\NN$ coding binary operations $+_c,\cdot_c$ on $\NN$, elements $0_c,1_c$ and a map $w_c:\NN\to\QQ\cup\{\infty\}$. Let $\mathrm{Ax}(c)$ say: $(\NN,+_c,\cdot_c,0_c,1_c)$ is a field of characteristic $0$; every element is a root of a nonzero polynomial with coefficients in the prime field; every nonconstant polynomial has a root; $w_c$ is a valuation ($w_c(x)=\infty$ iff $x=0_c$, $w_c(xy)=w_c(x)+w_c(y)$, $w_c(x+y)\ge\min(w_c(x),w_c(y))$); and $w_c(n\cdot1_c)=v_p(n)$ for $0\ne n\in\ZZ$. Each clause quantifies over finitely many elements, finite tuples and integers, so $\mathrm{Ax}$ is arithmetical. A \emph{name} over $c$ of an element of the completion is a sequence $(x_k)$ in $\NN$ with $w_c(x_k-x_{k+1})\ge k+1$; a name of a power series in two variables is a family of names $(x_{\alpha,k})_{\alpha\in\NN^2,k}$ of its coefficients $a_\alpha$. For a name, $w_c(a)\ge m$ holds iff $w_c(x_k)\ge m$ for some (equivalently all) $k\ge m$; so the condition $\mathrm{Ent}(c,\nu)$, ``for all $j,m\in\NN$ there is $N$ with $w_c(a_\alpha)\ge m+j|\alpha|$ for all $|\alpha|>N$'', which expresses that the series is entire (it suffices to test the radii $p^j$), is arithmetical.

Let $\Phi$ be a system $P_1=\dots=P_r=0$, where the $P_i$ are integer polynomials in $z_1,z_2,s_1,s_2$ and the unknowns $X_1,\dots,X_q$. Since products of power series have finite coefficient sums, for every $i$ and $\alpha$ the coefficient of $z^\alpha$ in $P_i(z_1,z_2,s_1,s_2,\bar X)$ is $E_{i,\alpha}$ evaluated at finitely many coefficients of the $X_l$ and the rational numbers $\beta_k$ of Lemma~\ref{l:C-s}, where the integer polynomial $E_{i,\alpha}$ is computable from $(\Phi,i,\alpha)$. If $(x^{(k)})$ are names of the arguments, then $E(x^{(k)})\to E(a)$, so $E(a)=0$ iff for every $m$ there is $k\ge m$ with $w_c(E(x^{(k)}))\ge m$ (the $\beta_k$ are elements of the prime field). Hence ``$\nu$ codes a solution of $\Phi$ over $c$'' is an arithmetical condition $\mathrm{Sol}_\Phi(c,\nu)$, uniformly in $\Phi$, and we claim
\[\Phi\in\HT(\OO(\Cp^2))\iff\exists c\,\exists\nu\ \big[\mathrm{Ax}(c)\wedge\mathrm{Ent}(c,\nu)\wedge\mathrm{Sol}_\Phi(c,\nu)\big],\]
which is $\Sig11$. If $\Phi$ has a solution, let $c$ code $F_0$ with $v_p$ via a bijection with $\NN$; by Lemma~\ref{l:C-F0}(1) this satisfies $\mathrm{Ax}$ and every coefficient of the solution has a name over $c$. Conversely, given $c,\nu$, Lemma~\ref{l:C-F0}(2) gives an isometric isomorphism $\tau$ from the coded field onto $F_0$, fixing $\QQ$. It maps names to Cauchy sequences in $F_0\subseteq\Cp$; the limits $\tau(a_\alpha)$ satisfy $v_p(\tau(a_\alpha))=w_c(a_\alpha)$, so the series $\sum\tau(a_\alpha)z^\alpha$ are entire, and since $\tau$ is a ring isomorphism that fixes the rational numbers $\beta_k$ and is continuous, all the coefficient identities $E_{i,\alpha}=0$ hold for the images. So $\Phi$ has a solution in $\OO(\Cp^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:padic}]
Combine \S\ref{ss:C-lower} and Proposition~\ref{p:C-upper}.
\end{proof}

\begin{remark}\label{r:C-plain}
The constants $s(z_j)$ supply the infinitely many lines. In the plain language $\{z_1,z_2\}$ the method needs a positive-existential formula all of whose solutions vanish on infinitely many parallel lines, and the witnesses available from Lemmas~\ref{l:pell} and~\ref{l:C-int} are polynomials; whether $\HT(\OO(\Cp^2),\{z_1,z_2\})$ is $\Sig11$-hard is open. The undecidability of the one-variable problem $\HT(\OO(\Cp),\{z\})$ is the theorem of Lipshitz and Pheidas \cite{LipshitzPheidas}.
\end{remark}

\section{Growth bounds and effective witnesses}\label{s:growth}

Theorem~\ref{t:entire} places $\HT(\OO(\CC^2),L)$, $L=\{z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2}\}$, at $\Sig11$. The witnesses that realise this level are wild in two independent senses: they may grow arbitrarily fast, and they may be non-computable. This section measures both. Theorem~\ref{t:growth} shows that any growth bound of finite order cuts the problem down to $\Sig02$, and that $\Sig02$ is attained for every growth class containing the functions of exponential type. The upper bound is a compactness argument (Montel's theorem made effective by Cauchy's estimates and K\"onig's lemma); the lower bound runs a register machine on the lines, where its configurations grow only linearly, so that all witnesses have exponential type. Theorem~\ref{t:ladder} restricts instead the computational complexity of the witnesses: for every Turing ideal $\mathcal C$ the problem over the ring of entire functions with names in $\mathcal C$ is $1$-equivalent to the problem of finding a path in $\mathcal C$ through a computable tree, and this gives a ladder of exact levels from $\Sig03$ (computable witnesses) through the arithmetical sets to $\Pii11$ (hyperarithmetical witnesses) and back to $\Sig11$.

Both theorems need the reduction of Theorem~\ref{t:entire} with explicit control of the witnesses, so we first make it explicit (\S\ref{ss:C-analytic}--\ref{ss:C-linesys}). Throughout, $\mathcal R=\OO(\CC^2)$, $\cA=\OO(\CC)$, $\|z\|=\max(|z_1|,|z_2|)$, $q_j=e^{2\pi iz_j}$, $s_j=q_j-1$, $M_H(t)=\max_{\|\zeta\|\le t}|H(\zeta)|$, and $\rho_n(F)=F(\cdot,n)$, $\rho'_n(F)=F(n,\cdot)$ for $n\in\ZZ$ are the restrictions to the horizontal and vertical lines.

\subsection{Interpolation and division with bounds}\label{ss:C-analytic}

\begin{lemma}\label{l:C-Ln}
For $n\in\ZZ$ let $L_n(w)=(e^{2\pi iw}-1)/(2\pi i(w-n))$, with $L_n(n)=1$. Then $L_n\in\cA$, $L_n(m)=\delta_{nm}$ for $m\in\ZZ$, and $|L_n(w)|\le e^{4\pi}e^{2\pi|w|}$ for all $w$. Consequently $Q_n:=2\pi iL_n$ satisfies $e^{2\pi iz}-1=(z-n)Q_n$ and $|Q_n(z)|\le2\pi e^{4\pi}e^{2\pi|z|}$.
\end{lemma}

\begin{proof}
$|e^{2\pi iw}-1|\le2e^{2\pi|w|}$, so $|L_n(w)|\le e^{2\pi|w|}$ when $|w-n|\ge1$. If $|w-n|<1$, the maximum principle on the disc $|\xi-n|\le1$, on whose boundary $|\xi|\le|w|+2$, gives $|L_n(w)|\le e^{2\pi(|w|+2)}$.
\end{proof}

\begin{lemma}[Gluing]\label{l:C-glue}
Let $f_n\in\cA$ ($n\in\ZZ$), $a\ge0$ and $B_n\ge1$ with $|f_n(z)|\le B_ne^{a|z|}$ for all $z$. For integers $k_n\ge0$ ($k_0=0$) put
\[F=\sum_{n\in\ZZ}f_n(z_1)\,L_n(z_2)\,(z_2/n)^{k_n}\qquad\big((z_2/0)^0:=1\big).\]
\begin{enumerate}
\item If $k_n\ge\log_2B_n+19+(\lceil a\rceil+6)|n|$ for $n\ne0$, the series converges locally uniformly on $\CC^2$, and on $\|z\|\le\varrho$ every term with $|n|\ge2\varrho$ is bounded by $2^{-|n|}$.
\item If $B_n\le B(1+|n|)^K$ for constants $B,K$ and $k_n=K+2$ for $n\ne0$, the series converges locally uniformly and $|F(z)|\le B'e^{(a+2\pi+1)\|z\|}$ with $B'$ depending only on $B,K,a$.
\end{enumerate}
In both cases $F\in\mathcal R$ and $\rho_m(F)=f_m$ for every $m\in\ZZ$. The same holds with the roles of $z_1,z_2$ exchanged, giving $\rho'_m(F)=f_m$.
\end{lemma}

\begin{proof}
(1) For $\|z\|\le|n|/2$ the $n$-th term is at most $B_ne^{a|n|/2}e^{4\pi}e^{\pi|n|}2^{-k_n}$, and $e^{4\pi}<2^{19}$, $e^{(a/2+\pi)|n|}\le2^{(\lceil a\rceil+5)|n|}$; this gives the bound $2^{-|n|}$. On $\|z\|\le\varrho$ all but finitely many terms are bounded by $2^{-|n|}$, so the series converges uniformly there (Weierstrass), and $F$ is holomorphic.
(2) Using $(1+|n|)^K\le2^K|n|^K$ and $|z_2|\le1+\|z\|$, the $n$-th term ($n\ne0$) is at most $B2^Ke^{4\pi}e^{(a+2\pi)\|z\|}(1+\|z\|)^{K+2}n^{-2}$, and the term $n=0$ is at most $Be^{4\pi}e^{(a+2\pi)\|z\|}$. So the series converges locally uniformly, and with $(1+t)^N\le N!\,e^{1+t}$ and $\sum_{n\ne0}n^{-2}<\pi^2$ we get $|F(z)|\le B'e^{(a+2\pi+1)\|z\|}$ with $B'=Be^{4\pi}(1+2^K\pi^2(K+2)!\,e)$.
In both cases $\rho_m(F)=\sum_nf_nL_n(m)(m/n)^{k_n}=f_m$.
\end{proof}

Fix a rational $\delta\in(0,1]$ with $|e^{2\pi iw}-1|\ge\delta$ whenever $\operatorname{dist}(w,\ZZ)\ge1/4$. Such $\delta$ exists: the function is $1$-periodic, continuous and nonvanishing on the closed set in question, it is at least $1-e^{-2\pi}$ when $|\mathrm{Im}\,w|\ge1$, and it has a positive minimum on the compact remainder of a period strip.

\begin{lemma}[Division]\label{l:C-cdiv}
\begin{enumerate}
\item If $H\in\mathcal R$ and $\rho_n(H)=0$ for all $n\in\ZZ$, then $H=s_2G$ with $G\in\mathcal R$ and $|G(z)|\le\delta^{-1}M_H(\|z\|+1)$.
\item Let $\lambda(w)\in\{0,\,w,\,w+1\}$. If $H\in\mathcal R$ vanishes on $\{z_1=\lambda(z_2)\}$, then $H=(z_1-\lambda(z_2))B$ with $B\in\mathcal R$ and $|B(z)|\le M_H(\|z\|+2)$.
\end{enumerate}
The same holds with $z_1,z_2$ exchanged.
\end{lemma}

\begin{proof}
(1) Off the lines $z_2\in\ZZ$ put $G=H/s_2$. Fix $z_1^0\in\CC$ and $m\in\ZZ$. On $U=\{|z_1-z_1^0|<1,\ |z_2-m|<1/4\}$ the function $\tilde G(z_1,z_2)=\frac1{2\pi i}\oint_{|\xi-m|=1/4}\frac{H(z_1,\xi)}{s_2(\xi)(\xi-z_2)}\,d\xi$ is holomorphic (differentiation under the integral). For fixed $z_1$, $w\mapsto H(z_1,w)/s_2(w)$ is holomorphic for $0<|w-m|<3/4$ with a removable singularity at $m$, since $H(z_1,m)=0$ and $m$ is a simple zero of $s_2$; by Cauchy's formula $\tilde G=G$ on $U$ off the line. So $G$ extends to an element of $\mathcal R$. If $\operatorname{dist}(z_2,\ZZ)\ge1/4$ then $|G(z)|\le\delta^{-1}|H(z)|$. Otherwise $|z_2-m|<1/4$ for some $m$, and the maximum principle for $w\mapsto G(z_1,w)$ on $|w-m|\le1/4$, on whose boundary $\operatorname{dist}(w,\ZZ)=1/4$, gives $|G(z)|\le\delta^{-1}\max_{|w-m|=1/4}|H(z_1,w)|\le\delta^{-1}M_H(\|z\|+1)$.
(2) Put $B(z)=\int_0^1\partial_1H\big(\lambda(z_2)+t(z_1-\lambda(z_2)),z_2\big)\,dt$, holomorphic by differentiation under the integral. Then $(z_1-\lambda(z_2))B=H(z_1,z_2)-H(\lambda(z_2),z_2)=H$. If $|z_1-\lambda(z_2)|\ge1$, $|B(z)|\le|H(z)|$. Otherwise apply the maximum principle to $\xi\mapsto B(\xi,z_2)$ on $|\xi-\lambda(z_2)|\le1$; on the boundary $|B|=|H|$ and $|\xi|\le|z_2|+2$.
\end{proof}

\begin{lemma}[Point ideals]\label{l:C-cpoints}
Let $\lambda(w)\in\{w,w+1\}$ and $Q\in\mathcal R$. Then $Q(\lambda(n),n)=0$ for all $n\in\ZZ$ if and only if $Q\in(s_2,z_1-\lambda(z_2))$; in that case $Q=s_2C+(z_1-\lambda(z_2))B$ with $|B(z)|,|C(z)|\le c_0M_Q(\|z\|+3)$, $c_0=2+\delta^{-1}$. Likewise $Q(0,0)=0$ iff $Q=z_1B_1+z_2B_2$ with $B_1,B_2\in\mathcal R$, and then $|B_1(z)|,|B_2(z)|\le2M_Q(\|z\|+3)$.
\end{lemma}

\begin{proof}
``If'' is evaluation. Let $Q_\lambda(z)=Q(\lambda(z_2),z_2)$, a function of $z_2$ with $|Q_\lambda(z)|\le M_Q(\|z\|+1)$, vanishing on the lines $z_2\in\ZZ$. Lemma~\ref{l:C-cdiv}(1) gives $C=Q_\lambda/s_2$ and (2) gives $B=(Q-Q_\lambda)/(z_1-\lambda(z_2))$, with the stated bounds. For the origin, $B_1=(Q-Q(0,z_2))/z_1$ and $B_2=Q(0,z_2)/z_2$, by (2) and its exchanged form with $\lambda=0$.
\end{proof}

In particular, if $|Q(z)|\le Ce^{\sigma\|z\|}$ then the quotients in Lemmas~\ref{l:C-cdiv} and~\ref{l:C-cpoints} are bounded by $c_0Ce^{3\sigma}e^{\sigma\|z\|}$: the functions of exponential type are closed under these divisions.

\subsection{Line systems}\label{ss:C-linesys}

In $\cA$ with the constants $z$ and $q=e^{2\pi iz}$ let
\begin{multline}\label{eq:C-Int}
\Int(c):\ \exists v,v',Q\ \big[c(c-1)(cv-1)=0\ \wedge\ c(c-1)((c-1)v'-1)=0\\ \wedge\ q-1=(z-c)Q\big].
\end{multline}
In the domain $\cA$, either $c\in\{0,1\}$, or $c$ and $c-1$ are units, so $c$ omits $0$ and $1$ and is constant by Picard's little theorem; and for a constant $c$, $z-c$ divides $e^{2\pi iz}-1$ iff $e^{2\pi ic}=1$. So $\Int$ defines the integer constants (this is the content of Lemma~\ref{l:intconst}), with witnesses $v=1/c$, $v'=1/(c-1)$ (or $0$) and $Q=Q_c$ for $c\in\ZZ$. Its horizontal lift is
\begin{multline}\label{eq:C-Inth}
\Int^h(X):\ \exists V,V',Q,C_1,C_2,C_3\ \big[X(X-1)(XV-1)=s_2C_1\ \wedge\\ X(X-1)((X-1)V'-1)=s_2C_2\ \wedge\ q_1-1-(z_1-X)Q=s_2C_3\big],
\end{multline}
and $\Int^v$ is obtained by exchanging $z_1,q_1,s_2$ with $z_2,q_2,s_1$.

\begin{lemma}\label{l:C-Inth}
If $\mathcal R\models\Int^h(X)$, then each $\rho_n(X)$, $n\in\ZZ$, is an integer constant. Conversely, for every $(c_n)\in\ZZ^\ZZ$ the function $X$ glued from the constants $c_n$ by Lemma~\ref{l:C-glue}(1) satisfies $\Int^h$, and if $|c_n|\le B(1+|n|)^K$ then $X$ glued by Lemma~\ref{l:C-glue}(2) satisfies $\Int^h$ with $X$ and all witnesses of exponential type. The same holds for $\Int^v$ and $\rho'_n$.
\end{lemma}

\begin{proof}
Applying $\rho_n$, which sends $z_1\mapsto z$, $q_1\mapsto q$ and $s_2\mapsto0$, gives $\Int(\rho_nX)$. Conversely glue $V$, $V'$ from the bounded constants $v_n,v'_n$ and $Q$ from the functions $Q_{c_n}$, which satisfy $|Q_{c_n}(z)|\le2^{24}e^{2\pi|z|}$ (Lemma~\ref{l:C-Ln}); in case (2) all of these have exponential type. Then $H_1=X(X-1)(XV-1)$, $H_2=X(X-1)((X-1)V'-1)$ and $H_3=q_1-1-(z_1-X)Q$ satisfy $\rho_n(H_j)=0$ for all $n$, and Lemma~\ref{l:C-cdiv}(1) gives $C_j=H_j/s_2$, of exponential type if $H_j$ is.
\end{proof}

\begin{definition}\label{d:C-linesys}
Let $\ell,m\ge1$, let $\mathcal P\subseteq\ZZ[\bar x,\bar y,\bar u]$ and $\mathcal I\subseteq\ZZ[\bar x,\bar u]$ be finite, with $\bar x,\bar y$ of length $\ell$ and $\bar u$ of length $m$. The \emph{line system} $\Lambda(\mathcal P,\mathcal I)$ is the following system over $\ZZ[L]$, in the horizontal unknowns $\bar X,\bar U,T_1,\dots,T_4$, the vertical unknowns $\bar Y$, and the witnesses of the formulas used:
\begin{align}
&\Int^h(X_i),\ \Int^h(U_j),\ \Int^h(T_k),\ \Int^v(Y_i);\label{eq:C-L1}\\
&X_i-Y_i\in(s_2,\ z_1-z_2)\quad(i\le\ell);\label{eq:C-L2}\\
&(z_2+1+T_1^2+T_2^2+T_3^2+T_4^2)\,P(\bar X,\bar Y,\bar U)\in(s_2,\ z_1-z_2-1)\quad(P\in\mathcal P);\label{eq:C-L3}\\
&I(\bar X,\bar U)\in(z_1,z_2)\quad(I\in\mathcal I).\label{eq:C-L4}
\end{align}
\end{definition}

\begin{proposition}\label{p:C-linesys}
\begin{enumerate}
\item If $\Lambda(\mathcal P,\mathcal I)$ has a solution in $\mathcal R$, then $x_n=\rho_n(\bar X)\in\ZZ^\ell$ and $u_n=\rho_n(\bar U)\in\ZZ^m$ satisfy $P(x_n,x_{n+1},u_n)=0$ for all $P\in\mathcal P$ and $n\ge0$, and $I(x_0,u_0)=0$ for $I\in\mathcal I$.
\item Conversely, if integer vectors $x_n,u_n$ ($n\ge0$) satisfy these conditions, then $\Lambda(\mathcal P,\mathcal I)$ has a solution in $\mathcal R$ with $\rho_n(\bar X)=x_n$. If moreover $|x_n|,|u_n|\le B(1+n)^K$, there is such a solution in which every unknown and every witness has exponential type.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{l:C-Inth} all $\rho_n(X_i),\rho_n(U_j),\rho_n(T_k)$ and $\rho'_n(Y_i)$ are integers; write $x_n,u_n,t_n,y_n$. The point $(n,n)$ lies on the horizontal line $n$ and the vertical line $n$, and $s_2$ and $z_1-z_2$ vanish there, so \eqref{eq:C-L2} gives $x_n=y_n$. The point $(n+1,n)$ lies on the horizontal line $n$ and the vertical line $n+1$, so \eqref{eq:C-L3} gives $(n+1+\sum_kt_{k,n}^2)P(x_n,y_{n+1},u_n)=0$; for $n\ge0$ the first factor is at least $1$. Evaluation of \eqref{eq:C-L4} at $(0,0)$ gives $I(x_0,u_0)=0$.
(2) Put $x_n=u_n=0$ for $n<0$; $t_n=0$ for $n\ge0$; and for $n<0$ choose $t_n\in\ZZ^4$ with $\sum_kt_{k,n}^2=-n-1$ (Lagrange), so $|t_{k,n}|\le\sqrt{|n|}$. Glue $\bar X,\bar U,\bar T$ horizontally from these constants and $\bar Y$ vertically from $y_n=x_n$, by Lemma~\ref{l:C-glue}(1), or (2) in the polynomially bounded case. Then \eqref{eq:C-L1} holds by Lemma~\ref{l:C-Inth}. $X_i-Y_i$ vanishes at every $(n,n)$, $n\in\ZZ$; the product in \eqref{eq:C-L3} vanishes at every $(n+1,n)$, because for $n\ge0$ the polynomial $P(x_n,x_{n+1},u_n)$ vanishes and for $n<0$ the first factor is $n+1+(-n-1)=0$; and $I(\bar X,\bar U)$ vanishes at $(0,0)$. Lemma~\ref{l:C-cpoints} gives the memberships, with witnesses of exponential type when the data are.
\end{proof}

With $\ell=1$, $\mathcal I=\emptyset$ and $\mathcal P=\{P_e(x,y,\bar u)\}$ the polynomial of Lemma~\ref{l:trees}, Proposition~\ref{p:C-linesys}, Lemma~\ref{l:path} and the DPRM equivalence show that $\Lambda_e:=\Lambda(\{P_e\},\emptyset)$ is solvable in $\mathcal R$ iff $T_e$ has an infinite path; this is the reduction behind Theorem~\ref{t:entire}, in an explicit form.

\subsection{Growth rings}\label{ss:C-growthrings}

For positive rationals $\rho,\sigma,C$ and $m\ge1$ let $K_{\rho,\sigma,C}=\{F\in\OO(\CC^m):|F(z)|\le Ce^{\sigma\|z\|^\rho}\text{ for all }z\}$. A \emph{growth ring} is a subring $G\subseteq\OO(\CC^m)$ of the form $G=\bigcup_iK_{\rho_i,\sigma_i,C_i}$ for a computable sequence of positive rational triples. The order of $F$ is $\limsup_{r\to\infty}\log\log M_F(r)/\log r$ (with $\log\log$ of values $\le e$ read as $0$).

\begin{lemma}\label{l:C-growthex}
The following are growth rings containing $z_j$ and $e^{2\pi iz_j}$: the functions of exponential type $\mathcal E(\CC^m)=\bigcup_{\sigma,C\in\QQ_{>0}}K_{1,\sigma,C}$; for rational $\rho\ge1$, $\mathcal E_\rho=\bigcup_{\sigma,C}K_{\rho,\sigma,C}$; for $\rho\in(1,\infty]$ rational or $\infty$, $\mathcal H^{<\rho}=\bigcup_{\rho'<\rho,\,C}K_{\rho',1,C}$ ($\rho'$ rational), which is the set of entire functions of order $<\rho$; and $\OO_{\rm fin}=\mathcal H^{<\infty}$, the functions of finite order. Each contains $\mathcal E(\CC^m)$.
\end{lemma}

\begin{proof}
For $\mathcal E_\rho$ ($\rho\ge1$): $K_{\rho,\sigma,C}+K_{\rho,\sigma',C'}\subseteq K_{\rho,\max(\sigma,\sigma'),C+C'}$ and $K_{\rho,\sigma,C}K_{\rho,\sigma',C'}\subseteq K_{\rho,\sigma+\sigma',CC'}$. Since $t\le1+t^\rho$ for $t\ge0$, $|z_j|\le e^{\|z\|^\rho}$, $|e^{2\pi iz_j}|\le e^{2\pi\|z\|}\le e^{2\pi}e^{2\pi\|z\|^\rho}$, and $K_{1,\sigma,C}\subseteq K_{\rho,\sigma,Ce^\sigma}$. $\mathcal E=\mathcal E_1$. If $F$ has order $<\rho$, choose a rational $\rho'$ strictly between; then $\log M_F(r)\le r^{\rho'}$ for $r\ge r_0$, so $F\in K_{\rho',1,C}$ with $C=\max(1,M_F(r_0))$; conversely members of $K_{\rho',1,C}$ have order $\le\rho'$. As $M_{F+G}\le2\max(M_F,M_G)$ and $M_{FG}\le M_FM_G$, the order of a sum or product is at most the larger order, so $\mathcal H^{<\rho}$ is a ring; it contains $\mathcal E$ because $\rho>1$.
\end{proof}

\begin{theorem}\label{t:growth}
\begin{enumerate}
\item Let $G\subseteq\OO(\CC^m)$ be a growth ring and $L$ a finite set of elements of $G$ that are computable (their values at Gaussian rational points are computable to any precision, uniformly). Then $\HT(G,L)\in\Sig02$.
\item Let $L=\{z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2}\}$. For every subring $G$ with $\mathcal E(\CC^2)\subseteq G\subseteq\OO(\CC^2)$, $\HT(G,L)$ is $\Sig02$-hard.
\item Hence $\HT(G,L)$ is $\Sig02$-complete for $G=\mathcal E(\CC^2)$, $\mathcal E_\rho$ ($\rho\ge1$), $\mathcal H^{<\rho}$ ($\rho\in(1,\infty]$) and $\OO_{\rm fin}$.
\end{enumerate}
\end{theorem}

Part (3) follows from (1), (2) and Lemma~\ref{l:C-growthex}. Without a growth bound the same language gives a $\Sig11$-complete problem (Theorem~\ref{t:entire}); so every growth bound of finite order, however weak, lowers the level from $\Sig11$ to $\Sig02$, and the level does not depend on the order.

\begin{lemma}[Compactness]\label{l:C-montel}
Let $K=K_{\rho,\sigma,C}\subseteq\OO(\CC^m)$, $b_0=C$ and $b_n=C(e\sigma\rho/n)^{n/\rho}$ for $n\ge1$.
\begin{enumerate}
\item Every $F=\sum a_\alpha z^\alpha\in K$ satisfies $|a_\alpha|\le b_{|\alpha|}$.
\item For $R>0$ and $n\ge n_R:=\lceil2^\rho e\sigma\rho R^\rho\rceil$, $b_nR^n\le C2^{-n}$. Hence for every $a$ in the box $Q=\{(a_\alpha):|a_\alpha|\le2b_{|\alpha|}\}$ the series $F_a=\sum a_\alpha z^\alpha$ is entire, with $\sup_{\|z\|\le R}|F_a-\sum_{|\alpha|\le N}a_\alpha z^\alpha|\le2C\sum_{n>N}(n+1)^m2^{-n}$ for $N\ge n_R$.
\item $K$ is compact in the topology of locally uniform convergence, and every growth ring is $\sigma$-compact.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Cauchy's inequality on the torus $|z_1|=\dots=|z_m|=r$ gives $|a_\alpha|\le Ce^{\sigma r^\rho}r^{-|\alpha|}$; take $r=(|\alpha|/(\sigma\rho))^{1/\rho}$. (2) $b_nR^n=C(e\sigma\rho R^\rho/n)^{n/\rho}\le C(2^{-\rho})^{n/\rho}$, and there are at most $(n+1)^m$ multi-indices of length $n$. (3) The box $Q$ is compact in the product topology (Tychonoff), and by the uniform tail bound of (2) the map $a\mapsto F_a$ is continuous from $Q$ to $\OO(\CC^m)$. By (1), $K$ is the image of the set of $a\in Q$ with $|F_a(z)|\le Ce^{\sigma\|z\|^\rho}$ for all $z$, which is closed. So $K$ is compact, and a growth ring is a countable union of such sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:growth}(1)]
Let $\Phi$ be a system $P_1=\dots=P_r=0$ in unknowns $X_1,\dots,X_k$, and for a tuple $\bar\imath=(i_1,\dots,i_k)$ let $S_{\Phi,\bar\imath}$ be the set of solutions with $X_j\in K_{i_j}:=K_{\rho_{i_j},\sigma_{i_j},C_{i_j}}$. Then $\Phi\in\HT(G,L)$ iff $\exists\bar\imath\ S_{\Phi,\bar\imath}\ne\emptyset$, and it suffices to show that ``$S_{\Phi,\bar\imath}\ne\emptyset$'' is $\Pii01$ uniformly in $(\Phi,\bar\imath)$.

Fix rationals $B_n\in[2b_n,4b_n]$, computable from the parameters and $n$, so that the box $Q'=\{|a_\alpha|\le B_{|\alpha|}\}$ contains the coefficient sequence of every member of $K$ and Lemma~\ref{l:C-montel}(2) holds for $Q'$ with $2C$ replaced by $4C$. A \emph{name} of $a\in Q'$ is a sequence $(\pi_0,\pi_1,\dots)$, where $\pi_\ell$ assigns to each $\alpha$ with $|\alpha|\le\ell$ a point of $2^{-\ell}\ZZ[i]$ of modulus at most $B_{|\alpha|}+2^{-\ell}$, with $|\pi_\ell(\alpha)-a_\alpha|\le2^{-\ell}$. The finite sequences satisfying $|\pi_\ell(\alpha)-\pi_{\ell'}(\alpha)|\le2^{-\ell}+2^{-\ell'}$ form a tree $\mathcal N$ with finitely many, computably listed, children at each node; its infinite paths are exactly the names of points of $Q'$ (a path converges coordinatewise to some $a$ with $|a_\alpha|\le B_{|\alpha|}$ and $|\pi_\ell(\alpha)-a_\alpha|\le2^{-\ell}$, and every $a\in Q'$ has a name by rounding). For an integer $R\ge1$ put $N_\ell=N_\ell(R)=\lfloor\ell/(2\lceil\log_2(R+1)\rceil)\rfloor\le\ell$, so that $R^{N_\ell}\le2^{\ell/2}$ and $N_\ell\to\infty$ as $\ell\to\infty$. From the first $\ell+1$ entries of a name and a Gaussian rational point $z$ with $\|z\|\le R$ one computes $A_\ell(z)=\sum_{|\alpha|\le N_\ell}\pi_\ell(\alpha)z^\alpha$ and the rational error bound $\epsilon_\ell(z)=2^{-\ell}(N_\ell+1)^mR^{N_\ell}+4C\sum_{n>N_\ell}(n+1)^m2^{-n}$, valid for $N_\ell\ge n_R$ (there are at most $(N_\ell+1)^m$ multi-indices with $|\alpha|\le N_\ell$, each contributing an error at most $2^{-\ell}R^{|\alpha|}$, and the tail is bounded by Lemma~\ref{l:C-montel}(2)), with $|F_a(z)-A_\ell(z)|\le\epsilon_\ell(z)$. Since $2^{-\ell}(N_\ell+1)^mR^{N_\ell}\le(\ell+1)^m2^{-\ell/2}$, $\epsilon_\ell(z)\to0$ as $\ell\to\infty$ for fixed $R$.

Consider $k$-tuples of names, interleaved into single sequences. Call a node of length $\ell$ \emph{refuted} if for some point $z$ of the finite set $Z_\ell$ of points with coordinates in $2^{-\ell}\ZZ[i]$ and $\|z\|\le\ell$, with $N_\ell(R)\ge n_R$ for $R=\max(1,\lceil\|z\|\rceil)$ and the parameters of each of the classes $K_{i_j}$, one of the following is verified using rational approximations, to precision $2^{-\ell}$, of the computable quantities involved: (a) for some $j$, $|A^{(j)}_\ell(z)|-\epsilon^{(j)}_\ell(z)$ exceeds an upper approximation of $C_{i_j}e^{\sigma_{i_j}\|z\|^{\rho_{i_j}}}$; (b) for some $P_l$, the value of $P_l$ at $z$, computed from the $A^{(j)}_\ell(z)$ and from approximations of the constants of $L$ at $z$, exceeds in modulus the rigorous error bound obtained by propagating the $\epsilon^{(j)}_\ell(z)$ and the approximation errors through the polynomial $P_l$. Refutation is decidable, and a refuted node certifies a genuine violation at $z$. Let $\mathcal T_{\Phi,\bar\imath}$ be the set of nodes of $\mathcal N^k$ no initial segment of which is refuted; it is a computable tree with computably bounded branching, uniformly in $(\Phi,\bar\imath)$.

Names of a solution in $S_{\Phi,\bar\imath}$ are never refuted, so they are paths of $\mathcal T_{\Phi,\bar\imath}$. Conversely, along a path the error bounds tend to $0$, so the limit functions satisfy the growth bounds and the equations at every point of the dense set $\bigcup_\ell Z_\ell$, hence everywhere by continuity; so a path gives an element of $S_{\Phi,\bar\imath}$. By K\"onig's lemma, $S_{\Phi,\bar\imath}\ne\emptyset$ iff $\mathcal T_{\Phi,\bar\imath}$ is infinite iff for every $\ell$ it has a node of length $\ell$, and for each $\ell$ this is decidable because the nodes of length $\ell$ form a finite, computably listed set. So $\Phi\in\HT(G,L)\iff\exists\bar\imath\,\forall\ell\ D(\Phi,\bar\imath,\ell)$ with $D$ decidable.
\end{proof}

The proof is the effective form of the statement that a growth ring is a countable union of compact sets on which the solution sets are closed. It explains why the $\Sig11$ mechanism of Theorem~\ref{t:entire} dies: in a fixed class $K_{\rho,\sigma,C}$ the integer on the line $z_2=n$ is bounded by $Ce^{\sigma n^\rho}$, so the coded paths run through a finitely branching tree.

\begin{proof}[Proof of Theorem~\ref{t:growth}(2)]
A register machine $M$ has registers $r_1,\dots,r_\ell$, states $1,\dots,h$, the halting state $h$, and for each state $a<h$ one instruction, either $(a:\ \mathrm{INC}\ i,\ b)$ or $(a:\ \mathrm{JZDEC}\ i,\ b,\ c)$ (if $r_i=0$ go to $b$, else decrement $r_i$ and go to $c$). Register machines compute every partial computable function \cite{ShepherdsonSturgis}; so there is $M$ such that $M(x,k)$, started in state $1$ with $r_1=x$, $r_2=k$ and the other registers $0$, halts iff $\varphi_{(x)_0}(\seq{(x)_1,k})$ converges, where $x\mapsto((x)_0,(x)_1)$ is a computable pairing. The set $A=\{x:\exists k\ M(x,k)\text{ does not halt}\}$ is $\Sig02$-complete: it is $\Sig02$, and for a $\Sig02$ set $\{y:\exists k\,\forall n\,R(y,k,n)\}$ with $R$ computable, let $i$ be an index of $\seq{y,k}\mapsto\mu n\,\neg R(y,k,n)$; then $y\mapsto\seq{i,y}$ reduces it to $A$.

We use the variables $\bar x=(\mathsf q,r_1,\dots,r_\ell)$, $\bar y=(\mathsf q',r'_1,\dots,r'_\ell)$ and $\bar u=(u_1,\dots,u_4,v_1,\dots,v_4)$. The instruction $(a:\mathrm{INC}\,i,b)$ contributes the disjunct $\{\mathsf q-a,\ \mathsf q'-b,\ r'_i-r_i-1,\ r'_j-r_j\ (j\ne i)\}$ (a set of polynomials required to vanish), and $(a:\mathrm{JZDEC}\,i,b,c)$ contributes the two disjuncts $\{\mathsf q-a,\ r_i,\ \mathsf q'-b,\ r'_j-r_j\ (\text{all }j)\}$ and $\{\mathsf q-a,\ r_i-1-\sum_{t\le4}u_t^2,\ \mathsf q'-c,\ r'_i-r_i+1,\ r'_j-r_j\ (j\ne i)\}$. If $D^1,\dots,D^N$ are all disjuncts, let $\mathrm{Step}$ be the set of products $\prod_{\nu\le N}E_\nu$ with $E_\nu\in D^\nu$. Over $\ZZ$, all products in $\mathrm{Step}$ vanish iff some disjunct vanishes entirely. If $\bar x$ is a configuration with $r_j\in\NN$, then $\mathrm{Step}(\bar x,\bar y,\bar u)$ is solvable in $(\bar y,\bar u)$ iff $\mathsf q\ne h$, and then $\bar y$ is the successor configuration: only the disjuncts of the instruction of state $\mathsf q$ can hold, and for $\mathrm{JZDEC}$ the second disjunct requires $r_i\ge1$; when $r_i\ge1$ it holds with $|u_t|\le\sqrt{r_i}$. Let $\mathcal I_x=\{\mathsf q-1,\ r_1-x,\ r_2-\sum_{t\le4}v_t^2,\ r_j\ (j\ge3)\}$ and $\Psi_x=\Lambda(\mathrm{Step},\mathcal I_x)$, computable from $x$ (in Definition~\ref{d:C-linesys} the tuples $\bar x,\bar y$ now have length $\ell+1$ and $\bar u$ has length $8$).

If $\Psi_x$ is solvable in $G\subseteq\mathcal R$, Proposition~\ref{p:C-linesys}(1) gives integer vectors with $x_0=(1,x,k,0,\dots,0)$, $k=\sum v_{t,0}^2\in\NN$, and $\mathrm{Step}(x_n,x_{n+1},u_n)$ for all $n\ge0$. By induction $x_n$ is the configuration of $M(x,k)$ at time $n$, with registers in $\NN$, and it is not halting. So $x\in A$. Conversely, if $M(x,k)$ never halts, the configurations satisfy $|x_n|\le h+x+k+n$, the witnesses $u_n$ are bounded by $\sqrt{x+k+n}$, and $v_0$ is a four-square representation of $k$ (put $v_n=0$ for $n>0$). By Proposition~\ref{p:C-linesys}(2), $\Psi_x$ has a solution in $\mathcal E(\CC^2)\subseteq G$. So $A\le_m\HT(G,L)$.
\end{proof}

\begin{remark}
Theorem~\ref{t:growth}(1) applies in one variable as well, so $\HT(\mathcal E(\CC),\{z,e^{2\pi iz}\})$ and $\HT(\OO_{\rm fin}(\CC),\{z\})$ lie in $\Sig02$; we do not know their exact levels. For rings defined by order $\le\rho$ with no bound on the type, such as those studied by Pasten \cite{PastenOrder}, no presentation as a computable union of classes $K_{\rho,\sigma,C}$ is available, and Theorem~\ref{t:growth} does not determine their level.
\end{remark}

\subsection{Witnesses of bounded complexity}\label{ss:C-ladder}

A \emph{name} of $F\in\mathcal R$ is a sequence $(p_k)_{k\in\NN}$ of polynomials with Gaussian rational coefficients, coded as an element of $\NN^\NN$, with $\sup_{\|z\|\le k}|F-p_k|\le2^{-k}$ for all $k$. Every entire function has names (Taylor polynomials). We identify a function $\NN\to\NN$ with its graph, a subset of $\NN$. A \emph{Turing ideal} is a nonempty $\mathcal C\subseteq\mathcal P(\NN)$ closed under $\oplus$ and downward closed under $\le_T$. For a Turing ideal $\mathcal C$ let
\[\mathcal R_{\mathcal C}=\{F\in\mathcal R:\ F\text{ has a name in }\mathcal C\}.\]
Examples: $\mathrm{REC}$ (computable sets), $\Delta_n=\{X:X\le_T\emptyset^{(n)}\}$, $\mathrm{ARITH}=\bigcup_n\Delta_n$, $\mathrm{HYP}$ (hyperarithmetical sets), $\{X:X\le_T\mathcal O\}$ with $\mathcal O$ Kleene's set of ordinal notations, and $\mathcal P(\NN)$, for which $\mathcal R_{\mathcal C}=\mathcal R$.

\begin{lemma}\label{l:C-names}
\begin{enumerate}
\item A sequence $(p_k)$ is a name of some $F\in\mathcal R$ iff $\sup_{\|z\|\le\min(j,k)}|p_j-p_k|\le2^{-j}+2^{-k}$ for all $j,k$; this is a $\Pii01$ condition.
\item Names of $F+G$ and $FG$ are computable from names of $F$ and $G$, uniformly; $z_j$ and $q_j$ have computable names. From a name of $F$ and a Gaussian rational point $z$ one computes $F(z)$ to any precision. A name of $Q(\lambda(z_2),z_2)$, $\lambda\in\{0,w,w+1\}$, is computable from a name of $Q$.
\item If names of $F_n$ ($n\in\ZZ$) are computable from $X$ uniformly in $n$, and $\sup_{\|z\|\le\varrho}\sum_{|n|>N}|F_n|\le2^{1-N}$ whenever $N\ge2\varrho$, then a name of $\sum_nF_n$ is computable from $X$.
\item Let $g$ be one of $s_2$, $z_1-\lambda(z_2)$ ($\lambda\in\{0,w,w+1\}$), or the analogous element with $z_1,z_2$ exchanged. A name of $H/g$ is computable from a name of $H\in g\mathcal R$, uniformly.
\end{enumerate}
In particular $\mathcal R_{\mathcal C}$ is a subring of $\mathcal R$ containing $z_1,z_2,q_1,q_2$.
\end{lemma}

\begin{proof}
(1) Necessity is the triangle inequality. Conversely the condition makes $(p_k)$ uniformly Cauchy on every polydisc, so it converges locally uniformly to an entire $F$, and letting $j\to\infty$ gives $|F-p_k|\le2^{-k}$ on $\|z\|\le k$. The supremum of the modulus of a polynomial with Gaussian rational coefficients over a polydisc is a computable real, uniformly, and $x\le c$ for a computable real $x$ and a rational $c$ is $\Pii01$.
(2) For sums use $p_{k+1}+p'_{k+1}$. For products, on $\|z\|\le k$ we have $|FG-p_jp'_j|\le2^{-j}(\sup|p_j|+\sup|p'_j|+1)$ for $j\ge k$, and $j$ with right side $\le2^{-k}$ is found by search. The exponential has the Taylor polynomials with the explicit tail bound. Values: $|F(z)-p_k(z)|\le2^{-k}$ once $k\ge\|z\|$. Substitution: $p_{k+2}(\lambda(z_2),z_2)$ approximates $Q(\lambda(z_2),z_2)$ within $2^{-k-2}$ on $\|z\|\le k$, since $\|(\lambda(z_2),z_2)\|\le\|z\|+1$.
(3) On $\|z\|\le k$, approximate $\sum_{|n|\le N}F_n$ with $N=2k+2$ to precision $2^{-k-1}$ by (2), and add the tail bound $2^{1-N}\le2^{-k-1}$.
(4) Let $G=H/g$. For every polynomial $p'$, $H-gp'=g(G-p')$, so Lemma~\ref{l:C-cdiv} gives $\sup_{\|z\|\le k}|G-p'|\le\delta^{-1}\sup_{\|z\|\le k+2}|H-gp'|$. The right side has computable upper approximations from names of $H$ and $g$ and the coefficients of $p'$. Search for a polynomial $p'$ and an upper approximation certifying $\delta^{-1}\sup_{\|z\|\le k+2}|H-gp'|<2^{-k}$, and output $p'$ as the $k$-th entry. The search terminates because Taylor polynomials $p'$ of $G$ make $\sup_{\|z\|\le k+2}|H-gp'|\le\sup|g|\cdot\sup|G-p'|$ arbitrarily small, and its output is correct by the inequality.
\end{proof}

We fix the following enumeration of trees: with $\varphi_{e,s}$ the $s$-step approximation of the $e$-th partial computable function,
\[T_e=\{\sigma\in\NN^{<\NN}:\ \text{no }\tau\sqsubseteq\sigma\text{ has }\varphi_{e,|\sigma|}(\seq\tau)\downarrow=0\}.\]
The $T_e$ are uniformly computable trees, and $[T_e]=\{\alpha:\forall n\ \neg(\varphi_e(\seq{\alpha\res n})\downarrow=0)\}$. Hence every $\Pii01$ class $\{\alpha:\forall n\,R(\alpha\res n)\}$, $R$ computable, equals $[T_e]$ for an $e$ computable from an index of $R$; so this family satisfies the conventions of Lemma~\ref{l:trees}, and $\IF=\{e:[T_e]\ne\emptyset\}$ is $\Sig11$-complete. Let $P_e$ be the polynomial of Lemma~\ref{l:trees} for this family, $\Lambda_e=\Lambda(\{P_e\},\emptyset)$ the line system of \S\ref{ss:C-linesys}, and, for a Turing ideal $\mathcal C$,
\[\Path(\mathcal C)=\{e:\ [T_e]\cap\mathcal C\ne\emptyset\}.\]

\begin{theorem}[Transfer]\label{t:C-transfer}
For every Turing ideal $\mathcal C$, $\Lambda_e$ is solvable in $\mathcal R_{\mathcal C}$ iff $e\in\Path(\mathcal C)$. Moreover there is a computable map $\Phi\mapsto e(\Phi)$, not depending on $\mathcal C$, such that a system $\Phi$ over $\ZZ[L]$ is solvable in $\mathcal R_{\mathcal C}$ iff $e(\Phi)\in\Path(\mathcal C)$, for every Turing ideal $\mathcal C$. Consequently $\HT(\mathcal R_{\mathcal C},L)\equiv_1\Path(\mathcal C)$.
\end{theorem}

\begin{proof}
($\Lambda_e$ sound.) A solution in $\mathcal R_{\mathcal C}$ is a solution in $\mathcal R$, so by Proposition~\ref{p:C-linesys}(1) and Lemma~\ref{l:trees} the integers $d_n=\rho_n(X)=X(0,n)$ satisfy $\Succ_{T_e}(d_n,d_{n+1})$ for $n\ge0$, and by Lemma~\ref{l:path} the union $\alpha$ of the sequences $\sigma_n$ with $\seq{\sigma_n}=d_n$ is a path of $T_e$. The integers $d_n$ are computable from a name of $X$ (evaluate to precision $1/3$), and $\alpha$ is computable from $(d_n)$; so $\alpha$ is computable from a name in $\mathcal C$ and lies in $\mathcal C$.

($\Lambda_e$ complete.) Let $\alpha\in[T_e]\cap\mathcal C$. Put $x_n=\seq{\alpha\res n}$ and let $u_n$ be the least witness of $\Succ_{T_e}(x_n,x_{n+1})$ in the polynomial $P_e$ (found by search). We check that the solution constructed in Proposition~\ref{p:C-linesys}(2), with gluing by Lemma~\ref{l:C-glue}(1), is computable from $\alpha$. The integers $x_n,u_n$, the four-square paddings $t_n$ and the exponents $k_n$ (with $B_n=\max(1,|c_n|)$ for constants $c_n$) are computable from $\alpha$. The glued functions have names computable from $\alpha$ by Lemma~\ref{l:C-names}(3), whose tail hypothesis is Lemma~\ref{l:C-glue}(1); the functions $Q_c(z)=\sum_{k\ge1}(2\pi i)^k(z-c)^{k-1}/k!$ used in $\Int^h$ have names computable uniformly in $c\in\ZZ$. The witnesses $C_j$ of $\Int^h$, $\Int^v$ are quotients by $s_2$ or $s_1$, and the witnesses of the memberships \eqref{eq:C-L2}, \eqref{eq:C-L3} are the quotients of Lemma~\ref{l:C-cpoints}; by Lemma~\ref{l:C-names}(2),(4) their names are computable from those already constructed. So every unknown and witness has a name computable from $\alpha$, hence lies in $\mathcal R_{\mathcal C}$.

(Reverse map.) Let $\Phi$ have unknowns $X_1,\dots,X_k$, and let $P_\Phi$ be the set of $\nu=\nu_1\oplus\dots\oplus\nu_k\in\NN^\NN$ such that each $\nu_j$ satisfies the $\Pii01$ condition of Lemma~\ref{l:C-names}(1) and the limits satisfy $\Phi$. For each equation $P=0$ of $\Phi$, a fixed Turing functional computes from $\nu$ a name $(h_k)$ of $P(z,\bar X)$ (Lemma~\ref{l:C-names}(2)), and $P(z,\bar X)=0$ iff $\sup_{\|z\|\le k}|h_k|\le2^{-k}$ for every $k$. On sequences violating the name condition the functional may be partial, but the conjunction of the name conditions with ``for all $k$ and $t$, if $h_k$ is computed within $t$ steps then $\sup_{\|z\|\le k}|h_k|\le2^{-k}$'' is $\Pii01$ and defines $P_\Phi$; so $P_\Phi$ is a $\Pii01$ class, uniformly in $\Phi$, and $P_\Phi=[T_{e(\Phi)}]$ with $e(\Phi)$ computable. A path $\nu\in\mathcal C$ consists of names $\nu_j\le_T\nu$ in $\mathcal C$ of a solution; conversely names in $\mathcal C$ of a solution give the path $\bigoplus_j\nu_j\in\mathcal C$.

Finally, $e\mapsto\Lambda_e$ becomes injective if the identically true equation $0\cdot z_1^e=0$ is appended to $\Lambda_e$, and $e(\cdot)$ can be taken injective by the padding lemma \cite{Rogers}; so the two reductions are $1$-reductions.
\end{proof}

Write $K_0=\emptyset$ and $K_{n+1}=K_n'=\{x:\varphi^{K_n}_x(x)\downarrow\}$, so $K_n\equiv_T\emptyset^{(n)}$, and $\emptyset^{(\omega)}=\{\seq{n,x}:x\in K_n\}$.

\begin{lemma}[Uniform singletons]\label{l:C-single}
There are uniformly computable trees $S_n$ and a Turing functional $\Gamma$ such that each $S_n$ has exactly one infinite path $p_n$, $p_n\le_TK_n$ uniformly in $n$, and $\Gamma(n,p_n)=\bigoplus_{m\le n}K_m$.
\end{lemma}

\begin{proof}
$S_0$ consists of the sequences $0\cdots0$, $p_0=0^\infty$, and $\Gamma(0,\cdot)=\emptyset$. Given $S_n$ and $\Gamma(n,\cdot)$, let $h_n(x)=0$ if $\varphi_x^{K_n}(x)\uparrow$ and $h_n(x)=s+1$ if it halts at step exactly $s$. For a node $\sigma$ let $\beta_\sigma$ be the finite partial function produced by $\Gamma(n,\sigma)$ within $|\sigma|$ steps; by monotonicity of functionals, $\beta_{\sigma'}\subseteq\beta_\sigma$ for $\sigma'\sqsubseteq\sigma$, and $\beta_\sigma\subseteq\bigoplus_{m\le n}K_m$ for $\sigma\sqsubseteq p_n$. Let $S_{n+1}$ consist of the interleavings $\sigma\oplus\tau$ ($|\tau|\le|\sigma|\le|\tau|+1$) with $\sigma\in S_n$ such that for no $x<|\tau|$ the following is seen, running $\varphi_x(x)$ with the $K_n$-part of $\beta_\sigma$ as oracle: (K1) $\tau(x)=s+1$, all oracle queries of the first $s$ steps are answered by $\beta_\sigma$, and the computation does not halt at step exactly $s$; (K2) $\tau(x)=0$ and the computation halts within $|\sigma|$ steps with all queries answered by $\beta_\sigma$. Both conditions persist when $\sigma\oplus\tau$ is extended, so $S_{n+1}$ is a tree, computable uniformly in $n$. Put $\Gamma(n+1,\sigma\oplus\tau)=\Gamma(n,\sigma)\oplus\{x:\tau(x)\ne0\}$.

The sequence $p_n\oplus h_n$ is a path: along it $\beta_\sigma$ is correct, so neither (K1) nor (K2) is ever seen. Conversely let $\sigma_\infty\oplus\tau_\infty$ be a path. Then $\sigma_\infty$ is a path of $S_n$, so $\sigma_\infty=p_n$ and $\beta_\sigma$ exhausts $\bigoplus_{m\le n}K_m$ along it. If $\varphi_x^{K_n}(x)$ halts at step $s$ and $\tau_\infty(x)=0$, (K2) is eventually seen; if $\tau_\infty(x)=s'+1$ with $s'\ne s$, or if the computation diverges and $\tau_\infty(x)=s'+1$, then (K1) is eventually seen, because the first $s'$ steps (or the steps up to halting) use finitely many oracle bits. Hence $\tau_\infty=h_n$, and $p_{n+1}=p_n\oplus h_n$ is the unique path. Since $h_n\le_TK_{n+1}$ (decide halting with $K_{n+1}$, then run the computation with oracle $K_n\le_TK_{n+1}$) we get $p_{n+1}\le_TK_{n+1}$; and $\Gamma(n+1,p_{n+1})=\bigoplus_{m\le n}K_m\oplus K_{n+1}$ because $x\in K_{n+1}$ iff $h_n(x)\ne0$.
\end{proof}

This is a uniform form of the classical fact that the finite jumps are Turing equivalent to $\Pii01$ singletons; the proof is included because uniformity in $n$ is needed for the arithmetical level.

\begin{lemma}\label{l:C-levels}
\begin{enumerate}
\item For every $n\ge0$, $\Path(\Delta_n)$ is $\Sig0{n+3}$-complete; in particular $\Path(\mathrm{REC})$ is $\Sig03$-complete.
\item $\Path(\mathrm{ARITH})$ is $\Sig01(\emptyset^{(\omega)})$-complete.
\item $\Path(\mathrm{HYP})$ is $\Pii11$-complete.
\item If $\mathcal O\in\mathcal C$, then $\Path(\mathcal C)=\IF$, which is $\Sig11$-complete.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Upper bound: $e\in\Path(\Delta_n)$ iff $\exists i\,[\varphi_i^{K_n}\text{ is total}\wedge\forall k\ (\varphi_i^{K_n}\res k\in T_e)]$, and the bracket is $\Pii02$ relative to $K_n$, hence $\Pii0{n+2}$ by Post's theorem \cite[Ch.~14]{Rogers}. Hardness: let $B\in\Sig0{n+3}$, so $x\in B\iff\exists y\,\forall m\,\exists k\ R(x,y,m,k)$ with $R=\Psi^{K_n}$ for a Turing functional $\Psi$ total on $K_n$. Let $U_x$ be the tree of sequences $(y,\sigma(0),k_0,\sigma(1),k_1,\dots)$ with $\sigma\in S_n$, killed as soon as, for some $m$, $\Psi(x,y,m,k_m)$ is seen to converge to ``false'' with oracle the $K_n$-part of $\beta_\sigma$ (as in Lemma~\ref{l:C-single}) within the length of the node. $U_x$ is a computable tree, uniformly in $x$, so $[U_x]=[T_{f(x)}]$ with $f$ computable. On a path the $\sigma$-part is $p_n$, so the oracle is eventually correct and $R(x,y,m,k_m)$ holds for all $m$: so $x\in B$. If $x\in B$ via $y$, the sequence $(y,p_n,(\text{least }k_m))$ is a path computable from $K_n$. So $x\in B$ iff $U_x$ has a path iff $U_x$ has a path in $\Delta_n$.
(2) Upper bound: $e\in\Path(\mathrm{ARITH})$ iff $\exists n\ e\in\Path(\Delta_n)$, and by (1) and the uniformity of Post's theorem the relation $e\in\Path(\Delta_n)$ is decidable from $K_{n+3}$, uniformly in $n$, hence from $\emptyset^{(\omega)}$. Hardness: let $x\in B\iff\Theta^{\emptyset^{(\omega)}}(x)\downarrow$. Let $U_x$ consist of sequences whose first entry codes a triple $(N,\tau,s)$, where $\tau$ is a finite partial function from $\{\seq{m,y}:m\le N\}$ to $\{0,1\}$ and $\Theta^\tau(x)$ halts within $s$ steps with all queries in the domain of $\tau$, followed by a node $\sigma$ of $S_N$; a node is killed when some value of $\tau$ disagrees with the corresponding bit of $\beta_\sigma$. On a path the $\sigma$-part is $p_N$, every value of $\tau$ is eventually checked, so $\tau\subseteq\emptyset^{(\omega)}$ and $\Theta^{\emptyset^{(\omega)}}(x)\downarrow$. If $x\in B$, take $\tau$ the oracle use of the halting computation and $N$ the largest first coordinate in it; then $((N,\tau,s),p_N)$ is a path in $\Delta_N$. So $x\in B$ iff $U_x$ has a path iff it has an arithmetical path.
(3) Upper bound: $\mathrm{HYP}=\Del11$ \cite{Kleene55}, and $\{e:\exists\alpha\in\Del11\ \alpha\in[T_e]\}$ is $\Pii11$ by Kleene's restricted quantification theorem \cite[4D.3]{Moschovakis}. Hardness: by the Spector--Gandy theorem \cite[Thm.~III.3.5]{Sacks}, \cite{Spector60,Gandy60}, every $\Pii11$ set $S\subseteq\NN$ has the form $x\in S\iff\exists X\in\mathrm{HYP}\ \psi(x,X)$ with $\psi$ arithmetical. Write $\psi$ in prenex form $\forall a_1\exists b_1\cdots\forall a_r\exists b_r\,\theta(x,X,\bar a,\bar b)$ with $\theta$ computable in $x$ and a finite part of $X$, and let $C_x$ be the $\Pii01$ class of $X\oplus f_1\oplus\dots\oplus f_r$, $X\in2^\NN$, $f_i:\NN^i\to\NN$, with $\theta(x,X,\bar a,f_1(a_1),\dots,f_r(a_1,\dots,a_r))$ for all $\bar a$; $C_x=[T_{g(x)}]$ with $g$ computable. A member of $C_x$ in $\mathrm{HYP}$ yields $X\in\mathrm{HYP}$ with $\psi(x,X)$. Conversely, if $\psi(x,X)$ with $X\in\mathrm{HYP}$, the least Skolem functions are arithmetical in $X$, hence hyperarithmetical. So $S\le_m\Path(\mathrm{HYP})$.
(4) For a computable tree $T$ the set $E_T=\{\sigma:\ T\text{ has an infinite path through }\sigma\}$ is $\Sig11$, uniformly, so its complement is many-one reducible to the $\Pii11$-complete set $\mathcal O$ \cite{Kleene55b}, and $E_T\le_T\mathcal O$. If $[T]\ne\emptyset$, the leftmost path, $\alpha(n)=\min\{j:\alpha\res n\,{}^\frown j\in E_T\}$, is computable from $E_T$, hence lies in $\mathcal C$. So $\Path(\mathcal C)=\IF$.
\end{proof}

\begin{theorem}[Witness-effectivity ladder]\label{t:ladder}
For the single computable family $e\mapsto\Lambda_e$ of systems over $\ZZ[z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2}]$, and for the full problem $\HT(\mathcal R_{\mathcal C},L)$, which is $1$-equivalent to it:
\begin{enumerate}
\item with computable witnesses ($\mathcal C=\mathrm{REC}$) the problem is $\Sig03$-complete;
\item with witnesses computable from $\emptyset^{(n)}$ ($\mathcal C=\Delta_n$) it is $\Sig0{n+3}$-complete;
\item with arithmetical witnesses it is $\Sig01(\emptyset^{(\omega)})$-complete;
\item with hyperarithmetical witnesses it is $\Pii11$-complete;
\item for every Turing ideal containing Kleene's $\mathcal O$, in particular for $\mathcal R$ itself, it is $\Sig11$-complete.
\end{enumerate}
\end{theorem}

\begin{proof}
Theorem~\ref{t:C-transfer} and Lemma~\ref{l:C-levels}; completeness is preserved by $1$-equivalence.
\end{proof}

\begin{remark}
The last step of the ladder is not monotone. $\mathcal R_{\mathrm{HYP}}$ is the union of the rings $\mathcal R_{\mathcal C}$ for $\mathcal C=\{X:X\le_TH\}$, $H$ hyperarithmetical, yet its problem is $\Pii11$-complete, and $\Pii11$-complete and $\Sig11$-complete sets are incomparable under many-one reducibility (Corollary~\ref{c:nothyp}). In particular $\Path(\mathrm{HYP})\ne\IF$, so there is a computable tree with an infinite path but no hyperarithmetical one, which is Kleene's classical theorem, and correspondingly an instance $\Lambda_e$ that is solvable in $\OO(\CC^2)$ but has no solution with hyperarithmetical names. By Lemma~\ref{l:C-levels}(4) every solvable system has a solution with names computable from $\mathcal O$.
\end{remark}

\begin{remark}
The method extends through the hyperarithmetical hierarchy as soon as Lemma~\ref{l:C-single} is available uniformly along Kleene's $\mathcal O$, which would give $\Sig03(H_a)$-complete problems for witnesses computable from $H_a$, $a\in\mathcal O$; this transfinite version is not treated here, and no claim is made about it. Restricting the witnesses to functions whose Taylor coefficients form a computable sequence gives a ring containing $\mathcal R_{\mathrm{REC}}$; its relation to $\mathcal R_{\mathrm{REC}}$ and the level of its problem are not determined here.
\end{remark}

\section{Sequence rings with a shift}\label{s:seq}

In this section the infinite objects are plain sequences. For a ring $A$ we consider $A^\NN$ with coordinatewise
addition and multiplication, the diagonal integer constants and the left shift $\sigma$, and we determine the exact
level of $\HT(A^\NN,\sigma)$ for the coefficient rings that occur naturally. The answers are as follows. Over $\ZZ$
the problem is $\Sig11$-complete, while without the shift it is just $\HT(\ZZ)$
(Theorem~\ref{t:seqZ}). Over $\RR$, over $\QQ$ and over every subring of $\RR$ it is $\Sig11$-hard, and
$\Sig11$-complete whenever the ring has a $\Sig11$ presentation (Theorem~\ref{t:seqR}); here the integers are not
Diophantine, and the lower bound comes from a countdown through sums of four squares (Lemma~\ref{l:countdown}),
a refinement of a gadget of Pogudin, Scanlon and Wibmer~\cite{PSW}. Over $\Zp$ the problem is $\Pii01$-complete
(Theorem~\ref{t:seqZp}): compactness gives the upper bound, and the lower bound stores a Turing machine tape in two
$p$-adic integers per time step and reduces the immortality problem of Hooper~\cite{Hooper}. Over $\CC$ and every
algebraically closed field the problem is decidable by the effective difference Nullstellensatz of Ovchinnikov,
Pogudin and Scanlon~\cite{OPS} (Theorem~\ref{t:seqC}), and over finite fields it is decidable by
Proposition~\ref{p:finite}. All results hold verbatim for two-sided sequences
(Propositions~\ref{p:D-twosided} and~\ref{p:D-grid}). With two commuting shifts on $\CC^{\NN^2}$ or $\CC^{\ZZ^2}$
the problem becomes $\Pii01$-complete (Proposition~\ref{p:D-grid}). Table~\ref{tab:D-summary} at the end of the section collects them.

\subsection{Setting}\label{ss:D-setting}

\begin{definition}\label{d:D-seq}
Let $A$ be a commutative ring and let $I$ be $\NN$ or $\ZZ$. The ring $A^I$ carries coordinatewise addition and
multiplication, the diagonal constants $c=(c,c,\dots)$ for $c\in\ZZ$, and the left shift
$(\sigma x)_k=x_{k+1}$. On $A^\ZZ$ the shift is an automorphism, on $A^\NN$ a surjective endomorphism.
We write $\HT(A^I,\sigma)$ for $\HT$ of the structure $(A^I;+,\cdot,0,1,\sigma)$ in the sense of
Definition~\ref{d:h10}, and $\HT(A^I)$ for the language without $\sigma$. Unless said otherwise the index set is
$I=\NN$.
\end{definition}

Since $\sigma$ is a ring endomorphism which fixes the diagonal constants, every term in $+,\cdot,\sigma$ and integer
constants equals, in $A^I$, a polynomial with integer coefficients in the iterated shifts $\sigma^iX^{(j)}$ of the
unknowns. A finite system is therefore given by polynomials
$\varphi_1,\dots,\varphi_s\in\ZZ[\bar x_0,\dots,\bar x_r]$, where each $\bar x_i$ is an $N$-tuple of variables, and
a solution is a sequence $(\bar a_k)_{k\in I}$ of points of $A^N$ with
\begin{equation}\label{eq:D-diff}
\varphi_j(\bar a_k,\bar a_{k+1},\dots,\bar a_{k+r})=0\qquad\text{for all }k\in I\text{ and all }j\le s .
\end{equation}
This is a system of difference equations with constant integer coefficients in the sense
of~\cite{OPS,PSW}; we call $r$ its order. The passage between terms and the form~\eqref{eq:D-diff} is computable
in both directions. On $A^\ZZ$ one may add $\sigma^{-1}$ to the language without changing $\HT$: applying a
sufficiently high power of the automorphism $\sigma$ to every equation removes all negative powers. Every system is
also computably equivalent to a \emph{flat} system, in which each equation has one of the forms $x=y+z$,
$x=yz$, $x=\sigma y$, $x=c$ with $c\in\ZZ$: introduce one new unknown for each subterm. The solutions of the flat
system project bijectively onto those of the original one, in every ring $A^I$.

\begin{lemma}\label{l:D-noshift}
For every commutative ring $A$ and $I\in\{\NN,\ZZ\}$, $\HT(A^I)=\HT(A)$.
\end{lemma}

\begin{proof}
Without $\sigma$ a system is a finite set of polynomials $\varphi_j(\bar x)$ with integer coefficients, and a
solution in $A^I$ is a family of solutions in $A$, one per coordinate, because the operations and constants act
coordinatewise. The projection to coordinate $0$ is a ring homomorphism $A^I\to A$ preserving the constants, so a
solution in $A^I$ gives one in $A$. Conversely the diagonal map $A\to A^I$ is a ring homomorphism preserving the
constants, so a solution in $A$ gives one in $A^I$.
\end{proof}

So all the complexity discussed below comes from the coupling of neighbouring coordinates by the shift.

\subsection{Integer sequences}\label{ss:D-Z}

\begin{theorem}\label{t:seqZ}
$\HT(\ZZ^\NN)=\HT(\ZZ)$ is $\Sig01$-complete, and $\HT(\ZZ^\NN,\sigma)$ is $\Sig11$-complete. More precisely,
with $U$ the polynomial of Lemma~\ref{l:trees}, the single equation
\begin{equation}\label{eq:D-Zsys}
U(e,Y,\sigma Y,X_1,\dots,X_m)=0
\end{equation}
in the unknown sequences $Y,X_1,\dots,X_m$ is solvable in $\ZZ^\NN$ if and only if $T_e$ has an infinite path.
The same holds for $\ZZ^\ZZ$.
\end{theorem}

\begin{proof}
The first statement is Lemma~\ref{l:D-noshift} together with the theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat70}.

Lower bound. A sequence $(Y,\bar X)$ in $\ZZ^\NN$ solves~\eqref{eq:D-Zsys} if and only if
$U(e,Y_k,Y_{k+1},X_{1,k},\dots,X_{m,k})=0$ for every $k$. If it does, then $\Succ_{T_e}(Y_k,Y_{k+1})$ holds for every
$k$ by Lemma~\ref{l:trees}, and $T_e$ has an infinite path by Lemma~\ref{l:path}. Conversely, if $\alpha$ is an
infinite path, put $Y_k=\seq{\alpha\res k}$ and choose by Lemma~\ref{l:trees} witnesses
$\bar c(k)\in\ZZ^m$ with $U(e,Y_k,Y_{k+1},\bar c(k))=0$; then $X_{i,k}=c_i(k)$ completes a solution. The map
$e\mapsto$~\eqref{eq:D-Zsys} is computable, so $\IF$ reduces to $\HT(\ZZ^\NN,\sigma)$, which is therefore
$\Sig11$-hard. In the language of Theorem~\ref{t:product} this is the case $\rho_k(x)=x_k$, $J=\{0\}$,
$Z=\ZZ^\NN$ and $\Sh(x,y)\Leftrightarrow y=\sigma x$.

Upper bound. Code an element $x\in\ZZ^\NN$ by the point $k\mapsto\nu(x_k)$ of Baire space, where
$\nu(n)=2n$ for $n\ge0$ and $\nu(n)=-2n-1$ for $n<0$ is a bijection $\ZZ\to\NN$. Every point
of Baire space is a code, and equality, the graphs of $+$, $\cdot$, $\sigma$ and of the integer constants are
$\Pii01$ relations of the codes, since each says that a decidable relation holds at every coordinate. This is a
$\Sig11$ presentation (Definition~\ref{d:presentation}), and Lemma~\ref{l:upper} gives
$\HT(\ZZ^\NN,\sigma)\in\Sig11$.

For $\ZZ^\ZZ$ the upper bound is the same, and the lower bound follows from Proposition~\ref{p:D-twosided}(c)
below; the system~\eqref{eq:D-Zsys} itself is not suitable there, since a two-sided chain of strict extensions in a
tree does not exist.
\end{proof}

By Corollary~\ref{c:nothyp}, $\HT(\ZZ^\NN,\sigma)$ is neither arithmetical nor hyperarithmetical, and the set of
unsolvable systems is $\Pii11$-complete. The proof is elementary; its point is the contrast with
Lemma~\ref{l:D-noshift}, where the same ring without the shift has an ordinary Diophantine problem.

\begin{remark}\label{r:D-ganz2}
Integer sequences with a shift appear in~\cite[\S18 and Appendix~B]{Ganz2} as integer strips. There, the existence
of an integral trajectory of a periodic affine integer strip is decidable~\cite[App.~B.1]{Ganz2}, the observed
images of strips whose alternatives are all single-valued are effectively closed, that is $\Pii01$, and one
additional rank-one load alternative raises these images to arbitrary effective analytic sets, that is
$\Sig11$~\cite[\S18.1, App.~B.4]{Ganz2}. Theorem~\ref{t:seqZ} is the polynomial counterpart: once the constraints
may be quadratic, a single equation with the shift already reaches $\Sig11$.
\end{remark}

\subsection{The four-squares countdown}\label{ss:D-countdown}

Over $\RR$ the integers are not Diophantine, even with the shift: no positive-existential condition can force a
real sequence to be integer-valued at every coordinate, since the four-squares conditions used below only force
inequalities. What the shift does allow is to force integrality \emph{at infinitely many coordinates} by letting a
nonnegative quantity decrease. This idea is due to Pogudin, Scanlon and Wibmer.

\begin{proposition}[{Pogudin, Scanlon, Wibmer~\cite[Lemma~4.4]{PSW}}]\label{p:D-psw}
Let $k\subseteq\RR$ be a field and $M\in\{\NN,\ZZ\}$. The system
\[
XY_1=0,\qquad Y_2=Y_3^2+Y_4^2+Y_5^2+Y_6^2,\qquad \sigma(Y_2)-Y_2+1-Y_1=0
\]
has the following properties: for every solution in $k^M$ the sequence $(x_i)_{i\in\NN}$ has infinitely many zeros,
and every sequence $x\in k^M$ whose restriction to $\NN$ has infinitely many zeros is the $X$-coordinate of a solution
in $k^M$.
\end{proposition}

Pogudin, Scanlon and Wibmer use this gadget to reduce Hilbert's tenth problem over $\ZZ$ to the solvability of
difference equations in real sequences, proving that for every field $k\subseteq\RR$ and every computable subfield
$k_0\subseteq k$ the solvability in $k^\NN$, and in $k^\ZZ$, of finite systems of difference equations over $k_0$
is undecidable~\cite[Theorem~3.6]{PSW}. Their reduction gives $\Sig01$-hardness. We add a phase structure to the
countdown, so that the integers forced at the zeros carry the successive nodes of a path; this gives the exact
level.

We write $\mathrm{pos}(Z)$ for the condition $Z=W_1^2+W_2^2+W_3^2+W_4^2$ with four fresh unknown sequences
$W_1,\dots,W_4$, and $Q^\sigma$ for $\sigma Q$. By Lemma~\ref{l:trees}, in the version with witnesses in $\NN$, there
is a polynomial $P_e(a,b,c_1,\dots,c_m)$ with integer coefficients, computable from $e$, such that for
$a,b\in\NN$
\[
\Succ_{T_e}(a,b)\iff\exists\bar c\in\NN^m\ P_e(a,b,\bar c)=0 .
\]

\begin{lemma}[countdown]\label{l:countdown}
There is a computable map $e\mapsto\mathcal S_e$ to finite systems of equations over $(+,\cdot,\sigma,0,1)$ with
the following two properties.
\begin{enumerate}
\item If $\mathcal S_e$ has a solution in $\RR^\NN$, then $T_e$ has an infinite path. In particular this holds for
a solution in $A^\NN$ for any subring $A\subseteq\RR$, for instance $A=\QQ$.
\item If $T_e$ has an infinite path, then $\mathcal S_e$ has a solution in $\ZZ^\NN$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The system.} The unknown sequences are a phase $\mu$; values $V_0,\dots,V_{m+1}$, where we also write
$A=V_0$, $B=V_1$ and $C_j=V_{1+j}$; registers $R_0,\dots,R_{m+1}$; decrement bits $E_0,\dots,E_{m+1}$; a slack
$S$; and the four-square witnesses of the conditions $\mathrm{pos}$. The system $\mathcal S_e$ consists of the
following equations, for all $0\le i\le m+1$:
\begin{align}
&\mu(\mu-1)=0,\qquad E_i(E_i-1)=0,\qquad \mathrm{pos}(R_i),\qquad \mathrm{pos}(S), \label{eq:D-cd1}\\
&(1-\mu)(R_i-V_i)=0,\qquad (1-\mu)\,P_e(A,B,C_1,\dots,C_m)=0, \label{eq:D-cd2}\\
&(1-E_i)R_i=0, \label{eq:D-cd3}\\
&\mu^\sigma(R_i^\sigma-R_i+E_i)=0,\qquad \mu^\sigma(V_i^\sigma-V_i)=0, \label{eq:D-cd4}\\
&(1-\mu^\sigma)R_i=0,\qquad (1-\mu^\sigma)(A^\sigma-B)=0, \label{eq:D-cd5}\\
&\mu^\sigma\Bigl(\textstyle\sum_{i=0}^{m+1}R_i-1-S\Bigr)=0. \label{eq:D-cd6}
\end{align}
It is computable from $e$. Read at a coordinate $k$, an index with $\mu_k=0$ is a \emph{boundary}, an index with
$\mu_k=1$ a \emph{countdown index}. Equations~\eqref{eq:D-cd2} load the registers with the values at a boundary
and check one successor relation there; \eqref{eq:D-cd4} decrements the registers and holds the values while the
next index is a countdown index; \eqref{eq:D-cd5} requires empty registers just before a boundary and passes $B$ on
as the next $A$; \eqref{eq:D-cd6} requires a nonzero total before every countdown index.

\emph{Soundness.} Let a solution in $\RR^\NN$ be given; we write $R_{i,k}$ for the $k$-th coordinate of $R_i$, and so
on. By~\eqref{eq:D-cd1}, $\mu_k,E_{i,k}\in\{0,1\}$, $R_{i,k}\ge0$ and $S_k\ge0$ for all $i,k$.

(a) \emph{There are infinitely many boundaries.} Suppose not, and choose $k_0$ with $\mu_k=1$ for all $k>k_0$. Let
$k\ge k_0$. Since $\mu_{k+1}=1$, \eqref{eq:D-cd6} gives $\sum_iR_{i,k}=1+S_k\ge1$, so some $R_{i,k}$ is nonzero, and
for this $i$ equation~\eqref{eq:D-cd3} gives $E_{i,k}=1$. Equation~\eqref{eq:D-cd4} gives
$R_{i,k+1}=R_{i,k}-E_{i,k}$ for every $i$. Summing over $i$, and using $E_{i,k}\ge0$,
\[
\textstyle\sum_iR_{i,k+1}=\sum_iR_{i,k}-\sum_iE_{i,k}\le\sum_iR_{i,k}-1 .
\]
By induction $\sum_iR_{i,k_0+n}\le\sum_iR_{i,k_0}-n$ for all $n\in\NN$. By the Archimedean property of $\RR$ there
is $n\in\NN$ with $n>\sum_iR_{i,k_0}$, and then $\sum_iR_{i,k_0+n}<0$, which contradicts $R_{i,k_0+n}\ge0$.

(b) \emph{At a boundary all values are natural numbers.} Let $k$ be a boundary and $k'>k$ the next boundary, which
exists by (a). Fix $i$ and put $x_j=R_{i,j}$ for $k\le j\le k'-1$. For $k\le j\le k'-2$ the index $j+1$ is a
countdown index, so $x_{j+1}=x_j-E_{i,j}$ with $E_{i,j}\in\{0,1\}$ by~\eqref{eq:D-cd4}. The index $k'$ is a
boundary, so $x_{k'-1}=0$ by~\eqref{eq:D-cd5}. By downward induction on $j$, every $x_j$ with $k\le j\le k'-1$ is a
natural number: $x_{k'-1}=0$, and $x_j=x_{j+1}+E_{i,j}$. In particular $R_{i,k}\in\NN$, and since $\mu_k=0$,
\eqref{eq:D-cd2} gives $V_{i,k}=R_{i,k}\in\NN$. (When $k'=k+1$ this argument reads $V_{i,k}=R_{i,k}=0$.)

(c) \emph{Consecutive boundaries are linked.} With $k<k'$ as in (b), equation~\eqref{eq:D-cd4} gives
$V_{i,j+1}=V_{i,j}$ for $k\le j\le k'-2$, so $V_{i,k'-1}=V_{i,k}$, and~\eqref{eq:D-cd5} at index $k'-1$ gives
$A_{k'}=B_{k'-1}=B_k$. At the boundary $k$, \eqref{eq:D-cd2} gives $P_e(A_k,B_k,\bar C_k)=0$ with
$A_k,B_k,\bar C_k$ natural numbers by (b), hence $\Succ_{T_e}(A_k,B_k)$.

Let $k_0<k_1<\cdots$ be the boundaries, and put $d_j=A_{k_j}\in\NN$. By (c), $B_{k_j}=A_{k_{j+1}}=d_{j+1}$, so
$\Succ_{T_e}(d_j,d_{j+1})$ for all $j$, and $T_e$ has an infinite path by Lemma~\ref{l:path}. The Archimedean
property was used only in (a), and only for $\RR$; a solution in $A^\NN$ for a subring $A\subseteq\RR$ is a
solution in $\RR^\NN$.

\emph{Completeness.} Let $\alpha$ be an infinite path through $T_e$. Put $d_j=\seq{\alpha\res j}$, so that
$\Succ_{T_e}(d_j,d_{j+1})$, and choose $\bar c(j)\in\NN^m$ with $P_e(d_j,d_{j+1},\bar c(j))=0$. Let
$v(j)=(d_j,d_{j+1},\bar c(j))\in\NN^{m+2}$, let $M_j=\max_iv_i(j)$, and define $k_0=0$ and
$k_{j+1}=k_j+M_j+1$. The block $[k_j,k_{j+1})$ has the $M_j+1$ indices $k_j+l$ with $0\le l\le M_j$, and on it we
put
\begin{gather*}
\mu_{k_j+l}=[l\ge1],\qquad V_{i,k_j+l}=v_i(j),\\
R_{i,k_j+l}=\max(v_i(j)-l,0),\qquad E_{i,k_j+l}=[R_{i,k_j+l}>0],
\end{gather*}
and $S_{k_j+l}=\sum_iR_{i,k_j+l}-1$ if $l<M_j$, $S_{k_j+l}=0$ if $l=M_j$. All these are integers. We check the
equations at an index $k=k_j+l$. \eqref{eq:D-cd1}: $\mu$ and $E_i$ are bits; $R_i\ge0$, and $S_k\ge0$ because for
$l<M_j$ some $i$ has $v_i(j)=M_j$, so that $\sum_iR_{i,k}\ge M_j-l\ge1$; by Lagrange's four-square
theorem~\cite[Theorem~369]{HardyWright} there are integer witnesses. \eqref{eq:D-cd2}: only at $l=0$, where
$R_i=v_i(j)=V_i$ and $P_e(v(j))=0$. \eqref{eq:D-cd3}: $E_i=0$ only where $R_i=0$. \eqref{eq:D-cd4}: relevant when
$k+1$ is a countdown index, that is for $l<M_j$; then $V$ is unchanged, and
$\max(v_i-l,0)-[v_i-l>0]=\max(v_i-l-1,0)$ in both cases $v_i-l\ge1$ and $v_i-l\le0$. \eqref{eq:D-cd5}: relevant for
$l=M_j$, where $R_{i,k}=\max(v_i(j)-M_j,0)=0$ and $A_{k+1}=d_{j+1}=B_k$. \eqref{eq:D-cd6}: relevant for $l<M_j$, by
the choice of $S$. So the sequences form a solution in $\ZZ^\NN$.
\end{proof}

\begin{remark}\label{r:D-cdform}
The proof shows slightly more, which is the form used in Section~\ref{s:witt}. The system $\mathcal S_e$ uses
only the constants $0,1$; it can be computably replaced by an equivalent flat system (Section~\ref{ss:D-setting}),
and the two properties of Lemma~\ref{l:countdown} pass to the flat system, because its solutions in $A^\NN$ project
onto those of $\mathcal S_e$ in $A^\NN$ for every ring $A$, and the auxiliary unknowns of an integer solution are
integers. Soundness uses of the coefficient ring only that it is a subring of $\RR$, through the order and the
Archimedean property; completeness uses only that it contains $\ZZ$.
\end{remark}

\subsection{Real and rational sequences}\label{ss:D-R}

\begin{lemma}\label{l:D-pres}
\begin{enumerate}
\item If a ring $M$ has a $\Sig11$ presentation in which the set of codes, equality and the graphs of $+$,
$\cdot$, $0$, $1$ are arithmetical, then so have $(M^\NN;+,\cdot,0,1,\sigma)$ and $(M^\ZZ;+,\cdot,0,1,\sigma)$.
\item The field $\RR$ has such a presentation, and so has every computable ring, in particular $\ZZ$, $\QQ$ and the
field $\RR_{\mathrm{alg}}$ of real algebraic numbers.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix a computable bijection $\seq{k,n}$ of $\NN^2$ with $\NN$. A point $f$ of Baire space codes the sequence whose
$k$-th term is coded by $f_k=(n\mapsto f(\seq{k,n}))$. The set of codes is $\{f:\forall k\ f_k\text{ is a code}\}$,
equality is $\forall k\ (f_k=g_k\text{ in }M)$, the graph of addition is $\forall k\ \mathrm{Add}(f_k,g_k,h_k)$,
similarly for multiplication and the constants, and the graph of the shift is
$\forall k\ (f_{k+1}=g_k\text{ in }M)$. Each is a number quantifier in front of an arithmetical relation of
$f,g,h$, hence arithmetical. For $M^\ZZ$ use a computable bijection of $\ZZ\times\NN$ with $\NN$.

(2) For $\RR$, let $f$ be a code if every $f(j)$ codes a rational number $r_j$ and $|r_j-r_{j'}|\le2^{-j}$ for all
$j\le j'$; this is $\Pii01$. Then $x=\lim r_j$ exists and $|x-r_j|\le2^{-j}$. If $f,g,h$ code $x,y,z$, with
rationals $r_j,r'_j,r''_j$, then
\[
x=y\iff\forall j\ |r_j-r'_j|\le2^{1-j},\qquad x+y=z\iff\forall j\ |r_j+r'_j-r''_j|\le3\cdot2^{-j},
\]
\[
xy=z\iff\forall j\ |r_jr'_j-r''_j|\le(|r_0|+|r'_0|+3)\,2^{-j}.
\]
In each case ``$\Rightarrow$'' follows from the triangle inequality, using $|x|\le|r_0|+1$ and
$|r'_j|\le|r'_0|+1$ in the last one, and ``$\Leftarrow$'' because the difference of the two sides is then bounded by
a constant multiple of $2^{-j}$ for every $j$. The constants $0,1$ are coded by constant sequences. All these
relations are $\Pii01$. A computable ring is a ring structure on a decidable set of natural numbers with computable
operations; coding $n$ by the constant function $n$ gives a presentation with decidable relations. The field
$\RR_{\mathrm{alg}}$ is computable: an element is represented by an integer polynomial together with an isolating
interval with rational endpoints, equality is decided by gcd computations and Sturm sequences, and sums and
products are computed by resultants followed by root isolation.
\end{proof}

\begin{theorem}\label{t:seqR}
\begin{enumerate}
\item For every subring $A$ of $\RR$, in particular every subfield, $\HT(A^\NN,\sigma)$ and $\HT(A^\ZZ,\sigma)$ are
$\Sig11$-hard. The reduction $e\mapsto\mathcal S_e$ of Lemma~\ref{l:countdown} does not depend on $A$.
\item If $A$ has a presentation as in Lemma~\ref{l:D-pres}(1), then both problems are $\Sig11$-complete. This
applies to $A=\RR$, $\QQ$, $\RR_{\mathrm{alg}}$, $\ZZ$, and every computable subring of $\RR$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $T_e$ has an infinite path, $\mathcal S_e$ has a solution in $\ZZ^\NN\subseteq A^\NN$ by
Lemma~\ref{l:countdown}(2). If $\mathcal S_e$ has a solution in $A^\NN$, this is a solution in $\RR^\NN$, and $T_e$
has an infinite path by Lemma~\ref{l:countdown}(1). So $e\mapsto\mathcal S_e$ is a computable reduction of the
$\Sig11$-complete set $\IF$ to $\HT(A^\NN,\sigma)$. For $A^\ZZ$ compose with the reduction of
Proposition~\ref{p:D-twosided}(c).

(2) By Lemma~\ref{l:D-pres}(1) the structures $A^\NN$ and $A^\ZZ$ have $\Sig11$ presentations, and
Lemma~\ref{l:upper} gives the upper bound.
\end{proof}

\begin{remark}\label{r:D-Rcontext}
(1) Theorem~\ref{t:seqR} sharpens the undecidability theorem~\cite[Theorem~3.6]{PSW} to the exact level and extends
it from subfields to subrings; Lemma~\ref{l:countdown} is the gadget of Proposition~\ref{p:D-psw} with a phase
structure added. We did not find the $\Sig11$ statement in the literature. By Corollary~\ref{c:nothyp} the set of
systems unsolvable in real sequences is $\Pii11$-complete.

(2) The real case escapes the cap of Theorem~\ref{t:cap} because $\RR$ is neither compact nor $\aleph_1$-saturated;
Proposition~\ref{p:realgap} gives a system all of whose finite stages are solvable in $\RR$ but which has no
solution in $\RR^\NN$. The countdown exploits exactly this: in~(a) of the proof of Lemma~\ref{l:countdown} every
finite stage of a boundary-free countdown is solvable, but an infinite one is not.

(3) Let $R^*$ be an $\aleph_1$-saturated real closed field. By Tarski's theorem~\cite{Tarski51} it is elementarily
equivalent to $\RR$ and its theory is decidable, and Theorem~\ref{t:cap} gives $\HT(R^{*\NN},\sigma)\in\Pii01$;
Proposition~\ref{p:D-grid}(1) with $d=1$ gives the same for $R^{*\ZZ}$. By the proof of
Theorem~\ref{t:cap} and the transfer principle between real closed fields, $\HT(R^{*\NN},\sigma)$ is the set of
systems all of whose finite stages are solvable in $\RR$; by Proposition~\ref{p:realgap} it strictly contains
$\HT(\RR^\NN,\sigma)$. Here the countdown breaks down: a register holding an infinitely large element counts down
forever, so every $\mathcal S_e$ has a solution with no boundary. Whether $\HT(R^{*\NN},\sigma)$ is decidable or
$\Pii01$-hard we do not know.

(4) Over $\CC$ the four-squares condition is vacuous, every $\mathcal S_e$ is solvable, and the problem is in fact
decidable (Theorem~\ref{t:seqC}).
\end{remark}

\subsection{$p$-adic sequences}\label{ss:D-Zp}

Over $\Zp$ the cap of Theorem~\ref{t:cap} applies, and we show that it is attained: a $p$-adic integer has a
Diophantine digit structure, which can hold a two-sided Turing machine tape, and the shift advances the machine by
one step.

\begin{definition}\label{d:D-tm}
A \emph{machine} is a triple $M=(\mathsf S,\Gamma,\delta)$ with finite sets $\mathsf S$ of states and $\Gamma$ of
tape symbols and a partial map $\delta:\mathsf S\times\Gamma\rightharpoonup\mathsf S\times\Gamma\times\{-1,0,1\}$.
A \emph{configuration} is a pair $(s,t)\in\mathsf S\times\Gamma^\ZZ$; the head is at cell $0$. If
$\delta(s,t_0)=(s',b,d)$, let $u\in\Gamma^\ZZ$ agree with $t$ except that $u_0=b$; the successor of $(s,t)$ is
$(s',t')$ with $t'_i=u_{i+d}$, so that the new head cell is the old cell $d$. If $\delta(s,t_0)$ is undefined, the
configuration is halting. A configuration is \emph{immortal} if all its iterated successors are defined, and $M$ is
\emph{immortal} if it has an immortal configuration. $\Imm$ denotes the set of codes of immortal machines.
\end{definition}

Arbitrary, possibly infinite, tape contents are allowed. The usual models are special cases: a quintuple machine has
$d=\pm1$ throughout, and the machines of Kari and Ollinger~\cite{KariOllinger}, with move instructions
$(s,\pm1,t)$ and matching instructions $(s,a,t,b)$, are the cases $\delta(s,a)=(t,a,\pm1)$ for all $a$ and
$\delta(s,a)=(t,b,0)$. Two configurations that differ by a translation of the tape have conjugate orbits, so the
moving-tape convention used here and the moving-head convention have the same immortal machines.

\begin{lemma}\label{l:D-immupper}
$\Imm\in\Pii01$.
\end{lemma}

\begin{proof}
Let $H_n$ be the set of configurations from which $n$ successive steps are defined. Whether $(s,t)\in H_n$ depends
only on $s$ and $t_{-n},\dots,t_n$, since the head moves at most one cell per step, so ``$H_n\ne\emptyset$'' is
decidable uniformly in $M$ and $n$. If $M$ is immortal, every $H_n$ is nonempty. Conversely the sets $H_n$ are
closed in the compact space $\mathsf S\times\Gamma^\ZZ$ (product of discrete topologies), being finite unions of
cylinders, and decreasing; if all are nonempty their intersection is nonempty, and a configuration in the
intersection is immortal. So $M\in\Imm\iff\forall n\ H_n\ne\emptyset$.
\end{proof}

\begin{theorem}[Hooper]\label{t:D-hooper}
There is a computable map $e\mapsto M_e$ to machines such that $M_e$ is immortal if and only if the $e$-th Turing
machine does not halt on the empty input. Consequently $\Imm$ is $\Pii01$-complete.
\end{theorem}

Hooper~\cite{Hooper} proved that $\Imm$ is undecidable, for machines with a two-symbol alphabet and arbitrary
infinite tapes; Jeandel~\cite[Theorem~1]{Jeandel} restates the theorem in the present moving-tape convention. Hooper's
proof simulates a counter machine and replaces every unbounded search on the tape by a recursive call of the
simulation from its initial configuration, so that a configuration with garbage on the tape cannot run forever
unless the simulated machine does. Kari and Ollinger~\cite[Theorem~7]{KariOllinger} give a reversible version of the
construction, and the proof there states the reduction in exactly the form needed: for a given reversible
two-counter machine without periodic configurations and an initial state $s_0$ one effectively constructs a machine
that is mortal if and only if the counter machine halts from $(s_0,0,0)$. Since the halting problem of reversible
two-counter machines from $(s_0,0,0)$ is $\Sig01$-complete under computable many-one reductions by Morita's
simulation~\cite{Morita} (the additional requirement of no periodic configuration is arranged by an extra counter,
as explained in~\cite{KariOllinger}), the map of Theorem~\ref{t:D-hooper} exists. Together with
Lemma~\ref{l:D-immupper} this gives the $\Pii01$-completeness.

\medskip
\emph{The encoding.} Fix a machine $M=(\mathsf S,\Gamma,\delta)$ and a prime $p$. Choose $s\ge1$ with
$q:=p^s\ge|\Gamma|$ and an injection $\iota:\Gamma\to\{0,1,\dots,q-1\}$; we identify $\Gamma$ with its image
$D=\iota(\Gamma)\subseteq\ZZ$ and put $\pi_D(x)=\prod_{a\in D}(x-a)$. Every $y\in\Zp$ has a unique base-$q$ expansion
$y=\sum_{i\ge0}y_iq^i$ with digits $y_i\in\{0,\dots,q-1\}$, because $\{0,\dots,q-1\}$ is a set of representatives
of $\Zp/q\Zp$. A configuration $(s,t)$ with $t\in D^\ZZ$ is represented by the state $s$ and the two $p$-adic
integers
\begin{equation}\label{eq:D-LR}
R=\sum_{i\ge0}t_iq^i,\qquad L=\sum_{i\ge0}t_{-1-i}q^i ,
\end{equation}
which hold the head cell with everything to its right, and everything to its left.

For $(s,a)\in\operatorname{dom}\delta$ write $\delta(s,a)=(s'_{sa},b_{sa},d_{sa})$. The system $\mathcal T_M$ has the
unknown sequences $B_s$ $(s\in\mathsf S)$, $L,R,L',R',\lambda,\rho$ and $\beta_{s,a}$ $(s\in\mathsf S,a\in D)$, and the
following equations, where sums $\sum_{d}$ run over the pairs $(s,a)\in\operatorname{dom}\delta$ with $d_{sa}=d$:
\begin{align}
&B_s^2=B_s,\qquad B_sB_{s'}=0\ (s\ne s'),\qquad \textstyle\sum_{s\in\mathsf S}B_s=1, \label{eq:D-tm1}\\
&R=\rho+qR',\qquad L=\lambda+qL',\qquad \pi_D(\rho)=0,\qquad \pi_D(\lambda)=0, \label{eq:D-tm2}\\
&\beta_{s,a}^2=\beta_{s,a},\quad \beta_{s,a}\beta_{s,a'}=0\ (a\ne a'),\quad \textstyle\sum_{a\in D}\beta_{s,a}=B_s,
\quad \beta_{s,a}(\rho-a)=0, \label{eq:D-tm3}\\
&\beta_{s,a}=0\quad\text{for }(s,a)\notin\operatorname{dom}\delta, \label{eq:D-tm4}\\
&\sigma B_{s'}=\textstyle\sum\{\beta_{s,a}:(s,a)\in\operatorname{dom}\delta,\ s'_{sa}=s'\}\quad(s'\in\mathsf S),\label{eq:D-tm5}\\
&\sigma L=\textstyle\sum_{+1}\beta_{s,a}(b_{sa}+qL)+\sum_{0}\beta_{s,a}L+\sum_{-1}\beta_{s,a}L', \label{eq:D-tm6}\\
&\sigma R=\textstyle\sum_{+1}\beta_{s,a}R'+\sum_{0}\beta_{s,a}(b_{sa}+qR')+\sum_{-1}\beta_{s,a}(\lambda+qb_{sa}+q^2R').
\label{eq:D-tm7}
\end{align}
It uses only $+,\cdot,\sigma$ and integer constants, and it is computable from $M$ and $p$. In a configuration,
$\rho$ is the symbol under the head and $\lambda$ the symbol to its left, and $\beta_{s,a}$ is the indicator of
``state $s$, head symbol $a$''.

\begin{lemma}\label{l:D-digits}
Let $(B_s,L,R,L',R',\lambda,\rho,\beta_{s,a})$ be elements of $\Zp$ satisfying~\eqref{eq:D-tm1}--\eqref{eq:D-tm4}.
Then there is exactly one $s_*\in\mathsf S$ with $B_{s_*}=1$, and $B_s=0$ otherwise; $\rho=R_0$ and $\lambda=L_0$ are
the lowest base-$q$ digits of $R$ and $L$ and lie in $D$; $R'=\sum_{i\ge0}R_{i+1}q^i$ and
$L'=\sum_{i\ge0}L_{i+1}q^i$; $\beta_{s,a}=1$ if $(s,a)=(s_*,\rho)$ and $\beta_{s,a}=0$ otherwise; and
$(s_*,\rho)\in\operatorname{dom}\delta$.
\end{lemma}

\begin{proof}
We use only that $\Zp$ is a domain. From $B_s^2=B_s$ we get $B_s\in\{0,1\}$; since $B_sB_{s'}=0$ for $s\ne s'$, at
most one $B_s$ equals $1$, and then $\sum_sB_s=1$ forces exactly one. From
$\pi_D(\rho)=0$ we get $\rho\in D\subseteq\{0,\dots,q-1\}$, and $R=\rho+qR'$ with $R'\in\Zp$ then says
$R\equiv\rho\pmod{q}$, so $\rho=R_0$ by uniqueness of the digit, and $R'=(R-R_0)/q=\sum_iR_{i+1}q^i$; likewise for
$L$. For each $s$ the elements $\beta_{s,a}\in\{0,1\}$ are pairwise orthogonal, so at most one is $1$ and their sum
is $0$ or $1$ according as none or one of them is $1$. For $s\ne s_*$ the sum is $B_s=0$, so all vanish. For
$s=s_*$ exactly one $\beta_{s_*,a}$ equals $1$, and $\beta_{s_*,a}(\rho-a)=0$ forces $a=\rho$ for it. Finally~\eqref{eq:D-tm4} with
$\beta_{s_*,\rho}=1$ gives $(s_*,\rho)\in\operatorname{dom}\delta$.
\end{proof}

\begin{theorem}\label{t:seqZp}
Let $p$ be a prime.
\begin{enumerate}
\item A finite system~\eqref{eq:D-diff} is solvable in $\Zp^\NN$ if and only if for all $K,n\in\NN$ there are
$\bar x_0,\dots,\bar x_{K+r}\in(\ZZ/p^n)^N$ with $\varphi_j(\bar x_k,\dots,\bar x_{k+r})\equiv0\pmod{p^n}$ for all
$j$ and all $k\le K$. Hence $\HT(\Zp^\NN,\sigma)\in\Pii01$.
\item For every machine $M$, the system $\mathcal T_M$ is solvable in $\Zp^\NN$ if and only if $M$ is immortal.
Hence the computable map $e\mapsto\mathcal T_{M_e}$ (with $M_e$ from Theorem~\ref{t:D-hooper}) reduces the
complement of the halting problem to $\HT(\Zp^\NN,\sigma)$.
\item $\HT(\Zp^\NN,\sigma)$ and $\HT(\Zp^\ZZ,\sigma)$ are equal and $\Pii01$-complete.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) ``Only if'' holds by reducing a solution modulo $p^n$. For ``if'', let $C_{K,n}$ be the set of
$x=(\bar x_k)_k\in(\Zp^N)^\NN$ with $\varphi_j(\bar x_k,\dots,\bar x_{k+r})\in p^n\Zp$ for all $j$ and $k\le K$. It
is nonempty: lift a solution modulo $p^n$ to $\Zp$ arbitrarily, which preserves the congruences because the
$\varphi_j$ have integer coefficients, and extend arbitrarily. It is closed, since it is defined by finitely many
conditions on finitely many coordinates, each the preimage of the closed set $p^n\Zp$ under a continuous map. The
sets $C_{K,n}$ decrease in both indices. The space $(\Zp^N)^\NN$ is compact by Tychonoff's theorem, so by the finite
intersection property there is $x\in\bigcap_{K,n}C_{K,n}$, and $\varphi_j(\bar x_k,\dots,\bar x_{k+r})\in
\bigcap_np^n\Zp=\{0\}$ for all $j$ and $k$. The condition in~(1) is a universal quantifier over $(K,n)$ in front of
a finite search, uniformly in the system, so $\HT(\Zp^\NN,\sigma)\in\Pii01$. Alternatively this follows from
Theorem~\ref{t:cap}, since $\Zp$ is compact and its existential theory is decidable: the elementary theory of $\Qp$
is decidable~\cite{AxKochen,Ershov}, and $\Zp$ is existentially definable in $\Qp$ (Remark~\ref{r:D-Qp}).

(2) Let $M$ be immortal, with an immortal configuration $\gamma_0$, and let $\gamma_k=(s_k,t^{(k)})$ be its orbit.
All symbols lie in $D$. At index $k$ put $B_s=[s=s_k]$, let $R,L$ be given by~\eqref{eq:D-LR} for $t^{(k)}$, put
$\rho=t^{(k)}_0$, $\lambda=t^{(k)}_{-1}$, $R'=(R-\rho)/q$, $L'=(L-\lambda)/q$, and $\beta_{s,a}=[(s,a)=(s_k,\rho)]$.
Equations~\eqref{eq:D-tm1}--\eqref{eq:D-tm3} hold by construction, \eqref{eq:D-tm4} because $\gamma_k$ is not
halting, and in~\eqref{eq:D-tm5}--\eqref{eq:D-tm7} only the term with $(s,a)=(s_k,\rho)$ survives. Write
$(s',b,d)=\delta(s_k,\rho)$. Then~\eqref{eq:D-tm5} says $s_{k+1}=s'$. For $d=+1$ the new tape has
$t^{(k+1)}_i=t^{(k)}_{i+1}$ for $i\ge0$, $t^{(k+1)}_{-1}=b$ and $t^{(k+1)}_{-1-i}=t^{(k)}_{-i}$ for $i\ge1$, so its
$R$ and $L$ are $R'$ and $b+qL$. For $d=0$ they are $b+qR'$ and $L$. For $d=-1$ the new tape has
$t^{(k+1)}_0=t^{(k)}_{-1}=\lambda$, $t^{(k+1)}_1=b$, $t^{(k+1)}_i=t^{(k)}_{i-1}$ for $i\ge2$ and
$t^{(k+1)}_{-1-i}=t^{(k)}_{-2-i}$ for $i\ge0$, so its $R$ and $L$ are $\lambda+qb+q^2R'$ and $L'$. These are the
right-hand sides of~\eqref{eq:D-tm6} and~\eqref{eq:D-tm7}, so we have a solution in $\Zp^\NN$.

Conversely let a solution be given. Apply Lemma~\ref{l:D-digits} at every index $k$, and let $s_k$ be the selected
state and $x^{(k)}\in\{0,\dots,q-1\}^\ZZ$ the digit tape with $x^{(k)}_i=(R_k)_i$ and $x^{(k)}_{-1-i}=(L_k)_i$ for
$i\ge0$. Extend $\delta$ to the alphabet $\{0,\dots,q-1\}$ by leaving it undefined on symbols outside $D$, and
call the resulting machine $\hat M$. By Lemma~\ref{l:D-digits} the pair $(s_k,x^{(k)}_0)$ lies in
$\operatorname{dom}\delta$, and by the computation in the first part, read backwards with the uniqueness of
base-$q$ expansions, equations~\eqref{eq:D-tm5}--\eqref{eq:D-tm7} say that $(s_{k+1},x^{(k+1)})$ is the
$\hat M$-successor of $(s_k,x^{(k)})$. So $(s_0,x^{(0)})$ is an immortal configuration of $\hat M$, whose head symbol
lies in $D$ at every step.

It remains to remove digits outside $D$. Let $h_0=0$ and $h_{k+1}=h_k+d_k$, where $d_k$ is the move made at step
$k$; in absolute coordinates the tape at time $k$ is $y^{(k)}_j=x^{(k)}_{j-h_k}$, and $y^{(k+1)}$ differs from
$y^{(k)}$ at most in cell $h_k$, which receives a symbol of $D$. Let $H=\{h_k:k\in\NN\}$ be the set of visited cells.
A cell $j\in H$ first visited at time $k$ has not been written before, so $y^{(0)}_j=y^{(k)}_j=x^{(k)}_0\in D$. Fix
$a_*\in D$ and let $z_j=y^{(0)}_j$ for $j\in H$ and $z_j=a_*$ for $j\notin H$. Run $M$ from $(s_0,z)$. By induction on
$k$ its tape at time $k$, in absolute coordinates, agrees with $y^{(k)}$ on $H$ and equals $a_*$ off $H$, its state
is $s_k$ and its head is at $h_k$: the step at time $k$ reads and writes only cell $h_k\in H$, where the two tapes
agree, and cells outside $H$ are never written by either run. So every step of $M$ from $(s_0,z)$ is defined, and
$M$ is immortal. The tape $z$ has all symbols in $D=\Gamma$.

(3) By Proposition~\ref{p:D-twosided}(a) below, a system is solvable in $\Zp^\ZZ$ if and only if it is solvable in
$\Zp^\NN$. The upper bound is (1). For the lower bound, every $\Pii01$ set many-one reduces to the complement of
the halting problem, which reduces to $\HT(\Zp^\NN,\sigma)$ by (2).
\end{proof}

\begin{remark}\label{r:D-Zpuse}
(1) For Section~\ref{s:witt} the relevant form is (2): the computable map $e\mapsto\mathcal T_{M_e}$, or its flat
version, takes values in finite systems over $(+,\cdot,\sigma)$ with integer constants, and is solvable in
$\Zp^\NN$ if and only if $e$ does not halt. The construction works for every prime $p$; the system depends on $p$ through $q=p^s$.

(2) Theorems~\ref{t:seqZp} and~\ref{t:seqC} show that the cap of Theorem~\ref{t:cap} is sharp in both directions:
$\Zp$ and $\CC$ both satisfy its hypotheses, yet one sequence ring is $\Pii01$-complete and the other decidable. The
difference is the Diophantine digit structure of $\Zp$. The proof of (1) did not use the decidability of the
existential theory of $\Zp$, only compactness and the finiteness of $\ZZ/p^n$. It therefore applies to
$\FF_p[[t]]^\NN$ with $t$ named as a constant: there the problem is in $\Pii01$, and the proof of (2) applies
verbatim with $q=t^s$, $p^s\ge|\Gamma|$, digits the polynomials over $\FF_p$ of degree $<s$ (all expressible from
$t$ and integer constants), and $\pi_D(x)=\prod_{a\in D}(x-a)$. So $\HT(\FF_p[[t]]^\NN;+,\cdot,0,1,t,\sigma)$ is
$\Pii01$-complete; Lemma~\ref{l:D-digits} was proved for an arbitrary domain, so it applies in characteristic $p$.
\end{remark}

\begin{remark}\label{r:D-Qp}
The level of $\HT(\Qp^\NN,\sigma)$ is open; we can only place it between $\Pii01$ and $\Sig11$. The membership
$x\in\Zp$ is Diophantine in $\Qp$: for odd $p$, $x\in\Zp$ iff $\exists y\ y^2=1+px^2$, and for $p=2$, $x\in\ZZ_2$
iff $\exists y\ y^2=1+8x^2$. Indeed for $x\in\Zp$ the right-hand side is $\equiv1\pmod p$, respectively
$\pmod 8$, hence a square by Hensel's lemma; for $x\notin\Zp$ with $p$ odd, or with $p=2$ and $v_2(x)\le-2$, the
right-hand side has odd valuation; and for $p=2$, $v_2(x)=-1$ it is $\equiv3\pmod4$. Imposing this on every unknown,
coordinatewise, reduces $\HT(\Zp^\NN,\sigma)$ to $\HT(\Qp^\NN,\sigma)$, which is therefore $\Pii01$-hard. The
problem is in $\Sig11$ by Lemmas~\ref{l:D-pres}(1) and~\ref{l:upper}, because $\Qp$ has a presentation with
arithmetical relations: let the codes be the $\alpha\in\NN^\NN$ with $\alpha(i)<p$ for all $i\ge1$, put
$\nu(\alpha)=p^{-\alpha(0)}X_\alpha$ with $X_\alpha=\sum_{i\ge0}\alpha(i+1)p^i\in\Zp$, and let
$x_j(\alpha)=\sum_{i<j}\alpha(i+1)p^i\in\NN$, so that $X_\alpha\equiv x_j(\alpha)\pmod{p^j}$. With $n=\alpha(0)$,
$n'=\beta(0)$, $n''=\gamma(0)$, one has $\nu\alpha+\nu\beta=\nu\gamma$ if and only if
$p^{n'+n''}x_j(\alpha)+p^{n+n''}x_j(\beta)-p^{n+n'}x_j(\gamma)\equiv0\pmod{p^j}$ for all $j$, because the left-hand
side is congruent modulo $p^j$ to $p^{n+n'+n''}(\nu\alpha+\nu\beta-\nu\gamma)\in\Zp$ and $\bigcap_jp^j\Zp=0$;
likewise $\nu\alpha\cdot\nu\beta=\nu\gamma$ if and only if $p^{n''}x_j(\alpha)x_j(\beta)\equiv
p^{n+n'}x_j(\gamma)\pmod{p^j}$ for all $j$, $\nu\alpha=\nu\gamma$ if and only if $p^{n''}x_j(\alpha)\equiv p^{n}x_j(\gamma)\pmod{p^j}$ for all $j$ (the
addition condition with $\beta$ the zero sequence), and the constants
$0,1$ are coded by $(0,0,0,\dots)$ and $(0,1,0,0,\dots)$. All these relations are $\Pii01$. The cap does not apply: the system
\[
p\,\sigma X=X,\qquad XY=1,\qquad Z^2=1+pX^2\quad(\text{for }p=2:\ Z^2=1+8X^2)
\]
has, for every $K$, a solution of its first $K$ stages ($X_k=p^{K+1-k}$), but no solution in $\Qp^\NN$, since a
solution has $X_k=p^{-k}X_0\in\Zp$ for all $k$, hence $X_0=0$, against $X_0Y_0=1$. So the tape gives the lower bound $\Pii01$, while compactness,
which gives the upper bound for $\Zp$, fails, and the countdown, which needs an ordering, is not available.
\end{remark}

\subsection{Algebraically closed and finite coefficients}\label{ss:D-C}

\begin{theorem}[{Ovchinnikov, Pogudin, Scanlon~\cite{OPS}}]\label{t:seqC}
Let $K$ be an algebraically closed field. Then $\HT(K^\NN,\sigma)=\HT(K^\ZZ,\sigma)$, this set depends only on the
characteristic of $K$, and it is decidable. In particular $\HT(\CC^\NN,\sigma)$ is decidable.
\end{theorem}

\begin{proof}
We quote the results of~\cite{OPS} in the numbering of arXiv:1712.01412v3. Regard $K$ as a difference field with
the identity automorphism; it is inversive, and $K^\NN$, $K^\ZZ$ are the sequence rings with the shift. For a finite
system $F$ of difference polynomials, \cite[Theorem~7.1]{OPS} states that for every algebraically closed inversive
difference field $K$, without restriction on the cardinality, the following are equivalent: $F$ has a solution in
$K^\ZZ$; $F$ has a solution in $K^\NN$; $F$ has finite partial solutions of every length in $K$; $F$ has a solution
in some difference $K$-algebra, that is, in a difference ring containing $K$. By~\cite[Theorem~3.1]{OPS},
applied with $k=K$, the last condition holds if and
only if the finite polynomial system $\{\sigma^i(F):0\le i<B(d,D)\}$ is consistent, where $d$ and $D$ are the
dimension and degree of the affine variety defined by $F$ in the affine space of the $H$ unknowns and transforms
occurring in $F$, and $B(d,D)$ is the explicit function defined before~\cite[Theorem~3.1]{OPS}: $B(0,D)=D+1$,
$B(1,D)=\tfrac16D^3+\tfrac12D^2+\tfrac43D+1$, $B(d,D)=B(d-1,D)+D^{B(d-1,D)}$ for $d>1$. (For $K=\CC$ this combination is
also~\cite[Corollary~3.2]{OPS} together with~\cite[Theorem~7.1]{OPS}.)

For a system with integer coefficients, consistency over $K$ means by Hilbert's Nullstellensatz that $1$ is not in
the ideal generated by the polynomials in $K[\text{variables}]$, and this holds if and only if it holds over the
prime field of $K$, because the membership of $1$ is the solvability of a linear system with coefficients in the
prime field, for each bound on the degrees of the cofactors. So the answer depends only on $\operatorname{char}K$.
It is decidable: $H$ is computed from the orders of $F$, $d\le H$ because the variety lies in affine $H$-space, and
$D\le\delta^{H+1}$, where $\delta\ge1$ bounds the degrees of the equations of $F$, since $D$ is at most the product of
the degrees of the $H+1$ equations of highest degree~\cite[Remark~3.6, with no $x$-variables]{OPS}; $B$ is
increasing in both arguments (for $d\ge1$, $B(d,D)\ge B(d-1,D)+1$, and every clause is increasing in $D$); the
consistency of more transforms implies that of fewer, and a solution makes all transforms consistent. So one may use
any computable upper bound for $B(d,D)$ in the criterion, and test consistency with a Gr\"obner basis over $\QQ$ or
$\FF_p$.
\end{proof}

\begin{remark}\label{r:D-Csat}
The cap alone gives less. $\CC$ satisfies hypothesis~(c) of Theorem~\ref{t:cap} and $\HT(\CC)$ is decidable
(Corollary~\ref{c:A-capinst}(i)), so Theorem~\ref{t:cap} gives $\HT(\CC^\NN,\sigma)\in\Pii01$; that argument is the
equivalence ``solution in $K^\NN$ iff finite partial solutions of every length'' of~\cite[Theorem~7.1]{OPS}.
Decidability needs the effective bound $B(d,D)$, which is the main content of~\cite{OPS}. The full first-order
theory of $\CC^\NN$ as a difference ring is undecidable, by a theorem of Hrushovski and Point cited in the
introduction of~\cite{OPS}; only the positive-existential fragment is decidable. Nor does decidability survive a
second shift: Pogudin, Scanlon and Wibmer~\cite[Proposition~3.9]{PSW} proved that solvability over $k^{\NN^2}$ and
$k^{\ZZ^2}$ with two commuting shifts is undecidable for every field $k$ of characteristic $0$. Proposition~\ref{p:D-grid}
below determines the level for $\CC$.
\end{remark}

For $d\ge1$ let $I$ be $\NN^d$ or $\ZZ^d$, with unit vectors $\epsilon_1,\dots,\epsilon_d$. For a ring $A$ the ring
$A^I$ carries coordinatewise operations, the diagonal integer constants and the $d$ commuting shifts
$(\sigma_jx)_i=x_{i+\epsilon_j}$; we write $\HT(A^I;\sigma_1,\dots,\sigma_d)$ for its Hilbert tenth problem. A finite
set $\tau$ of \emph{Wang tiles} is a finite set together with relations $H_1,\dots,H_d\subseteq\tau\times\tau$
(the admissible neighbours in direction $j$); a \emph{tiling} of $I$ is a map $f\colon I\to\tau$ with
$(f(i),f(i+\epsilon_j))\in H_j$ for all $i\in I$ and all $j$. For $d=2$ this is the classical domino problem.

\begin{proposition}\label{p:D-grid}
Let $d\ge1$ and $I\in\{\NN^d,\ZZ^d\}$.
\begin{enumerate}
\item Let $A$ be a ring with $\HT(A)\in\Pii01$ which satisfies one of the hypotheses (a), (b), (c) of
Theorem~\ref{t:cap}. Then a system over $(A^I;\sigma_1,\dots,\sigma_d)$ is solvable if and only if all its finite
stages, defined in the proof, are solvable in $A$, and $\HT(A^I;\sigma_1,\dots,\sigma_d)\in\Pii01$. This applies to
$A=\CC$, to $A=\Zp$, and to every $\aleph_1$-saturated real closed field.
\item For every field $k$ there is a computable map $\tau\mapsto\mathcal D_\tau$ from finite sets of Wang tiles to
systems over $(+,\cdot,\sigma_1,\dots,\sigma_d,0,1)$ such that $\mathcal D_\tau$ is solvable in $k^I$ if and only if
$\tau$ tiles $I$.
\item $\HT(\CC^{\NN^2};\sigma_1,\sigma_2)$ and $\HT(\CC^{\ZZ^2};\sigma_1,\sigma_2)$ are $\Pii01$-complete.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) \emph{Window form.} Since every $\sigma_j$ is a ring endomorphism fixing the constants, by induction on terms
every term $t$ has a computable $r_t\in\NN$ and an $L_A$-term $t^\natural$ in the variables $\bar x_w$,
$w\in\{0,\dots,r_t\}^d$, with $t(X)_i=t^\natural\bigl((X_{i+w})_w\bigr)$ for all $X$ and all $i\in I$; for $\sigma_jt$
one shifts the variables of $t^\natural$ by $\epsilon_j$, and the other cases are as in Lemma~\ref{l:A-window}.
Letting $r$ be the maximum over the terms of $\Phi$, one obtains an $L_A$-system $\varphi$ in the variables $\bar
x_w$, $w\in W=\{0,\dots,r\}^d$, with $A^I\models\Phi(X)$ if and only if $A\models\varphi((X_{i+w})_{w\in W})$ for every
$i\in I$. For $K\in\NN$ let $I_K=I\cap[-K,K]^d$ and $V_K=I_K+W$, both finite, and let the \emph{stage} $\chi_K$ be
the $L_A$-system $\bigcup_{i\in I_K}\varphi((\bar x_{i+w})_{w\in W})$ in the variables $\bar x_v$, $v\in V_K$. It is
computable from $(\Phi,K)$, and $I_K\subseteq I_{K'}$, $V_K\subseteq V_{K'}$ for $K\le K'$. A solution of $\Phi$
restricts to a solution of every stage. Conversely assume that every stage is solvable.

Let $m$ be the number of unknowns of $\Phi$, so that each $\bar x_v$ is an $m$-tuple.
Under (a), let $C_K\subseteq(A^m)^I$ be the set of $\xi$ satisfying the equations of $\chi_K$. As in the proof of
Theorem~\ref{t:cap}(a), $C_K$ is closed and nonempty, and $C_0\supseteq C_1\supseteq\cdots$; a point of
$\bigcap_KC_K$, which exists by Tychonoff's theorem, solves $\Phi$, since every $i\in I$ lies in some $I_K$.

Under (c), choose for each $K$ some $\xi^{(K)}\in(A^m)^I$ whose restriction to $V_K$ solves $\chi_K$, and let
$\Xi_i\in B^m$, $B=A^\NN/\mathcal F$, be the class of $(\xi^{(K)}_i)_{K\in\NN}$. For fixed $i\in I$ the equations
$\varphi((\Xi_{i+w})_w)$ hold coordinatewise at every $K$ with $i\in I_K$, that is, for all but finitely many $K$,
hence in $B$. Applying the isomorphism $B\to A$ gives a solution of $\Phi$.

Under (b), fix an enumeration $I=\{p_0,p_1,\dots\}$ without repetitions. For $n\ge-1$ and $K\in\NN$ let
$\gamma_{n,K}(\bar x_{p_0},\dots,\bar x_{p_n})$ be the Diophantine formula obtained from $\chi_K$ by existentially
quantifying the variables $\bar x_v$ with $v\in V_K\setminus\{p_0,\dots,p_n\}$ (variables $\bar x_{p_l}$ with
$p_l\notin V_K$ occur in it as dummy variables). Then $\gamma_{n,K'}$ implies $\gamma_{n,K}$ for $K\le K'$. Exactly as
in the proof of Theorem~\ref{t:cap}(b) one constructs $\bar a_{p_0},\bar a_{p_1},\dots\in A^m$ with
$A\models\gamma_{n,K}(\bar a_{p_0},\dots,\bar a_{p_n})$ for all $n\ge-1$ and all $K$: the case $n=-1$ is the
hypothesis; given the case $n$, the set $\{\gamma_{n+1,K}(\bar a_{p_0},\dots,\bar a_{p_n},\bar x_{p_{n+1}}):K\in\NN\}$
is finitely satisfiable, because a finite subset is implied by the formula with the largest $K$, and that formula is
satisfied by the witness for $\bar x_{p_{n+1}}$ of $\gamma_{n,K}(\bar a_{p_0},\dots,\bar a_{p_n})$ (or by any element
if $p_{n+1}\notin V_K$); positive $\aleph_0$-saturation realizes it. Given $i\in I$, choose $n$ with
$i+W\subseteq\{p_0,\dots,p_n\}$ and $K$ with $i\in I_K$; then $\gamma_{n,K}(\bar a_{p_0},\dots,\bar a_{p_n})$ contains
the conjunct $\varphi((\bar a_{i+w})_w)$ with all variables instantiated. So $X_i=\bar a_i$ solves $\Phi$.

If $\HT(A)=\{\Psi:\forall n\,R(\Psi,n)\}$ with $R$ computable, then $\Phi$ is solvable if and only if
$\forall K\forall n\,R(\chi_K,n)$, which is $\Pii01$. The ring $\CC$ satisfies (c) and $\HT(\CC)$ is decidable, and
$\Zp$ satisfies (a) with $\HT(\Zp)\in\Pii01$ (Corollary~\ref{c:A-capinst}). An $\aleph_1$-saturated real closed
field satisfies (b), and its Hilbert tenth problem equals $\HT(\RR)$ by Tarski's theorem~\cite{Tarski51}, so it is
decidable.

(2) The unknowns of $\mathcal D_\tau$ are $x_t$, $t\in\tau$, and its equations are
\begin{gather*}
x_t^2=x_t,\qquad x_tx_{t'}=0\ (t\ne t'),\qquad \textstyle\sum_{t\in\tau}x_t=1,\\
x_t\cdot\sigma_jx_{t'}=0\ \ ((t,t')\notin H_j,\ 1\le j\le d).
\end{gather*}
In a solution in $k^I$, at each $i\in I$ every $x_t(i)$ lies in $\{0,1\}$ because $k$ is a field, at most one is $1$
by orthogonality, and the sum condition forces exactly one; let $f(i)$ be that $t$. If $(f(i),f(i+\epsilon_j))\notin
H_j$, the last equation at $i$ for $(t,t')=(f(i),f(i+\epsilon_j))$ reads $1\cdot1=0$, which is false. So $f$ is a
tiling. Conversely a tiling $f$ gives the solution $x_t(i)=[f(i)=t]$.

(3) For $d=2$, $\tau$ tiles $\NN^2$ if and only if it tiles $\ZZ^2$. A tiling of $\ZZ^2$ restricts to $\NN^2$.
Conversely, a tiling of $\NN^2$, restricted to $[0,2n]^2$ and translated, tiles $[-n,n]^2$ for every $n$; the
tilings of the finite squares $[-n,n]^2$ form a finitely branching tree under restriction, which is infinite, so by
K\"onig's lemma it has an infinite branch, and the union of a branch is a tiling of $\ZZ^2$. By Berger's
theorem~\cite{Berger} there is a computable map sending each Turing machine to a finite set of Wang tiles that tiles
the plane if and only if the machine does not halt on the empty tape. Composing with (2) for $k=\CC$ reduces the
complement of the halting problem, which is $\Pii01$-complete, to both problems. The upper bound is (1).
\end{proof}

For finite coefficient rings the problem is decidable: for $\FF_q$ this is Proposition~\ref{p:finite}, whose proof
applies to every finite ring, and by Proposition~\ref{p:D-twosided}(a) the two-sided problem is the same set.

\subsection{Two-sided sequences}\label{ss:D-twosided}

\begin{proposition}\label{p:D-twosided}
Let $A$ be a commutative ring. A solution of a system in $A^\ZZ$ restricts to a solution in $A^\NN$. Moreover:
\begin{enumerate}
\item[(a)] if $A$ is a compact Hausdorff topological ring (for instance a finite ring, $\Zp$ or
$\FF_p[[t]]$), then $\HT(A^\NN,\sigma)=\HT(A^\ZZ,\sigma)$;
\item[(b)] if $A$ is an algebraically closed field, the same equality holds;
\item[(c)] there is a computable map $\mathcal S\mapsto\mathcal S^\pm$ such that for every subring $A\subseteq\RR$,
$\mathcal S$ is solvable in $A^\NN$ if and only if $\mathcal S^\pm$ is solvable in $A^\ZZ$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first statement holds because the equations~\eqref{eq:D-diff} at indices $k\ge0$ only involve coordinates
$\ge0$.

(a) Let $x=(\bar x_k)_{k\in\NN}$ solve~\eqref{eq:D-diff} in $A^\NN$. For $n\in\NN$ define $y^{(n)}\in(A^N)^\ZZ$ by
$y^{(n)}_k=\bar x_{k+n}$ for $k\ge-n$ and $y^{(n)}_k=\bar x_0$ for $k<-n$. The space $(A^N)^\ZZ$ is compact, so the
sequence $(y^{(n)})$ has a cluster point $y$. For fixed $j$ and $k$ the set of $z$ with
$\varphi_j(z_k,\dots,z_{k+r})=0$ is closed, since $\varphi_j$ is continuous and $A$ is Hausdorff, and it contains
$y^{(n)}$ for all $n\ge-k$. Hence it contains $y$, and $y$ solves the system in $A^\ZZ$.

(b) This is part of~\cite[Theorem~7.1]{OPS}, quoted in the proof of Theorem~\ref{t:seqC}.

(c) Let $\mathcal S$ consist of the equations $\varphi_j=0$ as in~\eqref{eq:D-diff}. The system $\mathcal S^\pm$ has
the unknowns of $\mathcal S$, two new unknowns $\beta,G$, the witnesses of $\mathrm{pos}(G)$, and the equations
\begin{gather*}
\beta(\beta-1)=0,\qquad \beta(1-\sigma\beta)=0,\qquad (1-\beta)(\sigma G-G+1)=0,\\
\mathrm{pos}(G),\qquad \beta\,\varphi_j=0\quad(j\le s).
\end{gather*}
Suppose $\mathcal S^\pm$ has a solution in $A^\ZZ$. Then $\beta_k\in\{0,1\}$, $\beta_k=1$ implies $\beta_{k+1}=1$,
and $G_k\ge0$. If $\beta_k=0$ for all $k\ge0$, then $G_k=G_0-k$ for all $k\ge0$, which is negative for $k>G_0$ by
the Archimedean property; so there is $k_1\ge0$ with $\beta_k=1$ for all $k\ge k_1$. Then $\varphi_j$ vanishes at
every index $k\ge k_1$, and $(\bar x_{k_1+k})_{k\in\NN}$ solves $\mathcal S$ in $A^\NN$. Conversely, given a solution
$(\bar x_k)_{k\in\NN}$ of $\mathcal S$ in $A^\NN$, put $\bar x_k=0$ for $k<0$, $\beta_k=[k\ge0]$ and
$G_k=\max(-k,0)$, with integer four-square witnesses. For $k<0$ we have $G_{k+1}=G_k-1$, and the equations
$\beta\varphi_j=0$ hold trivially; for $k\ge0$ they hold because $\bar x$ solves $\mathcal S$. All new values are
integers, so this is a solution in $A^\ZZ$.
\end{proof}

Consequently every level determined in this section is the same for one-sided and two-sided sequences: for $\ZZ$,
$\RR$, $\QQ$ and the other subrings of $\RR$ by (c) and the upper bounds of Lemma~\ref{l:D-pres}, for $\Zp$ and
finite rings by (a), and for algebraically closed fields by (b).

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{4.6cm}p{3.6cm}p{3.6cm}}
coefficient ring $A$ & level of $\HT(A^\NN,\sigma)$ and of $\HT(A^\ZZ,\sigma)$ & reference\\\hline
any $A$, without $\sigma$ & that of $\HT(A)$ & Lemma~\ref{l:D-noshift}\\
$\FF_q$, any finite ring & decidable & Proposition~\ref{p:finite}\\
algebraically closed field & decidable & Theorem~\ref{t:seqC}, \cite{OPS}\\
$\Zp$; $\FF_p[[t]]$ with $t$ & $\Pii01$-complete & Theorem~\ref{t:seqZp}, Remark~\ref{r:D-Zpuse}\\
$\Qp$ & between $\Pii01$ and $\Sig11$ & Remark~\ref{r:D-Qp}\\
$\aleph_1$-saturated real closed field & in $\Pii01$; lower bound open & Remark~\ref{r:D-Rcontext}\\
$\RR$, $\QQ$, $\RR_{\mathrm{alg}}$, computable subrings of $\RR$ & $\Sig11$-complete & Theorem~\ref{t:seqR}\\
any subring of $\RR$ & $\Sig11$-hard & Theorem~\ref{t:seqR}\\
$\ZZ$ & $\Sig11$-complete & Theorem~\ref{t:seqZ}
\end{tabular}
\caption{Diophantine problems of sequence rings with the shift.}\label{tab:D-summary}
\end{table}

\section{Witt vectors}\label{s:witt}
In this section the ring of infinite objects is a ring of Witt vectors over $\ZZ$ or over $\Zp$, in the language of rings
expanded by some of the Frobenius operators $F_m$ and Verschiebung operators $V_m$. Over $\ZZ$ these rings are
subrings of $\ZZ^{\NN_{\ge1}}$ cut out by congruences, and $F_m$ acts on them as a shift of indices, so they are
natural candidates for the sequence-coding principle of Section~\ref{s:principle}. We prove the following.
In the pure ring language nothing new happens: $\HT(\Wbig(\ZZ))=\HT(\ZZ)$ and $\HT(\Wbig(\Zp))=\HT(\Zp)$
(Proposition~\ref{p:wittring}). A single Verschiebung $V_p$, $p$ prime, makes the problem over $\Wbig(\ZZ)$
$\Sig11$-complete, by a direct coding of a path through a tree into the congruences between ghost coordinates
(Theorem~\ref{t:wittV}). A single Frobenius $F_m$, for any $m\ge2$, also makes it $\Sig11$-complete
(Theorem~\ref{t:wittF}); here no Verschiebung is available, the natural scaling constant is not
positive-existentially definable (Proposition~\ref{p:wittobs}), and we replace it by an unknown eigenvector whose
coordinates are certified to be nonzero, read off a rational sequence from ratios, and conclude with the four-squares
countdown of Lemma~\ref{l:countdown}. Consequently every language $(+,\cdot,0,1)\cup\Phi$ with
$\Phi\subseteq\{F_m,V_m:m\ge1\}$ gives a $\Sig11$-complete problem over $\Wbig(\ZZ)$ as soon as $\Phi$ contains an
operator with index $m\ge2$, and the same holds for the $\lambda$-ring $\Wbig(\ZZ)$ with its Adams operations
(Corollaries~\ref{c:E-all} and~\ref{c:E-adams}). Over $\Zp$ the picture changes: $\Wbig(\Zp)$ is compact, every such
problem is in $\Pii01$, and with $V_p$ in the language it is $\Pii01$-complete (Theorem~\ref{t:wittZp}).

Everything is done in ghost coordinates. The only input from the theory of Witt vectors is the description of the
image of the ghost map (Dwork's lemma), which we prove in full (Lemma~\ref{l:dwork}).

Throughout, $\NN=\{0,1,2,\dots\}$, $\NN_{\ge1}=\{1,2,3,\dots\}$, $v_\ell$ is the $\ell$-adic valuation, and for
integers $m,n\ge1$ we write $[m\mid n]$ for $1$ if $m$ divides $n$ and $0$ otherwise. All rings are commutative with
$1$. The coefficient ring $A$ is always $\ZZ$ or $\Zp$ for a prime $p$; both are torsion-free.

\subsection{Big and $p$-typical Witt vectors}\label{ss:E-background}

Let $A$ be a ring. The ring of \emph{big Witt vectors} $\Wbig(A)$ has underlying set $A^{\NN_{\ge1}}$; an element is
written $x=(x_n)_{n\ge1}$ (the \emph{Witt coordinates}). The \emph{ghost map} is
\begin{equation}\label{eq:E-ghost}
  \gh:\Wbig(A)\to A^{\NN_{\ge1}},\qquad \gh_n(x)=\sum_{d\mid n} d\,x_d^{\,n/d},
\end{equation}
where $A^{\NN_{\ge1}}$ carries the coordinatewise ring structure. There is a unique ring structure on $\Wbig(A)$,
functorial in $A$, for which $\gh$ is a natural ring homomorphism \cite[Prop.~1.2]{Hesselholt}. The ring of
\emph{$p$-typical Witt vectors} $\Wp(A)$ is the ring of Witt vectors for the truncation set $\{1,p,p^2,\dots\}$ in the
sense of \cite[\S1]{Hesselholt}. We index it by $k\in\NN$ (the index $k$ corresponds to $p^k$): its elements are
sequences $x=(x_k)_{k\ge0}$ and its ghost map is
\begin{equation}\label{eq:E-ghostp}
  \gh:\Wp(A)\to A^{\NN},\qquad \gh_k(x)=\sum_{i=0}^{k}p^i x_i^{\,p^{k-i}} .
\end{equation}
For $m\ge1$ there are natural maps $F_m,V_m:\Wbig(A)\to\Wbig(A)$, the $m$-th \emph{Frobenius} and \emph{Verschiebung}:
$F_m$ is a ring homomorphism, $V_m$ is additive, and they are characterised by their effect on ghost coordinates
\cite[Lemmas~1.3 and 1.4]{Hesselholt}:
\begin{equation}\label{eq:E-FV}
  \gh_n(F_m x)=\gh_{mn}(x),\qquad \gh_n(V_m x)=[m\mid n]\, m\,\gh_{n/m}(x)\qquad(n\ge1).
\end{equation}
On $\Wp(A)$ the operators $F=F_p$ and $V=V_p$ act by
\begin{equation}\label{eq:E-FVp}
  \gh_k(Fx)=\gh_{k+1}(x),\qquad \gh_0(Vx)=0,\quad \gh_k(Vx)=p\,\gh_{k-1}(x)\ (k\ge1).
\end{equation}
Since $\gh$ is a ring homomorphism, the integer $c\in\ZZ$ (that is, $c\cdot1$) has ghost coordinates
$(c,c,c,\dots)$ in both rings.

We need two elementary congruences.

\begin{lemma}\label{l:E-power}
Let $A\in\{\ZZ,\Zp\}$ and let $\ell$ be a prime.
\begin{enumerate}
\item $\alpha^\ell\equiv\alpha\pmod{\ell A}$ for every $\alpha\in A$.
\item If $\alpha,\beta\in A$, $j\ge1$ and $\alpha\equiv\beta\pmod{\ell^jA}$, then
$\alpha^e\equiv\beta^e\pmod{\ell^{\,j+v_\ell(e)}A}$ for every integer $e\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $A=\ZZ$ this is Fermat's little theorem. For $A=\Zp$ and $\ell=p$ it follows from $\Zp/p\Zp\cong\FF_p$. For
$A=\Zp$ and $\ell\ne p$ the element $\ell$ is a unit, $\ell A=A$, and there is nothing to prove.

(2) First let $e=\ell$. Write $\alpha=\beta+\ell^j\gamma$. Then
$\alpha^\ell-\beta^\ell=\sum_{i=1}^{\ell}\binom{\ell}{i}\beta^{\ell-i}\ell^{ij}\gamma^i$. The term $i=1$ is divisible
by $\ell\cdot\ell^j$. For $2\le i\le\ell-1$ the binomial coefficient is divisible by $\ell$ and $ij\ge 2j\ge j$, so the
term is divisible by $\ell^{j+1}$. The term $i=\ell$ is divisible by $\ell^{\ell j}$ and $\ell j\ge2j\ge j+1$. Hence
$\alpha^\ell\equiv\beta^\ell\pmod{\ell^{j+1}A}$. By induction,
$\alpha^{\ell^s}\equiv\beta^{\ell^s}\pmod{\ell^{j+s}A}$ for every $s\ge0$. For general $e=\ell^se'$ with
$\ell\nmid e'$, the difference $\alpha^e-\beta^e=(\alpha^{\ell^s})^{e'}-(\beta^{\ell^s})^{e'}$ is divisible by
$\alpha^{\ell^s}-\beta^{\ell^s}$, hence by $\ell^{j+s}=\ell^{j+v_\ell(e)}$.
\end{proof}

\begin{lemma}[Dwork's lemma]\label{l:dwork}
Let $A\in\{\ZZ,\Zp\}$.
\begin{enumerate}
\item The ghost map $\gh:\Wbig(A)\to A^{\NN_{\ge1}}$ is injective, and its image is the set of sequences
$a=(a_n)_{n\ge1}$ such that for every $n\ge1$ and every prime $\ell\mid n$
\begin{equation}\label{eq:E-dwork}
  a_n\equiv a_{n/\ell}\pmod{\ell^{\,v_\ell(n)}A}.
\end{equation}
For $A=\Zp$ the conditions with $\ell\ne p$ are empty, since $\ell^{v_\ell(n)}\Zp=\Zp$; so the image is the set of
$a\in\Zp^{\NN_{\ge1}}$ with $a_n\equiv a_{n/p}\pmod{p^{v_p(n)}\Zp}$ whenever $p\mid n$.
\item The ghost map $\gh:\Wp(A)\to A^{\NN}$ is injective, and its image is the set of sequences $w=(w_k)_{k\ge0}$ with
\begin{equation}\label{eq:E-dworkp}
  w_k\equiv w_{k-1}\pmod{p^kA}\qquad(k\ge1).
\end{equation}
\end{enumerate}
\end{lemma}

This is the case $\varphi_\ell=\id$ of \cite[Lemma~1.1]{Hesselholt}; the identity of $\ZZ$ and of $\Zp$ lifts the
Frobenius modulo every prime by Lemma~\ref{l:E-power}(1). The same statement, in the equivalent form
$a_{n\ell}\equiv a_n\pmod{\ell^{v_\ell(n)+1}}$, is \cite[Lemma~9.93]{Hazewinkel}, where its history is traced back to
Dwork \cite{Dwork} and Dieudonn\'e; for $A=\ZZ$ it is equivalent to Dold's condition
$\sum_{d\mid n}\mu(n/d)a_d\equiv0\pmod n$ for all $n$ \cite[(9.95)]{Hazewinkel}. We give the proof, since the whole
section rests on it.

\begin{proof}
(1) Let $x\in\Wbig(A)$ be a vector of Witt coordinates, $n\ge1$, $\ell$ a prime dividing $n$, and $v=v_\ell(n)\ge1$.
We first show
\begin{equation}\label{eq:E-key}
  \sum_{d\mid n,\ d<n} d\,x_d^{\,n/d}\ \equiv\ \gh_{n/\ell}(x)\pmod{\ell^vA}.
\end{equation}
A divisor $d$ of $n$ either divides $n/\ell$ or satisfies $v_\ell(d)=v$; in the second case $\ell^v\mid d$, so the
term $d\,x_d^{n/d}$ is $\equiv0$. Every divisor of $n/\ell$ is $<n$. So the left side of \eqref{eq:E-key} minus
$\gh_{n/\ell}(x)$ is congruent to
$\sum_{d\mid n/\ell} d\,\big(x_d^{\,n/d}-x_d^{\,n/(\ell d)}\big)$. Fix $d\mid n/\ell$ and put $e=n/(\ell d)$, so
$n/d=\ell e$ and $v_\ell(e)=v-1-v_\ell(d)$. By Lemma~\ref{l:E-power}(1), $x_d^\ell\equiv x_d\pmod{\ell A}$, and by
Lemma~\ref{l:E-power}(2) with $j=1$,
$x_d^{\ell e}=(x_d^\ell)^e\equiv x_d^{\,e}\pmod{\ell^{1+v_\ell(e)}A}$, where $1+v_\ell(e)=v-v_\ell(d)$. Multiplying by
$d$, which is divisible by $\ell^{v_\ell(d)}$, gives $d(x_d^{\ell e}-x_d^e)\equiv0\pmod{\ell^vA}$. This proves
\eqref{eq:E-key}.

\emph{The image satisfies \eqref{eq:E-dwork}.} We have $\gh_n(x)=\sum_{d\mid n,\,d<n}d\,x_d^{n/d}+n\,x_n$, and
$\ell^v\mid n$. By \eqref{eq:E-key}, $\gh_n(x)\equiv\gh_{n/\ell}(x)\pmod{\ell^vA}$.

\emph{Every sequence satisfying \eqref{eq:E-dwork} is in the image, and the preimage is unique.} Let $a$ satisfy
\eqref{eq:E-dwork}. We construct $x_1,x_2,\dots$ by induction on $n$ such that $\gh_d(x)=a_d$ for all $d\le n$, and
show that each $x_n$ is forced; note that $\gh_d(x)$ only involves $x_{d'}$ for $d'\mid d$. For $n=1$ the condition
is $x_1=a_1$. Let $n>1$ and assume $x_d$ has been constructed for $d<n$ with $\gh_d(x)=a_d$. Put
$b=\sum_{d\mid n,\,d<n}d\,x_d^{n/d}$. The requirement $\gh_n(x)=a_n$ reads $n\,x_n=a_n-b$. For every prime
$\ell\mid n$, \eqref{eq:E-key} and \eqref{eq:E-dwork} give $b\equiv\gh_{n/\ell}(x)=a_{n/\ell}\equiv a_n\pmod{\ell^{v_\ell(n)}A}$.
So $a_n-b\in\ell^{v_\ell(n)}A$ for every prime $\ell\mid n$, and hence $a_n-b\in nA$: for $A=\ZZ$ by unique
factorisation, and for $A=\Zp$ because $nA=p^{v_p(n)}A$. Since $A$ is torsion-free, there is exactly one $x_n\in A$
with $n\,x_n=a_n-b$. This completes the induction. The uniqueness at every step shows that $\gh$ is injective.

(2) The argument is the same with only the prime $p$ and the indices $p^k$. For $x\in\Wp(A)$ and $k\ge1$,
$$\sum_{i=0}^{k-1}p^ix_i^{\,p^{k-i}}-\gh_{k-1}(x)=\sum_{i=0}^{k-1}p^i\big((x_i^{p})^{p^{k-1-i}}-x_i^{\,p^{k-1-i}}\big),$$
and by Lemma~\ref{l:E-power} each bracket is divisible by $p^{1+(k-1-i)}$, so each term by $p^k$. Hence
$\gh_k(x)=\sum_{i<k}p^ix_i^{p^{k-i}}+p^kx_k\equiv\gh_{k-1}(x)\pmod{p^kA}$. Conversely, given $w$ satisfying
\eqref{eq:E-dworkp}, put $x_0=w_0$ and, inductively, let $x_k$ be the unique element of $A$ with
$p^kx_k=w_k-\sum_{i<k}p^ix_i^{p^{k-i}}$; the right side is $\equiv w_k-w_{k-1}\equiv0\pmod{p^kA}$ by the computation
just made, and $x_k$ is unique since $A$ is torsion-free.
\end{proof}

\begin{definition}[ghost picture]\label{d:E-ghost}
For $A\in\{\ZZ,\Zp\}$ we identify $\Wbig(A)$ with the subring $\gh(\Wbig(A))\subseteq A^{\NN_{\ge1}}$ described by
\eqref{eq:E-dwork}, and $\Wp(A)$ with the subring $\gh(\Wp(A))\subseteq A^{\NN}$ described by \eqref{eq:E-dworkp}.
From now on an element of $\Wbig(A)$ is a sequence $a=(a_n)_{n\ge1}$ of ghost coordinates, ring operations are
coordinatewise, the integer $c$ is the constant sequence $(c,c,\dots)$, and
\begin{equation}\label{eq:E-FVghost}
  (F_ma)_n=a_{mn},\qquad (V_ma)_n=[m\mid n]\,m\,a_{n/m}.
\end{equation}
Likewise an element of $\Wp(A)$ is a sequence $w=(w_k)_{k\ge0}$ with $(Fw)_k=w_{k+1}$, $(Vw)_0=0$ and
$(Vw)_k=p\,w_{k-1}$ for $k\ge1$.
\end{definition}

By injectivity of $\gh$ this identification is an isomorphism of rings with operators. The following lemma checks
directly, in ghost coordinates, that the operators preserve the congruences; it is implied by the cited facts, but we
use the computations later.

\begin{lemma}\label{l:E-closed}
Let $A\in\{\ZZ,\Zp\}$. The set of sequences satisfying \eqref{eq:E-dwork} is a subring of $A^{\NN_{\ge1}}$ containing
all constant sequences with values in $A$ and stable under every $F_m$ and $V_m$ given by \eqref{eq:E-FVghost}. The
set of sequences satisfying \eqref{eq:E-dworkp} is a subring of $A^{\NN}$ containing the constant sequences and stable
under $F$ and $V$. Moreover, in ghost coordinates:
\begin{enumerate}
\item $F_1=V_1=\id$, $F_mF_{m'}=F_{mm'}$ and $V_mV_{m'}=V_{mm'}$;
\item $F_mV_m(a)=m\,a$;
\item $V_m(F_m(a)\cdot b)=a\cdot V_m(b)$ (projection formula);
\item $V_m(1)_n=m\,[m\mid n]$, and $V_m(Y)=V_m(1)\cdot X$ holds if and only if $Y=F_m(X)$.
\end{enumerate}
The same holds in $\Wp(A)$ with $F,V,p$ in place of $F_m,V_m,m$; in particular $V(Y)=V(1)\cdot X$ if and only if
$Y=F(X)$.
\end{lemma}

\begin{proof}
Closure under sums is clear. For products, $a_nb_n-a_{n/\ell}b_{n/\ell}=a_n(b_n-b_{n/\ell})+b_{n/\ell}(a_n-a_{n/\ell})$.
Constant sequences satisfy \eqref{eq:E-dwork} trivially. For $F_m$: if $\ell\mid n$ then
$(F_ma)_n-(F_ma)_{n/\ell}=a_{mn}-a_{mn/\ell}$ is divisible by $\ell^{v_\ell(mn)}$, hence by $\ell^{v_\ell(n)}$. For
$V_m$, let $\ell\mid n$ and compare $(V_ma)_n$ with $(V_ma)_{n/\ell}$. If $m\nmid n$ then $m\nmid n/\ell$ and both are
$0$. If $m\mid n/\ell$, the difference is $m(a_{n/m}-a_{n/(m\ell)})$, divisible by
$\ell^{v_\ell(m)}\ell^{v_\ell(n/m)}=\ell^{v_\ell(n)}$. If $m\mid n$ but $m\nmid n/\ell$, then
$v_\ell(m)>v_\ell(n)-1$, so $v_\ell(m)=v_\ell(n)$, and the difference $m\,a_{n/m}$ is divisible by
$\ell^{v_\ell(n)}$. The $p$-typical case is the special case of indices $p^k$: $(Fw)_k-(Fw)_{k-1}=w_{k+1}-w_k$ is
divisible by $p^{k+1}$; $(Vw)_1-(Vw)_0=pw_0$ and $(Vw)_k-(Vw)_{k-1}=p(w_{k-1}-w_{k-2})$ for $k\ge2$ are divisible by
$p^k$.

(1)--(3) are immediate from \eqref{eq:E-FVghost}: for instance
$(V_m(F_m(a)b))_n=[m\mid n]\,m\,a_{n}b_{n/m}=(a\cdot V_mb)_n$. For (4), $(V_mY)_n=[m\mid n]\,m\,y_{n/m}$ and
$(V_m(1)X)_n=[m\mid n]\,m\,x_n$. These agree for all $n$ if and only if $y_{n/m}=x_n$ for every $n$ divisible by $m$
($A$ is torsion-free), that is, $y_j=x_{mj}$ for all $j\ge1$, that is, $Y=F_mX$. In $\Wp(A)$:
$(VY)_k=p\,y_{k-1}$ and $(V(1)X)_k=p\,x_k$ for $k\ge1$, both vanish at $k=0$, and they agree iff $y_{k-1}=x_k$ for
all $k\ge1$.
\end{proof}

The big and the $p$-typical rings are linked by two maps that commute with $F_p$ and $V_p$. The first is the classical
restriction to the truncation set $\{1,p,p^2,\dots\}$ \cite[\S1]{Hesselholt}; the second is a section of it.

\begin{lemma}\label{l:E-section}
Let $p$ be a prime and $A\in\{\ZZ,\Zp\}$. Define
\begin{align*}
r&:\Wbig(A)\to\Wp(A), & r(a)_k&=a_{p^k}\quad(k\ge0),\\
s&:\Wp(A)\to\Wbig(A), & s(w)_n&=w_{v_p(n)}\quad(n\ge1).
\end{align*}
Both are well defined ring homomorphisms preserving the integer constants, $r\circ s=\id$, and
$$r\circ F_p=F\circ r,\quad r\circ V_p=V\circ r,\quad s\circ F=F_p\circ s,\quad s\circ V=V_p\circ s .$$
Consequently, for $\Phi\subseteq\{F,V\}$ and $\Phi_p$ obtained from $\Phi$ by renaming $F\mapsto F_p$, $V\mapsto V_p$,
a finite system has a solution in $(\Wp(A);\Phi)$ if and only if the renamed system has a solution in
$(\Wbig(A);\Phi_p)$; that is, $\HT(\Wp(A);\Phi)=\HT(\Wbig(A);\Phi_p)$ as sets of systems.
\end{lemma}

\begin{proof}
$r(a)$ satisfies \eqref{eq:E-dworkp}: this is \eqref{eq:E-dwork} at $n=p^k$, $\ell=p$. For $s(w)$ and a prime
$\ell\mid n$: if $\ell\ne p$ then $v_p(n/\ell)=v_p(n)$ and $s(w)_n=s(w)_{n/\ell}$; if $\ell=p$ then, with
$v=v_p(n)\ge1$, $s(w)_n-s(w)_{n/p}=w_v-w_{v-1}\in p^vA$. Both maps select coordinates, so they are ring
homomorphisms mapping constant sequences to constant sequences, and $r(s(w))_k=w_{v_p(p^k)}=w_k$. Frobenius:
$r(F_pa)_k=a_{p^{k+1}}=(Fr(a))_k$ and $s(Fw)_n=w_{v_p(n)+1}=w_{v_p(pn)}=s(w)_{pn}=(F_ps(w))_n$. Verschiebung:
$r(V_pa)_0=(V_pa)_1=0=(Vr(a))_0$ and $r(V_pa)_k=p\,a_{p^{k-1}}=(Vr(a))_k$ for $k\ge1$; $(V_ps(w))_n=[p\mid n]\,p\,
w_{v_p(n)-1}$, which equals $s(Vw)_n=(Vw)_{v_p(n)}$ in both cases $p\mid n$ and $p\nmid n$ (in the latter both are
$0$, since $(Vw)_0=0$). A homomorphism of rings with operators maps solutions of a system with integer coefficients to
solutions; apply $s$ in one direction and $r$ in the other.
\end{proof}

\subsection{Languages and upper bounds over $\ZZ$}\label{ss:E-upper}

For a set $\Phi\subseteq\{F_m,V_m:m\ge1\}$ we write $\HT(\Wbig(A);\Phi)$ for $\HT$ of the structure $\Wbig(A)$ in the
language $(+,\cdot,0,1)\cup\Phi$ (Definition~\ref{d:h10}); similarly $\HT(\Wp(A);\Phi)$ for $\Phi\subseteq\{F,V\}$. We
only consider finite or computable $\Phi$, as required in Definition~\ref{d:h10}. Systems are finite and have integer
coefficients; only conjunctions of equations are used in this section (the rings $\Wbig(A)$ are not domains, for
instance $V_2(1)\cdot(V_2(1)-2)=0$).

\begin{lemma}\label{l:E-terms}
Let $\tau(X_1,\dots,X_r)$ be a term of $(+,\cdot,0,1)\cup\{F_m,V_m:m\ge1\}$ with integer constants, and $n\ge1$. There
are a finite set $J(\tau,n)\subseteq\NN_{\ge1}$ and a polynomial $P_{\tau,n}\in\ZZ[x_{i,j}:i\le r,\ j\in J(\tau,n)]$,
both computable from $(\tau,n)$, such that for all $A\in\{\ZZ,\Zp\}$ and all $X_1,\dots,X_r\in\Wbig(A)$ the $n$-th
ghost coordinate of $\tau(X_1,\dots,X_r)$ is $P_{\tau,n}((X_i)_j)$. The same holds for $\Wp(A)$ and terms in $F,V$.
\end{lemma}

\begin{proof}
Induction on $\tau$. Constants: $P=c$, $J=\emptyset$. Variables: $P=x_{i,n}$, $J=\{n\}$. Sums and products: add or
multiply, take unions. $F_m\sigma$: $P_{F_m\sigma,n}=P_{\sigma,mn}$. $V_m\sigma$: $P=m\,P_{\sigma,n/m}$ if
$m\mid n$, and $P=0$ otherwise. In the $p$-typical case $F$ moves $k$ to $k+1$ and $V$ moves $k\ge1$ to $k-1$ with a
factor $p$.
\end{proof}

\begin{lemma}\label{l:E-upperZ}
For every finite or computable $\Phi\subseteq\{F_m,V_m:m\ge1\}$, the structure $(\Wbig(\ZZ);\Phi)$ has a $\Sig11$
presentation in the sense of Definition~\ref{d:presentation}, and $\HT(\Wbig(\ZZ);\Phi)\in\Sig11$. The same holds for
$\Wp(\ZZ)$ and $\Phi\subseteq\{F,V\}$.
\end{lemma}

\begin{proof}
Fix a computable bijection $\zeta:\ZZ\to\NN$ and code $a\in\ZZ^{\NN_{\ge1}}$ by $\alpha\in\NN^{\NN}$,
$\alpha(j)=\zeta(a_{j+1})$. The set of codes of elements of $\Wbig(\ZZ)$ is the set of $\alpha$ satisfying the
congruences \eqref{eq:E-dwork}; each congruence is a decidable property of two values of $\alpha$, so the set is
$\Pii01$. Equality of elements is equality of codes. The graphs of $+$, $\cdot$, $F_m$ and $V_m$ are $\Pii01$, uniformly
in $m$, by \eqref{eq:E-FVghost}, for instance $\{(\alpha,\beta):\forall n\ge1\ \beta(n-1)=\alpha(mn-1)\}$ for $F_m$, and the
integer $c$ has the computable code $j\mapsto\zeta(c)$. Lemma~\ref{l:upper} gives $\HT\in\Sig11$. Directly: a system is
solvable iff there exist codes of the unknowns satisfying \eqref{eq:E-dwork} such that for every $n$ and every
equation $\tau=\tau'$ of the system, $P_{\tau,n}=P_{\tau',n}$ holds at the coded values (Lemma~\ref{l:E-terms}), an
$\exists\alpha\,\forall n$ statement with a decidable matrix. The $p$-typical case is the same with
\eqref{eq:E-dworkp}.
\end{proof}

\subsection{The ring language}\label{ss:E-ring}

\begin{proposition}\label{p:wittring}
Let $p$ be a prime.
\begin{enumerate}
\item $\HT(\Wbig(\ZZ);\emptyset)=\HT(\Wp(\ZZ);\emptyset)=\HT(\ZZ)$ as sets of systems; in particular these problems
are $\Sig01$-complete \cite{DPR,Mat70}.
\item $\HT(\Wbig(\Zp);\emptyset)=\HT(\Wp(\Zp);\emptyset)=\HT(\Zp)$, and these problems are decidable.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $A\in\{\ZZ,\Zp\}$. The map $\iota:A\to\Wbig(A)$ sending $c$ to the constant sequence $(c,c,\dots)$ is a ring
homomorphism into $\Wbig(A)$ (constant sequences satisfy \eqref{eq:E-dwork}), and $\pi:\Wbig(A)\to A$, $a\mapsto a_1$,
is a ring homomorphism with $\pi\circ\iota=\id$. A ring homomorphism maps a solution of a system with integer
coefficients to a solution; so a system is solvable in $A$ iff it is solvable in $\Wbig(A)$. The same argument with
$w\mapsto w_0$ applies to $\Wp(A)$. Hilbert's tenth problem over $\ZZ$ is $\Sig01$-complete \cite{DPR,Mat70}. The
existential theory of $\Zp$ is decidable, since the elementary theory of the valued field $\Qp$, with a predicate for
$\Zp$, is decidable \cite{AxKochen,Ershov}.
\end{proof}

So the operators carry all the complexity in what follows.

\subsection{Verschiebung: integer coding}\label{ss:E-V}

Throughout this subsection $p$ is a prime and, in $\Wbig(\ZZ)$, we write $F=F_p$, $E=V_p(1)$ and $v=v_p$; thus
$E_n=p$ if $p\mid n$ and $E_n=0$ otherwise. By Lemma~\ref{l:E-closed}(4) the graph of $F$ is defined by the equation
$V_p(Y)=E\cdot X$; so every system in the language $\{F_p,V_p\}$ can be computably rewritten as an equisolvable system in
the language $\{V_p\}$, replacing each subterm $F_p(t)$ by a new unknown $Y$ together with the equation
$V_p(Y)=V_p(1)\cdot t$.

\begin{lemma}[the scaling element]\label{l:E-scale}
The system
\begin{equation}\label{eq:E-nu}
  \nu(N):\qquad F(N)=p\,N,\qquad (E-p)(N-p)=0
\end{equation}
has exactly one solution $N=N^\natural$ in $\Wbig(\ZZ)$, given by $N^\natural_n=p^{\,v(n)+1}$.
\end{lemma}

\begin{proof}
Let $N$ be a solution. If $p\nmid n$ then $(E-p)_n=-p\ne0$, so $N_n=p$. The first equation says $N_{pn}=pN_n$ for all
$n$. Writing $n=p^{v(n)}n'$ with $p\nmid n'$ we get $N_n=p^{v(n)}N_{n'}=p^{v(n)+1}$. Conversely $N^\natural$
satisfies \eqref{eq:E-dwork}: for a prime $\ell\ne p$ dividing $n$, $v(n/\ell)=v(n)$, so
$N^\natural_n=N^\natural_{n/\ell}$; for $\ell=p$, $N^\natural_n-N^\natural_{n/p}=p^{v(n)}(p-1)$. It satisfies
$\nu$: $N^\natural_{pn}=p^{v(n)+2}=pN^\natural_n$, and $(E-p)_n(N^\natural_n-p)$ vanishes for $p\mid n$ because
$E_n=p$, and for $p\nmid n$ because $N^\natural_n=p$.
\end{proof}

\begin{lemma}[free integers]\label{l:E-delta}
For $Y\in\Wbig(\ZZ)$ and $k\ge1$ the number
$$\delta_k(Y)=\frac{y_{p^k}-y_{p^{k-1}}}{p^k}$$
is an integer, and at the index $n=p^{k-1}$
$$(FY-Y)_n=N^\natural_n\,\delta_k(Y),\qquad (F^2Y-FY)_n=p\,N^\natural_n\,\delta_{k+1}(Y).$$
\end{lemma}

\begin{proof}
Integrality is \eqref{eq:E-dwork} at $n=p^k$, $\ell=p$. At $n=p^{k-1}$ we have $N^\natural_n=p^k$,
$(FY-Y)_n=y_{p^k}-y_{p^{k-1}}=p^k\delta_k(Y)$ and $(F^2Y-FY)_n=y_{p^{k+1}}-y_{p^k}=p^{k+1}\delta_{k+1}(Y)$.
\end{proof}

Every integer sequence arises as $(\delta_k(Y))_{k\ge1}$: given $d_1,d_2,\dots\in\ZZ$, the sequence
$f(0)=0$, $f(k)=f(k-1)+p^kd_k$ satisfies \eqref{eq:E-dworkp}, and $Y=s(f)$ (Lemma~\ref{l:E-section}) has
$\delta_k(Y)=d_k$. This is the source of the lower bound.

\emph{The homogenised polynomial.} Let $(T_e)$, $\Succ$ and $P_e$ be as in Lemma~\ref{l:trees}. We use the form with
integer witnesses: $P_e(a,b,c_1,\dots,c_q)\in\ZZ[a,b,\bar c]$ is computable from $e$ and
\begin{equation}\label{eq:E-dprm}
  \Succ_{T_e}(a,b)\iff\exists\bar c\in\ZZ^q\ P_e(a,b,\bar c)=0\qquad\text{for all }a,b\in\ZZ .
\end{equation}
Let $D$ be the total degree of $P_e$ and write $P_e=\sum\gamma_{i,j,\kappa}a^ib^j\bar c^\kappa$, with
$\bar c^\kappa=\prod_lc_l^{\kappa_l}$ and $s=i+j+|\kappa|\le D$. Define
\begin{equation}\label{eq:E-Q}
  Q_e(N,A,B,\bar C)=\sum\gamma_{i,j,\kappa}\,p^{\,D-j}\,N^{\,D-s}A^iB^j\bar C^\kappa\in\ZZ[N,A,B,\bar C].
\end{equation}
Since $j\le s\le D$, all exponents are nonnegative. Substituting and collecting powers gives the polynomial identity
\begin{equation}\label{eq:E-Qid}
  Q_e(N,\ Na,\ pNb,\ N\bar c)=(pN)^D\,P_e(a,b,\bar c)
\end{equation}
in $\ZZ[N,a,b,\bar c]$: the monomial $a^ib^j\bar c^\kappa$ contributes
$$\gamma_{i,j,\kappa}\,p^{D-j}N^{D-s}\,(Na)^i\,(pNb)^j\,(N\bar c)^\kappa=\gamma_{i,j,\kappa}\,(pN)^D\,a^ib^j\bar c^\kappa .$$
Thus $Q_e$ is $P_e$ evaluated at $A/N$, $B/(pN)$, $\bar C/N$ with denominators cleared; no division occurs in the
system below.

\begin{theorem}\label{t:wittV}
Let $p$ be a prime.
\begin{enumerate}
\item $\HT(\Wbig(\ZZ);\{V_p\})$ is $\Sig11$-complete. More precisely, the system $\Psi_e$ below, in the language
$\{F_p,V_p\}$ and rewritten in the language $\{V_p\}$, is computable from $e$, and it has a solution in $\Wbig(\ZZ)$ if
and only if $T_e$ has an infinite path.
\item $\HT(\Wp(\ZZ);\{V\})$ is $\Sig11$-complete.
\item The same holds for $\HT(\Wbig(\ZZ);\Phi)$ for every finite or computable $\Phi\subseteq\{F_m,V_m:m\ge1\}$
containing $V_p$, and for $\HT(\Wp(\ZZ);\{F,V\})$.
\end{enumerate}
\end{theorem}

The system $\Psi_e$ has unknowns $N,Y,X_1,\dots,X_q$ and consists of $\nu(N)$ from \eqref{eq:E-nu} together with
\begin{equation}\label{eq:E-Psi}
  Q_e\big(N,\ FY-Y,\ F^2Y-FY,\ FX_1-X_1,\ \dots,\ FX_q-X_q\big)=0 .
\end{equation}

\begin{proof}
\emph{Soundness.} Let $(N,Y,\bar X)$ be a solution in $\Wbig(\ZZ)$. By Lemma~\ref{l:E-scale}, $N=N^\natural$. Fix
$k\ge1$ and read \eqref{eq:E-Psi} at the index $n=p^{k-1}$. By Lemma~\ref{l:E-delta} and \eqref{eq:E-Qid},
\begin{align*}
0&=Q_e\big(N_n,\ N_n\delta_k(Y),\ pN_n\delta_{k+1}(Y),\ N_n\delta_k(X_1),\dots,N_n\delta_k(X_q)\big)\\
 &=(pN_n)^D\,P_e\big(\delta_k(Y),\delta_{k+1}(Y),\delta_k(X_1),\dots,\delta_k(X_q)\big),
\end{align*}
and $pN_n=p^{k+1}\ne0$. Hence $P_e$ vanishes at the integer point
$(\delta_k(Y),\delta_{k+1}(Y),\delta_k(\bar X))$, and by \eqref{eq:E-dprm}
$\Succ_{T_e}(\delta_k(Y),\delta_{k+1}(Y))$ holds for every $k\ge1$. By Lemma~\ref{l:path}, $T_e$ has an infinite path.

\emph{Completeness.} Let $\alpha$ be an infinite path through $T_e$. For $k\ge1$ put
$d_k=\seq{\alpha\res(k-1)}$; then $\Succ_{T_e}(d_k,d_{k+1})$, and by Lemma~\ref{l:path} and \eqref{eq:E-dprm} there are
$\bar c(k)\in\ZZ^q$ with $P_e(d_k,d_{k+1},\bar c(k))=0$. Define integer sequences indexed by $k\ge0$:
\begin{align*}
f(0)&=0, & f(k)&=f(k-1)+p^kd_k,\\
g_l(0)&=0, & g_l(k)&=g_l(k-1)+p^kc_l(k)\qquad(1\le l\le q).
\end{align*}
They satisfy \eqref{eq:E-dworkp}, since $f(k)-f(k-1)=p^kd_k$ and $g_l(k)-g_l(k-1)=p^kc_l(k)$. Put
$$Y=s(f),\qquad X_l=s(g_l),\qquad N=N^\natural=s\big((p^{k+1})_{k\ge0}\big),$$
with $s$ from Lemma~\ref{l:E-section}; explicitly $y_n=f(v(n))$, $(X_l)_n=g_l(v(n))$, $N_n=p^{v(n)+1}$. By
Lemma~\ref{l:E-section} these lie in $\Wbig(\ZZ)$; we recall why, at every index: for a prime $\ell\ne p$ dividing $n$
the coordinates at $n$ and $n/\ell$ coincide because $v(n/\ell)=v(n)$, and for $\ell=p$ the difference is
$p^{v(n)}d_{v(n)}$, resp.\ $p^{v(n)}c_l(v(n))$, resp.\ $p^{v(n)}(p-1)$, divisible by $p^{v_p(n)}$. By
Lemma~\ref{l:E-scale}, $N$ satisfies $\nu$. Now let $n\ge1$ be arbitrary, not only a power of $p$, and $h=v(n)$. Since
$v(pn)=h+1$ and $v(p^2n)=h+2$,
\begin{align*}
(FY-Y)_n&=f(h+1)-f(h)=p^{h+1}d_{h+1}=N_n\,d_{h+1},\\
(F^2Y-FY)_n&=f(h+2)-f(h+1)=p^{h+2}d_{h+2}=pN_n\,d_{h+2},\\
(FX_l-X_l)_n&=g_l(h+1)-g_l(h)=N_n\,c_l(h+1).
\end{align*}
By \eqref{eq:E-Qid}, the $n$-th coordinate of the left side of \eqref{eq:E-Psi} is
$$(pN_n)^D\,P_e\big(d_{h+1},d_{h+2},\bar c(h+1)\big)=0 .$$
So $\Psi_e$ holds at every index. Finally the auxiliary unknowns
introduced when $F$ is eliminated (each standing for some $F(t)$) are given the values $F(t)$; by
Lemma~\ref{l:E-closed}(4) their defining equations $V_p(F(t))=V_p(1)\cdot t$ hold.

\emph{Conclusion.} $e\mapsto\Psi_e$ is computable and reduces $\IF$, which is $\Sig11$-complete
(Lemma~\ref{l:trees}), to $\HT(\Wbig(\ZZ);\{V_p\})$; the upper bound is Lemma~\ref{l:E-upperZ}. This proves (1). Part
(2) follows from (1) and Lemma~\ref{l:E-section}, which identifies $\HT(\Wp(\ZZ);\{V\})$ with
$\HT(\Wbig(\ZZ);\{V_p\})$ (and $\HT(\Wp(\ZZ);\{F,V\})$ with $\HT(\Wbig(\ZZ);\{F_p,V_p\})$). For (3), every system in
the language $\{V_p\}$ is a system in the language $\Phi$, and the upper bound holds for every finite or computable
$\Phi$.
\end{proof}

\begin{remark}\label{r:E-composite}
The proof uses that $m=p$ is prime in one place: the integrality of $\delta_k(Y)$. For composite $m$ the analogous
quotient $(y_{m^k}-y_{m^{k-1}})/m^k$ need not be an integer. For example, in Witt coordinates
$\gh_6(x)-\gh_1(x)=x_1^6-x_1+2x_2^3+3x_3^2+6x_6\equiv x_3\pmod 2$, so $y_6-y_1$ is odd for the Witt vector with
$x_3=1$ and all other coordinates $0$. For composite $m$ we therefore use the method of the next subsection, which
does not need integral free parameters.
\end{remark}

\subsection{Frobenius alone}\label{ss:E-F}

Without a Verschiebung the constant $V_p(1)$, and with it the scaling element $N^\natural$, are not available; indeed
neither is positive-existentially definable from $F$ (Proposition~\ref{p:wittobs}). We work instead with an unknown
eigenvector $N$ of the Frobenius whose coordinates are certified to be nonzero, and with ratios $X_k/N_k$. The
certificate is the equation $NU=(2V-1)(3V-1)$. All of this happens in the following ring of integer sequences.

\begin{definition}\label{d:E-Dm}
For $m\ge2$ let $\mathcal D_m=\{w\in\ZZ^{\NN}:\ w_k\equiv w_{k-1}\pmod{m^k}\text{ for all }k\ge1\}$, and let
$\sigma$ be the left shift, $(\sigma w)_k=w_{k+1}$. Let $N^{(m)}\in\ZZ^{\NN}$ be $N^{(m)}_k=m^{k+1}$. For $n\ge1$ let
$v_m(n)=\max\{j\ge0:m^j\mid n\}$.
\end{definition}

By Lemma~\ref{l:dwork}(2), $\mathcal D_p=\Wp(\ZZ)$ with $\sigma=F$.

\begin{lemma}\label{l:E-Dm}
Let $m\ge2$.
\begin{enumerate}
\item $\mathcal D_m$ is a subring of $\ZZ^{\NN}$ containing the constant sequences, and $\sigma(\mathcal D_m)\subseteq
\mathcal D_m$.
\item $N^{(m)}x\in\mathcal D_m$ for every $x\in\ZZ^{\NN}$; in particular $N^{(m)}\in\mathcal D_m$, and
$\sigma N^{(m)}=m\,N^{(m)}$.
\item The map $r_m:\Wbig(\ZZ)\to\ZZ^{\NN}$, $r_m(a)_k=a_{m^k}$, is a ring homomorphism preserving the integer
constants, with $r_m\circ F_m=\sigma\circ r_m$.
\item The map $s_m:\mathcal D_m\to\Wbig(\ZZ)$, $s_m(w)_n=w_{v_m(n)}$, is well defined, is a ring homomorphism
preserving the integer constants, and satisfies $F_m\circ s_m=s_m\circ\sigma$.
\end{enumerate}
For $m=p$ prime, $r_p$ and $s_p$ are the maps $r$ and $s$ of Lemma~\ref{l:E-section}.
\end{lemma}

\begin{proof}
(1) As in Lemma~\ref{l:E-closed}; for the shift, $(\sigma w)_k-(\sigma w)_{k-1}=w_{k+1}-w_k\in m^{k+1}\ZZ$. (2)
$m^{k+1}x_k-m^kx_{k-1}\in m^k\ZZ$, and $N^{(m)}_{k+1}=mN^{(m)}_k$. (3) $r_m$ selects coordinates, and
$r_m(F_ma)_k=a_{m^{k+1}}=r_m(a)_{k+1}$.

(4) $s_m$ selects coordinates, so it is additive, multiplicative and maps constants to constants. Since
$m^j\mid mn$ iff $m^{j-1}\mid n$, we have $v_m(mn)=v_m(n)+1$, hence
$(F_ms_m(w))_n=s_m(w)_{mn}=w_{v_m(n)+1}=s_m(\sigma w)_n$. It remains to show that $s_m(w)$ satisfies
\eqref{eq:E-dwork}. Let $\ell$ be a prime dividing $n$ and $v=v_m(n)$. Clearly $v_m(n/\ell)\le v$. If
$v_m(n/\ell)=v$ the two coordinates are equal. Suppose $v_m(n/\ell)<v$; then $v\ge1$. If $\ell\nmid m$ then $m^v$
divides $n$ and is prime to $\ell$, so $m^v\mid n/\ell$, which is impossible; hence $\ell\mid m$. Then
$n/\ell=(n/m^v)\cdot m^{v-1}\cdot(m/\ell)$, so $m^{v-1}\mid n/\ell$ and $v_m(n/\ell)=v-1$. Since $m^v\mid n$ but
$m^v\nmid n/\ell$, and $n/\ell$ differs from $n$ only at the prime $\ell$, we get $v_\ell(n)-1<v\,v_\ell(m)$, that is,
$\ell^{v_\ell(n)}\mid m^v$. Therefore $s_m(w)_n-s_m(w)_{n/\ell}=w_v-w_{v-1}\in m^v\ZZ\subseteq\ell^{v_\ell(n)}\ZZ$.
For $m=p$ we have $v_p(n)=v(n)$ and the maps agree with $r,s$.
\end{proof}

\begin{lemma}[nonvanishing certificate]\label{l:E-cert}
Let $m\ge2$. There are $u,v\in\mathcal D_m$ with
\begin{equation}\label{eq:E-cert}
  m^{k+1}u_k=(2v_k-1)(3v_k-1)\qquad\text{for all }k\ge0 .
\end{equation}
Conversely, for any ring $R\subseteq\ZZ^{\NN}$ with coordinatewise operations, if $N,U,V\in R$ satisfy
$NU=(2V-1)(3V-1)$ then $N_k\ne0$ for every $k$.
\end{lemma}

\begin{proof}
The converse is clear: for an integer $t$, $2t-1$ is odd and $3t-1\not\equiv0\pmod 3$, so
$(2t-1)(3t-1)\ne0$, and $N_kU_k=(2V_k-1)(3V_k-1)$.

Write $f(t)=(2t-1)(3t-1)$. \emph{Local step.} Fix a prime $\ell\mid m$, write $m=\ell^em'$ with $e\ge1$ and
$\ell\nmid m'$, and let $(a,b)=(2,3)$ if $\ell\ne2$ and $(a,b)=(3,2)$ if $\ell=2$. Then $a$ is a prime different from
$\ell$, and $b-a=\pm1$. For each $k\ge0$ choose, by the Chinese remainder theorem for the coprime moduli $a$ and
$\ell^{e(k+1)}$, an integer $t_k$ with
$$1+\ell^{e(k+1)}t_k\equiv0\pmod a\qquad\text{and}\qquad (b-a)\,t_k\equiv a\,m'^{\,k+1}\pmod{\ell^{e(k+1)}}$$
(the first congruence is solvable because $\ell\nmid a$, the second because $b-a=\pm1$). Put
$v^{(\ell)}_k=(1+\ell^{e(k+1)}t_k)/a\in\ZZ$. Then $av^{(\ell)}_k-1=\ell^{e(k+1)}t_k$, so
$f(v^{(\ell)}_k)=\ell^{e(k+1)}g_k$ with $g_k=t_k(bv^{(\ell)}_k-1)\in\ZZ$, and
$$a\,g_k=t_k\big((b-a)+b\,\ell^{e(k+1)}t_k\big)\equiv(b-a)t_k\equiv a\,m'^{\,k+1}\pmod{\ell^{e(k+1)}},$$
so $g_k\equiv m'^{\,k+1}\pmod{\ell^{e(k+1)}}$, because $a$ is invertible modulo $\ell$. Also
$a(v^{(\ell)}_k-v^{(\ell)}_{k-1})=\ell^{e(k+1)}t_k-\ell^{ek}t_{k-1}\equiv0\pmod{\ell^{ek}}$, so
$v^{(\ell)}_k\equiv v^{(\ell)}_{k-1}\pmod{\ell^{ek}}$ for $k\ge1$.

\emph{Gluing.} For each $k$ choose $v_k\in\ZZ$ with $v_k\equiv v^{(\ell)}_k\pmod{\ell^{e(2k+2)}}$ for every prime
$\ell\mid m$ (Chinese remainder theorem). Fix $\ell\mid m$ with $e=v_\ell(m)$. Then
$f(v_k)\equiv f(v^{(\ell)}_k)=\ell^{e(k+1)}g_k\pmod{\ell^{e(2k+2)}}$; in particular $\ell^{e(k+1)}\mid f(v_k)$.
As this holds for every prime $\ell\mid m$, $m^{k+1}\mid f(v_k)$, and we define $u_k=f(v_k)/m^{k+1}\in\ZZ$; this is
\eqref{eq:E-cert}. Moreover $m'^{\,k+1}u_k=f(v_k)/\ell^{e(k+1)}\equiv g_k\equiv m'^{\,k+1}\pmod{\ell^{e(k+1)}}$, and
$m'$ is prime to $\ell$, so $u_k\equiv1\pmod{\ell^{e(k+1)}}$ for every $k$. Hence $u_k-u_{k-1}\equiv0\pmod{\ell^{ek}}$
and, from the local step, $v_k-v_{k-1}\equiv v^{(\ell)}_k-v^{(\ell)}_{k-1}\equiv0\pmod{\ell^{ek}}$ for $k\ge1$. Since
$m^k=\prod_{\ell\mid m}\ell^{v_\ell(m)k}$, we get $m^k\mid u_k-u_{k-1}$ and $m^k\mid v_k-v_{k-1}$, so
$u,v\in\mathcal D_m$.
\end{proof}

For $m=p$ odd one can take simply $v_k=(1+p^{k+1})/2$ and $u_k=(1+3p^{k+1})/2$: then $2v_k-1=p^{k+1}$, $3v_k-1=u_k$,
and $v_k-v_{k-1}=p^k(p-1)/2$, $u_k-u_{k-1}=3p^k(p-1)/2$.

\begin{remark}\label{r:E-mask}
The polynomial $(2t-1)(3t-1)$ has no root in $\ZZ$ but has a root in $\ZZ_\ell$ for every prime $\ell$ ($1/2$ if
$\ell\ne2$, $1/3$ if $\ell=2$), and at that root the other factor is a unit. The proof of Lemma~\ref{l:E-cert} is a
coherent approximation of these roots. A mask of the same shape, $(2u-1)(3v-1)$ with two independent unknowns, is used
in \cite[Lemma~4.18]{Ganz1} for the related reason that multiplication by $2a-1$ and by $3a-1$ is injective integrally
while each becomes zero after inverting $2$, resp.\ $3$, at $a=1/2$, resp.\ $a=1/3$.
\end{remark}

\emph{Flat systems and the ratio transfer.} A system over $(+,\cdot,\sigma)$ with integer constants is \emph{flat} if
each equation has one of the forms $x=y+z$, $x=y\cdot z$, $x=\sigma y$, $x=c$ ($c\in\ZZ$), where $x,y,z$ are unknowns.
Every finite system $\mathcal S$ is computably transformed into a flat system $\mathcal S'$ whose unknowns include those
of $\mathcal S$, such that in every commutative ring $B$ the solutions of $\mathcal S$ in $B^{\NN}$ are exactly the
restrictions of the solutions of $\mathcal S'$: introduce an unknown $x_t$ for every subterm $t$ of $\mathcal S$ that is
not an unknown, add the flat equation expressing $x_t$ through the unknowns of its immediate subterms (integer
constants via $x=c$; a difference $t=t_1-t_2$ via $x_{t_1}=x_t+x_{t_2}$, which determines $x_t$ uniquely; a
negation $-t_1$ is read as $0-t_1$), and replace each equation $t=t'$ of $\mathcal S$ by $x_t=x_{t'}+z$ together with $z=0$. The
values of the new unknowns are forced to be the values of the subterms.

\begin{definition}\label{d:E-ratio}
Let $m\ge2$ and let $\mathcal S$ be a flat system in unknowns $x^{(1)},\dots,x^{(r)}$. The system
$\mathcal S^{[m]}$, in the language of rings with one unary operation symbol $\varphi$ and with unknowns
$N,U,V,X^{(1)},\dots,X^{(r)}$, consists of
\begin{equation}\label{eq:E-SD1}
  \varphi(N)=m\,N,\qquad N\cdot U=(2V-1)(3V-1),
\end{equation}
and, for each equation of $\mathcal S$, the corresponding equation
\begin{equation}\label{eq:E-SD2}
  X=Y+Z,\qquad N\cdot X=Y\cdot Z,\qquad m\cdot X=\varphi(Y),\qquad X=c\cdot N,
\end{equation}
where $X,Y,Z$ are the capitals of $x,y,z$.
\end{definition}

\begin{lemma}[ratio transfer]\label{l:E-ratio}
Let $m\ge2$ and let $\mathcal S$ be flat.
\begin{enumerate}
\item If $\mathcal S^{[m]}$ has a solution in $(\ZZ^{\NN};\varphi=\sigma)$, then $\mathcal S$ has a solution in
$\QQ^{\NN}$.
\item If $\mathcal S$ has a solution in $\ZZ^{\NN}$, then $\mathcal S^{[m]}$ has a solution in
$(\mathcal D_m;\varphi=\sigma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $(N,U,V,\bar X)$ be a solution in $\ZZ^{\NN}$. The first equation of \eqref{eq:E-SD1} gives
$N_{k+1}=mN_k$, and by Lemma~\ref{l:E-cert} every $N_k\ne0$. For each unknown put
$\hat x_k=X_k/N_k\in\QQ$. Coordinatewise: $X=Y+Z$ gives $\hat x_k=\hat y_k+\hat z_k$. $NX=YZ$ gives
$N_kX_k=Y_kZ_k$, hence $\hat x_k=Y_kZ_k/N_k^2=\hat y_k\hat z_k$. $mX=\sigma Y$ gives $mX_k=Y_{k+1}$, hence
$\hat x_k=mX_k/(mN_k)=Y_{k+1}/N_{k+1}=\hat y_{k+1}$. $X=cN$ gives $\hat x_k=c$. So $(\hat x^{(i)})$ solves
$\mathcal S$ in $\QQ^{\NN}$.

(2) Let $(x^{(i)})$ solve $\mathcal S$ in $\ZZ^{\NN}$. Put $N=N^{(m)}$, take $U=u$, $V=v$ from Lemma~\ref{l:E-cert},
and $X^{(i)}=N^{(m)}x^{(i)}$. All of these lie in $\mathcal D_m$ (Lemmas~\ref{l:E-Dm} and~\ref{l:E-cert}).
\eqref{eq:E-SD1} holds by Lemma~\ref{l:E-Dm}(2) and \eqref{eq:E-cert}. For \eqref{eq:E-SD2}, coordinatewise with
$N_k=m^{k+1}$: $m^{k+1}x_k=m^{k+1}y_k+m^{k+1}z_k$; $m^{k+1}\cdot m^{k+1}x_k=m^{k+1}y_k\cdot m^{k+1}z_k$;
$m\cdot m^{k+1}x_k=m^{k+2}y_{k+1}$; $m^{k+1}x_k=c\,m^{k+1}$. Each follows from the corresponding equation of
$\mathcal S$.
\end{proof}

We use the four-squares countdown of Section~\ref{s:seq} in the following form.

\begin{lemma}[{= Lemma~\ref{l:countdown}}]\label{l:E-countdown}
There is a computable map $e\mapsto\mathcal S_e$ to finite systems of equations over $(+,\cdot,\sigma,0,1)$ with
integer coefficients such that: if $\mathcal S_e$ has a solution in $\RR^{\NN}$, then $T_e$ has an infinite path; and if
$T_e$ has an infinite path, then $\mathcal S_e$ has a solution in $\ZZ^{\NN}$.
\end{lemma}

\begin{theorem}\label{t:wittF}
\begin{enumerate}
\item For every $m\ge2$, $\HT(\Wbig(\ZZ);\{F_m\})$ is $\Sig11$-complete.
\item For every prime $p$, $\HT(\Wp(\ZZ);\{F\})$ is $\Sig11$-complete, and it coincides with
$\HT(\Wbig(\ZZ);\{F_p\})$ as a set of systems.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $(\mathcal R,\varphi)$ be $(\Wbig(\ZZ),F_m)$ with $m\ge2$, or $(\Wp(\ZZ),F)$ with $m=p$. There are homomorphisms of
rings with an operator, preserving the integer constants,
$$(\mathcal D_m,\sigma)\xrightarrow{\ \iota\ }(\mathcal R,\varphi)\xrightarrow{\ \rho\ }(\ZZ^{\NN},\sigma):$$
for $\Wbig(\ZZ)$ take $\iota=s_m$ and $\rho=r_m$ (Lemma~\ref{l:E-Dm}); for $\Wp(\ZZ)=\mathcal D_p$ take the identity
and the inclusion. Given $e$, compute $\mathcal S_e$ (Lemma~\ref{l:E-countdown}), its flattening $\mathcal S_e'$ and
$\Theta_e=(\mathcal S_e')^{[m]}$, read in $\mathcal R$ with $\varphi$ interpreted as $F_m$, resp.\ $F$.

If $T_e$ has an infinite path, $\mathcal S_e$ has a solution in $\ZZ^{\NN}$, hence so has $\mathcal S'_e$, hence
$\Theta_e$ has a solution in $\mathcal D_m$ (Lemma~\ref{l:E-ratio}(2)), and $\iota$ maps it to a solution in
$\mathcal R$. Conversely, if $\Theta_e$ has a solution in $\mathcal R$, then $\rho$ maps it to a solution in
$(\ZZ^{\NN},\sigma)$; by Lemma~\ref{l:E-ratio}(1), $\mathcal S'_e$ and hence $\mathcal S_e$ have a solution in
$\QQ^{\NN}\subseteq\RR^{\NN}$, and $T_e$ has an infinite path by Lemma~\ref{l:E-countdown}. Thus $e\mapsto\Theta_e$
reduces $\IF$ to $\HT(\mathcal R;\{\varphi\})$, which is therefore $\Sig11$-hard; it is in $\Sig11$ by
Lemma~\ref{l:E-upperZ}. The equality of sets in (2) is Lemma~\ref{l:E-section} with $\Phi=\{F\}$.
\end{proof}

The proof uses about $\Wbig(\ZZ)$ only the two homomorphisms $s_m$ and $r_m$. The soundness direction takes place in
$\ZZ^{\NN}$ and does not use the Dwork congruences at all; the congruences are needed only to see that the witnesses
$N^{(m)}x$, $u$, $v$ come from Witt vectors.

\begin{corollary}\label{c:E-all}
Let $\Phi\subseteq\{F_m,V_m:m\ge1\}$ be finite or computable. If $\Phi$ contains some $F_m$ or $V_m$ with $m\ge2$, then
$\HT(\Wbig(\ZZ);\Phi)$ is $\Sig11$-complete; otherwise $\Phi\subseteq\{F_1,V_1\}$ and $\HT(\Wbig(\ZZ);\Phi)=\HT(\ZZ)$.
For every nonempty $\Phi\subseteq\{F,V\}$, $\HT(\Wp(\ZZ);\Phi)$ is $\Sig11$-complete. These sets are not
hyperarithmetical, and their complements are $\Pii11$-complete.
\end{corollary}

\begin{proof}
The upper bound is Lemma~\ref{l:E-upperZ}. If $F_m\in\Phi$ with $m\ge2$, systems in the language $\{F_m\}$ are systems
in the language $\Phi$, and Theorem~\ref{t:wittF} applies. If $V_m\in\Phi$ with $m\ge2$, rewrite the systems
$\Theta_e$ of the proof of Theorem~\ref{t:wittF} (for $\varphi=F_m$) in the language $\{V_m\}$ by replacing each
subterm $F_m(t)$ with a new unknown $Y$ and the equation $V_m(Y)=V_m(1)\cdot t$; by Lemma~\ref{l:E-closed}(4) this
preserves solvability in $\Wbig(\ZZ)$. If $\Phi\subseteq\{F_1,V_1\}$, both operators are the identity
(Lemma~\ref{l:E-closed}(1)), so deleting them from a system does not change its solutions, and
Proposition~\ref{p:wittring} applies. The $p$-typical statement follows in the same way from Theorem~\ref{t:wittF}(2),
Theorem~\ref{t:wittV}(2) and Lemma~\ref{l:E-closed}. The last sentence is Corollary~\ref{c:nothyp}.
\end{proof}

\begin{corollary}[Adams operations]\label{c:E-adams}
Consider $\Wbig(\ZZ)$ with its natural $\lambda$-ring structure. For every $m\ge2$, the solvability of finite systems of
polynomial equations with integer coefficients in the ring $\Wbig(\ZZ)$ with the Adams operation $\psi^m$, or with all
Adams operations $\psi^1,\psi^2,\dots$, is $\Sig11$-complete.
\end{corollary}

\begin{proof}
Under the standard isomorphism of $\Wbig(A)$ with the ring $\Lambda(A)=1+tA[[t]]$, the Adams operations of the
$\lambda$-ring structure are the Frobenius operators: $\psi^n=F_n$ \cite[Thm.~16.22]{Hazewinkel}. Apply
Corollary~\ref{c:E-all} with $\Phi=\{F_m\}$, resp.\ $\Phi=\{F_n:n\ge1\}$ (a computable set).
\end{proof}

\begin{remark}[$\lambda$-rings]\label{r:E-lambda}
In Borger's approach \cite{Borger}, a $\lambda$-ring structure on a torsion-free ring is the same as a family of
commuting Frobenius lifts $\psi_\ell$, one for each prime $\ell$, and $\Wbig$ is the right adjoint of the forgetful functor
from $\lambda$-rings to rings \cite[1.8, 1.15, 1.17]{Borger}; for torsion-free $A$ the cofree object is realised
inside the ghost ring $A^{\NN_{\ge1}}$, on which $\psi_n$ acts by $(\psi_na)_k=a_{nk}$. Thus Theorem~\ref{t:wittF} says
that a single Frobenius lift of the cofree $\lambda$-ring on $\ZZ$ already makes existential problems
$\Sig11$-complete, while the ring structure alone gives back $\HT(\ZZ)$. The same holds in the language of the
$\lambda$-operations $\lambda^1,\lambda^2,\dots$. For the lower bound, Newton's identity
$\psi^n=\sum_{i=1}^{n-1}(-1)^{i-1}\lambda^i\psi^{n-i}+(-1)^{n-1}n\lambda^n$ expresses $\psi^m$ as an integer
polynomial in $\lambda^1,\dots,\lambda^m$, so every system with $\psi^m$ translates into one with
$\lambda^1,\dots,\lambda^m$. For the upper bound, the same identity read as
$n\lambda^n(x)=\sum_{i=1}^{n}(-1)^{i-1}\lambda^{n-i}(x)\,\psi^i(x)$ (with $\lambda^0=1$) determines the ghost coordinates
of $\lambda^n(x)$ recursively from those of $x$, because the ghost ring is torsion-free; so the graphs of the
$\lambda^n$ are $\Pii01$ in ghost coordinates, uniformly in $n$, and Lemma~\ref{l:upper} applies.
\end{remark}

\subsection{Compact coefficients: $\Wbig(\Zp)$}\label{ss:E-Zp}

Over $\Zp$ the same operators lead only to $\Pii01$, because the coefficient ring is compact. This is the Witt vector
counterpart of Theorem~\ref{t:cap}; the Dwork congruences are closed conditions, so the argument goes through. With
$V_p$ in the language the bound is attained, by an interpretation of $(\Zp^{\NN},\sigma)$, which is
$\Pii01$-complete by Theorem~\ref{t:seqZp}.

We give $\Zp^{\NN_{\ge1}}$ and $\Zp^{\NN}$ the product topology.

\begin{lemma}\label{l:E-compact}
Let $p$ be a prime.
\begin{enumerate}
\item $\Wbig(\Zp)$, in the ghost picture of Definition~\ref{d:E-ghost}, is a closed subset of
$\Zp^{\NN_{\ge1}}$, hence compact. The ghost map is a homeomorphism from $\Zp^{\NN_{\ge1}}$ with the product topology
on Witt coordinates onto $\Wbig(\Zp)$. The same holds for $\Wp(\Zp)\subseteq\Zp^{\NN}$.
\item For every term $\tau(X_1,\dots,X_r)$ in $(+,\cdot,0,1)\cup\{F_m,V_m:m\ge1\}$ the map
$\Wbig(\Zp)^r\to\Wbig(\Zp)$, $\bar X\mapsto\tau(\bar X)$, is continuous; hence the set of solutions of a finite system
is closed in $\Wbig(\Zp)^r$. The same holds for $\Wp(\Zp)$ and terms in $F,V$.
\item Let $J\subseteq\NN_{\ge1}$ be finite and closed under divisors, and let $(a_n)_{n\in J}\in\Zp^J$ satisfy
$a_n-a_{n/p}\in p^{v_p(n)}\Zp$ for every $n\in J$ with $p\mid n$. Define $a_n$ for $n\notin J$ by recursion on $n$:
$a_n=a_{n/p}$ if $p\mid n$, and $a_n=0$ if $p\nmid n$. Then $(a_n)_{n\ge1}\in\Wbig(\Zp)$. Similarly, every
$(w_0,\dots,w_K)$ satisfying \eqref{eq:E-dworkp} for $1\le k\le K$ extends to an element of $\Wp(\Zp)$ by
$w_{k}=w_K$ for $k>K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{l:dwork}(1) the ghost image is the intersection over $n$ with $p\mid n$ of the sets
$\{a:a_n-a_{n/p}\in p^{v_p(n)}\Zp\}$, each the preimage of the closed set $p^{v_p(n)}\Zp$ under a continuous map. A
closed subset of the compact space $\Zp^{\NN_{\ge1}}$ (Tychonoff) is compact. Each ghost coordinate \eqref{eq:E-ghost}
is a polynomial in finitely many Witt coordinates, so the ghost map is continuous; it is a bijection onto
$\Wbig(\Zp)$ by Lemma~\ref{l:dwork}, and a continuous bijection from a compact space to a Hausdorff space is a
homeomorphism. The $p$-typical case is identical.

(2) By Lemma~\ref{l:E-terms} each coordinate of $\tau(\bar X)$ is a polynomial in finitely many coordinates of
$\bar X$, hence continuous; a map into a product is continuous iff its coordinates are. The solution set of
$\tau=\tau'$ is the preimage of the closed diagonal.

(3) The recursion is well defined since $n/p<n$. Condition \eqref{eq:E-dwork} over $\Zp$ only concerns $\ell=p$
(Lemma~\ref{l:dwork}(1)). For $n\in J$ with $p\mid n$ it holds by hypothesis, since $n/p\in J$. For $n\notin J$ with
$p\mid n$ we have $a_n-a_{n/p}=0$. The $p$-typical case is clear.
\end{proof}

\begin{theorem}\label{t:wittZp}
Let $p$ be a prime.
\begin{enumerate}
\item For every finite or computable $\Phi\subseteq\{F_m,V_m:m\ge1\}$, $\HT(\Wbig(\Zp);\Phi)\in\Pii01$. For every
$\Phi\subseteq\{F,V\}$, $\HT(\Wp(\Zp);\Phi)\in\Pii01$.
\item $\HT(\Wp(\Zp);\{F,V\})$ and $\HT(\Wp(\Zp);\{V\})$ are $\Pii01$-complete, and $\HT(\Wbig(\Zp);\Phi)$ is
$\Pii01$-complete for every finite or computable $\Phi$ containing $V_p$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\Sigma$ be a system in unknowns $X_1,\dots,X_r$. For $K\ge1$ let $C_K\subseteq\Wbig(\Zp)^r$ be the set of
tuples at which every equation $\tau=\tau'$ of $\Sigma$ holds at all ghost indices $n\le K$. By
Lemma~\ref{l:E-compact}(2) each $C_K$ is closed; $C_{K+1}\subseteq C_K$, and $\bigcap_KC_K$ is the set of solutions.
Since $\Wbig(\Zp)^r$ is compact, $\Sigma$ is solvable iff $C_K\ne\emptyset$ for every $K$ (a decreasing sequence of
nonempty closed subsets of a compact space has nonempty intersection).

It remains to decide $C_K\ne\emptyset$ uniformly in $(\Sigma,K)$. Let $J_K$ be the union of the sets $J(\tau,n)$ and
$J(\tau',n)$ of Lemma~\ref{l:E-terms} over the equations of $\Sigma$ and $n\le K$, and let $J'_K$ be the set of all
divisors of elements of $J_K$; both are finite and computable. Let $\theta_K$ be the existential sentence over the ring
$\Zp$, with unknowns $x_{i,j}$ and $t_{i,j}$ ($i\le r$, $j\in J'_K$),
$$\bigwedge_{i\le r}\ \bigwedge_{j\in J'_K,\ p\mid j}\big(x_{i,j}-x_{i,j/p}=p^{v_p(j)}t_{i,j}\big)\ \wedge
\bigwedge_{\tau=\tau'\text{ in }\Sigma}\ \bigwedge_{n\le K}\big(P_{\tau,n}(x)=P_{\tau',n}(x)\big).$$
If $\bar X\in C_K$, its coordinates with indices in $J'_K$ satisfy $\theta_K$. Conversely, a solution of $\theta_K$ in
$\Zp$ extends, by Lemma~\ref{l:E-compact}(3) applied to each $i$, to elements $X_i\in\Wbig(\Zp)$, and these lie in
$C_K$ because the equations at indices $n\le K$ only involve coordinates in $J_K$. So $C_K\ne\emptyset$ iff
$\Zp\models\theta_K$. The existential (indeed the full elementary) theory of $\Zp$ is decidable, since the elementary
theory of the valued field $\Qp$ is \cite{AxKochen,Ershov}, and $\theta_K$ is computable from $(\Sigma,K)$. Hence
``$\Sigma$ is solvable'' is of the form $\forall K\,R(\Sigma,K)$ with $R$ decidable, i.e.\ $\Pii01$. The
$p$-typical case is the same, with indices $0,\dots,K'$ and the extension $w_k=w_{K'}$.

(2) \emph{The scaling element over $\Zp$.} In $\Wp(\Zp)$ the system $FN=pN$, $(V(1)-p)(N-p)=0$ has exactly one
solution, $N^*=(p^{k+1})_{k\ge0}$. Indeed $FN=pN$ gives $N_k=p^kN_0$; at $k=0$ the second equation reads
$(0-p)(N_0-p)=0$, so $N_0=p$ since $\Zp$ is a domain; at $k\ge1$ it holds because $V(1)_k=p$. And $N^*$ satisfies
\eqref{eq:E-dworkp}, as $p^{k+1}-p^k\in p^k\Zp$.

\emph{The scaled copy of $\Zp^{\NN}$.} Let $I=\{FY-Y:Y\in\Wp(\Zp)\}$. Then
$I=\{N^*x:x\in\Zp^{\NN}\}=\{X\in\Zp^{\NN}:X_k\in p^{k+1}\Zp\text{ for all }k\}$. If $Y\in\Wp(\Zp)$ then
$(FY-Y)_k=Y_{k+1}-Y_k\in p^{k+1}\Zp$ by \eqref{eq:E-dworkp}. Conversely, given $x\in\Zp^{\NN}$, put $Y_0=0$ and
$Y_{k+1}=Y_k+p^{k+1}x_k$; then $Y_k-Y_{k-1}=p^kx_{k-1}\in p^k\Zp$, so $Y\in\Wp(\Zp)$, and $FY-Y=N^*x$. Since $\Zp$ is
torsion-free, $x$ is determined by $N^*x$.

\emph{The reduction.} Let $\mathcal S$ be a finite system over $(+,\cdot,\sigma)$ with integer constants; by the
flattening described before Definition~\ref{d:E-ratio} we may assume it is flat. Let $\mathcal S^\sharp$ be the system in
the language $\{F,V\}$ with unknowns $N$ and, for each unknown $x$ of $\mathcal S$, two unknowns $X,\tilde X$,
consisting of
$$FN=pN,\quad (V(1)-p)(N-p)=0,\quad X=F\tilde X-\tilde X\ \text{ for each unknown }x,$$
and, for each equation of $\mathcal S$, the corresponding equation of \eqref{eq:E-SD2} with $\varphi=F$ and $m=p$:
$X=Y+Z$, $NX=YZ$, $pX=F(Y)$, $X=cN$. If $\mathcal S^\sharp$ has a solution in $\Wp(\Zp)$, then $N=N^*$, each $X$ lies
in $I$, so $X=N^*x$ for a unique $x\in\Zp^{\NN}$, and the four kinds of equations read coordinatewise
\begin{align*}
p^{k+1}x_k&=p^{k+1}(y_k+z_k), & p^{2k+2}x_k&=p^{2k+2}y_kz_k,\\
p^{k+2}x_k&=p^{k+2}y_{k+1}, & p^{k+1}x_k&=p^{k+1}c;
\end{align*}
cancelling the nonzero factors in the domain $\Zp$ shows that the $x$ solve $\mathcal S$. Conversely, if the $x$ solve
$\mathcal S$ in $\Zp^{\NN}$, put $N=N^*$, $X=N^*x$, and choose $\tilde X$ with $F\tilde X-\tilde X=X$ as above; all
equations hold by the same computation. So $\mathcal S\mapsto\mathcal S^\sharp$ is a computable reduction of
$\HT(\Zp^{\NN},\sigma)$ to $\HT(\Wp(\Zp);\{F,V\})$, and the former is $\Pii01$-complete by Theorem~\ref{t:seqZp}. With
(1), $\HT(\Wp(\Zp);\{F,V\})$ is $\Pii01$-complete. The operator $F$ can be eliminated in favour of $V$ by
Lemma~\ref{l:E-closed}(4), which holds over the torsion-free ring $\Zp$; this gives $\{V\}$. By
Lemma~\ref{l:E-section} with $A=\Zp$, $\HT(\Wp(\Zp);\{F,V\})=\HT(\Wbig(\Zp);\{F_p,V_p\})$, and $F_p$ can again be
eliminated in favour of $V_p$; so every finite or computable $\Phi\ni V_p$ gives a $\Pii01$-hard problem, which is in
$\Pii01$ by (1).
\end{proof}

Thus the same finite languages give $\Sig11$-complete problems over $\ZZ$ and $\Pii01$-complete problems over $\Zp$.
Since a $\Sig11$-complete set is not arithmetical (Corollary~\ref{c:nothyp}), no uniform construction can establish
$\Sig11$-hardness over $\Zp$; the proofs of Theorems~\ref{t:wittV} and~\ref{t:wittF} fail exactly where integrality
enters. In Theorem~\ref{t:wittV} the numbers $\delta_k(Y)$ become $p$-adic integers, to which the integer
representation \eqref{eq:E-dprm} does not apply. In Theorem~\ref{t:wittF} the certificate of Lemma~\ref{l:E-cert}
certifies nothing, since $(2t-1)(3t-1)$ has a root in $\Zp$; the next proposition shows that no other
positive-existential certificate can replace it.

\subsection{Obstructions}\label{ss:E-obs}

\begin{proposition}\label{p:wittobs}
Let $p$ be a prime and $N^*=N^{(p)}=(p^{k+1})_{k\ge0}$.
\begin{enumerate}
\item $F$ is an endomorphism of the structure $(\Wp(\ZZ);+,\cdot,0,1,F)$. Hence every Diophantine subset $S$ of
$\Wp(\ZZ)^j$ in the language $\{F\}$ satisfies $F(S)\subseteq S$. In particular:
\begin{enumerate}
\item every Diophantine set containing $V(1)$ contains $p$, so $\{V(1)\}$ is not Diophantine in $\{F\}$;
\item every Diophantine set containing $N^*$ contains $p^jN^*$ for all $j\ge0$, so $\{N^*\}$ is not Diophantine in
$\{F\}$;
\item $\ker F=\{(pc,0,0,\dots):c\in\ZZ\}$, and every nonempty Diophantine subset of $\ker F$ contains $0$.
\end{enumerate}
The same holds for $(\Wbig(\ZZ);F_m)$, $m\ge2$, with $V_m(1)$, $m$ and $s_m(N^{(m)})$ in place of $V(1)$, $p$ and
$N^*$ in (a) and (b), and with $\ker F_m=\{a\in\Wbig(\ZZ):a_n=0\text{ whenever }m\mid n\}$ in (c).
\item For $N\in\Wp(\ZZ)$, $FN=pN$ holds if and only if $N=tN^*$ for some $t\in\ZZ$.
\item Every Diophantine subset of $\Wp(\Zp)$ in the language $\{F\}$ that contains $N^*$ contains $0$. In particular
the system $FN=pN$, $NU=(2V-1)(3V-1)$ has the solution $N=U=0$, $V=c$, where $c=1/2$ if $p\ne2$ and $c=1/3$ if $p=2$
(constant sequences).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $F$ is a ring endomorphism of $\Wp(\ZZ)$, fixes the integer constants and commutes with itself. Hence
$F(t(\bar a))=t(F\bar a)$ for every term $t$, and if $\exists\bar y\bigwedge_it_i=t'_i$ holds at $(\bar a,\bar b)$,
it holds at $(F\bar a,F\bar b)$. Now $V(1)=(0,p,p,\dots)$, so $F(V(1))=(p,p,\dots)=p\ne V(1)$; this gives (a). $F(N^*)=pN^*$
gives (b), and $pN^*\ne N^*$. For (c): $Fw=0$ means $w_k=0$ for $k\ge1$, and \eqref{eq:E-dworkp} at $k=1$ forces
$p\mid w_0$; conversely $(pc,0,0,\dots)$ satisfies \eqref{eq:E-dworkp}. If $a\in S\subseteq\ker F$ then
$0=F(a)\in S$. For $(\Wbig(\ZZ);F_m)$ the same argument applies, using $F_mV_m(1)=m$ (Lemma~\ref{l:E-closed}(2)) and
$F_ms_m(N^{(m)})=s_m(\sigma N^{(m)})=m\,s_m(N^{(m)})$ (Lemma~\ref{l:E-Dm}).

(2) $FN=pN$ means $N_k=p^kN_0$ for all $k$. Then \eqref{eq:E-dworkp} at $k=1$ reads $(p-1)N_0\in p\ZZ$, so $p\mid N_0$;
write $N_0=tp$. Conversely $tN^*\in\Wp(\ZZ)$ since $tp^{k+1}-tp^k\in p^k\ZZ$.

(3) Let $S=\{x:\exists\bar y\ \varphi(x,\bar y)\}$ with $\varphi$ a conjunction of equations. The set of
solutions of $\varphi$ is closed in the compact space $\Wp(\Zp)^{1+|\bar y|}$ (Lemma~\ref{l:E-compact}), so its
projection $S$ is compact, hence closed in $\Wp(\Zp)$. As in (1), $F(S)\subseteq S$ (the argument only uses that $F$
is a ring endomorphism fixing the integers). If $N^*\in S$ then $F^jN^*=p^jN^*\in S$ for all $j$, and
$p^jN^*\to0$ in the product topology, since every coordinate $p^{j+k+1}$ tends to $0$ in $\Zp$. Hence $0\in S$. The
displayed solution is checked coordinatewise: $(2c-1)(3c-1)=0$.
\end{proof}

So with Frobenius alone one cannot define a scaling constant, only an eigenvector $tN^*$ with an unknown factor $t$;
this is why Theorem~\ref{t:wittF} works with ratios and needs the nonvanishing certificate, and why over $\Zp$, where
no positive-existential condition separates $N^*$ from $0$, the method gives nothing.

\subsection{Remarks, prior work and questions}\label{ss:E-remarks}

\begin{remark}[prior work]\label{r:E-prior}
The model theory of rings of Witt vectors has been developed for $\Wp(k)$ with $k$ a perfect field of characteristic
$p$, that is, for complete unramified discrete valuation rings of mixed characteristic and their fraction fields. The
model theory of unramified mixed characteristic henselian valued fields is well understood (see the introduction of
\cite{Kartas} and the references there, among them \cite{BelairCoeff}); van den Dries \cite{vdDriesWitt} studies the
elementary theory of $\Wp(k)$ expanded by a multiplicative set of representatives of the residue field; and B\'elair,
Macintyre and Scanlon \cite{BMS} axiomatise the Witt vectors of $\overline{\FF}_p$ with
the Witt Frobenius as a valued difference field and prove relative quantifier elimination and decidability. Kartas
\cite{Kartas} proves decidability results for perfectoid fields and tame fields of mixed characteristic via the tilting
correspondence, where Witt vectors over perfect rings of characteristic $p$ enter. In all of these the coefficient ring
has characteristic $p$, the ring of Witt vectors is a valuation ring, and the Verschiebung is not part of the language.
We did not find in the literature any study of Diophantine or first-order problems over $\Wbig(\ZZ)$, $\Wp(\ZZ)$ or
$\Wbig(\Zp)$ with Frobenius or Verschiebung operators. The two ingredients of the lower bounds that are not specific
to Witt vectors are the integer coding of paths (Lemma~\ref{l:trees}) and the four-squares countdown of
Lemma~\ref{l:countdown}, whose idea of forcing integrality over $\RR$ goes back to Pogudin, Scanlon and Wibmer
\cite{PSW}.
\end{remark}

\begin{remark}[relation to the coupled-product principle]\label{r:E-principle}
$\Wbig(\ZZ)$ is not a product of copies of a fixed ring, but Lemma~\ref{l:E-Dm} places $(\Wbig(\ZZ),F_m)$ between
$(\mathcal D_m,\sigma)$ and $(\ZZ^{\NN},\sigma)$ by homomorphisms of rings with an operator, and $\mathcal D_m$
contains the ideal $N^{(m)}\ZZ^{\NN}$ of $\ZZ^{\NN}$, a copy of $\ZZ^{\NN}$ rescaled by $N^{(m)}$, with $\sigma$ acting
on it as $m\cdot\sigma$. Theorem~\ref{t:wittF} is therefore an instance of the general pattern of
Section~\ref{s:principle}: coding of sequences in a ring with a shift, here up to an unknown nonzero scale. The scale
cannot be removed (Proposition~\ref{p:wittobs}), and the price is that only rational solutions are transferred back,
which the countdown of Lemma~\ref{l:countdown} tolerates.
\end{remark}

\begin{remark}[positive characteristic]\label{r:E-charp}
For coefficient rings of positive characteristic, such as $\FF_p$ or $\FF_p[t]$, the ghost map is not injective and
nothing in this section applies (for instance $\Wp(\FF_p)\cong\Zp$, while the ghost map of $\Wp(\FF_p)$ takes values in
$\FF_p^{\NN}$).
\end{remark}

\begin{question}\label{q:E-Zp-F}
What is the complexity of $\HT(\Wp(\Zp);\{F\})$ and of $\HT(\Wbig(\Zp);\{F_p\})$? Both are in $\Pii01$ by
Theorem~\ref{t:wittZp}(1); by Proposition~\ref{p:wittobs}(3) every Diophantine condition in this language that holds
at $N^*$ also holds at $0$, so the interpretation used in Theorem~\ref{t:wittZp}(2) is not available. Is the problem
decidable, or $\Pii01$-complete?
\end{question}

\begin{question}\label{q:E-Zp-ell}
For $\ell\ne p$ the element $\ell$ is a unit of $\Zp$, so $\ell^{-1}V_\ell(1)$ is an idempotent of $\Wbig(\Zp)$ and
$\Wbig(\Zp)$ splits accordingly. What is the complexity of $\HT(\Wbig(\Zp);\Phi)$ when $\Phi$ contains only operators
$F_m,V_m$ with $p\nmid m$?
\end{question}

\section{Summary and open problems}\label{s:synthesis}
Table~\ref{tab:all} lists the exact levels obtained. In each row the language consists of the ring operations, the integers and the listed constants or operators, and ``complete'' refers to many-one reductions.

\begin{table}[ht]
\centering
\small
\begin{tabular}{p{0.47\textwidth}p{0.22\textwidth}p{0.2\textwidth}}
\hline
Structure & Level of $\HT$ & Reference\\
\hline
$\OO(\CC^2)$; $z_j$, $e^{2\pi iz_j}$ & $\Sig11$-complete & Thm.~\ref{t:entire}\\
$\OO(\CC^2)$; $z_j$, $e^{2\pi iz_1}$, $e^{2\pi i(z_2-\omega z_1)}$, $\omega$ computable & $\Sig11$-complete & Thm.~\ref{t:tilt}\\
$\OO(\CC^2)$; $z_j$, $s(z_j)$, for $s=\sin\pi z$, $1/\Gamma$, \dots & $\Sig11$-complete & Cor.~\ref{c:B-examples}\\
$\OO(\Cp^2)$; $z_j$, $s(z_j)$ & $\Sig11$-complete & Thm.~\ref{t:padic}\\
growth rings in $\OO(\CC^2)$; $z_j$, $e^{2\pi iz_j}$ & $\Sig02$-complete & Thm.~\ref{t:growth}\\
$\OO(\CC^2)$, computable witnesses & $\Sig03$-complete & Thm.~\ref{t:ladder}\\
$\OO(\CC^2)$, hyperarithmetical witnesses & $\Pii11$-complete & Thm.~\ref{t:ladder}\\
$\ZZ^\NN$, $\QQ^\NN$, $\RR^\NN$; $\sigma$ & $\Sig11$-complete & Thms.~\ref{t:seqZ}, \ref{t:seqR}\\
$\Zp^\NN$; $\sigma$ & $\Pii01$-complete & Thm.~\ref{t:seqZp}\\
$K^\NN$, $K$ algebraically closed; $\sigma$ & decidable \cite{OPS} & Thm.~\ref{t:seqC}\\
$A^\NN$, $A$ finite; $\sigma$ & decidable & Prop.~\ref{p:finite}\\
$\Wbig(\ZZ)$; no operator & $\Sig01$-complete & Prop.~\ref{p:wittring}\\
$\Wbig(\ZZ)$; any $F_m$ or $V_m$, $m\ge2$ & $\Sig11$-complete & Cor.~\ref{c:E-all}\\
$\Wp(\ZZ)$; $F$ or $V$ & $\Sig11$-complete & Cor.~\ref{c:E-all}\\
$\Wp(\Zp)$; $V$ or $F,V$ & $\Pii01$-complete & Thm.~\ref{t:wittZp}\\
\hline
\end{tabular}
\caption{Exact levels of the Diophantine problems treated in this paper.}\label{tab:all}
\end{table}

Three observations organise the table. First, every $\Sig11$ lower bound has the shape of Theorem~\ref{t:principle}: an integer per factor, a shift between factors, and Kleene's tree problem. For entire functions, integer sequences and Witt vectors with Verschiebung the theorem applies directly; for real and rational sequences and Witt vectors with Frobenius integrality is forced by the countdown of Lemma~\ref{l:countdown}. In $\OO(\CC^2)$ and $\OO(\Cp^2)$ the factors are lines, in sequence rings they are coordinates, and in Witt vectors they are the ghost components along a geometric progression of indices. Second, the upper bounds below $\Sig11$ all come from a compactness property of the space of candidate solutions: compact factors in Theorem~\ref{t:cap}, normal families in Theorem~\ref{t:growth}. Third, compactness fixes only an upper bound. Within it the level depends on finer structure: digits in $\Zp$ carry a Turing machine tape, while algebraically closed fields admit an effective Nullstellensatz for difference equations \cite{OPS}.

\subsection{Open problems}
The following questions are left open by the results above. The first two are the most significant.

\begin{question}\label{q:onevar}
Is $\HT(\OO(\CC);z)$ decidable? If it is undecidable, is it $\Sig11$-hard? Theorem~\ref{t:plain} reduces $\Sig11$-hardness to the Diophantine definability of integrality on $\NN$ and of one shift-type coupling, and Proposition~\ref{p:pointwise} shows that without a coupling the natural class of systems stops at $\Pii02$.
\end{question}

\begin{question}\label{q:plain}
Is $\HT(\OO(\CC^2);z_1,z_2)$ $\Sig11$-complete? Undecidability in several variables is known in the meromorphic setting \cite{PheidasVidaux}. Theorem~\ref{t:plain} gives $\Sig11$-completeness if the family $\{(c,e^{cz})\}$ is Diophantine in $\OO(\CC)$. The same question arises for $\OO(\Cp^2)$ in the language $\{z_1,z_2\}$, where no Diophantine way of producing a function with infinitely many zeros is known.
\end{question}

\begin{question}\label{q:wittF}
Determine the level of $\HT(\Wp(\Zp);\{F\})$, which lies in $\Pii01$. The method of Theorem~\ref{t:wittF} degenerates over $\Zp$ by Proposition~\ref{p:wittobs}. The same question is open for $\Wbig(\Zp)$ with operators of index prime to $p$, and for Witt vectors of rings of positive characteristic such as $\FF_p[t]$.
\end{question}

\begin{question}\label{q:Qp}
Determine the level of $\HT(\Qp^\NN,\sigma)$, which is $\Pii01$-hard and $\Sig11$. Determine the level of $\HT(R^\NN,\sigma)$ for an $\aleph_1$-saturated real closed field $R$, which is $\Pii01$ by Theorem~\ref{t:cap}; the countdown of Lemma~\ref{l:countdown} does not terminate at infinite elements.
\end{question}

\begin{question}\label{q:natural}
Is there a ring given without reference to computability whose Diophantine problem is hyperarithmetical but not arithmetical, or $\Pii11$-complete? The intermediate levels in Theorem~\ref{t:ladder} are obtained by restricting the witnesses to classes defined by computability.
\end{question}

\begin{question}\label{q:converse}
Does every structure with a $\Sig11$ presentation and a $\Sig11$-complete Diophantine problem admit a sequence coding in the sense of Definition~\ref{d:coding}? Is there an ordinal rank on the unsolvable systems over $\OO(\CC^2)$ with exponentials that is intrinsic, in the sense of not depending on a reduction to trees? Proposition~\ref{p:ranks} excludes ranks bounded in terms of the shape of the system.
\end{question}

\begin{question}\label{q:real}
Is there a version of Theorem~\ref{t:mainA} for real analytic or continuous functions on $\RR^2$ with $\sin\pi x_1,\sin\pi x_2$ named? The quotient by $\sin\pi x_2$ is again a product over lines, but no Diophantine definition of the integers as constants on a line is available, since Picard's theorem has no real counterpart.
\end{question}

\section*{Acknowledgments}
Anthropic Claude assisted in developing the arguments and preparing the manuscript.

\end{document}